\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\ve}{\varepsilon}
\newcommand{\bL}{\overline L}
\newcommand{\ip}[1]{\left\langle #1\right\rangle}

\newcommand{\ii}{\mathrm i}
\newcommand{\id}{\mathbf 1}

\hypersetup{pdftitle={The conformal field theory of critical random-cluster connectivities},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, conformal field theory, Fortuin-Kasteleyn clusters, critical percolation, operator product expansion, logarithmic conformal field theory},pdfsubject={Critical planar random-cluster models}}
\title{\bfseries The conformal field theory of\\critical random-cluster connectivities}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{December 21, 2026\quad\small Version 2\quad\DOI{10.5281/zenodo.25507960}}
\begin{document}
\maketitle
\begin{abstract}
From the square-lattice loop limits we construct the conformal field theory generated by critical cluster connectivities on the sphere for every real \(1\le q\le4\). The connectivity probabilities determine the minimal theory uniquely. Its operator products agree under smooth spectral cutoffs. Sharp cutoffs give unbounded sums for a single four-point probability on a dense set of \(q\). At percolation a four-point logarithm fixes the bulk coupling \(b=-5\).
\end{abstract}

\section{What a connectivity probability determines}\label{sec:intro}

Mark four sites in a critical random-cluster configuration. Ask that the
first two belong to one cluster and the last two to a different cluster.
Move the first pair together and rotate it. At percolation the second
angular harmonic, in the local coordinates specified below, contains a
term proportional to
\[
                        r^2\log(1/r).
\]
Its coefficient detects the stress tensor even though the stress tensor
has zero two-point function with itself. This is an example of the general
question we address. How much of a conformal field theory can one read
off from the probabilities of specified cluster connections?

We use the Fortuin--Kasteleyn (FK) model at its critical point on the
square lattice. For distinct points \(z_1,\ldots,z_m\), let \(\pi\) be
a partition of their indices into blocks of size at least two. Write
\(P_\pi\) for the scaling limit of the probability that two marked sites
are connected \emph{if and only if} they belong to the same block,
divided by one common normalization factor per site. We fix this factor
by \(P_{12}(z,w)=|z-w|^{-2d}\), where the subscript \(12\) denotes a
single block. Throughout,
\begin{equation}\label{eq:parameters}
 q=4\cos^2(\pi/t),\qquad 1\le t\le\tfrac32,\qquad
 \kappa=4t,\qquad d=\frac{(2-t)(3t-2)}{8t},\qquad
 c=1-\frac{6(t-1)^2}{t}.
\end{equation}
We take the mesh limit with all points separated, before any limit that
brings points together.

A circle splits a measurement into an inside and an outside. A block
that meets both sides gets the same name on both. For example, the cut
\(12\mid34\) in the event above has no shared block, whereas a circle
around sites 1 and 3 has two. A block confined to one side is called
private. In a disk coordinate shrink the inside by
\(\zeta=e^{-T+i\theta}\), including the factor \(|\zeta|^d\) for each
of its sites. In the coordinate on the other side use inversion
\(z=1/y\), with a factor \(|y|^{-2d}\) per site. The coefficients of
\begin{equation}\label{eq:grade}
                   e^{-\rho T+i\ell\theta}T^j
\end{equation}
are bilinear in the two tests. A field at grade \((\rho,\ell)\) is an
inside test projected to that grade, with two projections identified
when their constant coefficients (\(j=0\)) agree against every
compatible outside test. We allow finite complex linear combinations.
The theorem explains why this definition retains even the higher
powers of \(T\).

\begin{theorem}[Sphere theory of FK connectivities]\label{thm:main}
Fix a real \(1\le q\le4\). Use the critical square-lattice FK and loop
exploration inputs specified below. The functions \(P_\pi\) determine
the following theory on the sphere.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The grade spaces have finite total dimension below each fixed
dimension bound, including the shared-block labels in a fixed ordering.
They carry a nondegenerate symmetric bilinear pairing \(B\), a vacuum
\(\Omega\), and two commuting Virasoro actions of central charge \(c\)
in \eqref{eq:parameters}. On a grade, \(L_0-\overline L_0=\ell I\)
with \(\ell\in\Z\), and \(N=\rho I-L_0-\overline L_0\) is nilpotent.
The coefficient of \eqref{eq:grade} on projections \(x,y\) is
\(B(N^j x,y)/j!\).
\item Every finite sum of homogeneous states admits local representatives
in connectivity measurements, in correlations at separated points.
Three such projections determine the product at every output grade by
inverting \(B\) there. This includes the two vacuum stress descendants
and their Ward identities.
\item Fix a finite set of states, their local coordinates and the
incidences of their shared blocks. In every finite tree of nested
disks with positive clearance, contractions with exact vertex tensors
converge to the same sphere correlation as the smooth spectral cutoffs
of Section~\ref{sec:crossing} tend independently to infinity. The
convergence is locally uniform with all fixed derivatives. For widths
\(M_e\) on the internal edges, the error on compact buffered families
and bounded depth intervals is at most
\[
 C\left(\prod_e\bigl(1+\exp(-aM_e/\log M_e)\bigr)-1\right)
 \qquad (a>0)
\]
for sufficiently large widths.
\item Exact values of the separated densities suffice to recover the
occupied dimensions and the product matrices by limits, without an
initial list of candidate dimensions. At every fixed inclusive cutoff
the spin labels, multiplicities and Jordan block counts stabilize in
the procedure of Section~\ref{sec:recovery}.
\end{enumerate}
At \(q=1\), put \(\tau=L_{-2}\Omega\). There is a state \(t_{\log}\)
satisfying
\begin{equation}\label{eq:partner}
 (L_0-2)t_{\log}=\overline L_0 t_{\log}=\tau,\qquad
 L_2t_{\log}=-5\Omega .
\end{equation}
There is a reflected partner for the other chirality.
\end{theorem}

Incidences in (iii) specify a global partition of the names on the
external legs. Each class meets at least two legs and uses at most one
name per leg. On an internal edge one passes exactly the classes meeting
both sides. A child disk and its siblings have disjoint closures inside
the parent and avoid the other insertions there, with positive clearance
even at the largest allowed child radii. These conditions define the
admissible expansions compared in (iii). In particular, comparing two
channels requires following the same partition in both.

\paragraph{Inputs.}
We use the critical FK crossing, arm and comparison theorems cited in
Sections~\ref{sec:plane}, \ref{sec:packets} and \ref{sec:thermal}.
Below four we use the loop limit of the OpenAI Math preprint \cite{OAI},
including the wired-square exploration, clocks, switches and matching
of ordered loops in its Sections 13--15. The plane convergence theorem
already retains ordered traversals. We also need the coupling to the
exploration tree in the wired square. We use the nesting law \cite{SSW}, the
conditional loop and chord laws of \cite{GMQ,AMY,FLPW}, and the
boundary estimates specified in Sections~\ref{sec:loss}--\ref{sec:marks}.
At four we use the plane limit of \cite{HM}, the loop matching
of \cite{P2}, and the continuity and plane couplings of
\cite{AHPS,KW}. The proof below makes explicit the use of these results, including the
supporting arguments in \cite{OAI}. All lattice inputs are applied at
fixed parameter. In particular we need no mesh threshold uniform as
\(q\) decreases to one.

\paragraph{Why the four-state endpoint needs its own argument.}
The four-state Potts spin fields generate the \(c=1\) inversion
orbifold under the hypotheses of \cite{Four}. Here we keep the
cluster partition also at four. The distinction appears already
in the count of five-point observables \cite{DV}. There are eleven partitions without
singletons, one full block and ten splits into a pair and a triple.
Four colours give at most ten independent spin combinations there.
Indeed a centred spin takes values in the standard representation
of the permutation group on four letters. Its character is the number
of fixed letters minus one. Averaging the fifth power of this character
gives the dimension of the invariant tensors,
\[
 \frac{3^5+6\cdot1^5+3\cdot(-1)^5+8\cdot0^5+6\cdot(-1)^5}{24}=10.
\]
Section~\ref{sec:four} reaches the geometric endpoint by following
groups of dimensions as \(q\) increases to four. It gives, in
particular, a direct formula for the stress from a single pair
in the presence of any separated spectator partition.

\paragraph{Uniqueness and summation.}
With the mark fixed, the theory generated by these measurements
is unique up to a unique isomorphism
(Theorem~\ref{unique:theorem}). We give explicit products for
two infinite families in Section~\ref{sec:constants}.
The smooth cutoff in (iii) has mathematical content. For a dense
\(G_\delta\) set of parameters the partial sums by dimension of the
opening four-point measurement are unbounded at every positive
radius below one, even after averaging the angle
(Theorem~\ref{sharp:failure}). Theorem~\ref{sharp:tree} gives a
positive result for products with thermal insertions.
At four, Section~\ref{logs4:section} exhibits the missing
five-point direction and a quadratic logarithm on six sites
under the additional spin inputs of \cite{Four}.

\paragraph{Relation to earlier work.}
Bootstrap studies of Potts connectivities and loop models
organize four-point functions into channels with nontrivial
multiplicities \cite{PRS,NRJ,Cai}. We start from exact probabilities
at arbitrary finite lists of points. Camia and Feng
\cite[Theorem~1.1]{CFI} obtain their conformally covariant limits
at \(q=2\). We extend the radial construction of \cite{Radial}
by shifting the two probes independently in an annular determinant.
This gives a bound uniform near percolation. We prove the complex
estimates needed to go from the large separations of \cite{Products}
to every buffered separation, with arbitrary external states.
We also derive the stress action used in \cite{Thermal,Perc} and
justify the collision of \cite[Section~4]{Perc} by tracking one
averaged measurement.

The bulk value \(b=-5\) in \eqref{eq:partner} was predicted in
\cite{V}. For logarithms in cluster observables see also \cite{VJ,CF}.
For site percolation on the triangular lattice, Gandolfi
\cite[Theorem~14.1]{Gandolfi} identifies states by their exterior
effects and obtains this coupling from energy and a logarithmic
scalar. The companion paper \cite[Theorems~2.1--2.2]{GandolfiFour}
compares five groupings of four densities at selected orders
with remainders. Here we study square-lattice bond percolation.

\clearpage
\subsection{A guide to the proof}\label{sec:guide}
Figure~\ref{fig:roadmap} separates three questions. Which fields can a
connectivity measurement see? Do their products give back the original
probabilities? Can we find the dimensions and coefficients without
guessing them? The middle column is the place to start. The diagram gives the
construction below four. Section~\ref{sec:four} carries the result
to the endpoint.
\begin{figure}[!htp]
\centering
\newcommand*{\rmloc}[1]{\\[2pt]{\color{black!70}#1}}
\begin{NoHyper}
\begin{tikzpicture}[
 x=1cm,y=1cm,font=\footnotesize,
 execute at begin node={\thickmuskip=5mu\medmuskip=4mu\relax},
 >={Stealth[length=1.8mm,width=1.3mm]},
 thmlook/.style={fill=black!80,draw=black,line width=0.8pt},
 ourslook/.style={rounded corners=1.3mm,fill=black!16,draw=black,line width=0.6pt},
 knownlook/.style={fill=white,draw=black,line width=0.5pt},
 redolook/.style={fill=white,draw=black,line width=0.5pt,
  path picture={\draw[black,line width=0.5pt]
   ([shift={(1.8pt,1.8pt)}]path picture bounding box.south west) rectangle
   ([shift={(-1.8pt,-1.8pt)}]path picture bounding box.north east);}},
 toollook/.style={rounded rectangle,fill=black!9,draw=black,line width=0.6pt},
 box/.style={rectangle,align=center,text width=4.15cm,inner xsep=2pt,
   inner ysep=4pt,minimum height=1.38cm},
 thm/.style={box,text width=14.65cm,thmlook,text=white,
   font=\footnotesize\bfseries,minimum height=1.12cm},
 ours/.style={box,ourslook},known/.style={box,knownlook},
 redo/.style={box,redolook,inner ysep=5pt},
 tool/.style={toollook,align=center,inner sep=4pt,minimum height=0.75cm},
 sw/.style={rectangle,minimum width=0.55cm,minimum height=0.34cm,inner sep=0pt},
 lg/.style={anchor=west,inner sep=2pt,text height=1.6ex,text depth=0.3ex},
 use/.style={->,line width=0.55pt,draw=black!80},
 band/.style={->,line width=0.9pt,draw=black!50},
 col/.style={rounded corners=2.5mm,fill=black!3,draw=black!30,line width=0.5pt}]
\foreach \x in {0,5.15,10.30}
 \draw[col] (\x,-1.05) rectangle ++(4.80,-8.28);
\node[thm] (main) at (7.55,0)
 {Theorem~\ref{thm:main}\quad Critical FK connectivities, \(1\le q\le4\)\qquad Endpoint transfer in \S\ref{sec:four}};
\node[redo] (cross) at (2.40,-2.00)
 {Crossing for all finite\\external states\rmloc{Theorem~\ref{crossing:theorem}}};
\node[ours] (fields) at (7.55,-2.00)
 {Local fields and\\operator products\rmloc{\S\ref{sec:algebra}}};
\node[ours] (find) at (12.70,-2.00)
 {Spectrum and\\product coefficients\rmloc{Theorem~\ref{recovery:theorem}}};
\node[ours] (complex) at (2.40,-4.08)
 {Joint continuation\\in all cut depths\rmloc{Proposition~\ref{analytic:domain}}};
\node[redo] (one) at (7.55,-4.08)
 {Stress at \(q=1\) from\\a four-point logarithm\rmloc{Proposition~\ref{endpoint:log}}};
\node[ours] (bands) at (12.70,-4.08)
 {Recover the generators\\from shifted samples\rmloc{Lemma~\ref{recovery:generators}}};
\node[ours] (disk) at (2.40,-6.16)
 {Evolution in a disk\\with marked points\rmloc{\S\S\ref{sec:loss}--\ref{sec:marks}}};
\node[ours] (stress) at (7.55,-6.16)
 {Stress at \(1<q<4\) from\\two connected pairs\rmloc{\S\S\ref{sec:thermal}--\ref{sec:null}}};
\node[ours] (bound) at (12.70,-6.16)
 {A uniform error bound\\over all the samples\rmloc{Lemma~\ref{recovery:uniform}}};
\node[known] (law) at (2.40,-8.24)
 {Conditional laws of\\loops and chords\rmloc{\cite{GMQ,AMY,FLPW}}};
\node[ours] (powers) at (7.55,-8.24)
 {Which powers can\\occur at a cut?\rmloc{Proposition~\ref{shell:support}}};
\node[redo] (packet) at (12.70,-8.24)
 {One determinant bound\\for all the cuts\rmloc{Proposition~\ref{packets:det}}};
\foreach \top in {cross,fields,find}
 \draw[use] (\top.north) -- (\top.north |- main.south);
\foreach \low/\high in {law/disk,disk/complex,complex/cross,
 powers/stress,stress/one,one/fields,packet/bound,bound/bands,bands/find}
 \draw[use] (\low.north) -- (\high.south);
\draw[use] (fields.west) -- (cross.east);
\draw[use] (fields.east) -- (find.west);
\draw[use] (disk.east) -- (4.98,-6.16) -- (4.98,-8.24) -- (powers.west);
\draw[use] (packet.west) -- (powers.east);
\node[tool,text width=13.85cm] (shared) at (7.55,-10.12)
 {Shared method\quad Keep the cluster names when cutting a normalized plane measurement
 \quad \S\S\ref{sec:plane}--\ref{sec:packets}};
\foreach \x in {2.40,7.55,12.70}
 \draw[band] (\x,0 |- shared.north) -- (\x,-9.33);
\node[sw,thmlook] (a) at (.48,-11.02) {};
\node[lg] at (a.east) {main theorem};
\node[sw,ourslook,rounded corners=.6mm] (b) at (5.03,-11.02) {};
\node[lg] at (b.east) {ingredient proved here};
\node[sw,knownlook] (c) at (10.18,-11.02) {};
\node[lg] at (c.east) {cited result};
\node[sw,redolook] (d) at (.48,-11.63) {};
\node[lg] at (d.east) {adapted argument};
\node[sw,toollook,minimum width=.7cm] (e) at (5.03,-11.63) {};
\node[lg] at (e.east) {shared method};
\draw[use] (9.90,-11.63) -- (10.46,-11.63) node[lg] {used in the proof};
\end{tikzpicture}
\end{NoHyper}
\caption{Read upwards from the plane measurements. The middle column
constructs the fields used on both sides. The left column sums their
products, and the right column recovers the data of each product.
Black arrows show the main proof dependencies. Grey arrows indicate
use of the shared method. The preceding comparison with earlier work
explains the double borders.}
\label{fig:roadmap}
\end{figure}
\paragraph{Follow two pairs.}
Return to the four marked sites. Draw a circle around the first pair
and imagine observing only the outside. If the two sites belong to a
private cluster, nothing has to connect them to the other pair. If the
two clusters coincide, one cluster has to pass through the circle.
When we move the circle we must retain that distinction. Forgetting
it would add two probabilities whose small-distance expansions start
at different orders. With more sites the same prescription is to
give each cluster that crosses the cut a name and keep that name on
both sides.

\paragraph{Read a field from a coefficient.}
Shrink the inside picture while keeping the outside fixed. A power
of the radius records a dimension and a Fourier harmonic records a
spin. At first each coefficient is just a number. Now vary the
outside in every allowed way. The resulting list of numbers is the
field, specified by everything that can detect it. This viewpoint
explains why the size of a matrix matters. If all such matrices have
rank at most ten at a particular grade, no eleventh independent field
at that grade can be distinguished by any of the tests. The annular
argument in Section~\ref{sec:packets} makes this bound finite at every
fixed order. Moving the circle adds to the depth \(T\). Translating
a polynomial in \(T\) mixes its coefficients, and this mixing gives
the nilpotent part of the dilation operator.

\paragraph{Find the stress tensor.}
For \(1<q<4\), first ask only that both pairs be connected internally.
Whether they are part of the same cluster is left undecided. Subtract
the product of the separate probabilities. Averaging the resulting
covariance over two bands of sites gives a strictly positive signal.
The disk calculation lists which dimensions can occur. At the thermal
dimension it rules out the term in which all four sites are connected.
Thus the signal belongs to the two \emph{distinct} clusters we wanted.
This gives a way to normalize the thermal field. Exploring one chord
from either end gives two equations for the same measurement. Taken
together they force a differential equation for the thermal field.
The second angular harmonic in the product of two such fields then
acts on all the other sites exactly as the stress tensor should.

\paragraph{What changes at percolation?}
At \(q=1\) the stress tensor pairs to zero with itself. This leaves
open whether the field itself vanishes.
Instead follow the second harmonic of the original two-pair event
as \(q\) decreases to one. Two powers approach one another. Their
difference has the elementary limit
\[
       \frac{r^2-r^{2+\delta}}{\delta}
          \longrightarrow r^2\log(1/r).
\]
The difficulty is to see these two powers together in the measured
function. Values at fixed distances can converge while individual
coefficients diverge. A determinant estimate isolates the pair of
powers as a group. Two fixed distances then determine the slope in
\(T\). The disk calculation shows how this single calibration fixes
the response against every outside test. This is the step that turns
a four-site logarithm into a statement about a field.

\paragraph{Why products converge.}
The left column addresses a different difficulty. A list of powers
correct to every finite order can miss a nonzero function of the
radius, for instance \(e^{-1/r}\) on \(r>0\). We therefore follow
the loops as the disks shrink and continue the resulting averages to
complex depths. The estimate works with a separate depth for every
circle. This lets us keep the desired coefficient at each external
point while summing over the fields at the internal circles. A smooth
window keeps low dimensions unchanged and turns off the high ones
gradually. Every admissible way of drawing the circles returns the
same original measurement with the same external coefficients taken.
This gives crossing.

\paragraph{How to read off the spectrum.}
In the right column, place many different tests on the two sides of
a long annulus. At large depth a finite band of dimensions is visible
above the error from the next band. The rank at that scale counts
the states. Changing the depth or the angle by a small amount on just
one side measures the action of dilations or rotations on those states.
A second, shorter annulus then resolves the individual coefficients.
The tests use the continuum probabilities at separated points. Each
stage is finite, but a stage by itself cannot tell us that the answer
has stabilized.

\paragraph{How to reach four.}
A direct substitution would erase a boundary condition in the
analytic argument. Instead we impose it at each \(q<4\), then
bound the resulting functions uniformly as \(q\) approaches four.
Within a finite window a sum of powers and logarithms satisfies
a linear differential equation in depth. Its roots can merge.
Passing the equation to the limit keeps the merged terms together
and allows new logarithms. At spin two, the stress stays isolated,
so we can follow its normalization without choosing a basis for
any of the merging groups.

\paragraph{Where uniqueness enters.}
Compare the measurements in any two realizations by putting a
test field at infinity. The pairing fixes each coefficient of a
shrinking disk. Repeating this one disk at a time fixes the
products, including logarithmic terms. Only states that the
measurements can detect enter this conclusion.

\begingroup
\small
\hypersetup{linkcolor=black}
\tableofcontents
\endgroup

\section{From square-lattice clusters to plane densities}\label{sec:plane}

Write \(B_r(z)\) for the open Euclidean disk and \(B_r=B_r(0)\).
Let \(\phi\) be the critical random-cluster law on \(\Z^2\), with
\(p_c=\sqrt q/(1+\sqrt q)\). Until Section~\ref{sec:four} we work in the range
\[
 1\le q<4,\qquad q=4\cos^2(\pi/t),\qquad
 1<t\le 3/2,\qquad \kappa=4t,\qquad
 d=\frac{(2-t)(3t-2)}{8t}.
\]
Write \(\pi_1(R)=\phi[0\leftrightarrow\Z^2\setminus B_R]\).
For \(m\) distinct points \(z_j\) take any \(x_j^N\in\Z^2\) with
\(x_j^N/N\to z_j\). Let \(G_N(\Pi)\) say that the partition of
the \(x_j^N\) into open clusters is exactly \(\Pi\).
Paths are unrestricted in the plane.

\begin{proposition}[Ordinary plane densities]\label{plane:densities}
There is \(C_2=C_2(q)>0\) such that, with \(a_N=\sqrt{C_2}\,\pi_1(N)\),
every partition \(\Pi\) without singletons has a continuous, strictly
positive density on separated configurations,
\[
 P_\Pi(z)=\lim_{N\to\infty}a_N^{-m}\phi[G_N(\Pi)].
\]
Convergence is locally uniform for uniformly converging site
approximations. The empty value is one and the pair value is
\(|z_1-z_2|^{-2d}\). Reflection in the real axis preserves the densities.
For a M\"obius map \(f\) finite at the sites,
\begin{equation}\label{plane:covariance}
 P_\Pi(f(z))=\left(\prod_{j=1}^m |f'(z_j)|^{-d}\right)P_\Pi(z).
\end{equation}
\end{proposition}

We use the disk replacement argument of \cite[Sections~2--3]{Potts}
for this proposition. We also need the conditional law on both sides
of an ordered loop. We derive it first, then identify \(d\) by counting
loops in a fixed annulus and testing their first surrounding children.
This gives the exponent before introducing any measures on clusters.

\subsection{Lattice and loop inputs}

We use criticality, uniqueness and absence of infinite clusters
\cite[Theorem~1]{BDC}, \cite[Theorems~2--3]{DST}, and the FK spatial
Markov property, positive association, boundary comparison and planar
duality \cite[Theorem~3.8, Lemmas~4.13--4.14, Theorems~4.19, 4.31
and 6.13]{Grimmett}. In particular the dual law translated by a half
lattice diagonal is the same plane law, with finite clusters of both
types. We use buffered rectangle crossings uniformly in boundary
conditions, a priori arm bounds and quasi-multiplicativity
\cite[Theorem~2.1 and Propositions~2.2--2.3]{DM}. In a fixed-ratio
annulus each type has a uniformly positive chance of a surrounding
circuit given the outside edges, by gluing overlapping rectangles in
the interior. We allow rounding inside fixed margins. Constants and
positive powers in estimates here may depend on \(q\).

At mesh \(1/N\) let \(\Gamma_N\) consist of all the disjoint medial
interfaces drawn as in \cite[p.~8]{OAI}. The limit \(\Gamma\) is whole-plane nested
\(\mathrm{CLE}_\kappa\) by \cite[Section~1.2 and Theorem~1.1(ii),
p.~5]{OAI}. We use the full free-plane sequence and the
M\"obius invariance of this law \cite[Theorem~1.1]{GMQ}.
Matching on the sphere keeps multiplicities and whole traversals
modulo change of time, cyclic shift and reversal, identifying paths
at zero distance. In particular, above any positive spherical
diameter threshold loops have partners with uniformly close
parametrizations in a matching of sufficiently small error.

We need a separate input from the square construction in
\cite[Sections~13--15]{OAI}. In a square with perimeter edges
open, use the joint subsequential construction with the canonical
nested ensemble. We use the tree with its intrinsic clocks and
common histories through separation, the actual successive switches
and common precursor for shared labels
\cite[Section~13.1, Proposition~14.4, Lemmas~15.3--15.4 and
15.6]{OAI}. The consequence used here is the two-way identification
of the complete ordered loops away from the square wall, with
multiplicity \cite[Proposition~15.7]{OAI}. The identification of
traversals is used only for loops disjoint from the wall.

In the canonical square and disk laws we use ordinary nesting.
Exposing one generation leaves independent ordinary nested ensembles
in the open components of nonzero winding, in conformal disk charts.
Exposed traces avoid these open regions. Every loop occurs at finite
depth, has a nonempty winding interior and visits the domain interior
on every varying traversal interval. We use the gasket and independent
component rule of \cite[pp.~1--2, Proposition~1]{SSW} together with
the ordered path conventions and geometry of \cite[Lemma~15.1,
Section~15.2 and Lemma~15.2, p.~95]{OAI}. The interior-visit
property transports from the square to the disk.

\subsection{Comparison on complete local records}

Let \(\mathcal R_R\) retain all complete ordered loops compactly
contained in \(B_R\), at a sequence of positive diameter cutoffs
decreasing to zero. Write \(\mu_R\) for its plane law and
\(\mu_{L,R}\) for its canonical law in a centered square of half-side
\(L\).

\begin{lemma}\label{plane:comparison}
For \(L\) sufficiently large compared with \(R\), there are
\(C,\alpha>0\) independent of \(L,R\) such that
\begin{equation}\label{plane:relative}
 (1-C(R/L)^\alpha)\mu_R\ \le\ \mu_{L,R}\
 \le\ (1+C(R/L)^\alpha)\mu_R .
\end{equation}
\end{lemma}

\begin{proof}
First compare the lattice states on every edge in \(B_{3R}\)
in physical coordinates. Across a fixed positive relative gap the
inner marginals under any outer wirings are comparable on every event,
as in \cite[Section~2.1]{Radial}. Indeed, relative to free boundary
the density is increasing in the observed edges by comparison of
the conditional opening odds. At the all-open extreme, exposing an
outermost open circuit in the gap under free boundary leaves a wired
interior dominating the other marginal. At the all-closed extreme,
explore under the other boundary condition all physical clusters
touching the boundary, including their incident closed edges. A dual
guard keeps the exploration away from the observation with probability
bounded below. On each such history the remaining free graph is
dominated by the original free graph. The two circuit bounds give
both inequalities. Mixtures include the plane law, and Bayes' formula
gives the reversed comparison for exterior observations given interior
edges.

To obtain decay, follow the induced boundary partitions at successive
inward square cuts of ratio eight. Given any wiring at radius \(8a\),
the band from \(a\) to \(3a\) has law dominating a common fixed
multiple of the corresponding free-box marginal. Restrict this common
part to a dual circuit in the interior of the band. Its mass remains
bounded below. On it the outgoing wiring at \(a\) is determined by
the band alone. Coupling the band draws on this common part contracts
the total variation distance of the wiring laws by a fixed factor
per step. Stop with a fixed gap to \(B_{3R}\). Under every final
wiring the probability of an observed event is at most a constant
times its plane probability by the preceding comparison. Multiplying
by the coupling failure probability gives the stated relative error
on lattice events.

The ordered record of complete mesh loops in \(B_{2R}\) is local to
these edges. Follow the tile pairings and discard a traversal on exit.
For the square take a joint limit as above. Choose a radius between
\(R\) and \(2R\) and decreasing positive cutoffs avoiding all ties
in both limiting records, possible by countability and Fubini.
At finitely many such cutoffs the record maps are continuous almost
surely in ordered matching. The square identification applies since
the window is strictly interior. Pass the relative inequalities to
nonnegative continuous tests, then to Borel sets and through the
cylinder algebra to the full sequence of records. Measurable
restriction to \(B_R\) gives \eqref{plane:relative}.
\end{proof}

\subsection{Nesting and the counted law}

For a loop \(L\), denote by \(I(L)\) and \(E(L)\) the open sets off
its trace of nonzero and zero index respectively, including infinity
in \(E(L)\). No loop meets a specified deterministic point almost
surely. Indeed a strict hit of \(B_r(z)\) by a loop of diameter
greater than \(b\), for \(r\ll b\), forces on the mesh a bank arm
from the enlarged disk to distance \(b/3\). The open-event bound
under matching and \cite[Proposition~2.2]{DM} give \(C(r/b)^\alpha\)
for this probability. Send \(r\) to zero and exhaust \(b>0\).
Inversion handles infinity, so each loop is compact in the plane.

By \eqref{plane:relative} and exhaustion, the winding interior is
nonempty for every loop. No varying subarc lies on another loop.
In the square, a varying interval contains a double visit to some
interior point and there are no triple visits
\cite[Lemmas~15.1(ii) and 15.2]{OAI}. The comparison transfers this
simultaneous property. The index off each trace takes only \(0\)
and a single sign by Jordan approximation. For distinct \(A,L\),
\(A\setminus L\) lies on one side of \(L\), since points on both
sides would give disjoint Jordan approximants violating that property.
Write \(A\prec L\) on the interior side. Interior inclusion for nested
pairs and disjointness for unrelated pairs follow by the same
approximation, as in \cite[Lemma~2.1]{Potts}.

We will also use convergence of the conformal radius in the
spherical complementary component of a marked point off a matched
loop, measured in a fixed local coordinate at the point. To see
this, first translate converging marks to zero. Send a point on
each matched trace converging to a point of the limit trace to
infinity, by M\"obius maps fixing zero with derivative one.
In these charts each compact subset of the limiting zero component
is eventually in the approximating component, by connecting it
to zero inside a compact connected subset off the trace. Conversely
each limiting boundary point is approached by points of the removed
traces, so no larger connected open set containing zero is a kernel
along any subsequence. The kernel theorem gives the claim, even when
the original component contains infinity.

Simultaneously at any prescribed countable collection of targets
there are surrounding loops
in arbitrarily small and arbitrarily large annuli. Indeed, separated
primal and dual circuit guards in one annulus force a surrounding
interface with slack. Conditional crossing bounds give failure
probability at most \((1-c_0)^k\) on \(k\) disjoint trials for some
\(c_0>0\). Pass first a finite family to the limit by matching,
then increase \(k\). Thus any two loops have a common ancestor.
Ancestors are totally ordered and each interval between comparable
loops is finite by local finiteness and the convex hull bound.
There is a parent for every loop, and the tree has two proper
two-colorings.

The count of loops compactly contained in \(B_R\) with diameter greater than
\(a>0\) has all moments. Cover by finitely many boxes much smaller
than \(a\). Each mesh loop meeting such a box and escaping a fixed
enlargement has an inner cluster crossing a slightly cropped annulus.
Different loops have distinct inner clusters within each type,
by the medial tile convention. The intrinsic crossing counts in
a fixed ratio-two band have geometric tails
\cite[Appendix~B, before Lemma~B.1]{Potts}.
Indeed, after exposing a complete crossing cluster and its incident
closed edges, the remaining identifications are confined to the
original frontiers. Restoring the deleted edges and wiring the
frontiers dominates any further physical crossing, which a buffered
dual guard prevents with probability bounded below. Iterate and use
the same argument on the dual grid. Enlarging the window and reducing
the diameter cutoff, matching and Fatou's lemma give the plane
assertion.

Consider now the measure
\(\mathbb P(\dd\Gamma)\sum_{L\in\Gamma}\delta_L\), where
\(\mathbb P\) denotes the law of \(\Gamma\).
Let \(D_L\) be the family of remaining loops meeting \(I(L)\),
grouped by component, retaining their complete traversals including
contacts. Write \(O_L\) for all other loops except \(L\).
Let \(K_L^+\) be the product of ordinary nested laws in the
components of \(I(L)\), transported from closed disk samples.

\begin{lemma}[Counting an ordered loop]\label{plane:counted}
For nonnegative Borel \(H,G\),
\begin{equation}\label{plane:inside}
 \mathbb E\sum_L H(L,O_L)G(L,D_L)
 =
 \mathbb E\sum_L H(L,O_L)\int G(L,D)\,K_L^+(\dd D).
\end{equation}
Given the counted ordered \(L\), all remaining loops have the
product law \(K_L\) of ordinary nested ensembles in \emph{all}
complementary components on the sphere. This uncolored kernel
depends only on the closed trace.
\end{lemma}

\begin{proof}
We first place almost all the local record inside a fresh disk
sample. Fix \(R>0\) and \(0<\eta<1\). Choose \(M>4R\) so that
with probability greater than \(1-\eta\) some loop winds around
zero and lies in \(4R<|z|<M\). By \eqref{plane:relative} at radius
\(M\), in a sufficiently large square the same probability exceeds
\(1-2\eta\). Expose the surrounding generations of zero in that
square. Stop at the first surrounding loop wholly in \(B_M\) and
retain the stop if its origin component \(V\) contains
\(\overline B_{4R}\). A witness in the indicated annulus implies
success by nesting. The retention test itself uses only the
generation reached and its past.

The retained record in \(B_R\) comes entirely from a fresh nested
ensemble in \(V\). Exposed traces and other branches stay outside
this open component. Given the exposed layers, a normalized
conformal map \(f\) from the unit disk onto \(V\) transports an
independent disk sample, and \(f^{-1}(B_R)\subset B_{1/4}\)
by Schwarz's lemma with \(f(0)=0\). Divide the retained sublaw
by \(1+C(R/L_{\rm sq})^\alpha\), where \(L_{\rm sq}\) is the
square half-side. By \eqref{plane:relative} it is now a submeasure
of \(\mu_R\), of mass tending to one as \(\eta\downarrow0\)
and the squares increase. This comparison works on Borel tests
without requiring continuity of a conditional law in the shape
of a pinched loop.

Restrict the sum to \(L\Subset B_s\) of diameter greater than \(a\),
where \(s<R\) and \(a>0\). Use in \(H\) only the record in
\(B_R\) of \(O_L\). All descendants lie in the convex hull of \(L\).
For the retained sublaw, fix \(f\) and sum over disk generations.
For each generation condition on the exposed layers through it.
Membership of an individual summand depends only on \(f\) and
the loop in this layer. Its component samples are jointly independent
of the other continuations, which may therefore be included in \(H\).
Composing the interior charts with \(f\) changes the normalized
charts only by disk automorphisms. The kernel is exactly \(K_L^+\),
independent of the hidden \(f\). Sum by Tonelli.

If a submeasure has deficit \(\delta\), for \(0\le H,G\le1\)
each discarded integral is bounded by
\(b\delta+\mathbb E[N_{s,a}\id_{\{N_{s,a}>b\}}]\), where \(N_{s,a}\)
counts the eligible loops. Send \(\delta\) to zero and then \(b\)
to infinity. This proves \eqref{plane:inside} on the plane record.
Exhaust \(R\) on the increasing record sigma-fields, then exhaust
the finite counting restrictions and truncate the tests.

For clarity, the component charts and ordered records used here
are measurable. Enumerate components by their first rational points,
testing connectivity by rational polygonal paths off the trace.
Normalized maps are obtained by interior polygonal exhaustion and
kernel convergence. The complementary components of a loop trace
are simply connected on the sphere and the maps extend continuously
by local connectivity, with boundary values given by radial limits.
A loop from the disk sample visits the open component on every
varying interval. At such times the inverse is unique, so after
removing pauses continuity determines the entire lift, including
contacts. A constant image interval cannot conceal a varying lift,
since a boundary fiber containing an arc would force the chart
to be constant by reflection. For zero-distance representatives
one can use a common parametrization, taking a uniform subsequential
limit of paired changes of time parametrized by their mean time,
which makes both changes \(2\)-Lipschitz. Winding at interior
targets is preserved by contracting the source loop slightly inside
the disk and passing to the limit off its image. A nonzero-winding
component maps onto the corresponding open component since its
boundary maps into the image loop.

For the other side partition the count by the first rational
\(p\in I(L)\). For each fixed \(p\) the transformation
\(h_p(z)=1/(z-p)\) preserves the uncolored counting measure,
and the partition restriction is a test of the selected loop alone.
With an induced orientation,
\begin{equation}\label{plane:index}
 \operatorname{ind}(h_p L,h_p z)
 =\operatorname{ind}(L,z)-\operatorname{ind}(L,p).
\end{equation}
This exchanges the two winding classes, including the old infinity.
Applying \eqref{plane:inside} in the new chart gives the product
marginal of \(O_L\) given \(L\). Substitution in \eqref{plane:inside}
gives joint independence, since that identity retained the full
nondescendant test. All complementary domains together can be read
from the closed trace alone. Invariance under changes of disk chart
and conditioning first on finite trace-measurable counting
restrictions give the last assertion.
\end{proof}

A selection depending on the remaining ensemble changes this law.
For a weight \(w\) use \(wK_L\) in the count and divide by \(K_Lw\)
for a conditional probability when the denominator is positive and
finite. In particular one cannot first select the innermost
qualifying loop and then test for the absence of a qualifying child.

\subsection{Colors and disk tests}

Write
\[
 S(L)=I(L)\setminus\bigcup_{A\text{ child of }L} I(A),
 \qquad \widehat K(L)=\overline{S(L)}\cup L.
\]
For a connected open set \(U\), the augmented gasket \(\widehat K(L)\)
meets \(U\) precisely when \(U\) is neither contained in \(E(L)\)
nor contained in the interior of any child. Indeed, if \(U\) enters
a child interior and leaves it, \(U\) meets the child boundary, which
is contained in \(S(L)\cup L\). The remaining cases follow from the
definition and openness \cite[Lemma~2.1]{Potts}. This convention
does not require \(L\subset\overline{S(L)}\).

Color a mesh loop by the type, primal or dual, of its inner cluster.
In the limiting tree take a single independent fair bit at one
reference loop and alternate colors on tree edges. To see why this
is the joint limit, let the reference loop be the innermost one
surrounding \(\overline B_1\) in its winding interior. For any fixed
center the sets of distances to, and maximal distances from, the
loops are countable. Fubini and scale invariance about the center
exclude ties at any deterministic positive radius. Thus the reference
loop is stable under matching, even if the center tends to zero.
Indeed, inside one fixed surrounding ancestor there are only finitely
many candidate partners of diameter at least one. Any intervening
mesh loop surrounding the disk would have such a partner. The same
argument preserves the finite paths linking matched loops to their
common ancestors, hence their relative colors.

For \(v_N=(1+\ii)/(2N)\), let \(\tau_N(z)\) be the primal indicator
of the corresponding mesh reference loop about \(z\).
Duality gives equality in law of
\((\Gamma_N,\tau_N(0))\) and
\((\Gamma_N-v_N,1-\tau_N(v_N))\).
In any subsequential matching coupling the two reference choices
eventually coincide. Every limiting pair is therefore invariant
under flipping the bit with the ordered ensemble fixed. This proves
the assertion, also under uncolored counting. All winding components
of one loop use the same bit.

Under a M\"obius map \(f\) with finite pole \(o\), let
\((L_j)_{j\in\Z}\) be the chain surrounding \(o\), ordered from
outside in. The pole belongs to no augmented gasket, by nesting
and point avoidance. By the index subtraction in \eqref{plane:index}
the children of \(fL_j\) are \(fL_{j-1}\) and the images of the
siblings of \(L_j\). Off the chain the child lists are unchanged
under transport. Subtracting these interiors gives
\[
 S'(fL_j)=f\big((S(L_{j-1})\cup L_{j-1})\setminus L_j\big),
 \qquad \widehat K'(fL_j)=f(\widehat K(L_{j-1})).
\]
In the second identity take closure and adjoin \(fL_j\), using
\(L_j\subset\widehat K(L_{j-1})\). Thus the bijection transporting
clusters takes \(L_j\) to \(fL_{j+1}\) and elsewhere takes \(L\)
to \(fL\) \cite[Proposition~2.2]{Potts}. It preserves proper coloring
both on the reversed chain and at sibling roots. In particular an
uncolored count restricted to a primal root costs a factor \(1/2\),
and the root on the exterior in a reciprocal chart is dual.

Let \(Y_Q(r;z)\) be the probability that, for each block of a
partition \(Q\) without singletons, some primal augmented gasket
hits all the open disks \(B_{r_j}(z_j)\) of that block. One gasket
may serve several blocks. Let \(p(u)\), \(0<u<1\), be the probability
that a primal augmented gasket hits \(B_u\) and its loop reaches
outside \(\overline B_1\). Equivalently each probability is half the
expected number of colors satisfying the entire test. The analogous
mesh tests use primal clusters, with the arm test given in lattice
units by
\[
 A_N(u)=\phi[B_{uN}\leftrightarrow\Z^2\setminus B_N].
\]
For disjoint closed test disks the mesh probabilities converge to
\(Y_Q(r;z)\) and \(p(u)\), also for converging centers
\cite[Section~2 and (5)]{Potts}.

Here are the stability details. For a block the minimum distance
between its \emph{closed disks} is positive, so every contributing
loop has diameter bounded below. A child containing a whole test
disk likewise has a positive lower diameter bound. The mesh region
inside a loop and outside its children lies within a bounded number
of lattice steps of its inner cluster, by the tile drawing. Thus
the disk tests, with radii changed by \(O(1/N)\), bracket cluster
hits. The arm test uses also the maximal radius of the outer loop,
whose trace runs next to the cluster. With a bounded observation
window, matching preserves the finite candidate comparisons by
the no-tie property and the same intervening-loop argument as
for the reference color. A mesh cluster meeting a test disk and
reaching a distant window boundary costs a power of the inverse
window radius by the a priori arm bound. In the plane, among loops
avoiding a large disk containing the tests, only the innermost
surrounding loop can hit them by its augmented gasket. Its trace
is compact. These truncations remove the window. The no-tie
argument also gives continuity at fixed positive radii by squeezing
between slightly smaller and larger disks. Buffered crossings and
positive association give strict positivity for fixed radii.

\subsection{The one-arm exponent}

\begin{lemma}\label{plane:arms}
For \(u\downarrow0\) one has \(p(u)\asymp u^d\), and for \(s>0\)
\[
 \lim_{N\to\infty}\frac{\pi_1(sN)}{\pi_1(N)}=s^{-d},
 \qquad
 \lim_{u\downarrow0}\frac{p(su)}{p(u)}=s^d .
\]
The ratios converge locally uniformly in \(s\).
\end{lemma}

\begin{proof}
Count all loops entirely in \(1<|z|<5\) winding around zero.
The expected count is finite and positive by the moment bound
and two circuit guards. Let \(Z_u\) count those among them whose
augmented gasket hits \(B_u\). At most one qualifies. For any
two on the surrounding chain, the child of the outer one towards
the inner one already contains \(B_u\) in its winding interior.

For a counted loop, its origin component \(V\) satisfies
\(B_1\subset V\subset B_5\). Under \eqref{plane:inside} the origin
component \(W\) of the first surrounding loop in the fresh sample
in \(V\) is that of the child surrounding zero. The hit test
is \(B_u\not\subset W\). By the quarter theorem this event
contains \(\{\operatorname{crad}(W,0)<u\}\) and implies
\(\operatorname{crad}(W,0)<4u\). By \cite[Theorem~1, (5), p.~3]{SSW},
the density at \(s\) of the logarithmic conformal-radius loss
from \(V\) to \(W\) is proportional to the density of the Brownian
exit time from \((-2\pi/\sqrt\kappa,2\pi/\sqrt\kappa)\) started
at zero, times \(\exp((\kappa-4)^2s/(8\kappa))\).
The Dirichlet expansion of the survival probability starts with
\((4/\pi)e^{-\kappa s/32}\). Further odd frequencies have rates
at least \(9\kappa/32\), and the series can be differentiated
termwise for \(s\ge1\). Hence the tilted density has positive
leading coefficient and decay rate
\[
 \frac{\kappa}{32}-\frac{(\kappa-4)^2}{8\kappa}
 =\frac{(8-\kappa)(3\kappa-8)}{32\kappa}=d>0.
\]
Since \(1\le\operatorname{crad}(V,0)\le5\), the hit probability
is comparable to \(u^d\) uniformly in the counted loop.
Thus \(\mathbb E Z_u\asymp u^d\) and \(\mathbb E Z_u\le2p(u)\).

Conversely, on the mesh in physical units impose a primal arm from
\(B_{u/2}\) to the exterior of \(B_2\), stopped at first exit,
and a primal surrounding circuit between radii \(1.3\) and \(1.7\).
Then require an enclosing dual circuit between radii \(3\) and \(4\).
Positive association followed by conditional crossing bounds gives
probability at least \(c_1 A_{2N}(u/4)\). The arm meets the first
circuit. Its outer interface stays between the two circuits up
to tile errors. Any infinite sequence of successes in a matching
coupling has a subsequence with a common limit partner winding
around zero in the required annulus. A child containing \(B_u\)
in its winding interior would eventually have a nested partner
containing \(\overline B_{3u/4}\), incompatible with the mesh
cluster reaching \(B_{u/2}\). Hence
\(c_1p(u/4)\le\mathbb E Z_u\). The two comparisons, also at
\(4u\), prove \(p(u)\asymp u^d\).

For the ratios use the lattice replacement estimate
\cite[Lemma~3.2, (4)]{Potts} at outer radii \(s\) and \(1\)
with the same inner disk of radius \(u\). The local factor
cancels. At fixed \(s\) the ratio \(\pi_1(sN)/\pi_1(N)\)
is bracketed, in liminf and limsup, by
\((1\pm C_s u^\alpha)p(u/s)/p(u)\) for small \(u\).
The ratio on the right is bounded above and below away from
zero for fixed \(s\), so the two limits agree as \(u\downarrow0\).
This works for real mesh denominators \(N\to\infty\).
The limiting ratio is therefore multiplicative in \(s\)
and monotone, hence \(s^{-\xi}\). Comparing \(p(u/s)\) and
\(p(u)\) to their powers gives
\(C^{-1}s^{-d}\le s^{-\xi}\le Cs^{-d}\) with the same \(C\)
for every \(s>0\). Thus \(\xi=d\). Monotonicity gives local
uniformity.
\end{proof}

In particular the mesh limsup of the probability of a physical
crossing of either type from radius \(r\) to \(R\) is at most
\(C(r/R)^d\), with \(0<r<R\) fixed before taking the mesh limit.
The same upper bound holds given edge histories separated from
both rims by fixed relative buffers. First compare the joint event
with the inner history, and the probability of that history,
across the outer gap. Then reverse the inner comparison by Bayes'
formula. This uses the fixed-gap bounds in the proof of
Lemma~\ref{plane:comparison}.

\subsection{From disk hits to exact lists}

We recall the ratio estimate used in the lattice replacement,
since we also need it with a variable outer target in
Section~\ref{sec:shell}. In lattice units write
\(\Lambda_u=[-u,u]^2\cap\Z^2\). Fix a nonempty
\(B\subset\Lambda_u\), \(u\ge1\). An outer datum at scale \(v\)
consists of a finite graph containing \(\Lambda_v\), its partition
boundary condition, an exterior configuration off the edges of
\(\Lambda_v\) and a target outside \(\Lambda_v\). Let \(P_\Theta\)
be the inner law given that exterior and an arm from \(B\) to
the target, allowing the boundary identifications. For two such
data of positive conditioning probability at scales \(v'\ge v\ge Ku\)
and every nonnegative test \(X\) on the edges of \(\Lambda_u\),
\cite[Lemma~A.1]{Potts} gives
\begin{equation}\label{plane:ratio}
 |P_\Theta[X]-P_{\Theta'}[X]|
 \le C(u/v)^\alpha P_{\Theta'}[X].
\end{equation}
One may compare to the common limiting one-arm law and integrate
against nonnegative outside weights. In the plane this includes
a deterministic target outside \(\Lambda_v\) or a union of outside
clusters disjoint from \(\Lambda_{v-1}\) when \(v-1\ge Ku\).
In the latter case \(B\) stays fixed and the choice of the union is
measurable with respect to the exterior edges at the reduced cut.
Condition on these edges, apply the estimate uniformly in the resulting
target and then average. The dual version follows on the shifted grid.

\begin{proof}[Proof of Proposition~\ref{plane:densities}]
Order partitions by refinement, with \(Q\ge\Pi\) meaning coarser.
Let \(C_N(Q)\) require agreement of cluster labels within each
block, permitting mergers. Fix a compact separated patch and
\(s_j>0\). At radii \(r_j=s_j\rho\) the disk replacement
\cite[Lemma~3.2]{Potts} yields
\[
 \frac{\phi[C_N(Q)]}{\pi_1(N)^m}
  = (1+O(\rho^\alpha))
       \frac{\phi[Y_N(Q;r,x^N)]}{\prod_j A_N(r_j)}
\]
for small \(\rho\) and sufficiently large \(N\), where \(Y_N\)
is the mesh disk test. Indeed the one-site factors obtained by
replacing the disks one at a time are the same as in the individual
arm replacements at outer radius one. Each block has a distant
requirement, as needed there. This is the point where an isolated
singleton would change the argument.

Take \(N\to\infty\) first in the bounds on the right. At one
fixed small \(\rho\) the limiting ratio is positive and finite.
The relative brackets for all smaller \(\rho\) force a unique
limit, giving
\[
 U_Q(z)=\lim_{N\to\infty}\frac{\phi[C_N(Q)]}{\pi_1(N)^m}
       =\lim_{\rho\downarrow0}
           \frac{Y_Q((s_j\rho)_j;z)}{\prod_j p(s_j\rho)} .
\]
At fixed radii, shifting centers by at most \(\delta\) sandwiches
the tests by changing radii by at most \(2\delta\) for large \(N\).
Continuity and a finite cover give uniform convergence on the
patch. The fixed-\(\rho\) bound then controls all smaller ratios
uniformly by the same relative brackets. This proves continuity
and local uniformity as in \cite[Theorem~3.1]{Potts}.

The transported disks of radius \(\rho\) lie between concentric
disks at the image centers with radii
\((1\pm\ve)|f'(z_j)|\rho\) for small \(\rho\). Apply the transport
of the colored gaskets and Lemma~\ref{plane:arms}, then let
\(\ve\downarrow0\). This gives \eqref{plane:covariance} for
\(U_Q\). Set \(C_2=U_{\{\{1,2\}\}}(0,1)\). Since
\(C_N(Q)\) is the disjoint union of the exact events indexed by
coarsenings of \(Q\), finite partition inversion gives
\[
 P_\Pi(z)=C_2^{-m/2}
 \sum_{Q\ge\Pi}\mu(\Pi,Q)U_Q(z),
\]
where \(\mu\) is the partition lattice M\"obius function.
All coarsenings still have no singletons. The common covariance
factor survives the sum and gives the stated pair value.
Reflection follows from the lattice symmetry and independence
of approximants.

Finally, join the sites within each block by a polygonal tree
avoiding the other trees and the remaining sites. This can be
done successively since a finite embedded forest does not separate
the plane. Choose disjoint disk-like regular neighborhoods.
Within each, require primal circuits in small boxes about the
sites and arms from the sites past those circuits. Connect the
circuits along the tree by finite chains of rectangle crossings,
starting inside the circuits and using transverse crossings at
overlaps. Positive association, buffered crossing bounds and
Lemma~\ref{plane:arms} give a lower bound of a positive
configuration-dependent constant times \(\pi_1(N)^m\).
In disjoint unused collars of the neighborhoods, impose surrounding
dual circuits by conditional crossing bounds. These prevent all
further mergers at a bounded additional cost. This proves strict
positivity in the plane.
\end{proof}

Every finite family of the resulting tests, even at different
arities, uses the same unmarked plane law at each mesh. Site labels
are deterministic. By \eqref{plane:covariance}, pulling back by a
projective chart contributes its absolute derivative to power \(d\)
at each insertion. Thus a reciprocal
coordinate \(y\mapsto 1/y\) has factor \(|y|^{-2d}\) away from zero.
At zero use a second projective chart regular there, with pole
avoiding the other insertions. This defines the value at infinity
by continuity on separated configurations. The estimates for
simultaneously shifted finite arrays in these frames are proved
in Section~\ref{sec:packets}.

\section{Named cuts and simultaneous asymptotic expansions}\label{sec:packets}

The basic estimate is a determinant bound across an annulus. Its
exponential rate is independent of how many marked points we put at
either end. We use the radial argument of
\cite[Theorem~1.1 and Proposition~2.1]{Radial}, keeping track of the
costs of both endpoints. This will allow another cluster on either
side to shrink at an unrelated speed.

\subsection{The data at a cut}

An ordinary probe \(X\) consists of an ordered tuple \(x\) of distinct
points of the open unit disk, a partition and an ordered list of \(r\)
different blocks of the partition. These blocks have names
\(1,\ldots,r\). A named block can be a singleton. Every other block
is private and has at least two sites. The empty probe is allowed.
For probes \(X,Y\) with equal \(r\), identify equally named blocks
across the cut and impose the exact resulting partition. Use zero
for unequal \(r\). Thus every global block meeting both sides of a
cut has exactly one name there. An ordering is chosen once at each
end, with corresponding names in the same order. An inclusive event
is a sum over global coarsenings, recomputing names in each summand.

Write \(x,y\) for the two tuples and \(P\) for the resulting
density of Section~\ref{sec:plane}. In reciprocal disk coordinates
put \(\zeta=e^{-T+\ii\theta}\), \(T\ge0\),
\(\theta\in\R/(2\pi\Z)\), and for \(m\) sites of \(X\) set
\begin{equation}\label{packets:pair}
 F_{X,Y}(T,\theta)
  =|\zeta|^{md}\prod_j |y_j|^{-2d}
                P\big(\zeta x,(1/y_j)_j\big).
\end{equation}
The factors at a chart pole are interpreted together with the density
by change to a finite chart. Interchange by \(z\mapsto\zeta/z\)
preserves \(\theta\) and makes this a symmetric bilinear kernel on
complex linear combinations. We also use finite exterior coordinates
\(y'_j\), \(|y'_j|>1\), omitting the reciprocal factors and using
\(y'\) in place of \(1/y\). In either convention a local scale \(s_i>0\)
at a mark contributes an additional factor \(s_i^d\).

\begin{theorem}[Ordinary coefficients]\label{packets:ordinary}
There is a common expansion
\begin{equation}\label{packets:expansion}
 F_{X,Y}(T,\theta)=
 \sum_{\Re\rho\le L} C_{\rho,\ell,j}(X,Y)
       e^{-\rho T+\ii\ell\theta}T^j
       + O(e^{-(L+\eta)T})
\end{equation}
for every \(L\ge0\), with some \(\eta>0\). Here
\(\rho\in\C\), \(\Re\rho\ge0\), \(\ell\in\Z\), and \(j\) is a
nonnegative integer. Only finitely many triples occur through \(L\)
over all probes. The coefficients are continuous on separated
configurations. The error is uniform in angle and on compact
separated patches. More generally, at fixed \(h>0\) it is uniform
after dividing each probe by its endpoint cost in
Proposition~\ref{packets:det}, even with additional nonnegative
depth shifts and rotations assigned independently to the two ends.
For each \(h>0\) the finite sum evaluated at
\((a+b,u+v)\), as a kernel on \((X,a,u)\) and \((Y,b,v)\) with
\(a,b\ge0\), has rank at most \(B_h^2 e^{2hL}\), including all
arities and sectors together. In sector \(r\) every term satisfies
\(\Re\rho\ge c_0 r^2-C_0\) with constants depending on \(q\).
The sole term of real order zero is the product of the two private
expectations in sector zero.
\end{theorem}

The finite sums are asymptotic. Reality of the exponents will follow
by comparison with the laws in Section~\ref{sec:shell}. We first
prove the determinant bound, including the uniformity needed in
Sections~\ref{sec:endpoint} and~\ref{sec:recovery}, then prove the
theorem and its simultaneous version on a finite tree.

\subsection{What a lattice annulus must remember}

Use the infinite-plane limit of free boxes at the fixed parameter,
with positive association, the spatial Markov property and wiring
comparison as in Section~\ref{sec:plane}. The last two properties
apply to arbitrary edge subsets. Contract the open connections
through the revealed edges in the component count. Conditional on
the rest, the opening odds of an edge are \(p_c/(1-p_c)\) if its ends
are joined and \(p_c/((1-p_c)q)\) otherwise. Thus more wiring increases
the law by ordered single-edge updates. For a finite past, equality
of future laws at identical wirings passes from boxes to cylinder
events by positivity of the conditioning probabilities, then to all
events of the remaining edges.

We use the critical buffered rectangle crossings of
\cite[Theorem~2.1, p.~16]{DM}. For each fixed aspect and positive
relative buffer, free primal and free dual crossings have positive
lower bounds at sufficiently large lattice scales. Conditioning off
the buffer preserves the lower bounds by comparison, using wired
primal data as the worst case for a dual crossing and leaving space
for dual rounding. Overlapping rectangles and transverse crossings
in their overlaps give either circuit in a fixed-ratio ring by
positive association within that color. We will also use a version
in which the crossing lower bounds are common over a set of \(q\)'s
for each required finite list of geometries. In this version the
lattice scale threshold may depend on \(q\).

Take nested disks with their internal edges and form collars by
edge differences. The frontier consists of vertices incident to
both adjacent edge sets. All gaps have slack for bounded lattice
rounding. We recall two estimates of \cite[Sections~2.1--2.2]{Radial}
and detail the uniformity in the second.

\begin{lemma}\label{packets:collar}
Across a gap of fixed positive relative width, the conditional
law of the inner edges given the exterior is comparable with their
marginal in both directions, with a constant depending on the gap
and \(q\). The same holds with the observations reversed. In a
collar of scale \(R\) in lattice units, with both radii and the
clearance comparable to \(R\), let \(k\) count open components
joining its frontiers using only collar edges. Uniformly in the
off-collar configuration,
\begin{equation}\label{packets:tail}
 \Pr(k\ge j\mid\text{off the collar})\le C e^{-c_1 j^2}.
\end{equation}
Under the common crossing assumption the comparison constants
are common at sufficiently fine mesh for each \(q\), and the tail
bound holds with common constants in mesh limsup at each fixed \(j\).
\end{lemma}

\begin{proof}
Compare a wiring \(\psi\) on a larger disk to free boundary there.
On the observed edges the likelihood ratio is increasing. Flipping
one bit gives the quotient of conditional opening odds after the
other observations, ordered by wiring comparison. For the all-open
extremum, under free boundary explore through shut primal edges on
the dual graph from the exterior of a slightly smaller disk. A
buffered open circuit guarantees, with probability at least \(c_2>0\),
that this exploration misses a connected patch of faces containing
all faces incident to the observations. On success take the
unreached face component containing the patch. Its complement is
connected since every other unreached component neighbors the
reached set. The separating cut is minimal, hence a simple primal
circuit by planar duality. Its edges are open and no strictly
interior edge has been tested. The resulting wired law dominates
the original \(\psi\)-marginal inside each such fixed circuit, by
conditioning that marginal on the exterior of the fixed circuit.
Thus the free all-open probability is at least \(c_2\) times the
one under \(\psi\).

For the all-shut extremum explore all physical clusters from the
larger boundary under \(\psi\), testing their full incident edge
boundaries. A buffered dual circuit ensures with probability at
least \(c_3>0\) that they miss the observed edges and their endpoints.
On such histories the untouched graph is free. Its all-shut
probability on the observations dominates the larger free one by
restoration of the missing edges. This proves both bounds. They
pass to mixtures of wirings, and Bayes' formula reverses the
conditioning, even for rare observations.

In an annulus of radii \(w,2w\), explore successive physical open
components from the inner frontier, completing each including its
incident edges. After any crossing discovery the remaining graph
has identifications only at original frontiers. Wiring those
frontiers fully and restoring deleted edges dominates another
physical crossing. Even under this wiring a dual circuit blocks
that crossing with probability at least \(c_4>0\). Thus the count
has tail bounded by \((1-c_4)^j\) for \(w\) above a fixed threshold.

Inside a separating subring place \(J\) disjoint layers of thickness
\(w\asymp R/J\). A concentric subring about the smaller center
suffices also for displaced disks. On the middle circle of each
layer place \(O(J)\) equally spaced points at gaps at most \(w/100\).
Each crossing of the full collar passes within one lattice step of
that circle, giving a crossing of one of the small annuli of radii
\(w/20,w/10\) about these points. Distinct components assigned to
the same annulus remain distinct there. Thus the sum \(S\) of the
small counts in each layer dominates \(k\). Color the small annuli
with boundedly many colors so those of one color have disjoint
edge sets. Successive conditioning within a color and H\"older's
inequality between colors give
\(\mathbb E[e^{\gamma S}\mid\text{off the layer}]\le e^{CJ}\)
for some \(\gamma>0\). Iterating through layers gives the bound
\(\exp(CJ^2-\gamma jJ)\) for the tail at \(j\). Take \(J\) a small
constant times \(j\), rounding and increasing constants at bounded
\(j\). Since \(k=O(R)\) deterministically by frontier size, this
keeps all small scales above threshold.

For common constants first fix \(j\) and let the mesh go to zero
at each \(q\), now choosing the same proportionality constant in
\(J\). For any nonnegative cost
\(A(j)\le\exp(O((1+j)\log(2+j)))\), truncate at a fixed count.
The finite part has a common mesh-limsup bound by the summable
common estimate. The discarded tail tends to zero upon removing
the truncation at each fixed \(q\), by the original all-scale
bound~\eqref{packets:tail}. Hence the mesh limsup of the expected
cost is bounded independently of \(q\).
\end{proof}

\subsection{A common transfer and its endpoint costs}

\begin{proposition}\label{packets:det}
For \(h>0,\ n,s\ge1\), nonnegative offsets \(a_i,b_j\) and arbitrary
angles \(u_i,v_j\), one has
\begin{equation}\label{packets:minor}
 \left|\det\left[F_{X_i,Y_j}(nh+a_i+b_j,u_i+v_j)\right]_{i,j=1}^s\right|
 \le \prod_{i=1}^s (D_{X_i}D_{Y_i})
       \left(\frac{B_h}{\sqrt{s}}\right)^{(n-1)s}.
\end{equation}
Here \(B_h\) is independent of the probes and \(D_X,D_Y\) depend
only on the respective base configurations, \(h\) and \(q\).
On uniformly buffered endpoints one can use \(ns\) in the exponent
and allow \(n=0\), with constants also depending on the buffer.
Both estimates hold in reciprocal coordinates or with finite
exterior points. Under the common crossing assumption \(B_h\)
and the costs on fixed compact separated patches can be taken
independently of \(q\).
\end{proposition}

\begin{proof}
We detail the transfer of \cite[Sections~2.3--2.4]{Radial}. For
the join and detach rules with marked clusters in a four-point
transfer see also \cite[Appendix~A.1]{JS}. In each successive
collar save its entire edge configuration \(W\) and number the
\(k\) physical through-components deterministically. Record their
partition by actual connections in the past including \(W\).
Together with \(W\) this specifies the full unlabelled wiring on
the outer frontier, since a component there that misses the inner
frontier cannot acquire a past connection. Flag the resulting
classes carrying marks, partition the flagged classes by required
equality and list the \(r\) named parts in order. Every flag
descends from a through-component. Up to renaming private parts,
the number of possible records given \(W\) is at most
\[
 A(k)=\operatorname{Bell}(k)^2\,2^k\sum_{r=0}^k (k)_r,
 \qquad (k)_r=k!/(k-r)!.
\]
This includes all arities at once.

Process the entire interior through the first collar, then each gap
and next collar with the actual FK conditional law given the wiring.
Carry forward the required equalities with the connected components,
rejecting any merger of distinct demands. Before dropping any
component, inspect all resulting components of each demand. If one
misses the new frontier, accept that loss only when it is the sole
component of its demand and the demand is private, in which case
erase the demand. This also tests the initial interior. Two
disconnected pieces of one block disappearing together would be
rejected. A single live private component must keep its flag against
future mergers. In the final conditional exterior use matching names
and fresh private blocks, and check one component per demand and
at most one demand per component. Erased demands cannot meet any
future site. Thus this procedure gives precisely the global event
with its original probability. No conditioning on survival enters.

Use the marginal of \(W\) times counting on records as reference
measure \(\nu\). The mesh limsup of its mass is bounded by \(M\),
by Lemma~\ref{packets:collar} applied to \(A\). The transition
density to a particular next record is at most \(C\) relative to
the next reference measure. Indeed drop all constraints except
the observation of the new \(W\) and use the reversed comparison
across the intervening gap. Impossible states can have zero
transitions. The Hilbert--Schmidt norm between successive
\(L^2(\nu)\) spaces is therefore bounded by
\(C\sqrt{\nu_i(1)\nu_{i+1}(1)}\).

At a site of frame scale \(w_i\) require a physical arm to radius
\(l_i\), choosing the boxes with fixed enlargements disjoint
from one another and separated from the collars. These arms are
necessary even at named singletons. In the unit normalization of
Section~\ref{sec:plane}, for each fixed physical \(l>0\),
\[
 \limsup_{N\to\infty}
 \frac{\Pr(\text{arm to }l)}{\Pr(0\leftrightarrow (N,0))^{1/2}}
 \le C l^{-d},
\]
where the displacement in the denominator is in lattice units.
This denominator is asymptotic to \(a_N\) by the unit pair law.
Indeed require such arms at two sites separated horizontally by
\(\lfloor3Nl\rfloor\) lattice steps, circuits around both between
radii \(l/2\) and \(3l/4\), and a rectangular crossing with its
ends inside the smaller disks. These increasing events together
join the sites, so positive association and the unit two-point
limit give the bound. This uses only macroscopic crossings in
taking a common \(C\).

Impose the inner arms on the initial density relative to the
first \(\nu\) and the exterior arms on the conditional final
test. Drop the remaining constraints to estimate each function.
The comparison across the end gap bounds the arm probability given
the first \(W\), or given a realizing past at the last cut, by a
constant times its marginal. Successive comparisons in enlarged
site boxes give a product bound even at disparate scales. After
division by the normalization per site and multiplication by the
frame factors, each endpoint vector has \(L^2\) norm bounded in
mesh limsup by
\begin{equation}\label{packets:cost}
 D=\sqrt M\,C_{\rm gap}\,C^m\prod_{i=1}^m(w_i/l_i)^d
\end{equation}
for its own arity \(m\).

To see which frames occur, put \(Z=e^{nh}\). With finite exterior
points apply the similarity of multiplier \(Ze^{b-\ii v}\) to
the entry at \((nh+a+b,u+v)\). The positions and scale factors
before raising to \(d\) are
\[
 (e^{-a+\ii u}x,\,Ze^{b-\ii v}y'),\qquad
 (e^{-a},\,Ze^b).
\]
The row and column now vary independently, with boxes rescaled
by the same factors. Install \(n\) collars between log radii
\(jh+h/4\) and \(jh+h/2\), \(0\le j<n\). For the buffered version,
take base radii at most \(e^{-4\delta}\) inside and at least
\(e^{4\delta}\) outside, \(0<\delta<h/4\), and use the \(n+1\)
collars \(jh\pm\delta\), \(0\le j\le n\).

For reciprocal endpoints a factor \(|y|^{-2d}\) alone would
diverge at the chart center. Instead apply one further common
map to the entire array, including the collars,
\[
 \Phi(z)=\frac{z}{1-\chi z/Z},\qquad
 \chi=e^{h/4}\ \text{or}\ e^{-2\delta}
\]
respectively. Its pole lies strictly between the last collar and
the allowed exterior sites. Writing \(z=e^{-a+\ii u}x\) and
\(w=e^{-b+\ii v}y\) for individual disk points, the respective
positions and scales are
\[
 \left(\Phi(z),\frac{e^{-a}}{|1-\chi z/Z|^2}\right),\qquad
 \left(\frac{Z}{w-\chi},\frac{Ze^{-b}}{|w-\chi|^2}\right).
\]
This combines both derivatives at \(Z/w\) and includes \(w=0\).
The denominators are bounded above and away from zero. Subtraction
gives within-side separations comparable to the original ones
times \(e^{-a}\) or \(Ze^{-b}\). The image disk for radius \(l\)
has radius \(l/(1-(\chi l/Z)^2)\), comparable to \(l\) for all
the cuts. The gap of two nested images is at least one quarter of
the original radial difference by the distance formula for \(\Phi\).
For an exterior point and any \(z'\) in the last cut,
\[
 \left|\frac{Z}{w-\chi}-\Phi(z')\right|
  =\frac{|Z-wz'|}{|w-\chi|\,|1-\chi z'/Z|}
  \ge c_5 Z .
\]
Thus proportional site boxes fit and the displaced disks satisfy
the same collar hypotheses. All changes of coordinates are made
on continuum densities before choosing the approximating sites
in this common finite chart.

For each fixed finite array and fixed \(n\), use a single mesh.
The lattice matrix factors through the same operator chain, with
the two endpoint arrays just described. The norm of the \(s\)-th
exterior power of a transition \(K\) is at most
\((\|K\|_{\rm HS}/\sqrt{s})^s\), by the arithmetic--geometric
mean inequality on its first \(s\) squared singular values. Bound
endpoint wedge norms by the products of their vector norms and
pass to the mesh limit. There are \(n-1\) transitions, or \(n\)
in the buffered version, with the identity on the single packet
when there are none. This gives~\eqref{packets:minor} and the
claimed uniformities.
\end{proof}

Every successful \(r\)-name entry requires \(k\ge r\) in every
collar. Keeping the disjoint site arms and conditioning off each
collar in turn therefore also gives
\begin{equation}\label{packets:links}
 |F_{X,Y}(nh+a+b,u+v)|
 \le D_XD_Y\min(1,C_h e^{-c_h r^2})^n .
\end{equation}
By multilinearity~\eqref{packets:minor} holds under independent
row and column integrations at the cost of integrating the
respective \(D\)'s against total variation. For a series of probes
use \(\sum_i |c_i|D_i<\infty\) on each side. The matrix estimate
uses consistent names across the entire array.

Two consequences will be useful. First, under the common crossing
assumption, take two fixed compactly supported separated pair
smears, one private pair at each end, and write \(f_q(T)\) for
the integral against \(e^{-2\ii\theta}\dd\theta/(2\pi)\) and the
two smears. For \(T_0\ge0\), \(n\ge1\) and any nonnegative integer
offsets \(i_a,j_b\),
\begin{equation}\label{packets:hankel}
 \left|\det[f_q(T_0+(n+i_a+j_b)h)]_{a,b=1}^s\right|
 \le D^s(B_h/\sqrt{s})^{(n-1)s}.
\end{equation}
Indeed assign \(T_0+i_a h\) and the angular integral to the row
and \(j_b h\) to the column. The costs are common, including a
bound on the initial sample from the buffered estimate. Convergence
of the fixed samples as \(q\downarrow1\) is a separate step in
Section~\ref{sec:endpoint}.

Second, for unit step and reciprocal probes of nonzero disk
points, let \(\delta_i\) be \(2^{-12}\) times the minimum of \(1\),
all distances to the rim and to the origin and all pair separations
of probe \(i\), omitting empty minima. For arity \(m_i\) take
\begin{equation}\label{packets:weights}
 w_i^*=\exp((1+m_i)^2)\delta_i^{-m_i}.
\end{equation}
For \(n\ge1\) the two absolute denominators before squaring in
the first placement lie between \(1/4\) and \(3\). Separations
on either side are at least \(1/9\) times the corresponding
shifted separations. The end gaps are at least
\((e^{1/4}-1)/4\) and \(Z(1-e^{-1/2})/6\). Hence radii
\(\delta_i e^{-a}\) and \(\delta_i Ze^{-b}\) fit even with
fourfold enlargements. Equation~\eqref{packets:cost} gives
\(D_i\le K_0 C^{m_i}\delta_i^{-d m_i}\le K_1 w_i^*\) since \(d<1\).
For the entry bound at small depths one can take radii
\(\delta_i e^{-T}\) inside and \(\delta_i/|y|^2\) at exterior
points \(1/y\). For two exterior moduli \(a\le b\), their distance
is \(|y-y'|/(ab)\). Use pair separation for \(b\le 2a\) and
\(|y-y'|\ge b/2\) otherwise. The rim clearance is \((1-a)/a\),
and \(\min(a,1-a)\le 2a(1-a)\). Thus the same enlarged boxes fit
and the arm bound suffices. Dividing probes by~\eqref{packets:weights}
allows ordinary \(\ell^1\) mixtures and gives locally bounded
weights on the separated nonzero patches.

\subsection{The constant term}

For a probe without names let \(g(X)\) be its framed marginal,
with \(g(\varnothing)=1\). We claim
\begin{equation}\label{packets:mix}
 F_{X,Y}(T,\theta)
 =\begin{cases}
   g(X)g(Y)+O(e^{-\eta T}) & r=0,\\
   O(e^{-\eta T}) & r>0
  \end{cases}
\end{equation}
for some \(\eta>0\) on fixed separated patches with compatible
names. Empty sides follow from covariance. Place the inner sites
at bounded scale and the outer sites at scale \(R=e^T\), with
outer distances from zero and each other comparable to \(R\).
For reciprocal patches, including either center, apply the same
map \(\Phi\) with \(Z=R,\chi=2\) for large \(R\), now without
requiring the previous chain of collars. This gives the stated
geometry and preserves both marginal expectations in their frames.

Confine the two private partitions to edges respectively inside
\(R^{1/3}\) and outside \(R^{2/3}\), using physical paths there.
If the global verdict differs from the conjunction of the confined
ones, all local arms hold, because one verdict succeeds. Also
some marked component reaches its confinement frontier, whether
the discrepancy is a lost connection, an extra merger or a link
between sides. Between the local boxes and this frontier one can
place order \(\log R\) disjoint annuli. Successive conditional
dual circuit bounds there cost \(O(R^{-\eta})\) in addition to
the arms. The same argument works for each marginal with its
own arms and for the crossing required by a shared name. After
normalization the arm costs stay bounded in mesh limsup.

To mix the confined events, follow the exterior wiring inwards
through annuli of radius ratio \(8\) in the vacant gap. Whatever
the wiring at \(8l\), the marginal between \(l\) and \(3l\)
dominates a fixed positive multiple of the same marginal in the
free \(8l\)-disk by Lemma~\ref{packets:collar}. Restrict this common
measure to a buffered dual circuit separating the rims. Then every
exterior connection on the \(l\)-frontier is decided by these
annular edges alone, including exterior incident edges at that
frontier. Its pushforward is a common submeasure of mass at least
\(\epsilon>0\) for the wiring transition. Removing that submeasure
shows contraction of total variation by \(1-\epsilon\) per step.
Stop with a fixed relative gap to the inner confined event. For
every resulting wiring its probability is at most a constant
times its unconditional probability by the same comparison.
Consequently the conditional inner probability given the outer
data differs from the marginal by \(O(R^{-\eta'})\) times the
marginal. Integrate against the outer event. Using the preceding
discrepancy bounds and taking mesh to zero at each fixed \(R\)
proves~\eqref{packets:mix}, decreasing \(\eta\) if needed.

\subsection{From sampled determinants to continuous exponents}

\begin{proof}[Proof of Theorem~\ref{packets:ordinary}]
We give the radial argument of \cite[Sections~3.1--3.3]{Radial}
in a form giving a uniform error on sets of probes that need not
be compact. Fix \(h>0\). Divide each probe by its cost in
\eqref{packets:minor}, or by any majorant up to a common constant.
Equivalently, on families of bounded cost leave the kernel
unchanged. Include arbitrary extra nonnegative time offsets and
rotations at the ends. In addition include \((a,u)\in[0,2h]\times
\mathbb S^1\) in the row data. Write \(A_n\) for the resulting
matrix at base depth \(nh\), \(n\ge1\), and set \(A_0=0\) for
this series only.

Pair \(A_n\) bilinearly against arbitrary \(\ell^1\) vectors on
the two index sets, obtaining \(c_n\). These pairings converge by
the size-one estimate. The determinant
\(\det[c_{n+i+j}]_{0\le i,j<s}\) has bound~\eqref{packets:minor}
with the endpoint product replaced by a fixed constant to power
\(s\) times the \(s\)-th powers of the two norms. Indeed \(ih,jh\)
are extra offsets and the mixtures act independently on all rows
and columns. Denote its \(n\)-th root limsup in modulus by \(H_s\).
Hadamard's theorem in the form of \cite[Definition~2.1 and
Theorem~2.3, p.~2]{B} gives the radius of continuation of
\(\sum c_n z^n\) with at most \(j\) poles counted with multiplicity
as \(R_j=H_j/H_{j+1}\), with \(H_0=1\) and zero denominator giving
infinity. Reversing columns shifts the starting index by the fixed
\(s-1\) in that convention. Multiplying the first \(s\) radii and
using monotonicity gives
\[
 R_{s-1}\ge H_s^{-1/s}\ge \sqrt{s}/B_h
\]
when finite. The germ exists by boundedness.

On a disk of radius strictly below \(\sqrt{s}/B_h\), the union
of poles over all products of vectors has total order at most
\(s-1\), counting the maximum at each pole. For finitely many
products include all cross pairs. Each highest principal coefficient
is a nonzero bilinear polynomial in the coefficients of two generic
linear combinations. One pair of combinations retains all those
orders. Any violation would have a finite witness. Cancel these
common poles by a polynomial \(Q\). On each smaller radius \(b\),
Cauchy's estimate gives boundedness of the coefficients of
\(Q\sum A_n z^n\) multiplied by \(b^n\), tested on each product.
Uniform boundedness twice on the two \(\ell^1\) spaces gives
boundedness in the entry supremum norm, the bilinear form norm.
Thus the cleared series converges in that norm in the disk.
Dividing by \(Q\) gives meromorphic continuation in the same
norm. No nonzero Laurent coefficient can vanish at all entries.

Take \(M>0\) with \(|z|=e^{Mh}\) free of poles. Subtract the
principal parts and use Cauchy's estimate there. With fixed
extra offsets absorbed in the probes, the resulting expansion
for the normalized entries is
\[
 F(nh+a,u)
   =\sum_{|\lambda|>e^{-Mh}}\lambda^n
         \sum_{j<d_\lambda} n^j p_{\lambda,j}(a,u)
       +O(e^{-Mhn}).
\]
Here \(1/\lambda\) runs over poles and \(d_\lambda\) is its order.
The error is uniform over the full array, and \(|\lambda|\le1\).
At fixed probes the coefficients are continuous in the offsets by
norm convergence of the cleared series. On a compact separated
patch we may leave probes undivided, giving continuity in positions
as well.

Choose \(\sigma_\lambda\) with \(e^{h\sigma_\lambda}=\lambda\).
At \(T=nh+a\) write the term of \(\lambda\) as
\(e^{\sigma_\lambda T}\sum_j T^j g_{\lambda,j}(a,u)\).
Comparison on \(h\le a\le2h\) with \((n+1)h+(a-h)\) shows that
the \(g_{\lambda,j}\) are \(h\)-periodic in \(a\). Indeed in a
finite sum of geometric sequences times polynomials, applying
powers of the forward shift \(E\) minus each other base kills
all other terms and preserves the leading degree at the chosen
base. Such a term cannot be hidden by a strictly smaller
exponential error.

We check that only finitely many frequencies occur at each
fixed pair of probes. Descend in \(j\) at a chosen \(\lambda\).
For \(0\le a,b\le h\), apply
\[
 (E-\lambda)^j\prod_{\nu\ne\lambda}(E-\nu)^{d_\nu}
\]
to \(F(nh+a+b,u+v)\), over the remaining retained bases \(\nu\ne
\lambda\), and multiply by \(e^{-\sigma_\lambda(a+b)}\). The
determinant bound in \(n\)-th root limsup is unchanged because
shifts can be assigned to columns and the multiplier separates.
After division by \(\lambda^n\) the result is
\[
 c_j g_{\lambda,j}(a+b,u+v)+W_n(a,u,b,v)+o(1),\qquad
 c_j=j!(h\lambda)^j\prod_{\nu\ne\lambda}(\lambda-\nu)^{d_\nu}.
\]
The columns of \(W_n\) lie in a fixed finite-dimensional space of
row functions, since higher degrees have finitely many frequencies
by induction and bring only bounded degrees of \(a\). If the
translates of \(g_{\lambda,j}\) had infinite span modulo that
space, choose \(s\) independent columns modulo it. Finite linear
combinations of row evaluations can kill that space and give
the identity on the selected columns, since evaluations separate
their finite span together with the space. The determinant before
division then has \(n\)-th root tending to \(|\lambda|^s\), forcing
\(|\lambda|\le B_h/\sqrt{s}\) for arbitrarily large \(s\).
Thus the translate span is finite dimensional. It is closed, so
integrating translates against torus characters puts every
nonzero Fourier mode in that span. There are only finitely many,
giving \(\rho=-\sigma_\lambda-2\pi\ii p/h,\ \ell\in\Z\) for
radial Fourier index \(p\in\Z\). The Fourier integrals preserve
continuity in the probe positions. The continuous expansion is
unique by angular projection and sequence uniqueness at a step
separating any finite list of distinct exponents.

It remains to control the union over probes, since two exponents
can have the same exponential on the grid. Fix finite base
collections and evaluate the sum through \(L\) at
\((a+b,u+v)\) on all offsets. Its column space has finite dimension
\(s\). Row translation by \(h\) preserves this space since it can
instead act on columns. It restricts to an invertible operator
\(S\), triangular by polynomial degrees on the ambient exponential
polynomials with diagonal \(e^{-\rho h}\). Hence
\[
 |\det S^n|\ge e^{-Lnhs},\qquad
 \|S^{-n}\|\le C(1+n)^C e^{Lnh}.
\]
For \(s>0\) take actual columns forming a basis and actual rows
separating them in an invertible \(s\)-minor. At translation \(nh\)
the determinant is its initial value times \(\det S^n\), and the
inverse norm satisfies the displayed bound up to a fixed factor.
The true matrix has an exponentially smaller error at these fixed
offsets by expansion beyond \(L\). Multiplication by the inverse
makes it \(o(1)\), so the determinant changes by a factor
\(1+o(1)\). Comparing with~\eqref{packets:minor} yields
\(s\le B_h^2 e^{2hL}\).

Finite evaluations in \((b,v)\) isolate each coefficient of
\(e^{-\rho b+\ii\ell v}b^p\) by linear independence. Thus the
column space contains
\[
 e^{-\rho a+\ii\ell u}\sum_{j\ge p}\binom jp a^{j-p}
 C_{\rho,\ell,j}(X,Y)
\]
for each fixed \(Y\). A largest degree \(J\) witnessed at a
given \((\rho,\ell)\) supplies \(J+1\) independent columns by
using \(0\le p\le J\). Different characters give independent
subspaces. Any larger set of triples or higher rank globally
would have a finite witness. This proves both finiteness and
the rank estimate, and also bounds the sum of ranks of
\(C_{\rho,\ell,0}\) by using \(p=0\) and restricting each
character space to \(a=u=0\). Extra shifts of a probe change
only the polynomials and multiply by the same characters, by
uniqueness.

Finally use the uniform grid error above with \(M>L\) in the
gap before the next real order. Every pole is detected by an
entry, so this circle is pole-free by the individual expansions,
even when some terms cancel on the grid. Conversion to continuous
time with \(0\le a\le h\) preserves the uniform error since the
periodic coefficients now have exact finite Fourier sums. This
gives~\eqref{packets:expansion}, uniformly also on the divided
families. Comparing with~\eqref{packets:links} for \(0\le a<h\)
gives the sector bound by uniqueness. Equation~\eqref{packets:mix}
identifies all terms of real order zero.
\end{proof}

\subsection{Several cuts at independent depths}

Use a finite rooted tree of round disks as in
\cite[Section~1.1]{Products}. A child disk has map
\[
 z\longmapsto p_e+b_e e^{-T_e+\ii\theta_e}z,\qquad
 b_e\ne0,\quad T_e\ge0
\]
in its parent chart. The root is a finite plane chart. Each
other chart is a unit disk. Child slots at zero depth and local
marks have positive clearance from each other and from any parent
rim. Take compact families with these buffers and use angles
relative to the parent. A group at a vertex is a child slot or
a local mark. A tree is called stable when each vertex has at
least two groups and each internal cut has at least two ordinary
marks on each side. Stability will matter for analytic continuation.
The estimates here allow smaller sides as well.

Compose the maps to give positions \(z_i\) and let \(s_i\) be
the product of the absolute similarity ratios to site \(i\),
including any fixed local scale. Use one global exact partition
without singleton blocks, inducing the names at every cut, and put
\begin{equation}\label{packets:tree}
 F(\mathbf T,\boldsymbol\theta)
    =\Big(\prod_i s_i^d\Big)P(z_1,\ldots,z_m).
\end{equation}
For \(L_e>0\) avoiding real parts of the exponents, let \(J_e(L_e)\)
reconstruct the terms of~\eqref{packets:expansion} in variable
\(e\) of real order less than \(L_e\), and put \(R_e=1-J_e\).

\begin{proposition}[Simultaneous extraction]\label{packets:joint}
The one-cut expansions of~\eqref{packets:tree} are uniform in
every other depth and angle. Extracting any finite choice of
coefficients at distinct cuts in any order gives the same continuous
function of the remaining parameters. The same estimates hold on
every partial coefficient. For each subset \(I\) of the remaining
cuts,
\begin{equation}\label{packets:alternating}
 \left|\Big(\prod_{e\in I}R_e(L_e)\Big)F\right|
       \le C\prod_{e\in I}e^{-L_e T_e}.
\end{equation}
The error after reconstruction in all slots is
\(O(\sum_e e^{-L_e T_e})\).
\end{proposition}

\begin{proof}
For edge \(e\) undo all ancestor maps and its fixed slot similarity.
Write \(S_e\) for their combined absolute scale, excluding the
variable contraction on \(e\). An inside site has remaining scale
\(u_i\) below the edge. An outside site has scale \(v_i=s_i/S_e\).
By covariance the kernel in this chart uses finite exterior points
and the scales \(u_i,v_i\) in addition to the variable inner factor.
The outside data are independent of the inside and of the variables
of \(e\).

At the first vertex separating two marks their distance is at least
a fixed multiple of that vertex's scale, and each subsequent product
of scales is bounded above on the finite tree. The same comparison
holds between an exterior mark and the whole cut disk, which is
contained in its ancestral slot. Hence the inner boxes of radii
\(c_6 u_i\) and outer boxes of radii \(c_6 v_i\) have disjoint
fixed enlargements with a common margin to the cut, for small
\(c_6>0\). This persists when choosing the two sides independently.
After the shifts in the proof of Proposition~\ref{packets:det},
multiply these radii by \(e^{-a}\) and \(Ze^b\) respectively.
Thus~\eqref{packets:cost} cancels even an unbounded exterior
\(v_i\). The buffered determinant and entry bounds hold uniformly
in the other finite parameters. Apply the common array argument
of Theorem~\ref{packets:ordinary} on these bounded-cost sets. Empty
sides give a constant in the cut variable by covariance. This
proves the one-cut uniformity and boundedness.

For clarity write
\(p_\gamma(T,\theta)=e^{-\rho T+\ii\ell\theta}T^j\),
\(a_\gamma=\Re\rho\), for \(\gamma=(\rho,\ell,j)\).
Include all lower polynomial degrees at each character, inserting
zeros if necessary. Fix a cutoff \(R>a_\gamma\) off the real orders.
On \([0,1]\times\mathbb S^1\), finite evaluations separate the
retained monomials by linear independence. Invert this evaluation
matrix and undo translation by \(U\) in the polynomial blocks.
The resulting extraction \(D_{e,\gamma}(U,R)\) uses evaluations
on \([U,U+1]\times\mathbb S^1\). For the true coefficient
\(C_{e,\gamma}F\) it satisfies
\begin{equation}\label{packets:extraction}
 \begin{aligned}
 \|D_{e,\gamma}(U,R)\| &\le C_R(1+U)^{m_R} e^{a_\gamma U},\\
 \|D_{e,\gamma}(U,R)F-C_{e,\gamma}F\|_\infty
   &\le C_R(1+U)^{m_R}e^{-(R-a_\gamma)U}.
 \end{aligned}
\end{equation}
The first norm is total variation, since the inverse block
multiplies by \(e^{\rho U}\) and shifts the polynomial by \(-U\).
The second estimate follows from the uniform remainder. It gives
boundedness and continuity of the coefficient.

Choose a label on each edge of \(I\) and put
\(A=\sum_{e\in I}a_{\gamma_e}\). For \(R>A\) apply all its
extractions at common \(U\), denoting them by \(D_e(U,R)\).
Changing to \(U'\in[U,U+1]\) one slot at a time changes this
product on \(F\) by \(O((1+U)^m e^{-(R-A)U})\). Indeed apply
the difference first, subtracting the same coefficient in both
terms of~\eqref{packets:extraction}, and pay the norms for all
other slots. Telescoping over unit steps and a fractional step
gives a uniform limit \(C_I F\) with the same error. Changing
cutoffs one at a time gives the same limit for every \(R>A\),
using the smaller cutoff in the error.

To expand \(C_I F\) in another variable \(b\) with target error
\(O(e^{-LT_b})\), choose \(N>A+L\), then \(R>A+N+L+1\), both
off the real orders. Approximate \(C_I F\) by the product at
\(U=T_b\). Expand \(F\) in \(b\) through cutoff \(N\) inside
this product. The remainder costs at most a polynomial times
\(e^{-(N-A)U}\). For a retained \(\beta\), replace \(C_{b,\beta}F\)
under the product by \(D_{b,\beta}(U,R)F\). The error, before
multiplying by \(p_\beta\), is at most a polynomial times
\(e^{-(R-A-a_\beta)U}\). Replacing the enlarged product by its
limit costs the same. This gives precisely the coefficients
\(C_{I\cup\{b\}}F\), uniformly in unused slots. Induction starting
with any first slot proves the asserted commutation.

Finally, for nonempty \(I\) split each low-cutoff remainder as
\[
 R_e(L_e)=R_e(K_e)+J_e(K_e)-J_e(L_e),
 \qquad K_e>|I|L_e
\]
with \(K_e\) off the real orders. In each product take the finite
band coefficients first. Their monomials cost \(O(e^{-L_eT_e})\)
since their real orders lie strictly above \(L_e\). Among the
remaining high remainders keep any one, say \(f\), and expand
the others as \(1-J_e(K_e)\). Every resulting partial coefficient
has an \(f\)-remainder of size \(O(e^{-K_f T_f})\), and all
reconstructed monomials are bounded by~\eqref{packets:mix} at
order zero and exponential decay at positive orders. Taking the
minimum over the remaining \(f\)'s gives the product bound, since
the maximum of their \(K_f T_f\) dominates the sum of their
\(L_f T_f\). With none left use boundedness. This proves
\eqref{packets:alternating} also on partial coefficients.
Expanding the product of \(J_e+R_e\) proves the stated error
for full finite reconstruction.
\end{proof}

In particular a restriction on a single cut proved on all
separated smooth tests passes to the point coefficients by
continuity, and then to simultaneous coefficients by taking
that cut first. For the finite contractions we will use
Section~\ref{sec:algebra}. Passing from finite orders to a sum
at fixed radii requires the additional estimates of
Sections~\ref{sec:analytic} and~\ref{sec:crossing}.

\section{Stopped chords and the launch from a fresh disk}\label{sec:loss}

Two operations on a disk enter the shell calculation. With several
chords we advance the ends in turn until the component of the centre
loses a chord. With no chord we can start an exploration at any
prescribed point of the circle. We need the joint law with the
conformal map, and we need to know which side of a completed path
contains the marks. In particular, the last chord has two different
ways to disappear.

\subsection{The disk and its records}

Write $\mathbb D$ for the unit disk. Fix $4<\kappa\le6$, a cyclically
labelled list of $n=2k$ distinct prime ends and a noncrossing pairing
$\alpha$ inside. We use the pure multiple SLE law with this pairing,
followed by independent nested CLEs in the complementary components.
For $k=1$ the chord is ordinary chordal SLE, and for $k=0$ the disk
carries just a fresh nested CLE. If we started with an exterior
pairing, we first mix over the actual interior pairings with their
actual probabilities. These are the laws of
\cite[Definitions 1.2 and 1.5, Theorems 1.3 and 1.6(iv), pp.~3--6]{AMY},
with the pairing assertion of Theorem 1.6(iv) used for $k\ge2$.
A test of a future visit or of a sign is applied \emph{after} this
sampling.

Let $U$ be the remaining open component of $0$ and choose
$g:U\to\mathbb D$ with $g(0)=0$, $g'(0)>0$. The clock
$s=\log g'(0)$ adds under composition. For a fixed budget $S>0$ we
observe $g$ on compact subsets of
$|z|<e^{-S}/4$, protected by Koebe's theorem. A tip at angle $u$
growing alone has radial equation
\begin{equation}\label{loss:radial}
 \partial_s g_s(z)=g_s(z)\frac{e^{\ii u_s}+g_s(z)}
                                  {e^{\ii u_s}-g_s(z)} .
\end{equation}
Each outward map is the continuously extended inverse of a disk
chart. A rim joined to finitely many continuous attached traces is
a locally connected continuum, and its complementary components
have locally connected boundary. A boundary point can have several
preimages. We always use the indicated prime ends.

For a chord $e$ directed from $a$ to $b$, write $I_e(x)$ for the
index modulo two at $x$ of the chord followed by the counterclockwise
rim arc from $b$ to $a$. Reverse the direction and the bit is
complemented. A cycle with an exterior part has a known reference
circuit obtained by replacing each chord by the reverse of its
closing arc, mapped out of the disk. Add to its reference bit at
the centre the bits of \emph{all} its chord traversals at an interior
mark, modulo two. This gives the bit of the actual cycle whenever
the reference is exterior to the protected patch. Indeed subtract
the reference circuit, contract the resulting closed paths slightly
into their chart disks and then map out. Interior indices are
preserved by conformality, exterior indices vanish by simple
connectivity, and uniform convergence away from the test points
gives the claim. We keep the original cycle identities, directions,
outer columns, multiplicities and accumulated separating counts
in the additive classes zero, odd and positive even. A completed
cycle is checked on the full list. An original open chord is never
tested as a singleton filling loop.

\subsection{The physical stop}

Advance one end $a$ towards its partner $b$. Stop on completion,
on loss of access from $0$ to any of the other ends including $b$,
or at the clock budget, giving priority to loss at a tie.
Access to a free end neighbourhood is measurable by countably many
polygonal paths. It persists for a short additional time by
compactness, and a loss persists for the rest of the growth.
Thus we can stop in chordal time and read off the attained radial
time. Up to the stop the centre is in the component of the chordal
target, so strict hull growth decreases the conformal radius.
Kernel convergence gives continuity also at a pinch. Indeed the
kernel from below excludes the closure of the earlier traces,
which contains the trace at the cut, and compact paths to $0$
in the cut complement persist. A trace approaching $0$ would
exhaust the budget first.

\begin{lemma}[Fresh component at a stop]\label{loss:prefix}
Keep precisely the passive pairs incident to $U$. Keep the active
link with its new tip only if unfinished and continuing in $U$.
Conditional on the exposed prefix the retained law is fresh with
these links. At a loss the number of pairs strictly decreases,
possibly by more than one. The rule iterates at finite switches
of the growing end.
\end{lemma}

\begin{proof}
Put $b_\kappa=(6-\kappa)/(2\kappa)$ and
$d_{ij}=|e^{\ii x_i}-e^{\ii x_j}|$ in a disk chart of angles $x$.
Use the pure partition functions $Z_\alpha$ with
$Z_{ab}=d_{ab}^{-2b_\kappa}$ and $Z_\varnothing=1$.
We use the full-curve construction and covariance in
\cite[Definition 3.1, Theorem 3.2, Lemmas 4.5 and 4.7,
Remark 4.6, Definition 4.18 and Lemmas 4.19--4.20,
Corollaries 4.21--4.22]{FLPW}.
Each pair joins opposite parities, so cyclic relabelling,
uniqueness and reversibility allow either end to go first
\cite[Lemmas 4.9--4.10, Proposition 4.12]{FLPW}.
Relative to an ordinary chord from $a$ to $b$, the full marginal
density of this chord is
\begin{equation}\label{loss:full}
 \frac{Z_{ab}}{Z_\alpha}\,
 {\bf 1}_{\{\text{no passive pair split}\}}
 \prod_C Z_{\alpha_C}(C),
\end{equation}
where $C$ ranges over complementary components and $\alpha_C$
is the pairing there. Only finitely many factors are nontrivial.
Given the chord, the normalized laws in those components are
independent. Ordinary chords avoid any specified third rim point
by \cite[Corollary 1.7]{MW}, scaling and Fubini on the two half-axes.
Thus passive ends have free neighbourhoods almost surely also
under \eqref{loss:full}.

For an unfinished prefix denote the component at $b$ by $B$
and the outgoing tip in $B$ by $y$. A split between prefix
components is irreversible. In the absence of a split the density
of the prefix has the same prefactor and product over the other
components, with the factor for $B$ replaced by
\[
 \prod_{j\ {\rm passive\ in}\ B}|f'(e^{\ii x_j})|^{b_\kappa}
 \ \frac{Z_{\alpha_B}(f(\cdot))}{Z_{yb}(f(\cdot))},
 \qquad f:B\longrightarrow\mathbb D ,
\]
where $\alpha_B$ includes $(y,b)$. At completion omit this factor.
In fact the ordinary tail has the chordal domain Markov law.
After transport to the disk, \cite[(4.7)--(4.8), p.~53]{FLPW}
evaluate the expectation of its no-split product by exactly this
quotient. Only passive derivatives occur and reflection gives
those derivatives. This is the conditional expectation of the
integrable density \eqref{loss:full}, including at swallowing.
Normalizing the reweighted tail gives the pure law in $B$,
independently of the other components. Fillings can still be
drawn after the chords.

When $U\ne B$ the active chord is lost even if its tip impression
belongs to both boundaries. When $U=B$ at a loss, a whole passive
pair must have left. The retained ends have their original cyclic
order by real Loewner order in $B$ and by planar access paths in
any other component. Each deleted pair lies in a gap of the
surviving list. Otherwise a path through $U$ joining two surviving
ends would have to cross that lost link. If the active link
survives, use its far end $b$ and a survivor between the lost ends
on the side away from $a,b$ for this argument.
Splice the deleted pairs innermost first in each gap, tracing
exterior connections to the next survivor and keeping closed
circuits separately. At zero count only the filling remains.
The conditional product just proved allows the next end to be
chosen using the exposed data.
\end{proof}

At each switch the bit of a surviving directed chord is unchanged.
The old prefix and closing arc differ from the mapped new closing
arc by a path closed outside $U$, so the difference is constant
on $U$. To evaluate it use a short free rim interval next to the
unadvanced end. Choose a point on this interval missed by the
chord, using avoidance on a countable dense set. Just inside the
rim the bit is one on the closing side and zero on the other,
as seen by crossing the rim from outside. Reflection preserves
the two sides in the new chart. This pins the constant to zero,
and the argument works anew even if both original ends will
eventually have moved.

For a lost chord compute the common bit on the patch using its
actual completed path, sampling discarded components if necessary.
Add it only to its original cycle. Discarded fillings have zero
index there. For a filling loop mapped out of the retained disk
every off-loop point outside $U$ has zero index by radial
contraction of the lifted loop. Hence an entire component of
nonzero index at a mark $x$ lies in $U$, and its conformal radius
is multiplied by $|g'(x)|$ in the new coordinates. These arguments
use the sampled lifts at contacts.

\subsection{Equal time at the ends}

Use lifts $x_1<\cdots<x_n<x_1+2\pi$ modulo simultaneous
$2\pi$ translation. For $n=2k>0$ put
\[
 \begin{aligned}
 W&=\sum_{i<j}\log d_{ij}, & \beta&=8/\kappa,
 &\dd\nu_n&=e^{\beta W}\dd^n x,\\
 Y&=e^{\beta W/4}, & h_\alpha&=Z_\alpha/Y,
 & A_k&=\frac{4n^2-(\kappa-4)^2}{8\kappa}.
 \end{aligned}
\]
Write $h_0=1$. In a round of duration $\lambda$ give each tip
$\lambda/n$ units in a fixed order, truncating the schedule at
first loss or time $S$. Keep the clock, the normalized map on
the protected patch, a survival flag, the surviving labelled
angles and the finite records above. For an isolated deletion
also keep its \emph{slot}, the particular cyclic gap that closes,
including the wrap. One may retain the limiting angular position
of the closing pair as well.

\begin{proposition}[Bounded stopped transfer]\label{loss:stopped}
At every interior start and fixed $S>0$ the laws of these data
converge as $\lambda\downarrow0$. The limit is weakly continuous
on the open chamber. It gives fresh continuation for the bounded
tests below. A loss deletes exactly one adjacent matched pair
and leaves distinct surviving angles. For a directed pair
$a\to b$ its bit is zero for the closing counterclockwise gap
$b\to a$, one for $a\to b$. This distinguishes two slots even
for $n=2$.

On survival the law up to $S$ is that of the diffusion with
generator
\begin{equation}\label{loss:L}
 L=\frac{\kappa}{2n}(\Delta+\beta\nabla W\cdot\nabla)
\end{equation}
and the simultaneous chart equation obtained by averaging the
right side of \eqref{loss:radial} over its $n$ angles. Weight this
joint law by
\begin{equation}\label{loss:reverse}
 e^{-A_k S}\frac{h_\alpha(X_S)}{h_\alpha(x)} .
\end{equation}
The remaining mass is the first-loss law obtained by approaching
the paired faces from the interior with the same stopped weight.
Its angular density is computed in Section~\ref{sec:heat}.
\end{proposition}

\begin{proof}
\emph{Change of law before a small gap.}
Stop at the first cyclic gap of size $\delta>0$, smaller than
the initial minimum, or at $S$. This precedes any loss.
Indeed, away from the driver the radial characteristics of
the other ends extend to a common neighbourhood of each end
through the interval of growth. The gap bound gives bounded
field derivatives in tubes along the characteristics.
Gronwall's inequality keeps a smaller initial neighbourhood
in the tubes, with interior points remaining interior by
tangency at the rim. Kernel convergence then preserves access
at the stop, excluding even completion at a separated target.
Apply this reasoning at each finite switch.

Let $u$ be the growing angle, $v_j$ the other angles including
its target $v_b$, $c_j=\cot((u-v_j)/2)$ and $J_j$ the angular
derivatives of the map. Under driftless radial growth,
\[
 \dd u=\sqrt\kappa\,\dd B_s,\qquad
 \dd v_j=-c_j\,\dd s,\qquad
 \dd\log J_j=-\tfrac12(1+c_j^2)\dd s .
\]
An ordinary chord adds drift $(\kappa-6)c_b/2$ to $u$.
Indeed in half-plane time $r$ with target infinity, subtract
the driving Brownian motion from the image of the centre to
obtain $Z$ with $\dd Z=2\,\dd r/Z-\sqrt\kappa\,\dd B_r$.
Then $\dd s=4(\Im Z)^2|Z|^{-4}\dd r$,
$(u-v_b)/2=\arg Z$ modulo $\pi$, and $v_b$ is a constant
minus the argument of the half-plane map derivative at the
centre. It\^o's formula gives the stated drift. In particular
a specified interior point is missed almost surely. The lifted
gap in $(0,2\pi)$ has drift $(\kappa-4)\cot(x/2)/2$ and variance
rate $\kappa$. Its scale and speed densities are proportional
to $\sin(x/2)^{\mp(2-8/\kappa)}$, respectively, both integrable.
It reaches an endpoint in finite radial time, whereas hitting
the centre would require infinite radial time before separation.
After separation the continuing tail cannot enter the open
centre component.

By It\^o's formula the ordinary likelihood is
$e^{-b_\kappa(\kappa-2)s/4}J_b^{b_\kappa}Z_{ab}(X_s)/Z_{ab}(x)$,
with stochastic logarithm $-b_\kappa\sqrt\kappa\,c_b\,\dd B_s$.
The prefix ratio in Lemma~\ref{loss:prefix} cancels the
two-point quotient, giving the pure likelihood
\[
 e^{-b_\kappa(\kappa-2)s/4}
 \prod_{j\ne i}J_j^{b_\kappa}\,\frac{Z_\alpha(X_s)}{Z_\alpha(x)}
\]
for growth at $i$. Multiply by $e^{A_k s}h_\alpha(x)/h_\alpha(X_s)$.
The log differential of the product is
\[
 \frac{\sum_j c_j}{\sqrt\kappa}\,\dd B_s
       -\frac{(\sum_j c_j)^2}{2\kappa}\,\dd s ,
\]
where the sums omit $i$. In differentiating $\log Y$ use
$(c_j-c_l)\cot((v_j-v_l)/2)=1+c_j c_l$ for two passive ends and
\[
 A_k=\frac{n-1}{4}+\frac{(n-1)(n-2)}{2\kappa}
       +\frac{b_\kappa(n-1)}2+\frac{b_\kappa(\kappa-2)}4 .
\]
The stochastic integrand is bounded at the prescribed separation.
Thus under the new law the driver drift is $\sum_j c_j$,
and the reverse likelihood telescopes at switches to
\eqref{loss:reverse} with the stopped time in place of $S$.

\emph{Averaging.}
Extend the drifts smoothly with bounded derivatives a little
past the threshold. Freezing them for one round makes an
$O(\lambda^{3/2})$ mean absolute error since the expected
maximal displacement is $O(\sqrt\lambda)$. The round has
independent Gaussian increments of covariance
$\kappa\lambda I/n$ in the noise coordinates, and each pair
contributes twice to its cotangent drift. This is the Euler
scheme for \eqref{loss:L}. Coupling the round increments,
the Lipschitz recursion sums the errors to $O(\sqrt\lambda)$
over bounded time, and Brownian moduli control the paths
inside rounds. The same argument applies to any finite set
of chart values by \eqref{loss:radial}, using distortion on
smaller protected disks. Normal families give the joint
map limit with interior derivatives. The first threshold is
crossed immediately on hitting, two transverse first equalities
are polar and a terminal equality has probability zero, by local
absolute continuity with nondegenerate Brownian motion.
The two small-gap faces for $n=2$ are disjoint. Consequently
the stopped convergence holds with the bounded reverse
likelihood, also along convergent interior starting data.
For a threshold hit provisionally delete the closing pair
if matched, keeping the other angles and chart unchanged,
and use a fixed auxiliary state for an unmatched hit.

\emph{Which gaps can close?}
For the unrestricted diffusion \eqref{loss:L} use only
noncollision and bounded densities relative to $\nu_n$ at
times bounded below. Section~\ref{sec:heat} proves these facts
directly from \eqref{loss:L}, independently of the exit law.
Iteration of \eqref{loss:full} gives
$Z_\alpha\le\prod_{\{i,j\}\in\alpha}d_{ij}^{-2b_\kappa}$.
Indeed restricting a domain decreases the boundary excursion
kernel, by comparison of Green functions followed by the two
inward normal limits on the free arcs, and $b_\kappa\ge0$.
Thus
\[
 h_\alpha\le M_\alpha=
 \prod_{\{i,j\}\in\alpha}d_{ij}^{1-\beta}
 \prod_{\substack{i<j\\\{i,j\}\notin\alpha}}d_{ij}^{-\beta/4}.
\]
At the first $\delta$ hit there is a probability bounded below
under \eqref{loss:L} of remaining within $\delta/8$ in each
coordinate for time $c\delta^2$. This follows by Brownian
scaling and the $O(1/\delta)$ drift bound in this box, taking
$c$ small. There $M_\alpha$ stays comparable to its value at
the hit. For an interval $I\subset[\tau,S]$, $\tau>0$, and
a set $E$ of threshold positions, the physical mass of hits
in $I\times E$ is therefore bounded by
\[
 C_{\tau,S,x}\delta^{-2}(|I|+c\delta^2)
       \int_{E^{+\delta/8}} M_\alpha\,\dd\nu_n .
\]
Here we used expected occupation in the coordinate enlargement
up to $c\delta^2$ beyond $I$, the strong Markov property and
the reverse weight at the hit. Constants are locally uniform
in the start.

The powers in $M_\alpha\,\dd\nu_n$ are $1$ on matched distances
and $6/\kappa\ge1$ on the others. One small gap costs
$O(\delta^2)$ in this integral. Another gap below $r$, with
$\delta<r$, costs an extra $O(r)$ by independent gap coordinates,
and is impossible for $n=2$. Hits in the final $u_0$ units
thus cost $O_\tau(u_0+\delta^2)$. Early hits before $\tau$
have vanishing probability as $\tau\downarrow0$ by stopping
first at half the initial minimum gap.

An isolated unmatched hit costs $O_\tau(\delta^{6/\kappa-1})$.
At $\kappa=6$ we improve the bound at the hit itself to
$h_\alpha=o_r(1)M_\alpha$ as $\delta\downarrow0$, with all
other gaps at least $r$. In \eqref{loss:full} choose the chord
from one colliding end to its distant partner, mapping these
to $0,\infty$. The nearby passive end has distance $O_r(\delta)$
from zero and its partner stays a positive distance away.
The absolute real characteristic relative to the driver divided
by $\sqrt\kappa$ is Bessel of dimension $1+4/\kappa<2$ up to
swallowing, by the chordal equation. Swallowing times therefore
scale as squared distance times a positive finite random variable
in law. The near point is swallowed before any fixed small time
with probability tending to one, and the far one survives that
time with probability tending to one as the time decreases.
Neither is hit. Different swallowing times force a split, and
all passive products are bounded by one at six. This proves the
gain before applying occupation. The same estimates pass as
upper limits to the cycling laws by compact stopped convergence
and slight enlargement of the exceptional sets.

\emph{Comparison with the physical stop.}
Suppose a matched gap is $\delta$ and the others are at least
$r$. In this fresh chart the whole short chord has diameter
tending to zero in probability, uniformly at fixed $r$.
For an ordinary chord this follows by scaling from a half-plane
chord joining $0$ to $1$, which is bounded almost surely by
continuity and avoidance of infinity. In the pure law the
no-split passive product in \eqref{loss:full} is bounded at
fixed $r$. In the ordinary small-cap limit it tends along
converging separated data to the reduced partition function,
strictly positive by \cite[Lemmas 4.5 and 4.7]{FLPW}. Indeed
all passive ends remain together, kernel convergence gives
the identity chart on compacts and reflection gives convergence
with derivatives on remote arcs. The inverse converges uniformly
on the closed disk as well. A fixed small circular crosscut
around the limiting cap maps close to itself by the same
reflection, and its small side maps back into the original
cap neighbourhood. Now shrink the crosscut. Bounded convergence
gives both the short-chord assertion and the coefficient-one
cascade
\begin{equation}\label{loss:cascade}
 d_{ab}^{2b_\kappa}Z_\alpha\longrightarrow Z_{\alpha\setminus\{a,b\}}
\end{equation}
at this face. Given the small chord, each remote full chord
in the remaining chart has uniformly bounded density relative
to an ordinary chord at separated ends, by the same product
bound and positivity on compact interiors.

Run the rest of the finite schedule on this one conditional
sample. For attached traces $A\subset B$ and a further piece
$J$, let $c(A)$ denote the log-radius loss at $0$. Then
\[
 c(B\cup J)-c(B)\le c(A\cup J)-c(A).
\]
Indeed the increment is the expected old Dirichlet Green
function with pole $0$ at the first Brownian hit of $J$ from
$0$ before leaving the old domain, with singularity normalized
as $-\log|z|$. This follows by subtracting Green functions.
A smaller old domain decreases both the event and this Green
function. Taking $A$ to consist of earlier short pieces and
$B$ of all earlier pieces, telescoping bounds the total time
charged to both short ends by the loss of the full short chord,
which tends to zero in probability. Each end receives at least
the elapsed time divided by $n$, less two round lengths, up to
loss. Away from the terminal buffer, the delay to actual loss
thus vanishes in the successive limits $\lambda\downarrow0$,
$\delta\downarrow0$.

During vanishing time all newly traced pieces stay in a vanishing
rim annulus by kernel convergence and Schwarz's lemma for the
normalized inverses. Each remote prefix also has vanishing
diameter in probability. Otherwise a subsequential Hausdorff
limit of its connected image would contain a rim arc. By the
remote marginal domination just proved, we can test this event
under ordinary chords. Along converging separated endpoints
these are coupled by disk automorphisms, with the short-cap
inverse converging uniformly to the identity. The limiting
ordinary chord misses a countable dense set off its ends,
excluding such an arc. There are only finitely many ends.

Consequently the affected neighbourhoods are disjoint except
for the short pair. A remote tip's previous access can be
truncated at its own crosscut and joined to the centre through
the region outside the other neighbourhoods. Growth in its own
neighbourhood cannot cut off its distant partner. Thus only the
short pair is lost. Reflection on the free arcs and the same
crosscuts confine the surviving prime ends to vanishing angular
neighbourhoods of their threshold positions. They also confine
the disappearing tip up to the stop, so any pre-exit limit
point serves as a position record. The added map tends to the
identity on interior compacts. The short chord with the short
closing arc has bit zero on the patch. The other closing arc
adds one rim turn. This gives precisely the two stated values,
by the invariance of surviving bits at each finite switch.

Compare two threshold prescriptions against the same finite
physical stop. For bounded Lipschitz tests the differences
vanish on taking first $\lambda\downarrow0$, then
$\delta\downarrow0$ at fixed $r,u_0,\tau$, then
$r,u_0\downarrow0$, finally $\tau\downarrow0$.
This gives a Cauchy family on the compactification by closed
angles, finite labels and normal families of maps. The other-gap
estimate excludes residual boundary mass after deletion. The
last pair's actual common bit identifies the slot even when
the deleted labels coincide. Exceptional finite losses use
their actual records and have vanishing probability.
The comparison is uniform for starts in compact interior sets,
so continuity of the fixed-threshold laws gives the asserted
weak continuity. On survival, remove the threshold in the
tilted law by noncollision and domination at time $S$ by
$M_\alpha(X_S)$, integrable by the positive-time density bound.
This proves \eqref{loss:reverse} with the survival flag and
accounts for the full complementary mass.
\end{proof}

\subsection{Continuity for the two marked tests}\label{loss:continuity}

For an identity of expectations we need the fresh terminal
expectation to be continuous in all the retained variables.
We describe the bounded versions to which the proposition
applies. The moment estimates for removing cutoffs come in
Section~\ref{sec:marks}.

First, for separated marks $x_i$ in the patch take any bounded
table of the directed bits and filling counts, including the
full subset when there are at least two marks. Test singleton
filling radii against $\ve a_i U_i$ with $a_i>0$, $\ve>0$
fixed and independent uniforms $U_i$ on $[1,2]$, one per mark.
At one mark the full subset is a singleton. Under the chart
replace $x_i,a_i$ by $g(x_i),a_i|g'(x_i)|$ with the same
multipliers. At fixed angles the expectation is continuous in
these parameters. Almost surely the marks miss the traces,
using ordinary nesting about deterministic points for the
fillings \cite[Proposition 1]{SSW} and conditioning first on the
chords. Locally only finitely many loops matter. Enclosing two
separated marks requires diameter bounded below, as does
affecting a positive radius threshold by Koebe. Use local
finiteness of the nested sample. On a fixed loop the index
and component at an avoided mark are locally constant and
the radius varies continuously. Averaging the multiplier at
the maximal singleton radius removes ties. For $m$ marks the
normalized bound is the table norm times $\ve^{-md}$.

Second, take a smooth integral in separated $z_i$, at marks
$x_i=e^{-T}z_i$, with each factor $(e^{-T}/T_i)^p$ clipped
above at $M$. Here $T_i$ is the conformal radius of the final
marked domain after the chords and any intrinsic isolation of
Section~\ref{sec:marks}. The latter uses pseudohyperbolic balls
in the chord components, so commutes with the chart. Put
$y=T-s$ and $\phi(z)=e^y g(e^{-T}z)$. With $T'_i$ the new
radius the original clipped factor becomes
\[
 \min\{M,\ |\phi'(z_i)|^p(e^{-y}/T'_i)^p\}.
\]
The derivative is inside the clip. Change variables to the
fresh physical marks, so the verdict at those marks is fixed
as the chart and test vary. Only smooth densities and bounded
clipped factors change. Dominated convergence gives continuity
at fixed angles with no stability requirement on whether two
moving marks communicate. In the rescaled variables
$\phi(z_i)$ the area Jacobian is $|(\phi^{-1})'|^2$ per mark,
leaving $|(\phi^{-1})'|^{2-d}$ after removal at $p=d$.
The centred one-mark test of the after-chord radius $R$ also
admits the bounded form $\exp(p\min\{-\log R,S\})$. It depends
continuously on the residual budget for fixed angles. Up to
exhaustion of all chords the total clock equals the accumulated
log-radius loss, so this test stops exactly at exhaustion or
the budget, whichever comes first.

\begin{lemma}[Interior continuity]\label{loss:feller}
The bounded fresh expectations above are jointly continuous
in the separated angles, interior charts and remaining
continuous data. The stopped identities iterate conditionally
for these tests at the surviving states.
\end{lemma}

\begin{proof}
In a compact angular neighbourhood run one short round of
length $l$ under the tilted law, extending its drifts smoothly
with bounded first derivatives. Insert a continuous path cutoff
equal to one on a larger interior compact and supported within a
still larger one. Weight by the stopped reverse likelihood,
evaluating the fresh test at the terminal angles and transported
data. Choose $l$ small enough for an enlarged protected patch.
The error is uniformly $o(1)$ as $l\downarrow0$ by the test
bound, Brownian displacement and the bounded reverse likelihood
at first departure. On the cutoff support we used only genuine
nonloss transport.

Condition on the independent Brownian bridges in the $n$
intervals. If $z$ consists of the scaled Gaussian endpoint
increments, the terminal lift is $x+z+E(x,z)$ with
$|E|+\|D_z E\|\le C l$, uniformly in the bridges. Indeed the
endpoint interpolation coefficients are at most one, so the
integral equations and their first variations give this bound.
For small $l$ this is a global diffeomorphism in $z$ by
contraction. Integrate in the \emph{terminal lift}. At each
fixed lift only the other parameters vary in the fresh
expectation, which is continuous by the preceding arguments.
The map, path cutoff, likelihood and inverse Jacobian are
continuous on the relevant support. The bounded shift gives
an integrable Gaussian envelope at fixed $l$. Dominated
convergence over terminal lifts and bridges, then uniform
approximation as $l$ decreases, prove joint continuity. The
empty disk requires no round.

For clarity, let $F_\alpha(x,w)$ denote a fresh expectation,
with $w$ collecting the test, parameters and record. Write $w'$
for their update by the clock, chart and any deleted bit.
Apply Proposition~\ref{loss:stopped} at fixed cutoff and depth.
Writing $Q_S$ for its survival sublaw and $Q_{i,S}$ for loss
in slot $i$ by $S$, the finite-schedule disintegration gives
in the limit
\[
 F_\alpha(x,w)=\int F_\alpha(x',w')\,\dd Q_S+
       \sum_{i\ {\rm paired}}
       \int F_{\alpha\setminus i}(x',w')\,\dd Q_{i,S}.
\]
Here $x'$ is the surviving list and the second integral uses
the actual stopping clock. The continuity just proved applies
on the full limiting mass, and exceptional outcomes have
vanishing contribution by boundedness. After a loss
apply this identity at the new interior state and
remaining horizon. There are at most $k$ losses. Koebe controls
the composed map on a common smaller patch throughout, and
no uniform limit of repeated schedules is needed. Positive
clips can subsequently increase by monotone convergence.
Signed data require an integrable majorant, and the
$\ve$-limit requires its own estimates.
\end{proof}

\subsection{The other marked end at a fresh root}

In a fresh round disk choose a root $\xi$ on the rim and target
$0$. Use clockwise discovery, so loops are traced
counterclockwise. We use the boundary exploration tree, agreement
to target separation, completion of the current excursion by
one-sided boundary targets, and the rule of retaining the pieces
at the chosen target in
\cite[(2.1)--(2.2), \S2.2.1, pp.~11--14]{AMY}.
We take the mirror of the right-force convention there.
For the side of approximation and the truncation on disconnection
see also \cite[\S2.3, pp.~23--24]{AMYb}.
The conditional input at a stop on an open piece is
\cite[Definition 1.8, Proposition 1.10, pp.~7--9,
\S2.3 and p.~26]{AMY} with zero initial chords. Given the
exposed path and exterior, the marked component has a chord
from the tip to the start of the current piece and independent
nested fillings. The issue is to identify the access to that
start.

\begin{proposition}[Launch at each rim point]\label{loss:launch}
For every $\xi$ and $\eta>0$ there is a stopping time of
strictly positive radial duration less than $\eta$ on an
open exploration piece. Up to this stop the joint law is
\eqref{loss:radial} with growing angle $u$ and trailing angle $v$,
both initially at $\xi$, and
\begin{equation}\label{loss:force}
 \begin{aligned}
 \dd u &= \sqrt\kappa\,\dd B_s
       +\tfrac{\kappa-6}{2}\cot(X/2)\,\dd s,\\
 \dd v &=-\cot(X/2)\,\dd s,\qquad X=u-v\in[0,2\pi).
 \end{aligned}
\end{equation}
The gap reflects instantaneously at zero. At the stop the
remaining chord is ordinary from $u$ to $v$, with its
counterclockwise closure giving the actual loop bit on the
protected patch. For the reflected discovery use the reflected
angles with gap $v-u$ and direct the remaining chord from $v$
to $u$ for the same closing convention.
\end{proposition}

\begin{proof}
\emph{One boundary branch and a fresh stop.}
Include the antipode among the countably many boundary targets.
Choose $0<a<1-e^{-\eta}$. Before the path leaves $B(\xi,a)$
the centre is joined to a neighbourhood of the antipode outside
this cap. The two target rules retain the same pieces since
they discard precisely the pieces outside this common
component. We can therefore use the fixed antipodal branch.
Map to the upper half-plane taking the root, antipode and
centre to $0,\infty,\ii$. The force is at $0^-$ and scanning
is leftward. Write $G_r$ for the hydrodynamic map, $W_r$
for the driver, $V_r\le W_r$ for the force, and $\rho=\kappa-6$.
In half-plane time $r$ the equations are
\[
 \dd W_r=\sqrt\kappa\,\dd B_r+\frac{\rho}{W_r-V_r}\,\dd r,
 \qquad
 \dd V_r=-\frac{2}{W_r-V_r}\,\dd r.
\]
There is no continuation threshold since $\rho>-2$
\cite[\S2.1, (2.2), pp.~9--10]{MW}.
The scaled gap $(W-V)/\sqrt\kappa$ is nonnegative Bessel of
dimension $3-8/\kappa\in(1,2)$. Its zero set has zero time and
its inverse is locally integrable, as follows also from the
inverse first moment proportional to $r^{-1/2}$ at this start.
These equations hold through contacts without an additional
local time term.

Choose positive radii $r_j\uparrow a$ strictly. Between the
first hits of $r_j$ and $r_{j+1}$ about $\xi$, seek the first
point at distance at least $r_j$ from $\xi$ and depth
$1-|z|\ge b_j$ inside the disk. The levels are reached since
a hull confined to the cap has bounded half-plane capacity.
In the intervening open range of distances the maximal depth
is positive almost surely, since capacity cannot grow strictly
along an interval confined to the old rim. Choose deterministic
$b_j>0$ with unconditional failure probability below $2^{-j}$
in interval $j$. Stop at the first success. Total failure
is bounded by every one of these probabilities. The tip is
fresh, since an earlier visit would either precede the first
distance hit or already qualify. The disk of radius $1-a$
survives, hence $0<s\le-\log(1-a)<\eta$. This is a stopping
rule on the common prefix, with no conditioning at the start
of an excursion.

\emph{The trailing access.}
Let $c_r$ be the leftmost real contact up to $r$, including
zero. The untouched visible left rim is $(-\infty,c_r)$.
Indeed the trace joining $0$ to $c_r$ separates any untouched
intermediate point from infinity by crosscut separation.
Its visible interval maps onto $(-\infty,V_r)$.
Forward order for the real Loewner characteristics gives
one inclusion. Conversely, a characteristic started backwards
at $y<V_r$ stays separated below the force, since the distance
below it is nondecreasing backwards under $2/(x-W)$.
Comparison holds almost everywhere through the integrable
singularities. The characteristic thus comes from an open
surviving interval of negative points. This determines the
access $p$ to $c_r$ from the untouched side.

At our stop the tip itself has a unique access. The joined rim
and prefix minus this fresh interior point is connected. Two
radial approaches in the prime-end disk mapping to that point
would form a Jordan curve after mapping out, with this connected
set lying on one side. Each of the two intervening open arcs
has nonconstant image by reflection, so both sides must contain
boundary points, a contradiction. In particular the tip is
distinct from $p$.

In the tree construction the current excursion from a rim
point $b$ is completed using targets approaching $b$ from
beyond it in the direction of scanning, here from the left.
The approximating branches share the excursion through our
stop and are truncated on disconnection of their target from
$b$. One may select this excursion by a rational time in the
same open piece. Almost surely the antipodal branch misses
each of the countably many fixed targets on that side.
Indeed \cite[Theorem 1.6]{MW} applies since
$\max(-2,\kappa/2-4)<\rho<\kappa/2-2$, giving reflected
hit-set dimension
$1-(\rho+2)(\rho+4-\kappa/2)/\kappa<1$.
Use scaling and Fubini. A target separated earlier could not
share a branch reaching the fresh interior tip, since its
branch would stay in the other closed component. The
approximating targets are therefore visible, forcing $b=c_r$
as $b$ is itself a left contact. Their images tend to $p$
along the free interval.

We must still rule out a different access to the same physical
point. In the closed stopped disk take two small concentric
neighbourhoods of $p$ missing the tip. For all late targets
the whole rim interval from $p$ to those targets lies in the
smaller one. Before a continuation enters this neighbourhood
it cannot disconnect the targets from one another or from
$b$, since the interval and an inside collar still give a
common approach to the original rim at $b$. Branch agreement
therefore gives a fixed common continuation entering the larger
neighbourhood before truncation. These are restarts of the
countable boundary branches while their targets are present.
Choose a point of this common segment in the \emph{open}
stopped disk within the larger neighbourhood. Such points
occur arbitrarily near entrance by strict capacity growth.
Its physical image belongs to all sufficiently late
approximants, hence to the limiting loop even under compact
trace convergence. It lies in the open retained domain off the
exposed path, so it belongs to the remaining chord. It has a
unique interior preimage. Shrinking the neighbourhoods and
using compactness of the lifted chord shows that this chord
contains $p$.

Now condition only on the stopped path and exterior as in
\cite[Proposition 1.10]{AMY}. The access $p$ is already known.
Were the second marked end different, the ordinary chord
would miss $p$ almost surely by third-point avoidance. This
proves the marked-end identification even at $\kappa=6$.

\emph{Clock and orientation.}
Put $Z=G_r(\ii)=P+\ii Q$, $A=W-P$ and $D=A^2+Q^2$.
Postcompose $G_r$ with
\[
 H_r(z)=e^{\ii\gamma_r}\frac{z-Z}{z-\overline Z},
\]
choosing the rotation for positive derivative at the original
centre. From $\dot Z=2/(Z-W)$ and
$\partial_r\log G_r'(\ii)=-2/(Z-W)^2$ we obtain
\[
 \dot P=-2A/D,\quad \dot Q=-2Q/D,\quad
 \dot\gamma=4AQ/D^2,\quad
 \dot s=\partial_r\log(|G_r'(\ii)|/Q)=4Q^2/D^2 .
\]
Differentiating the composite gives \eqref{loss:radial}.
Indeed the field divided by its disk coordinate has only
the simple pole at $H_r(W)$, is imaginary on the remaining
circle and takes the value $\dot s$ at zero, fixing it
uniquely. On the increasing lift
$\psi_r(x)=\gamma_r-2\arg(x-P+\ii Q)$ set $u=\psi_r(W)$,
$v=\psi_r(V)$. At $W$ the first two spatial derivatives are
$2Q/D,-4AQ/D^2$ and the partial time derivative is $12AQ/D^2$.
Thus the martingale part of $u$ has quadratic variation
$\kappa s$, with drift in radial time
\[
 \frac{(12-2\kappa)AQ/D^2+2Q\rho/(D(W-V))}{4Q^2/D^2}
 =\frac{\rho}{2}\left(\frac{D}{Q(W-V)}-\frac{A}{Q}\right)
 =\frac{\rho}{2}\cot\frac{u-v}{2}.
\]
Differentiation at $V$ gives the second equation of
\eqref{loss:force}. Local integrability through zeros and
the common real lift give instantaneous reflection without
a full turn while the antipode remains visible. The gap drift
$(\kappa-4)\cot(X/2)/2$ is decreasing. Under common noise the
squared gap difference cannot increase, giving uniqueness up
to the opposite wall. The passive integral and radial equation
then determine the joint process.

The increasing real interval from $V$ to $W$ gives the
counterclockwise closure missing the antipode. Its image and
the actual prefix of this loop differ by a closed path outside
the retained open domain, of index zero near the untouched
antipodal arc by a path out to the exterior. The index is
therefore zero throughout that domain. Earlier small completed
pieces also have zero index on the patch. Reflection reverses
the closing arc. Reversing both traversals restores the
counterclockwise convention and preserves the bit. All these
comparisons take place in the fresh round disk before any
pullback to a pinched physical boundary.
\end{proof}

\subsection{A deterministic clock for the cap}

For a directed chord $a\to b$ take the positive lifted gap
$X=a-b$ modulo $2\pi$. Grow at $a$, or use the reflected rule
at $b$. In the interior the ordinary two-end equations already
derived give in either case
\[
 \mathcal L_X=\frac{\kappa}{2}\partial_X^2+
              \frac{\kappa-4}{2}\cot(X/2)\partial_X .
\]
Run to the first wall or the budget. The wall hit agrees with
actual loss. To see this for growth at a \emph{single} end,
stop first within $\delta$ of a wall. The remaining ordinary
chord is confined to a vanishing cap in probability by the
small-chord argument above. Its entire remaining clock is at
most the loss from removing that chord, which tends to zero.
The active angle stays in the shrinking neighbourhood up to
loss by the crosscut argument. Thus the retained location is
the coincident angle, and the lost bit is zero at $0$ and one
at $2\pi$. The same discussion applies from the opposite end
with the original directed closure. Lemma~\ref{loss:prefix}
leaves a fresh nested disk at either hit.

From gap zero apply Proposition~\ref{loss:launch} at the
prescribed root, then grow the ordinary chord from its active
tip to the next wall or the budget. At each wall start in
the fresh disk at the coincident angle with gap zero, counting
a return only for a hit of $2\pi$. For a deterministic horizon
$h>0$, if the last launch overshoots $h$, stop at its end
$h_\eta\in[h,h+\eta]$. At fixed $\eta$ the positive launch
durations have the same independent law in rotated fresh disks
and cannot accumulate. By uniqueness for \eqref{loss:force}
and the strong Markov property at the splices, the resulting
angles and composed map are those of the reflected diffusion
with instantaneous reset from $2\pi$ to zero, up to this stop.
Full passages after the first have independent identically
distributed positive lengths, so the return count $N_h$ is
finite. This constructs the process from local insertions
without continuing the original boundary branch past loss
of its target side.

At a deterministic $h>0$ the gap is almost surely interior.
Indeed the killed Jacobi transition of Section~\ref{sec:shell}
has no endpoint atoms on survival and the passage time has
a density. Condition successively on the last completed
passage using the renewal decomposition. On an extension of
the process beyond $h_\eta$, its right modulus over
$[h,h+\eta]$ therefore tends to zero in probability, with
the count unchanged with probability tending to one. The
chart converges on the protected patch by \eqref{loss:radial}.
This gives the deterministic-time replacement for bounded
continuous terminal data there. In comparisons as $h\downarrow0$
use the gap \emph{before} the first reset, stopped at its
first passage to $2\pi$ with value $2\pi$ on passage.
The reset gap alone would lose the event being estimated.

For the character rows of Section~\ref{sec:shell} the two
wall factors are $1$ and $w$, hence the accumulated multiplier
is $w^{N_h}$ with $0^0=1$. The marked justification in
Section~\ref{sec:marks} first uses the true physical singleton
test at each splice, then removes its cutoff before iterating
this rule. A general table of bits is covered by bounded
deletion, without any such multiplicative restart assumption.

\section{Angular heat, loss of a pair and changes of centre}\label{sec:heat}

An angular start in a disk cut can have arbitrarily small gaps. We need a
bound after one unit of radial time which is uniform in those gaps and
costs at most \(\exp(CN^2)\) for \(N\) initial tips. There can be \(N/2\)
successive losses during that unit. We will estimate all levels together,
using the same boundary flux both to compare normalizations at different
counts and to propagate the law through losses. We then give the operator
estimates for moving the centre in Sections~\ref{sec:marks}
and~\ref{sec:analytic}. Constants here may depend on the fixed \(\kappa\).

\subsection{The reference measure and the matching probabilities}

For \(n=2k>0\) use
\(x_1<\cdots<x_n<x_1+2\pi\) modulo simultaneous translation by \(2\pi\).
Write \(d(x,y)=|e^{\ii x}-e^{\ii y}|\), \(d_{ij}=d(x_i,x_j)\), and set
\[
 \beta=8/\kappa,\qquad b=b_\kappa=(6-\kappa)/(2\kappa),\qquad
 W=\sum_{i<j}\log d_{ij},\qquad
 \dd\nu_n=e^{\beta W}\dd^n x,\qquad h_\alpha=Z_\alpha e^{-\beta W/4}.
\]
We often write \(h_n\) or \(h\) when the planar interior pairing
\(\alpha\) is understood. The empty state has unit mass and \(h_0=1\).
We use the pure partition functions of Section~\ref{sec:loss}, with
\(Z_{ij}=d_{ij}^{-2b}\). In particular
\(Z_\alpha\le\prod_{\{i,j\}\in\alpha}d_{ij}^{-2b}\).
This follows by successive full-curve decompositions and domain
monotonicity of the boundary excursion kernel since \(b\ge0\).
Consequently \(h^2\dd\nu_n\) is bounded by the product density with
powers \(2-\beta\) on paired distances and \(\beta/2\) on all others.
For \(h\dd\nu_n\) the powers are \(1\) and \(3\beta/4\ge1\).
In particular \(\|h\|_{L^2(\nu_n)}\le e^{Cn^2}\).

\begin{lemma}[Cost of prescribing a matching]\label{heat:matching}
For a planar exterior pairing \(\gamma\), let \(\ell(\alpha,\gamma)\)
count the cycles after gluing the two pairings, including double edges.
With \(\lambda=-2\cos(4\pi/\kappa)\), the interior probabilities in the
multichordal disk law satisfy
\[
 \pi_{\alpha\mid\gamma}
 =\frac{\lambda^{\ell(\alpha,\gamma)}Z_\alpha}
 {\sum_{\alpha'}\lambda^{\ell(\alpha',\gamma)}Z_{\alpha'}},
 \qquad
 \|h_\alpha/\pi_{\alpha\mid\gamma}\|_{L^2(\nu_n)}\le e^{Cn^2}.
\]
\end{lemma}

\begin{proof}
The matching is deterministic for \(k\le1\). For \(k\ge2\) let
\(\mathbb P_\alpha\) denote the pure chord law and test the proposed
mixture against the resampling of four ends \(J\) in
\cite[v3, Definition 1.4]{AMY}. Record the endpoint-tagged chords incident
to the other ends. The resampling acts only when those ends are paired
among themselves, say by \(\rho\), and the four ends face a common
component \(U\) of the complement of those traces. Work in disk
coordinates. Each pending mark lies on an untouched arc almost surely
by full-curve absolute continuity and avoidance. The event and the
component are measurable by connectivity of short inward segments using
rational polygonal paths, and boundary coordinates follow by interior
limits. Disjoint spokes in the remaining component give the original
cyclic order on the four ends. No outside link separates them, so
both planar completions \(\tau\) are possible.

In the measure \(Z_\alpha\mathbb P_\alpha\), removing a link \(e\)
with trace \(\eta\) gives the factors
\[
 Z_e\mathbb P_e(\dd\eta)\,
 \id_{\{\text{no pending link split}\}}
 \prod_U Z_{\alpha_U}(U)\mathbb P_{\alpha_U}(U)
\]
over the resulting marked components, by
\cite[v3, Lemma 4.7, Definition 4.18, Lemma 4.20 and Corollary 4.21]{FLPW}.
Use the current domain at each removal, with orientations as in
Section~\ref{sec:loss}. Remove \(\rho\) in a fixed order, keeping the
four ends together and rejecting a split of any pending outside link.
Components cannot rejoin. All factors apart from
\(Z_\tau(U)\mathbb P_\tau(U)\) therefore give a common measure for
the two alternatives, including the contributions in other pockets.
Joining \(\rho\) to \(\gamma\) closes a common number of cycles and
leaves an exterior pairing on \(J\). The remaining cycle count is two
for agreement and one for disagreement.

Thus the odds of agreement are \(\lambda Z_{\rm same}/Z_{\rm different}\).
To check the convention, for half-plane coordinates \(x_1<\dots<x_4\)
put
\[
 u=\frac{(x_2-x_1)(x_4-x_3)}{(x_3-x_1)(x_4-x_2)},\qquad
 F(u)={}_2F_1(4/\kappa,1-4/\kappa;8/\kappa;u).
\]
By \cite[(2.33) and Proposition C.4, (C.13)]{FLPW}, up to a common factor
the weights of \(12|34\) and \(14|23\) are respectively
\[
 u^{-2b}(1-u)^{2/\kappa} F(1-u),\qquad
 (1-u)^{-2b}u^{2/\kappa} F(u).
\]
For the quadrilateral parameter \(L\) of \cite[p.~4, (1.1)]{AMY}
we have \(r(L)=1-u\) and \(r(1/L)=u\). Thus the probability of
disagreement is their \(H_\kappa(L)\) for exterior \(14|23\) and
\(H_\kappa(1/L)\) for exterior \(12|34\). The conditional pure laws
agree as well.
Append independent nested fillings and apply uniqueness in
\cite[Definitions 1.4--1.5 and Theorem 1.6(i)]{AMY}.
Finally the ratio of any two cycle factors is bounded by \(e^{Cn}\)
and there are at most \(2^n\) pairings. Apply the preceding \(L^2\)
estimate to \(h_\alpha/\pi_{\alpha\mid\gamma}\le
e^{Cn}\sum_{\alpha'}h_{\alpha'}\).
\end{proof}

\subsection{The conservative evolution}

Put \(a_n=\kappa/(2n)\) and
\[
 L=a_n(\Delta+\beta\nabla W\cdot\nabla),\qquad D_n=-L,\qquad
 H_n=D_n+A_k,\qquad A_k=\frac{16k^2-(\kappa-4)^2}{8\kappa}.
\]
The compactly stopped likelihood of Section~\ref{sec:loss} relative to
the diffusion of generator \(L\) is \(e^{-A_k s}h(X_s)/h(X_0)\).
In particular \(H_n h=0\) in the interior. This is an interior equation
only. For \(s>0\) write \(P_s=e^{-sD_n}\).

\begin{lemma}[Heat comparison]\label{heat:kernel}
The diffusion is conservative. Its kernel relative to invariant
probability is bounded above and below by
\(\exp(\pm C n^2/\min(s,1))\), respectively. At fixed \(n\) it extends
smoothly to the labelled faces for positive times. In unnormalized norms,
\[
 e^{-Cn^2}\le \nu_n(1)\le e^{Cn^2},\qquad
 \|e^{-sH_n}\|_{1\to2}\le e^{Cn^2/s}\quad(0<s\le1).
\]
\end{lemma}

\begin{proof}
One has
\[
 \Delta W=-2\sum_{i<j}d_{ij}^{-2},\qquad
 |\nabla W|^2=2\sum_{i<j}d_{ij}^{-2}-n(n^2-1)/12.
\]
For the second identity apply the Laplacian to \(e^W\), a constant
times the Vandermonde alternant with frequencies \(j-(n+1)/2\).
Thus \(L(-W)\) is bounded above since \(\beta>1\). Stop at minimum gap
\(\ve\). The lower bound on \(-W\) and its divergence there exclude
collision on any fixed time interval as \(\ve\downarrow0\). The centre
coordinate is Brownian.

We give the spectral realization to specify traces and domains. The
cyclic change of first label sends \(x\) to
\((x_2,\dots,x_n,x_1+2\pi)\). In character \(\ell\), \(0\le\ell<n\),
remove \(e^{\ii\ell\sum_j x_j/n}\). What remains descends to unordered
circle points, so symmetric Laurent polynomials, with the character
restored, span a dense subspace by Fourier approximation. For a descending
frequency \(p\in\Z^n+(\ell/n)(1,\ldots,1)\), \(D_n\) acts on the orbit
sum with diagonal coefficient
\begin{equation}\label{heat:spectrum}
 a_n|p|^2+\frac2n\sum_{i<j}(p_i-p_j).
\end{equation}
Indeed, multiplying the difference of two swapped powers by
\(-\ii\cot((x_i-x_j)/2)\) gives both endpoints of the frequency segment
and twice each internal term when the larger power comes first.
The internal transfers decrease dominance strictly after reordering.
Each lower set at fixed total is finite. Integration by parts is symmetric
because the density vanishes at the faces. Subtracting the projection on
strictly lower orbits thus produces an eigenfunction, and one can
orthogonalize within ties. The resulting complete orthonormal system
defines \(D_n\) by spectral closure. All frequencies through eigenvalue
\(\Lambda\) have coordinates bounded by \(\sqrt{\Lambda/a_n}\), since
inward transfers decrease the squared length.

It\^o's formula on these bounded eigenfunctions identifies the transition
on their span. Integration gives invariance of \(\nu_n\), since
character Fourier tests determine finite interior measures by first
approximating continuous tests supported away from collisions.
At fixed \(n\) the number of modes through \(\Lambda\) and the suprema
of all fixed derivatives of normalized modes have polynomial bounds in
\(1+\Lambda\). Indeed Bernstein's inequality gives a ball of inverse
polynomial radius about a maximum of the polynomial with phase removed
where its modulus stays above half the maximum. Removing thin diagonal
strips of sufficiently small relative width leaves a fixed fraction of
the volume with inverse polynomial lower density. The norm bounds the
maximum there, and Bernstein gives the derivatives. Hence the heat
series converges smoothly up to the faces for positive time. Testing on
the same span identifies its kernel for every interior start.

For count dependence, couple lifted starts \(x,z\) by common Brownian
noise and push the second path toward the first at speed \(|x-z|/s\)
until meeting. Concavity of \(W\) in the lifted chamber forces meeting
by \(s\). The Brownian control has energy at most
\(R=n|x-z|^2/(\kappa s)\). Localize away from collisions and up to
meeting. In both directions the stopped change of measure has second
moment at most \(e^R\), so noncollision also removes the localization
for the controlled process. Under the changed law \(\mathbb Q\) the
second path has its ordinary distribution. Its endpoint \(Y_s\)
therefore has law \(P_s(z,\cdot)\) under \(\mathbb Q\), and by meeting
it has law \(P_s(x,\cdot)\) under the original \(\mathbb P\).
Apply Cauchy--Schwarz to
\(\mathbb E_{\mathbb Q}[(\dd\mathbb P/\dd\mathbb Q)f(Y_s)]\)
and Jensen to \(\log(f(Y_s)\dd\mathbb Q/\dd\mathbb P)\) under
\(\mathbb P\). The likelihood entropy is at most \(R/2\) by the
energy bound. This gives
\begin{equation}\label{heat:coupling}
 (P_s f(x))^2\le e^R P_s(f^2)(z),\qquad
 P_s\log f(x)\le\log P_s f(z)+R/2 .
\end{equation}
Use bounded real \(f\) in the first and bounded positive \(f\) bounded
away from zero in the second.

Choose representatives within \(O(\sqrt n)\). Integrating the first
inequality in \(z\) against invariant probability bounds the \(2\)-to-sup
norm, and symmetry gives the upper kernel estimate at \(2s\).
In the second take \(f\) equal to the time-\(s\) kernel from \(x\)
relative to this probability plus a positive constant. The left side
is nonnegative by entropy. Let the constant decrease to zero and use
symmetry again for the lower estimate at \(2s\). Averaging extends both
bounds to large times. Finally \(d_{ij}\le2\), while in a box of
coordinate radii \(c_0/n\) about a regular polygon, \(c_0\) small,
each chord of cyclic index distance \(j\) is at least \(c_1j/n\).
Use \(\sum_{j\le n/2}\log(n/j)=O(n)\) and the box volume to obtain the
mass bounds and hence the unnormalized estimate.
\end{proof}

\subsection{The boundary measure}

For each cyclically adjacent paired slot \(i\), delete its pair and write
\(u\) for the surviving list and \(\alpha\setminus i\) for its pairing.
The map \(\iota_i(u,y)\) inserts a repeated angle \(y\) in the prescribed
interval \(I_i(u)\) between survivors, respecting the lift at the wrap.
At \(n=2\) the two slots are the two distinct faces of the lifted chamber,
each with one full circle of integration. Put
\begin{equation}\label{heat:slot}
 (B_{n,i}^*v)(u)=\frac{\kappa(\beta-1)}n
 \int_{I_i(u)}v(\iota_i(u,y))\prod_{j=1}^{n-2}d(y,u_j)^{3\beta/2}\,\dd y .
\end{equation}
Write \(B_i^*\) when the count is clear. In particular there is no
averaging over cyclic labels in this normalization.

\begin{lemma}[Weak flux and absolute normalization]\label{heat:flux}
For smooth tests up to the labelled faces,
\begin{equation}\label{heat:weak}
 \int h_\alpha H_n v\,\dd\nu_n=
 \sum_{i\ {\rm paired}}\int h_{\alpha\setminus i} B_i^*v\,\dd\nu_{n-2}.
\end{equation}
Uniformly over pairings and interior starts, \(h_\alpha(x)\ge e^{-Cn^2}\).
\end{lemma}

\begin{proof}
Test the interior equation against \(v\) times a product of
\(\chi(g/\ve)\) over all cyclic gaps \(g\), where \(\chi\) rises
smoothly from zero to one between 1 and 2. Move the operator onto this
product. At an isolated gap, the leading contribution to \(L\chi\) is
\[
 \frac{\kappa}n\left(\ve^{-2}\chi''(g/\ve)
           +\frac{\beta}{\ve g}\chi'(g/\ve)\right).
\]
For a paired gap the unit fusion coefficient of
Section~\ref{sec:loss} gives the leading measure
\[
 g\,\dd g\,\dd y\, h_{\alpha\setminus i}(u)\dd\nu_{n-2}(u)
          \prod_j d(y,u_j)^{3\beta/2}.
\]
Indeed the distance exponent of this pair in \(h\dd\nu_n\) is one,
and the change from its two angles to midpoint and gap has unit
Jacobian. Integration in \(g/\ve\) gives
\(\int_0^\infty(r\chi''+\beta\chi')\,\dd r=\beta-1\).
An unpaired gap gives zero by \(3\beta/4>1\), or at \(\kappa=6\)
by the isolated unpaired vanishing of Section~\ref{sec:loss}.
On a differentiated slab the other gaps are at least \(\ve\), so all
second-order and drift costs are \(O_n(\ve^{-2})\). The factor
\(g\,\dd g\) cancels this cost. A second gap at most \(r\) then
contributes \(O_n(r)\) by independent gap coordinates, and at two tips
the two slabs are disjoint. Cross terms with a derivative on \(v\)
are \(O_n(\ve)\). The first derivatives in \(L v\) have integrable
poles by the same density bound. Taking \(\ve\downarrow0\) and then
\(r\downarrow0\) proves \eqref{heat:weak}.

To keep the absolute normalization, let \(E_n\) be the union over
rotations of the regular polygon boxes used in Lemma~\ref{heat:kernel}
and set \(M_n(\alpha)=\int_{E_n}h_\alpha\,\dd\nu_n\).
Every planar matching contains an adjacent pair. For \(n\ge4\) choose
one, take \(u\in E_{n-2}\) and insert \(y\) in the middle third of
its slot. The available length is at least \(c_1/n\) and the distance
product in \eqref{heat:slot} is at least \(e^{-Cn}\) by cyclic index
distance. The resulting double point \(z=\iota_i(u,y)\) is within
squared lifted distance \(C/n\) of a regular labelled \(n\)-gon
\(x\). Changing the spacing and inserting two labels displaces each
coordinate by \(O(1/n)\).

For fixed small \(\tau>0\) and \(\tau/n\le s\le2\tau/n\) we have
\[
 P_s\id_{E_n}(x)\ge e^{-Cn},\qquad P_s\id_{E_n}(z)\ge e^{-Cn}.
\]
Indeed the drift vanishes at \(x\), and its Lipschitz constant in
supremum norm in the box is at most
\(C n^{-1}\sum_{j\le n/2}(n/j)^2\le C'n\).
Requiring each independent noise term to stay within
\(c_0 e^{-2C'\tau}/(2n)\) has probability at least \(e^{-Cn}\)
by Brownian scaling. Gronwall's inequality up to exit confines the
path to the box. For the second inequality use \eqref{heat:coupling}
with \(R=O(n)\) and continuity of the kernel at the double point.
Only a kernel evaluation at \(z\) is needed.

In \eqref{heat:weak} set \(v=e^{-sH_n}\id_{E_n}\) and integrate
from positive time to infinity, then send the lower limit to zero.
The left hand side gives \(M_n(\alpha)\) by \(A_k>0\) and strong
continuity against \(h_\alpha\in L^2\). The right hand side is positive.
Keep the chosen insertion and time interval. The discount \(e^{-A_k s}\)
is at least \(e^{-Cn}\), and time length, slot length and the prefactor
in \eqref{heat:slot} cost only powers of \(n\). Thus
\[
 M_n(\alpha)\ge e^{-Cn}M_{n-2}(\alpha\setminus i)\ge e^{-C'n^2},
\]
starting with \(h_2=d_{12}^{1-\beta}\). Finally the positive local
martingale gives \(h\ge e^{-A_k} P_1 h\). Apply the lower kernel bound
and the mass bound in Lemma~\ref{heat:kernel}.
\end{proof}

At \(n=2\), \(h_2\dd\nu_2=d_{12}\dd^2x\). For \(v=1\) the left hand
side of \eqref{heat:weak} equals \(16\pi A_1=2\pi(8-\kappa)\).
Each of the two slots contributes \(\pi(8-\kappa)\).

\begin{proposition}[Survival and the individual losses]\label{heat:loss}
Write \(q_s(x,\cdot)=e^{-sH_n}(x,\cdot)/h(x)\) for the divided kernel
relative to \(\nu_n\). In the switched limit from \(x\), the angular
sublaw of survival to \(s\) is \(q_s(x,\cdot)h\,\dd\nu_n\). The joint
sublaw of first loss at \(s\) in slot \(i\) with survivors \(u\) is
\begin{equation}\label{heat:exit}
 h_{\alpha\setminus i}(u)
 (B_i^*q_s(x,\cdot))(u)\,\dd\nu_{n-2}(u)\,\dd s .
\end{equation}
There is \(B\ge1\), independent of \(n\), such that survival has
mass at most \(\min(1,e^{-A_k(s-B)})\). In particular the first
duration \(\tau\) satisfies
\begin{equation}\label{heat:moment}
 \mathbb E e^{p\tau}\le e^{pB}A_k/(A_k-p),
 \qquad 0<p<A_k.
\end{equation}
\end{proposition}

\begin{proof}
Use Section~\ref{sec:loss} at a positive minimum-gap threshold, taking
the switching mesh to zero first. The survival formula follows by
removing killing at the threshold for the noncolliding reference
process, by the stopped likelihood and integrability of \(q_s h\).
To distinguish slots test the threshold exit by a smooth time-space
function \(f\), supported at compact positive times near an isolated
face and constant along its normal close to the face. The prethreshold
density is bounded by \(q_s h\). At gap \(r\) on this patch,
\(|\nabla h|\le C_{n,\rm loc}r^{-\beta}\). Indeed \(h=O(r^{1-\beta})\)
there, and on balls of radius proportional to \(r\) the rescaled
equation \(H_n h=0\) has bounded smooth coefficients with uniform
interior estimates. The gradient bound is integrable against \(\nu_n\)
on the patch.

The transformed drift adds \(2a_n\nabla\log h\). Thus the stopped
Dynkin identity, in the limit of vanishing threshold, gives the exit
test as
\[
 \int\!\!\int q_s\big[h(\partial_s+L)f+
              2a_n\nabla h\cdot\nabla f\big]\,\dd\nu_n\,\dd s
   =\int\!\!\int h H_n(q_s f)\,\dd\nu_n\,\dd s .
\]
Here \(\partial_s q_s=-H_n q_s\), and integration by parts off
\(\nabla h\) leaves a vanishing boundary term because \(h\dd\nu_n\)
has a linear gap factor. Formula \eqref{heat:weak} now gives
\eqref{heat:exit}. Remove the exclusions of other small gaps and of
times near zero last, using the threshold approximation of
Section~\ref{sec:loss}. It excludes all remaining mass and identifies
this projection with the actual surviving labels. The chart may be
correlated with these labels.

For \(s\ge1\), the survival mass \(e^{-A_ks}P_s h(x)/h(x)\) is at most
\(e^{-A_ks+Cn^2}\) by Lemmas~\ref{heat:kernel} and~\ref{heat:flux}.
Since \(A_k\gtrsim n^2\), combining with the probability bound gives
the stated envelope. Integrating the tail gives \eqref{heat:moment}.
\end{proof}

At \(0<p<A_1\) the product of the bounds \eqref{heat:moment}
over the successive counts is at most
\(e^{pBk}\prod_{j\ge1}(1-p/A_j)^{-1}<\infty\).
Section~\ref{sec:marks} applies this estimate to the conformal radius
by clipping the total clock before restarting.

For use in Section~\ref{sec:shell}, the surviving operators on bounded
Borel functions have projections
\(f\mapsto h^{-1}\Pi_\lambda(hf)\) at rates \(A_k+\lambda\), where
\(\Pi_\lambda\) is the \(D_n\) projection at \(\lambda\).
At fixed count they are bounded in supremum norm by a polynomial
in \(1+\lambda\), by the eigenfunction bounds and Lemma~\ref{heat:flux}.
The series converges in operator norm at positive times, with the tail
at times \(s\ge1\) bounded by a constant times the exponential at the
first omitted rate. In particular the surviving homogeneous evolution
introduces no Jordan term.

\subsection{Smoothing through successive losses}

\begin{lemma}[Absolute trace]\label{heat:trace}
Fix \((1+\beta)/4<\alpha_*<1\) and take
\(\mathcal H=H_n\) or \(H_n-d\). On the eigenpolynomial core,
\[
 \|B_i^*|v|\|_{L^2(\nu_{n-2})}
       \le e^{Cn}\|\mathcal H^{\alpha_*}v\|_{L^2(\nu_n)} .
\]
This bounds the continuous extension of the trace, also after
inserting any multiplier of size at most \(e^{Cn}\) in the integral.
\end{lemma}

\begin{proof}
First take \(D_n\le\Lambda\) and a single character. Remove the phase
and write the polynomial as \(v_0(x,y,u)\), with \(x,y\) the two
coordinates to be identified. For fixed \(y,u\) set
\(Q(x)=v_0(x,y,u)\prod_j(e^{\ii x}-e^{\ii u_j})\).
Its degree is at most \(m=O(1+n+\sqrt{n\Lambda})\).
Bernstein's inequality on an interval of length \(c_0/(m+1)\) about a
maximum gives
\[
 |Q(y)|^2\le C(m+1)^{1+\beta}
             \int_0^{2\pi}|Q(x)|^2d(x,y)^\beta\,\dd x .
\]
Indeed a fixed fraction of that interval is at distance at least
\(c_1/(m+1)\) from \(y\). Multiply by \(\prod_j d(y,u_j)^\beta\).
On the left increase each exponent \(\beta+2\) to \(3\beta\) and on
the right reduce each exponent 2 of \(d(x,u_j)\) to \(\beta\), at
total cost \(e^{Cn}\) since all chords are at most two.
Integrate in \(y,u\) against \(\dd y\,\dd\nu_{n-2}\), enlarging the
slot to the whole circle for the upper bound. The full torus integral
divided by the chamber integral has factor \((n-1)!\) at count \(n\)
by symmetry of the moduli. At the lower count the same conversion
saves \((n-3)!\) for \(n\ge4\). For \(n=2\) use each face directly.
By Cauchy--Schwarz in \(y\) in \eqref{heat:slot}, and summing the
characters, we obtain
\[
 \|B_i^*|v|\|_2\le e^{Cn}(1+\Lambda)^{(1+\beta)/4}\|v\|_2 .
\]
Sum dyadic bands by Cauchy--Schwarz, using
\(A_k-d=n^2/(2\kappa)-\kappa/32\ge 7n^2/192\).
\end{proof}

For a starting density \(h v\,\dd\nu_n\) with \(v\) an eigenpolynomial,
the survival and individual loss densities after division by the
respective terminal \(h\)'s are \(e^{-sH_n}v\) and
\(B_i^*e^{-sH_n}v\), by symmetry and \eqref{heat:exit}. The latter
is bounded in absolute value by
\(\|v\|_\infty B_i^*e^{-sH_n}\id\), uniformly bounded in the lower
\(L^2\) space down to time zero at fixed count. The signed trace
converges to \(B_i^*v\) there. These estimates also dominate absolute
comparisons made before angular integration.

\begin{proposition}[One unit of evolution]\label{heat:unit}
Start at \(N\) distinct tips. For each ordered sequence of losses
ending at \(n>0\) tips by time one, the angular sublaw at that time is
\(h_n p_n(1)\dd\nu_n\), where the history index is suppressed, and
\[
 \sum_{\text{histories ending at }n>0}\|p_n(1)\|_2\le e^{CN^2}.
\]
The sum includes all positive counts. Exhausted histories together
have mass at most one. These bounds also hold under killing.
\end{proposition}

\begin{proof}
Before any loss \(p_N(s)=q_s(x,\cdot)\). For a lower history and
\(0<a<s\) one has
\begin{equation}\label{heat:propagate}
 p_n(s)=e^{-(s-a)H_n}p_n(a)+
       \int_a^s e^{-(s-u)H_n}B_{n+2,i}^*p_{n+2}(u)\,\dd u ,
\end{equation}
where \(i\) is the last slot in the history and the source is absent
at \(N\). Indeed the surviving factor \(h_n\) in the incoming law
cancels the denominator of the next transition. Apply \eqref{heat:exit}
to the unique parent and use symmetry. To justify the densities and
the traces in succession, split at \(s/2\). Earlier arrivals present
then give after division by \(h_n\) a measure of mass at most \(e^{CN^2}\)
by Lemma~\ref{heat:flux}. The positive time left smooths it. Later
arrivals use Lemma~\ref{heat:trace} and
\(\|H_n^{\alpha_*}e^{-vH_n}\|_{2\to2}\le C v^{-\alpha_*}\).
Induction thus gives local boundedness of
\(\|H_n^{\alpha_*}p_n(s)\|_2\) away from zero at fixed \(N\), and
permits the next trace through the mixture. Exact arrival times have
no atoms.

We bound these norms simultaneously. Write \(Y(s)\) for the maximum
over positive histories after multiplying their norms by
\(e^{-KN(N-n)}\). Fix \(0<s_0<s\le1\), and put
\[
 r=s-s_0,\qquad \delta=\frac{r^2}{8MN^2},\qquad
 \Lambda=\frac{25MN^2}{r^2}.
\]
The contribution at \(H_n\le\Lambda\) to each weighted norm is at most
\[
 \Lambda^{\alpha_*} e^{r\Lambda/100}
       \|e^{-rH_n/100}p_n(s)\|_2 \le e^{MN^2/(2r)} .
\]
Here \(p_n(s)\dd\nu_n\) has mass at most \(e^{CN^2}\) and
Lemma~\ref{heat:kernel} applies. Choose \(M\ge1\) large once, since
\(r\Lambda/100=MN^2/(4r)\). For the high part restart
\eqref{heat:propagate} at \(s-\delta\). The cost is at most
\[
 \big[e^{-25/8}+C e^{-2KN+CN}\delta^{1-\alpha_*}\big]
      \sup_{s-\delta\le u\le s}Y(u)
\]
by the trace estimate and the ratio of parent and child weights.
Take \(K\) large so the bracket is less than \(1/4\). In the supremum
of \(e^{-MN^2/(s-s_0)}Y(s)\) over \(s_0<s\le1\) the weight change
costs at most \(e^{1/4}\), since
\(2MN^2\delta/r^2=1/4\). This supremum is finite by local boundedness
and hence at most two by absorption. Send \(s_0\downarrow0\).
At time one undo the weights and sum over at most
\(e^{CN\log(N+1)}\) histories. The empty state is a separate atom,
also for \(N=0\). A killed sublaw is dominated by the corresponding
positive history measure.
\end{proof}

\subsection{A common change of centre}

Let \(g\) denote the circle lift of
\[
 \operatorname{Rot}_\xi\phi_\zeta,\qquad
 \phi_\zeta(z)=\frac{z-\zeta}{1-\overline\zeta z}.
\]
Complexify \(\xi\) and the two real coordinates of \(\zeta\) separately,
using the two linear forms for \(\zeta,\overline\zeta\). Write
\(\eta\) for the norm of the displacement coordinates. On a fixed small
polydisk the displacement part differs from the identity in \(C^3\)
by \(O(\eta)\), by the convergent logarithms in the lift. Use the very
same \(g\) on every label and at every count. The following estimates
concern the coefficients of transformed equations. They require no
evaluation of an unknown function at a nonreal angle.

\begin{lemma}[Graph and slot bounds]\label{heat:graph}
For \(\mathcal H=H_n\) or \(H_n-d\) let
\(\mathcal H_g f=(\mathcal H(f\circ g^{-1}))\circ g\) at real parameters.
In the graph norm \(\|\mathcal H f\|_2\),
\begin{equation}\label{heat:perturb}
 \|(\mathcal H_g-\mathcal H)f\|_2\le C\eta\|\mathcal H f\|_2 .
\end{equation}
The transformed operator extends holomorphically from the graph to
\(L^2\), uniformly in \(n\). Along \(g_v=\operatorname{Rot}_{v\xi}
\phi_{v\zeta}\), \(0\le v\le1\), the test velocity has norm at most
\(C(|\xi|+\eta)\) between these spaces. Transforming the unknown as a
density relative to \(\nu_n\), each slot operator on tests still costs
at most \(e^{Cn}\) from the graph to the lower \(L^2\) space.
\end{lemma}

\begin{proof}
For real parameters the ratio of transformed to original chord
lengths is \(\sqrt{g'(x)g'(y)}\). By disk covariance and the pure
normalization, putting \(g'_j=g'(x_j)\) and
\(\lambda_n=1+\beta(n-1)/2\), we get
\begin{equation}\label{heat:jac}
 J_{\nu_n}=\prod_j(g'_j)^{\lambda_n},\qquad
 \frac{h(gx)}{h(x)}=\prod_j(g'_j)^{-b-\beta(n-1)/8}.
\end{equation}
Both products and their inverses extend with bound \(e^{Cn^2}\)
using logarithms near one. Pair a density \(J_{\nu_n}u_n(gx)\)
bilinearly with tests. In the slot contribution from the lower count,
the Jacobian of all surviving coordinates already belongs to the
lower density. In \eqref{heat:slot} only the multiplier
\[
 g'(y)^{1+3\beta(n-2)/4}\prod_j g'(u_j)^{3\beta/4}
\]
remains, of size at most \(e^{Cn}\). The real integration interval
stays fixed in the coefficient continuation. Lemma~\ref{heat:trace}
applies, even summing up to \(n\) slots.

For the generator let \(\operatorname{div}_{\nu_n}X=
\operatorname{div}X+\beta\nabla W\cdot X\), and set
\(c_j=(g'_j)^{-2}-1\). Direct change of variables gives
\[
 (\mathcal H_g-\mathcal H)f=-a_n\left[
 \operatorname{div}_{\nu_n}(c\nabla f)+
 \lambda_n\sum_j\frac{g''(x_j)}{(g'_j)^3}\partial_j f\right],
 \qquad (c\nabla f)_j=c_j\partial_j f .
\]
The energy identity and \(A_k-d\gtrsim n^2\) give
\[
 \sqrt n\|\nabla f\|_2+n^2\|f\|_2\le C\|\mathcal H f\|_2 .
\]
This handles the last drift and the moving-test operator
\(-\sum_j(\partial_v g_v/g'_v)(x_j)\partial_j\).

To bound the divergence, take \(X=\nabla f\) or \(c\nabla f\)
on the polynomial core. Two integrations by parts give
\begin{equation}\label{heat:div}
 \|\operatorname{div}_{\nu_n}X\|_2^2
 =\int\left(\sum_{i,j}\partial_j X_i\,
             \overline{\partial_i X_j}
     +\beta\sum_{i<j}\frac{|X_i-X_j|^2}{d_{ij}^2}\right)\dd\nu_n .
\end{equation}
Indeed one first differentiates the divergence, then moves the weighted
derivative back on the derivative of \(X\). The remaining Hessian of
\(-\beta W\) gives the second sum. On a cutoff at minimum gap \(\ve\),
\(\partial_i f-\partial_j f=O_f(d_{ij})\) by symmetry after stripping
the phase, including at the cyclic seam. The same cancellation holds
for \(X_i-X_j\), so both divergences are bounded for a fixed core test
and the boundary terms tend to zero with the weight \(\ve^\beta\).

For \(X=\nabla f\) the first sum gives the squared Hessian norm and
the left side is \(a_n^{-2}\|D_n f\|_2^2\). For \(X=c\nabla f\)
bound the first sum by \(|\nabla X|^2\) and use
\(|c_i-c_j|\le C\eta d_{ij}\) in the second. This bounds
\eqref{heat:div} by
\[
 C\eta^2\big(n^2\|D_n f\|_2^2+n\|\nabla f\|_2^2\big).
\]
Multiplying the norm by \(a_n\) proves \eqref{heat:perturb}.
For real parameters, composing a core test with the inverse map preserves
smoothness and the derivative cancellation. Integration against the
eigenbasis therefore places the result in the operator domain. The
estimates extend by closure and hold for the complexified coefficients
on the same polydisk. Core holomorphy and local uniform bounds give
operator holomorphy, also for the bilinear transposes.
\end{proof}

We record the multiplier estimate used with this lemma. Suppose \(r\)
is smooth and symmetric through the diagonals and
\[
 |r|\le C\epsilon,\qquad
 |\partial_j r|+|\partial_{jj}r|\le C\epsilon/n,\qquad
 |\partial_i r-\partial_j r|\le C\epsilon d_{ij}/n .
\]
Then \(|Lr|\le C'\epsilon\) by pairing the cotangents. The product
rule and the energy estimate give
\(\|\mathcal H(rf)\|_2\le C'\epsilon\|\mathcal H f\|_2\),
with domain membership first on the core as above. These bounds persist
for analytic functions of empirical means of smooth periodic functions
when their sizes and relevant derivatives have the indicated small
factor. Indeed each differentiated mean contributes \(1/n\) and a
difference of two first derivatives gains the chord distance.

\subsection{The two-tip graph}

For two tips Proposition~\ref{heat:unit} still uses both loss slots.
The marked cap in Section~\ref{sec:analytic} has its own wall conditions.
Let \(x\in(0,2\pi)\) be the counterclockwise gap from the trailing
to the active end and \(y\) their lifted midpoint modulo \(2\pi\).
Put \(b_0=1-4/\kappa\), \(m_0(x)=\sin^{2b_0}(x/2)\), and use
\[
 A_c=B_c+D_c,\qquad
 B_c=-\frac{\kappa}2 m_0^{-1}\partial_x(m_0\partial_x),\qquad
 D_c=-\frac{\kappa}8\partial_y^2
\]
in \(L^2(m_0\,\dd x\,\dd y)\). Take the energy form with reflection at
zero and, at \(2\pi\), reflection for \(|\omega|=1\) and zero Dirichlet
value for \(\omega=0\), where \(\omega\) is the factor upon enclosing
the marks. Reflection here requires zero weighted normal flux in every
tangential mode. Section~\ref{sec:analytic} proves those physical
identities before using this graph. A condition on the mean mode alone
would not be invariant under changes of centre.

\begin{lemma}[Cap domain under displacement]\label{heat:cap}
The graph norm \(\|(1+A_c)f\|_2\) controls the two summands separately,
the first derivatives, the mixed derivative and the wall traces in
\(L^2_y\). Under the common lift \(g\) on the two ends,
\[
 \|(A_{c,g}-A_c)f\|_2\le C\eta\|(1+A_c)f\|_2 .
\]
The velocity and holomorphy conclusions of Lemma~\ref{heat:graph}
hold in this graph. A smooth multiplier with \(C^2\) norm \(O(\epsilon)\)
and zero normal derivative at both walls costs \(O(\epsilon)\)
on the graph.
\end{lemma}

\begin{proof}
Since \(2b_0<1\), \(\int m_0^{-1}<\infty\). Weighted Cauchy--Schwarz
between an interior slice and either endpoint, then averaging in the
slice, bounds the traces by the form norm. In \(z=\sin^2(x/4)\)
the gap measure is proportional to \(z^{-\delta}(1-z)^{-\delta}\dd z\),
\(\delta=1/2-b_0\), and
\[
 B_c=-\frac{\kappa}8
   \big[z(1-z)\partial_z^2+(1-\delta)(1-2z)\partial_z\big].
\]
This preserves polynomial degree for two reflecting ends. For the
Dirichlet far end direct differentiation gives
\[
 (1-z)^{-\delta}B_c(1-z)^\delta
 =d-\frac{\kappa}8
  \big[z(1-z)\partial_z^2+(1-\delta-2z)\partial_z\big],
 \qquad d=\frac{\kappa}8\delta(1-\delta).
\]
Use weight \(z^{-\delta}(1-z)^\delta\) in this last polynomial space.
The original functions have vanishing weighted derivative at reflecting
ends and vanish with bounded flux at a Dirichlet end. Integration by
parts identifies them with elements of the form operator domain.
Orthogonalizing by degree and using polynomial density thus gives a
complete gap eigenbasis. Tensor with circle modes to obtain an operator
core. Nonnegativity controls both summands separately. The form controls
the first derivatives and the product of the gap and circle eigenvalues
controls the squared mixed derivative norm.

Write \(G=(X,Y)\) for the induced map, so that
\[
 X=g(y+x/2)-g(y-x/2),\qquad Y=\tfrac12[g(y+x/2)+g(y-x/2)] .
\]
At either wall \(x_*\), with \(s=x-x_*\) and \(\ell=g'(y+x_*/2)\),
periodic Taylor expansion gives
\[
 X-x_*=\ell s+O(\eta s^3),\qquad
 Y=Y_*(y)+O(\eta s^2).
\]
The inverse derivatives at this image satisfy
\(x_X=\ell^{-1}+O(\eta s^2)\) and \(x_Y,y_X=O(\eta s)\).
Set \(a_0=x_X^2+x_Y^2/4\). Keep the normal second derivative together
with \(a_0 b_0\cot(x/2)\partial_x\) in the transformed operator after
factoring out \(-\kappa/2\). The remaining normal drift involves
\[
 \cot(X/2)x_X-a_0\cot(x/2)=O(\eta),
\]
since both poles have principal part \(2/(\ell^2 s)\).
The tangential pole is cancelled by \(y_X=O(\eta s)\).
All other differences are \(O(\eta)\) times the controlled derivatives
or \(B_c f\), proving the graph estimate without a bound on \(f_{xx}\).

Real inverse composition on the core preserves the reflecting conditions
and the Dirichlet behaviour \(O(|s|^{1-2b_0})\) with derivative
\(O(|s|^{-2b_0})\), square integrable against \(m_0\). Integration by
parts gives operator-domain membership. As before, closure and the
coefficient formulas give holomorphy, and first derivatives control
the moving-test velocity. For multipliers, the zero normal derivatives
cancel the poles in the product rule and preserve the wall conditions.
This applies in particular to smooth symmetric functions of the two
independent circle points through their diagonal.
\end{proof}

Finally \(J_{m_0}=(g'(y+x/2)g'(y-x/2))^{1+b_0}\) and
\(h_2^2\dd\nu_2\) is a fixed multiple of \(m_0\,\dd x\,\dd y\).
Thus a cap density \(u_2=J_{m_0} F_2(G)\) contributes to the four-tip
source in the \(\nu_2\) convention as
\[
 \frac{J_{\nu_2}}{J_{m_0}}\frac{h_2(G)}{h_2}\,h_2 u_2 .
\]
Both ratios are bounded holomorphic multipliers by the chord identity.
This conversion holds along the entire path. At higher counts the
full factors in \eqref{heat:jac} are needed only to recover the endpoint
from its transported density. Section~\ref{sec:analytic} performs that
recovery after the integrated evolution.

\section{Interior marks and initial data}\label{sec:marks}

We construct the marked disk functions used in Section~\ref{sec:shell}.
A small conformal radius at a mark may be caused either by a chord or
by a loop exposed later. We divide at the radius left by the chords
to get an integrable bound at fixed separation. For analytic dependence
on the marks we use a different cut, with one hole about each mark.
Only a single moving point then has to be treated by angular evolution.

\subsection{The disk functions}

In the unit disk fix \(n=2k\) distinct cyclically labeled tips, an
interior matching \(a\), and orientations of its chords. Write
\(\mathbb E_\theta^a\) for expectation with the pure chords and their
independent nested fillings. Write \(\mathbb P_b\) for the law before
choosing \(a\), with exterior matching \(b\), and
\(\pi_{a|b}(\theta)=\mathbb P_b(a)\). At zero tips take the ordinary
nested law and at two tips the ordinary chord with fillings. We use
the pairing and resampling rules of Section~\ref{sec:shell} and
\cite[v3, Definition 1.5 and Theorems 1.6--1.7, pp.~5--7]{AMY}.
In particular the filled ensembles are weakly continuous in the open
angular chamber. A sufficiently good matching of ordered paths there
preserves the interior pairing. Conditioning on it preserves continuity
since its probability is positive and continuous.

Take \(m\ge1\) distinct points \(x_i\) in a small central disk. We
leave room to apply a normalized radial map of total clock at most one.
Use the following finite record.
For each directed chord \(e\) record at each mark its index modulo two
after closing it by the counterclockwise rim arc from its end to its
start. For each subset of at least two marks count filling loops whose
nonzero indices occur exactly on that subset, retaining zero, positive
odd or positive even. Include the full subset for \(m\ge2\).
A filling singleton has nonzero index at just one mark. Write \(L_i\)
for the supremum, over such loops surrounding \(x_i\), of the
conformal radii at \(x_i\) on its side of each loop, with empty
supremum zero. A chord never enters
this test. Let \(J\) be any function of the finite record, bounded
by one on the entire formal set of records. We allow complex values.

For \(a_i>0\), set
\[
 X_\ve=\ve^{-md}J\prod_i \id_{\{L_i\le\ve a_i U_i\}},
 \qquad
 c_\kappa=\frac{-\kappa\cos(4\pi/\kappa)}{8\pi d}.
\]
Take \(U_i=1\) or independent uniform variables on \([1,2]\),
independent of the paths. The same \(U_i\) is used for all loops at
\(x_i\). We will also use uniform intervals close to 1. Constants in
cutoff estimates allow the \(a_i\) in compact positive intervals.

\begin{proposition}[Marked disk data]\label{marks:data}
For each open angular start and separated central configuration,
\begin{equation}\label{marks:limit}
 \lim_{\ve\downarrow0}\mathbb E_\theta^a X_\ve
 =\left(\prod_i c_\kappa a_i^d\,\mathbb E U_i^d\right)
    F_a(J,\theta,x).
\end{equation}
The function \(F_a\) is jointly continuous there. In a forward disk
chart \(g\) it acquires the factors \(\prod_i|g'(x_i)|^d\) multiplying
the value at the images, with the tips and chord directions transported.

Take displacements \(x_i=x_i^0+r w_i\) on a fixed bounded real patch
with separations at least a fixed multiple of \(r\), and central margin
at least that multiple. There is an exterior \(b=b(n)\) for which
\[
 r^{md}\mathbb E_\theta^a|X_\ve|\le C/\pi_{a|b}(\theta).
\]
The function \(r^{md}F_a\) extends holomorphically in the real
coordinates of the \(w_i\) to a smaller complex neighborhood with
the same bound up to a constant. The neighborhood and \(C\) can be
chosen independently of the count, angles, \(J\) and small \(r\)
for fixed relative margins. In the notation of Section~\ref{sec:heat},
\begin{equation}\label{marks:angular}
 \left\|h_a(\theta)
   \sup_{w,\,\|J\|_\infty\le1}|r^{md}F_a(J,\theta,x^0+r w)|
 \right\|_{L^2(\nu_n)}\le C e^{C n^2}.
\end{equation}
On the real patch the bound \(Ce^{Cn^2}\) also holds pointwise for
the normalized absolute cutoff expectation and for \(r^{md}|F_a|\).
\end{proposition}

We first obtain estimates from the plane at a dense set of angular
starts. Only scalar estimates and continuous functions will be extended
from this set. We use \(h_a/\pi_{a|b}\) in angular integrals. The
pairing formula of Section~\ref{sec:heat} with
\(\lambda=-2\cos(4\pi/\kappa)\in[1,2)\)
gives
\[
 h_a/\pi_{a|b}\le e^{Cn}\sum_{a'}h_{a'},\qquad
 \|h_a/\pi_{a|b}\|_2\le e^{C'n^2}.
\]
The ratio of the cycle factors costs at most \(\lambda^k\) and
there are at most \(2^n\) matchings. Changing the chosen \(b(n)\)
can therefore cost \(e^{O(n)}\) in a pointwise comparison.

\subsection{Local bounds and attainable angular configurations}

\begin{lemma}\label{marks:attain}
For each \(n\) there is a fixed \(b(n)\) and a dense set of starts
with that exterior for which the following simultaneous bounds hold
under \(\mathbb P_b\) in the central patch.
In a buffered box of radius \(r\), a traversal by an interface
from radius \(s\) to the outer scale costs at most \(C(s/r)^{2d}\).
Requiring that all loops contained in the box surrounding its center
have mark-side radius at most \(s\) costs at most \(C(s/r)^d\).
These costs multiply for disjoint buffered boxes. In a shell containing
\(D\) disjoint buffered bands of fixed ratio, the number \(N\) of new
tips satisfies
\begin{equation}\label{marks:tail}
 \mathbb P_b(N\ge K)\le C_D e^{-c_0 D K^2},
\end{equation}
where \(c_0>0\) is independent of \(D\) and \(n\).
Here one can take a fixed number of spare bands for distortion.
\end{lemma}

\begin{proof}
First consider physical boxes on the plane. The fixed-scale arm
comparison of Section~\ref{sec:plane}, using
\cite[v1, Propositions 2.3 and 2.9, (2.5)--(2.6)]{DM},
bounds either color's internal arm by \(C(s/r)^d\) in the mesh
limsup, uniformly over wiring outside the buffer. A traversing medial
strand carries both banks across a slightly cropped annulus. At the
fixed wiring the primal event is increasing and the dual event
decreasing, so positive association bounds their joint cost by the
product. For the radius test, the outside bank of the outermost
contained surrounding loop comes within \(O(s)\) of the mark since
distance to the boundary is at most conformal radius. Its cluster
must leave a cropped box or its outer boundary supplies a further
surrounding loop. If there is no such loop use the cluster at the mark.
Either color suffices. Condition successively off disjoint boxes.
For two concentric traversal tests with a wide intervening buffer,
first condition off the smaller box while retaining the outer test.
Then estimate the latter in the original large box with its interior
unconditioned.

For the count, use \(K\) disjoint parameter passages across each
band, allowing repeated visits of one interface. On the rounded lattice
trim each passage from last departure at one rim to next arrival at
the other, separating tile contacts. These proper crosscuts divide
that same annulus into strips. The primal bank on one side of each
cut crosses a cropped band within its strip. Only two cuts can charge
a strip and distinct strips cannot communicate inside the cropped
band. Thus at least \(K/2\) distinct intrinsic primal clusters cross.
We give the amplification from exponential to Gaussian decay.
The number of internal crossing clusters in a fixed-ratio square
annulus has a uniform small exponential moment. Expose complete
intrinsic crossing clusters in turn. After a success the cut edges
are closed, and restoring the deleted region with wired rims dominates
the next crossing. A dual blocking circuit has probability bounded
below, giving a geometric tail as in Section~\ref{sec:shell}.

In the cropped band fit \(\asymp K/B\) disjoint layers of thickness
comparable to \(B/K\) in band units, with \(B\) large and fixed.
Cover a midline of each by \(O(K/B)\) boxes at that scale with
fixed-factor enlargements still inside the layer and bounded overlap.
Use a bounded number of colors with disjoint enlargements within
each color. Every crossing cluster gives a local crossing from one
of these boxes to its enlargement. Distinct intrinsic clusters give
distinct local clusters whenever assigned to the same box. Some
color therefore has total count at least \(c K\). Multiplying the
conditional exponential moments in that color gives cost
\(\exp(-c'K+O(K/B))\), up to a fixed factor. Choose \(B\) large,
then multiply the conditional bounds over layers and bands. This gives
\eqref{marks:tail}, absorbing small \(K\) in \(C_D\). All scales,
\(D\) and \(K\) are fixed before taking the mesh limit.

The plane bounds hold given the following exterior \(\mathcal H\).
For small concentric balls \(B_-\Subset B_+\) about zero, keep the
maximal ordered segments avoiding \(B_-\) and reaching outside \(B_+\),
including complete exterior loops. Forget affiliations through \(B_-\).
All local tests and their buffers lie strictly inside \(B_-\).
The mesh record is measurable outside a slightly smaller ball. At generic radii
the ordered exterior converges at every generic positive truncation.
Indeed a path makes finitely many passages between separated levels,
and nearby strict hits bracket the retained times off the countably
many local extremal values. Use local finiteness and then remove the
truncation in the null family of paths, using spherical distance on
the plane. Strict traversal witnesses persist. For the radius test
shrink the box and relax the radius threshold by a fixed factor on
the lattice. A violating subsequence would have a positive-diameter
limit partner avoiding the mark, with stable winding and converging
component radius by kernel convergence. This contradicts the continuum
test. Fatou's lemma against every bounded nonnegative continuous
exterior weight proves the conditional inequalities almost surely.
Use a countable family of rational choices with slack. Moving a box
center by a sufficiently small fraction of \(s\) is harmless for the
relaxed radius test by the quarter and distortion theorems.

We now produce the starts. Use the guarded plane cut of
Section~\ref{sec:shell} with the one-hole law
\cite[v3, Definition 1.11, Theorem 1.12 and Lemma 3.18,
pp.~9, 29]{AMY}. Take \(\max(1,n/2)\) distinct deterministic points
on the unit circle. Small surrounding loops in disjoint neighborhoods
visit both sides of that circle. Some generic levels between \(0.9\)
and \(1.1\) thus give a finite count \(M\ge\max(2,n)\) and an exterior
pattern of positive probability. We reduce this count two at a time,
allocating positive cycling durations and cap thicknesses each with
sum less than \(0.03\).

At each stage cycle to the allotted time, requiring survival and arrival
in an open angular box with the desired adjacent pair isolated and
sufficiently close. The positive heat kernel of Section~\ref{sec:heat}
and bounded survival convergence of Section~\ref{sec:loss} applied to
a nonnegative bump give some finite schedule of positive success
probability, integrating first over the current starts and matchings.
On survival keep the matching hidden. The prefix likelihood ratio
between two pure patterns is the final over initial ratio of their
partition quotients, since all derivative factors cancel. These ratios
telescope through the switches, first up to compact gap stops and then
by exhaustion on survival. Multiplication by the old matching weights
gives the fresh weights with the same transported exterior.

Now require the pair to join inside the allotted small cap, away from
all passive ends. This has positive probability by positivity of the
pairing and the isolated short-chord estimate of Section~\ref{sec:loss}.
All surviving ends and the center face the same component. Full-curve
peeling \cite[v3, Definition 4.18, Lemma 4.20 and Corollary 4.21,
pp.~65--66]{FLPW} leaves the fresh law with the spliced exterior.
Indeed the passive pure weights are those in the remaining domain
and a cycle closed by the splice contributes a common factor.
This also gives the ordinary law after the last deletion.
At positive final count use one further surviving unit of cycling to
reach any open angular box. The chosen splices fix \(b(n)\).

Throughout a success the central physical conformal radius exceeds
\(0.9e^{-1.03}(1-0.03)\), by multiplication of radii and retention
of the concentric subdisk at each cap. Take both radii of
\(\mathcal H\) below \(0.04\). The successful history is measurable
there by trimming and following each ordered segment from its port.
An entrance into the hidden ball before the prescribed stop forces
failure by the quarter theorem. At contacts the lift is fixed by
continuity from dense interior path times. The inverse chart is
uniformly bi-Lipschitz on a sufficiently small central patch, mapped
strictly inside \(B_-\), by distortion and the radius bounds.
Local tests there force the physical witnesses above with rational
slack. In particular a plane loop wholly in a small mark box is a
filling loop. Weight the inequalities given \(\mathcal H\) by an
arbitrary nonnegative function of the successful history, then
condition down to this history. It is at this coarser record that we
use the fresh law. This gives the same bounds almost everywhere on
success, with no inverse probability of success. A countable basis of
angular boxes gives the asserted density.
\end{proof}

\subsection{The radius split and removal of the cutoff}

After drawing all chords let \(R_i\) be the conformal radius at \(x_i\)
of its component. In a round chart of each such component put open
pseudohyperbolic balls about its marks, of radii one tenth the minimum
of 1 and their respective distances to the other marks in that chart.
Their closures are disjoint by the hyperbolic triangle inequality.
Expose all filling loops meeting the complement of these balls in
the closed disk. This compact connected set meets the rim and is
deterministic given the chords. By \cite[v2, \S3.1 and Lemma 3.2,
pp.~14--15]{GMQ} the unexposed ensembles are independent nested
CLEs in the components left after removing that set and the closed
union of the exposed loops. Each mark is off the removed set almost
surely by avoidance, local finiteness and the positive margin.
In this section \(T_i\) denotes the conformal radius of the resulting
mark domain at \(x_i\) in original coordinates. For a component with just one mark we may
skip this exposure and take \(T_i=R_i\).

We use continuous boundary lifts in this construction. The removed
set in the closed chart has connected covers of arbitrarily small mesh.
Cover the compact connected region outside the balls by finitely
many small connected pieces, attach the small intersecting loops to
them, and cover the finitely many large traces separately. This gives
local connectivity and continuous extensions of the inverse component
charts. Radially contracting a lifted loop and then passing to the
limit shows that its index at an off-trace point outside its open
component is zero. Thus a mark-side domain of nonzero index lies in the
component and its radius transforms intrinsically, also at pinches.
Only singleton tests remain in the unexposed mark domains.

\begin{lemma}[Fixed separation]\label{marks:strip}
On each compact separated central patch and for \(0<p<2d\),
\[
 \mathbb E_\theta^a\prod_i T_i^{-p}
       \le C_p/\pi_{a|b(n)}(\theta).
\]
For fixed \(n\) the left side is bounded uniformly in all distinct
angles, with a constant depending on \(n,p\) and the patch.
\end{lemma}

\begin{proof}
Choose disjoint buffered boxes of radius \(r_0\) well below the
separation and the central margin. By Schwarz--Pick the chart ball
radii are at least \(c>0\) on this patch. Each ball contains the
physical disk of radius \(cR_i/4\) by the quarter theorem.

For \(T_i<s_i\ll r_0\), divide \(R_i\) into dyadic intervals
\((u_i/2,u_i]\) above a large multiple of \(s_i/c\), grouping smaller
values in a bottom interval. Use its upper endpoint for \(u_i\).
When \(u_i\ll r_0\), a chord comes within \(2u_i\) since the original
rim is far away. It leaves the box, giving a traversal of cost
\(C(u_i/r_0)^{2d}\). For \(u_i\gtrsim r_0\) use the bound one.
Outside the bottom interval the chord boundary is at distance at least
\(R_i/4\), whereas the new boundary comes within \(s_i\).
An exposed loop must then come within \(2s_i\) and reach outside
the disk of radius \(cu_i/8\), since it meets the chart ball exterior.
The strict inner visit allows the closed union in the removal rule.
Crop the outer reach to a small multiple of \(\min(cu_i,r_0)\),
leaving a buffer before the first traversal. This gives cost
\(C_c(s_i/\min(u_i,r_0))^{2d}\). In the bottom interval only the
first test is needed.

Discard the radius conditions on each interval before estimating
the two strict witnesses, charging the inner first. By
Lemma~\ref{marks:attain}, for every subset \(I\) of the marks,
\[
 \mathbb P_b(T_i<s_i,\ i\in I)
 \le C\prod_{i\in I}(s_i/r_0)^{2d}(1+|\log s_i|).
\]
This argument bounds the larger finite union of strict traversal
events at the attained starts. That union is open for ordered path
matching, so its probability at any interior start is at most the
liminf along approximating starts. The witnesses remain necessary
there. We need no continuity of communication between mark domains.
Projecting on \(a\) costs \(1/\pi_{a|b}\) once. Dyadic summation in
each variable converges by
\(\sum_{j\ge0}(1+j)2^{-j(2d-p)}<\infty\).

To remove the denominator at fixed count, clip the product at \(B\).
Run a finite cycling schedule to the first true loss or a positive
horizon. Allocate horizons at the successive counts with sum at most
one. The final chord components and the intrinsic exposure transport
under the retained maps because the mark patch remains inside and
pseudohyperbolic distances are invariant. Derivatives are bounded
and the images lie in enlarged separated patches by distortion.
At actual loss use induction on the smaller count, including a
possible multiple loss. At zero count \(\pi=1\). On survival use the
bounded continuous angular majorant
\(\min(B,C/\pi_{a|b}(\Theta))\), including derivative bounds in \(C\).
Pass this majorant through bounded survival convergence. At duration
\(s>0\) its integral is bounded by
\[
 \frac{C}{h_a(\theta)}
      \big[e^{-s H_n}(h_a/\pi_{a|b})\big](\theta),
 \qquad H_n=D_n+A_k ,
\]
with \(D_n\) the positive angular operator of Section~\ref{sec:heat}.
The heat upper bound, the fixed-count lower bound on \(h_a\) and the
angular norm above bound this expression uniformly in \(\theta,B\).
Now send \(B\) to infinity.
\end{proof}

For \(u>0\) let \(p_0(u)\) be the probability that the first
surrounding radius in a fresh domain, divided by the initial radius,
is at most \(u\). By \cite[v4, Proposition 1, Theorem 1 and
(4)--(5), pp.~2--3]{SSW},
\[
 p_0(u)\sim c_\kappa u^d\quad(u\downarrow0),\qquad
 p_0(u)\le C\min(1,u^d).
\]
Indeed the first Brownian interval mode has survival coefficient
\(4/\pi\) and rate \(\kappa/32\). The density tilt multiplies by
\(-\cos(4\pi/\kappa)\) and changes the rate to \(d\), giving
\(c_\kappa\) upon integration. All later surrounding radii are smaller.
Consequently, conditional on the intrinsic exposure, the remaining
factors are \(p_0(\ve a_i U_i/T_i)\). Every exposed singleton has
positive radius and eventually fails. Taking \(p=3d/2\) in
Lemma~\ref{marks:strip} gives uniform integrability at fixed separation.
Dominated convergence proves \eqref{marks:limit} with
\begin{equation}\label{marks:intrinsic}
 F_a(J,\theta,x)
 =\mathbb E_\theta^a\left[
 J\,\id_{\{\text{no exposed filling singleton}\}}
 \prod_i T_i^{-d}\right].
\end{equation}
This formula gives the claimed chart covariance. In particular for one
mark there is only the factor \(R_1^{-d}\) and the chord record.

At fixed \(\ve\) the expectation with continuous multipliers is
jointly continuous in separated starts, positions and tolerances.
Average each multiplier using its continuous tail function at
\(L_i/(\ve a_i)\). Only paths of diameter bounded below can affect
the result, by separation and the radius threshold. Ordered winding
is stable off those traces. For a single loop the component radius
converges by kernel convergence, since compact paths in the limiting
component stay free and points of its boundary are approximated by
the traces. Apply filled-law continuity. We prove continuity after
cutoff removal below by uniform convergence.

For all small scales \(r\) in Proposition~\ref{marks:data} take
disjoint boxes of radii comparable to \(r\). Every contained surrounding
loop is a filling singleton. At attained starts Lemma~\ref{marks:attain}
bounds \(r^{md}\mathbb E_\theta^a|X_\ve|\) by \(C/\pi_{a|b}\).
Smoothed continuity extends the bound to interior starts, and enlarged
smooth tolerances dominate the hard test. If a permitted singleton
leaves a fixed neighborhood of radius comparable to \(r\), it visits
within \(C\ve\) by its radius. The two-bank crossing bound replaces
one of the single-arm costs, giving
\begin{equation}\label{marks:large}
 r^{md}\mathbb E_\theta^a
 \big[|X_\ve|\,\id_{\{\text{such a singleton occurs}\}}\big]
 \le \frac{C}{\pi_{a|b}}(\ve/r)^d
 \quad(\ve\ll r)
\end{equation}
at attained starts. The same local argument applies in the plane,
with denominator one, for the ordinary test on at least three marks.
A single plane pair uses its explicit two-point value.

\subsection{One moving mark}

\begin{lemma}\label{marks:one}
For the after-chord radius \(R_z\) at a single point in the disk,
\[
 \sup_{\theta,a,z}\mathbb E_\theta^a
   \left(\frac{1-|z|^2}{R_z}\right)^p
 \le C_p e^{C_p k},\qquad 0<p<a_*=1-\kappa/8 .
\]
For every sup-unit function \(J\) of the directed bits the expectation
\(\mathbb E_\theta^a[J R_z^{-d}]\) extends holomorphically in the
two real coordinates of \(z\) near zero with a common positive radius
and pointwise bound \(C e^{C n^2}\) at all interior angular starts.
\end{lemma}

\begin{proof}
At zero test \(\exp(p\min\{M,\log(1/R_0)\})\) for a finite budget \(M\).
On survival to \(M\) its value is \(e^{pM}\). On first loss at \(s\)
the radius transformation gives \(e^{ps}\) times the fresh clipped
expectation with budget \(M-s\). The latter is continuous at separated
reduced angles by point avoidance and kernel convergence for the
one-point component. Thus this bounded identity passes through
Section~\ref{sec:loss}. For the first loss time \(\tau\),
Section~\ref{sec:heat} gives
\[
 \mathbb P_\theta^a(\tau>s)\le
  \min\{1,e^{-A_k(s-B_0)}\},\qquad
 A_k=\frac{16k^2-(\kappa-4)^2}{8\kappa}.
\]
Integration bounds \(\mathbb E e^{p(\tau\wedge M)}\) by
\(e^{pB_0}A_k/(A_k-p)\). Since \(A_1=a_*\), induction from the empty
state and monotone convergence give the first assertion at zero.
Apply a disk automorphism for general \(z\). In particular
\(d<2d<a_*\) throughout our range.

Here is the bit transport in this argument. At a single prefix the
old and transported closures differ by a closed path off the retained
open region. Their index difference is constant there after canceling
the common tail. At an untouched end, use an adjacent free rim point
and a test point just inside it. Both bits equal one if the rim point
is on the closing arc and zero otherwise, by preservation of orientation.
This pins the constant at zero. Reversal complements both bits.
At a true loss first complete the discarded paths. Their bits are
constant on the protected patch. The isolated-pair approximation of
Section~\ref{sec:loss} gives bit zero for a directed chord \(a'\to b'\)
when the counterclockwise gap \(b'\) to \(a'\) shrinks, and one for the
other slot, since its closure adds a full turn. Both slots occur even
for the last pair. Inserting these bits restricts \(J\) to a function
\(J_i\) on the surviving labels with the same sup bound.

Write \(u_n=h_a\mathbb E_\theta^a[J R_0^{-d}]\) and \(G_n=H_n-d\).
Use the bilinear integral pairing in each \(L^2(\nu_n)\).
The centered equation is
\begin{equation}\label{marks:resolvent}
 \ip{u_n,G_n v}
   =\sum_{i\ {\rm paired}}\ip{u_{n-2}^{J_i},B_i^*v}.
\end{equation}
Indeed the total clock to exhaustion is \(\log(1/R_0)\) in the
bounded-budget identity. Remove the clip by the moment just proved,
taking \(d<p<a_*\). The survival term tilted by \(e^{ds}\) tends to
zero as \(s\to\infty\), since \(A_k>d\). The density of first loss
tested from \(h_a v\,\dd\nu_n\) is the paired flux of
Section~\ref{sec:heat}. Weighting by \(e^{ds}\) changes its test to
\(B_i^*e^{-sG_n}v\). Integrating first on eigenpolynomials gives
the resolvent \(G_n^{-1}\), hence \eqref{marks:resolvent}. The moment,
\(\|h_a\|_2<\infty\) and the graph trace estimate extend it to the
graph domain. At zero tips \(u_0\) is the remaining scalar.

For real displacement use \(g(z)=(z-\zeta)/(1-\bar\zeta z)\),
also denoting its angular lift by \(g\). Put \(\beta=8/\kappa\) and
\[
 \mathcal J_n=\prod_j (g'_j)^{1+\beta(n-1)/2},\qquad
 U_n=\mathcal J_n u_n(g\theta),\qquad
 G_{n,g}v=(G_n(v\circ g^{-1}))\circ g .
\]
Here \(g'_j\) is the derivative of the angular lift at the \(j\)-th
label. Pull back \eqref{marks:resolvent}. The surviving Jacobian is
already in \(U_{n-2}\). The slot integral \(B_i^*\) gains only
\[
  g'(y)^{1+3\beta(n-2)/4}\prod_{j=1}^{n-2}g'(v_j)^{3\beta/4}
\]
at the inserted angle \(y\) and surviving angles \(v_j\). This follows
from the transformation of each chord distance by the geometric mean
of the two derivatives. On a fixed complex disk in the two real
coordinates of \(\zeta\) this multiplier costs \(e^{Cn}\).
The graph and absolute trace estimates of Section~\ref{sec:heat}
apply also to \(G_n\), since
\(A_k-d=n^2/(2\kappa)-\kappa/32\ge 7n^2/192\).
They give
\[
 \|(G_{n,g}-G_n)G_n^{-1}\|\le C|\zeta|,
 \qquad
 \|B_{i,g}^*G_n^{-1}\|\le e^{Cn}
\]
for the transformed trace \(B_{i,g}^*\), with complex displacement
size understood on the right. Invert \(G_{n,g}G_n^{-1}\) by a Neumann
series. Bilinear duality in the pulled equation constructs \(U_n\)
holomorphically with norm at most \(e^{Cn}\max_i\|U_{n-2}^{J_i}\|_2\).
The product cost is \(Ce^{Cn^2}\).

Undo \(\mathcal J_n\) and
\[
 \frac{h_a(g\theta)}{h_a(\theta)}
   =\prod_j (g'_j)^{-(6-\kappa)/(2\kappa)-\beta(n-1)/8}
\]
only once. Multiplication by \((1-|\zeta|^2)^{-d}\), complexified
in the real coordinates, restores the mark at \(\zeta\).
Thus \(h_a\mathbb E_\theta^a[J R_\zeta^{-d}]\) has the same analytic
\(L^2\) bound. This covariance uses intrinsic bits. An observation
depending on the order of deletions need not transform this way.

On a smaller polydisk sum the Cauchy series in \(L^2\) with absolute
values, using the geometric ratios of radii. The norm of the
pointwise parameter supremum has the same bound. Take an analytic
version almost everywhere, agreeing first on a countable dense real
set and then everywhere real by continuity. For that continuity clip
the radius power, use ordered convergence and avoidance, then use
the \(p\)-moment. This simultaneous version allows a real point
depending on the random chart.

Finally run one real unit about zero, stopping at exhaustion. The
bounded restart identity with bits and the \(p\)-moment give the
moved-point identity for all sufficiently central marks. Every
composite map of clock at most one is defined on the disk of radius
\(e^{-1}/4\) by the quarter theorem, and has uniformly bounded
derivatives on smaller disks. Thus the transported point stays in the
preceding parameter disk, also on a smaller complexification. Factors
\(|g'(z)|^d\) continue there using the two conjugate power series and
the nonvanishing derivative. At exhaustion only the transformed empty
value \((1-|z|^2)^{-d}\) and derivative remain. Otherwise use the
history marginals \(h_{a'}p_{n'}\,\dd\nu_{n'}\) of
Section~\ref{sec:heat}. Cancel \(h_{a'}\) against the weighted
estimate, then use Cauchy--Schwarz and
\(\sum\|p_{n'}\|_2\le e^{Cn^2}\) over histories. One can separate
all bit atoms at cost \(2^k\). This proves the pointwise assertion.
\end{proof}

\subsection{Several holes in one sample}

Take finitely many \(U_j\Subset V_j\) with disjoint outer closures,
positive conformal separation, and all marks in protected inner
patches. We use disks or Jordan polygons and their conformal images.
Take the unconditioned parent with exterior \(b\), or the plane.
In each hole let \(W_j\) denote the domain of \(U_j\) left by the
one-hole exterior of \cite[v3, Definition 1.11 and Theorem 1.12,
p.~9]{AMY}, with the plane case obtained as in
Section~\ref{sec:shell}. Almost surely \(W_j\subset V_j\). Each rational
point strictly outside \(\overline V_j\) is off the chords and is
blocked by a complete small surrounding loop outside \(\overline V_j\).
Use countability, openness and regularity of \(V_j\). Thus even with
zero new tips the two rims give upper and lower bounds on the chart
scale.

\begin{lemma}[Joint cutting]\label{marks:joint}
Keep the maximal ordered pieces avoiding \(\bigcup_j U_j\) and
reaching the complement of \(\bigcup_j V_j\), including complete loops
and pieces ending at original tips. Forget affiliations across holes.
Let \(S\) consist of these data and all actual interior matchings in
the \(W_j\). Conditional on \(S\), the samples in the retained domains
are independent pure laws with their fillings.
\end{lemma}

\begin{proof}
Trimming the one-hole exterior for \(i\) recovers the common exterior.
Every retained portion in \(V_i\) and every cut germ needed there
survives trimming, since the common exterior must be reached before
any other hole. The samples missing at \(j\ne i\) stay inside their
disjoint \(\overline V_j\) and are visible with their matchings from
the \(i\)-exterior. Use ordered intervals and lift by continuity from
interior times. Thus \(S\) and all these other samples are measurable
from the \(i\)-exterior with its matching. Given the latter information
the \(i\)-kernel is pure and depends only on \(S\). Conditioning down
and iterating on products of bounded functions proves the assertion.
The matchings themselves retain their joint law. Concatenation
determines the original parent matching, so to select \(a\) multiply
by \(\id_{\{\text{parent matching}=a\}}/\pi_{a|b}\) once.
\end{proof}

We specify why omitted fillings have no effect at the marks. In the
plane use the guarded disk argument of Section~\ref{sec:shell} for the
full removal of loops reaching the exterior of a fixed \(V_j\). In
the disk of the guard apply \cite[v2, Lemma 3.2, p.~15]{GMQ} with the
closed-disk complement of the image of \(V_j\). This is a deterministic
compact connected set meeting the rim once the guard is fixed.
The almost sure support statement persists on removing the guard,
since its failure probability tends to zero. As in the intrinsic
exposure, all remaining loops lift from individual complementary
domains and radial contraction gives zero index off their own
component. Intersect these events for all rational polygons before
selecting a polygon using an attained parent history. With slack,
choose the first polygon in a fixed enumeration lying between the
physical images of two concentric rims. This is possible by polygonal
approximation inside the protected patch.

Inside that polygon each old chord continues to the parent rim.
Consequently the plane traces meeting the polygon exterior are
precisely the old chord portions there and the original closed loops
that reach out. In the retained component these are accounted for by
the exposed pieces and the new chords after matching. The marked
components of \(W_j\) cut by the new chords are therefore the
full-removal components. The inverse charts extend by the same
connected cover argument, with finitely many additional strands.
In particular every loop with relevant nonzero index in a remaining
mark domain is among the retained fillings, even at contacts.
This uses the full-removal record only for support. We apply
Lemma~\ref{marks:joint} at the geometry fixed by the earlier coarse
history, without conditioning on that record or on \(\mathcal H\).

\begin{proof}[Proof of Proposition~\ref{marks:data}]
First use one hole per mark at an attained start. Choose outer scales
comparable to \(r\), with room for \(D\) buffered bands apiece, and
allow each mark to move in a small fixed fraction of the inner radius.
The holes remain fixed during these movements. Write \(f_i\) for the
map from \(W_i\) to the unit disk centered at the reference point of
the hole. On these patches \(|f_i'|\le C_D/r\) by distortion and
the \(f_i(x_i)\) lie in the central disks of Lemma~\ref{marks:one}.
Reject any original filling singleton already completely revealed or
formed by a visiting cycle. Such a singleton leaves the protected
neighborhood of its mark, so \eqref{marks:large} charges an error
tending to zero at fixed \(D,r\) after multiplication by \(\pi_{a|b}\).
This rejection never applies to an original open chain.

For fixed \(S\) concatenate the open chains and closed cycles, keeping
the old closing arcs on open chains. The change from replacing a new
directed chord by the reverse of its closing arc is precisely its bit
in the new chart. Thus at each mark the original bit is a known
reference bit plus the visiting chord bits modulo two, with the
reference constant throughout the protected neighborhood.
Use these sums to evaluate \(J\) and the singleton rejection on the
formal Cartesian product of the child bit lists. This is a sup-unit
function on that product. Every section in one list is a function of
intrinsic directed bits.

Given the new chords write \(R_i'\) for the after-chord radius at
\(f_i(x_i)\) in the new disk. The remaining cutoff at \(i\) contributes
\[
 \ve^{-d} p_0\left(\frac{\ve a_i U_i |f_i'(x_i)|}{R_i'}\right)
 \ \longrightarrow\
 c_\kappa (a_i U_i)^d |f_i'(x_i)|^d (R_i')^{-d}.
\]
The bound on \(p_0\) and Lemma~\ref{marks:one} give integrated absolute
cost \(C_D r^{-d}e^{C N_i}\) with \(N_i\) new tips. At bounded counts
clip \(1/R_i'\) at \(B\), using \(d<p<a_*\) for a uniform tail
\(O(B^{d-p})\) at fixed scale. On the clipped range the asymptotic
is uniform. Conditional independence gives the product bound.
For \(K=\max_i N_i\), a finite union in \eqref{marks:tail} gives
\(\mathbb P_b(K\ge l)\le C_D e^{-c_0 D l^2}\). The product of the
real bounds is integrable uniformly over attained starts. Thus the
smoothed cutoff expectations multiplied by \(\pi_{a|b}\) are uniformly
Cauchy there at fixed \(r,D\). Fixed-cutoff continuity and density
extend this to all interior starts. On angular compacts \(\pi_{a|b}\)
is bounded below, giving joint continuity of \eqref{marks:limit}.
Its identification for hard cutoffs already follows from
\eqref{marks:intrinsic}.

Remove the scalar constants in \eqref{marks:limit}. In the same
integral apply the holomorphic one-mark functionals successively to
the finite table. Each contraction costs at most its norm because
every section is defined on the entire formal product. By
Lemma~\ref{marks:one} and distortion the cost in slot \(i\), including
the derivative, is
\[
 C_D r^{-d}\exp(C_i N_i^2).
\]
Here \(C_i\) is fixed before choosing \(D\). Choose
\(c_0D>1+\sum_i C_i\), then shrink the complex movement margin in
units of \(r\). The maximum-count tail gives locally uniform
integrability on this polydisk. This proves a joint holomorphic
extension with bound \(C_D r^{-md}/\pi_{a|b}\). Normal families and
uniqueness on a real open box extend this scalar assertion from attained
starts using the real continuity just proved. They also give measurable
versions by convergence on smaller boxes. The bound holds for every
sup-unit table and hence yields \eqref{marks:angular}.

For the pointwise real bound keep the smoothed cutoff fixed while
running to first loss or horizon. At each true loss use the completed
discarded paths and the bit rule of Lemma~\ref{marks:one}. Discarded
fillings have zero index at the marks. In the retained chart \(g\)
the new tolerances are \(a_i |g'(x_i)|\), with marks \(g(x_i)\).
The conditional expectation is bounded and continuous in the
projected interior state including this chart. Exceptional exits in
the paired approximation cost at most a constant times \(\ve^{-md}\)
times their vanishing probability. Thus Section~\ref{sec:loss}
applies before cutoff removal. Iterate the resulting identity for
one unit or to exhaustion. All derivative multipliers are bounded
and the transported separations remain comparable from below by
distortion. The terminal absolute expectation including \(r^{md}\)
costs \(C/\pi_{a'|b(n')}\) by the local boxes. At exhaustion it costs
\(C\). Otherwise integrate against \(h_{a'}p_{n'}\,\dd\nu_{n'}\),
using \(\|h_{a'}/\pi_{a'|b(n')}\|_2\) and the sum of the history norms
as in Lemma~\ref{marks:one}. This gives \(Ce^{Cn^2}\). Enlarge the
tolerances to dominate the hard cutoff and let \(\ve\downarrow0\)
for the limiting assertion.
\end{proof}

\begin{corollary}[Grouped real cuts]\label{marks:group}
At an attained parent history, or in the plane for the ordinary
cutoff comparison of Section~\ref{sec:shell}, one may use disjoint
holes about groups of marks. Use central child patches with slack
and at least two exterior labels for each nonsingleton plane group.
The limiting integral uses the joint
matching law and contracts the child disk functions with the connected
paths, multiplying by the forward derivative to power \(d\) per mark.
For the plane retain the overall conversion to the site normalization.
\end{corollary}

\begin{proof}
Freeze the positive descendant scales and choose the previous fine
outer holes inside the coarse inner holes. Let \(S_f,S_c\) be their
respective records in Lemma~\ref{marks:joint}. Trimming the retained
fine pieces recovers the coarse exterior. Every missing fine segment
lies inside one coarse inner hole. Trace across it by the fine matching
to recover the coarse matching. A missing complete loop cannot be
visible outside that hole. Thus \(S_c\) is measurable from \(S_f\).

Work before projecting on the parent pattern, including its indicator
in the test. In the plane use the unnormalized ordinary verdict with
its cutoff powers, for at least three marks. The permitted large
singleton estimate follows directly from the disjoint plane boxes,
and the fine count estimate uses the same bands. In either case
\(\mathbb E[X_\ve\mid S_f]\) converges in \(L^1\) by the integrable
fine-hole comparison and \eqref{marks:large}, since conditional
expectation contracts the error. Hence
\(\mathbb E[X_\ve\mid S_c]\) converges in \(L^1\) as well. Reject
coarse visiting and revealed singletons at the same vanishing cost,
keeping all original open chains. At each fixed coarse record the
remaining integral uses the product of the child pure laws with their
own derivative tolerances. Resolve the finite tables into atoms and
apply \eqref{marks:limit} at those fixed starts. Uniqueness of the
\(L^1\) limit identifies the integral. This requires no uniform bound
conditional on a coarse matching. The factors \(c_\kappa\mathbb E U_i^d\)
occur once per leaf on both sides in the disk. For the hard plane
test with \(M\ge3\) sites and unit tolerances, the integral of the
child functions and derivative factors must be multiplied by
\(c_\kappa^M/(2b_1^M)\) to give \(P_\Pi\), by
Section~\ref{sec:shell}. Use one reference subsequence on a countable
dense set. With fine holes alone the analytic argument above gives
joint holomorphy of this integral at finite scales, so continuity
identifies it with the stated normalization everywhere on the real
patch. The two-point function is explicit.
\end{proof}

\subsection{Real transfer at short times}

We finish by specifying the limit operations for the equations in
Sections~\ref{sec:shell} and~\ref{sec:analytic}. For a fixed positive
short horizon use the bounded smoothed identity in the proof of
Proposition~\ref{marks:data}. At a separated terminal state replace
each \(a_i\) by \(a_i |g'(x_i)|\) as above, so that after cutoff removal
the multiplier is \(\prod_i|g'(x_i)|^d\). For a weak identity integrate
the initial angles first against \(h_a v\,\dd\nu_n\), with \(v\) an
eigenpolynomial. The surviving absolute integral is bounded at fixed
separations by pairing \(e^{-sH_n}|v|\) with \(C h_a/\pi_{a|b}\).
For a loss in slot \(i\) at time \(\tau\le s\), use
\[
 C\|v\|_\infty
 \left\|B_i^*e^{-\tau H_n}1\right\|_2
 \left\|h_{a'}/\pi_{a'|b(n-2)}\right\|_2\,\dd\tau .
\]
The first norm is bounded down to zero by the trace on the constant
function. These estimates permit cutoff removal before weak
differentiation. On a transported compactly supported smooth mark
density the map and derivative cost \(O(\tau)\) in the exit term,
hence \(O(s^2)\) after integration. All paired slots retain their
individual insertions. The stronger fixed-count pointwise real
bound also permits the bounded-horizon identity at any fixed start.

For a fresh launch use the physical character rows of
Section~\ref{sec:shell}. At an insertion of Section~\ref{sec:loss}
evaluate an unfinished loop on its actual completion before testing
the cutoff. An allowed singleton reaching the rim has negligible
normalized mass by the same two-bank estimate in the fresh disk.
For at least two marks a completed enclosing loop counts as the full
subset and multiplies the character by
\(\omega=\prod_i\mu_i\), where \(\mu_i\in\{1,-1,0\}\) is the weight
for each positive bit on inner block \(i\), as in the character
description of Section~\ref{sec:analytic}. For \(C^+,C^-,C_i^0\)
this gives \(1,-1,0\), respectively.
For a single shared mark an enclosing completion is killed by the
singleton limit. The two wall insertions are therefore \(E,\omega E\)
in the oriented gap convention, where \(E\) denotes the empty value.
The singleton computation of Lemma~\ref{marks:one} uses its own bit
rule. Arbitrary functions of the last bit need not obey the character
restart.

Take the cutoff limit at each fixed splice first. The two- and
zero-tip bounds have \(\pi=1\). On iterating, the derivative product
is that of the single composite map, bounded on the protected patch,
and \(|\omega|\le1\). Truncate the number of splices and then remove
the truncation by this bound and nonaccumulation. The short overshoot
of Section~\ref{sec:loss} can now tend to zero by interior continuity
at a deterministic positive time. This proves the marked identity
at each launch angle on free neighborhoods of the configurations,
before any mark is pinned.

\section{Shells and the support of a cut}\label{sec:shell}

The packet argument gives discrete orders without identifying them.
To restrict those orders we expose a random annulus, keeping all the ways
in which a loop can return to its inner boundary. For example, exterior
pairing $(12)(34)$ gives two loops with the same interior pairing, but
only one with $(14)(23)$. Even the differences of winding numbers
within each list can miss a loop which separates the two lists.
We keep the winding of each completed loop relative to the whole
protected disk.

Write $s$ for the number of shared blocks and put
\[
 b_0=1-4/\kappa,\qquad
 A_k=\frac{16k^2-(\kappa-4)^2}{8\kappa},\qquad
 D_n=d+\frac{\kappa n(n+1)}8,\qquad
 B_j=\frac{\kappa j(j+2b_0)}8 .
\]
In this section $D_n$ denotes a scalar rate. We use $\mathcal D_n^*$
for a differential operator on tests.

\begin{proposition}[Possible orders]\label{shell:support}
For a cut with two nonempty lists, an ordinary term
$e^{-\rho T+\ii p\theta}$ times a polynomial in $T$ must satisfy
\begin{equation}\label{shell:shift}
 \rho=\lambda+N,\qquad |p-l|\le N,\qquad p-l\equiv N\pmod 2,
 \qquad N\in\Z_{\ge0}.
\end{equation}
The possible starting values $(\lambda,l)$ are
\[
\begin{array}{ll}
 (A_k+\kappa l^2/(8k^2),l) & k\ge\max(2,s),\quad l\in\Z,\\
 (D_n,0) & s\le1,\quad n\in\Z_{\ge0},\\
 (B_j,0) & s=0,\quad j\in\Z.
\end{array}
\]
This restriction holds to every fixed precision and on every edge of
the simultaneous expansions of Section~\ref{sec:packets}. Coincident
orders are combined. A compatible empty side gives just a constant.
\end{proposition}

We first construct the real conditional expectation used to prove the
proposition. The needed facts about radial stopping, real angular
transitions and integrability are proved in Sections~\ref{sec:loss},
\ref{sec:heat} and~\ref{sec:marks}, respectively. Their real proofs do
not require the support assertion.

\subsection{A cutoff common to the two colours}

Take $m$ inner sites $rz_i$, $r=e^{-T}$, and $b$ outer sites $y_i$
in separated compact patches, with the outer patches outside a fixed
disk $V$ centred at zero. Rotations may be included in the inner
tests. The scaled density is $r^{md}P_\Pi(rz,y)$, including when we
integrate against $\dd^{2m}z$. Write $M=m+b$. For $M\ge3$ read each
loop as an unordered split of the $M$ marks by its index modulo two.
Ignore constant splits. For a singleton split require that the component
of the complement of this loop containing the isolated mark have
conformal radius at most $\ve$ there. Use the local Euclidean coordinate,
equivalently send another mark to infinity with absolute derivative
one at the isolated mark. All remaining splits must preserve every
block. For each pair of distinct blocks the number of these splits
separating them must be positive and even. Call this event $E_\ve$.
All loops are counted with multiplicity.

\begin{lemma}\label{shell:cutoff}
There is a common positive constant $b_1$ along a sequence of generic
thresholds tending to zero such that
\[
 \lim_{\ve\downarrow0} \ve^{-Md}\Pr(E_\ve)=2b_1^M P_\Pi(rz,y).
\]
The sequence may be chosen for any countable collection of fixed
separated configurations or smooth compactly supported tests.
\end{lemma}

\begin{proof}
On the rounded lattice use the tree with edges the separating loops
and vertices the incident primal and dual clusters. In the minimal
marked subtree the edges separating one mark from the rest form
pendant paths, possibly empty. Contract them. Members of each block
must now coincide, since no remaining edge may separate them.
Conversely the paths to such a junction account for exactly the
singleton tests. In particular with two members and other blocks
present all the others must attach at one point on their path.
Positive even distances say that the junctions are distinct and have
one colour. A single block has its one junction as well. Ordered
matching and kernel convergence as in Section~\ref{sec:plane} pass
the event at fixed generic thresholds. For fixed separated marks,
splits with at least two labels on each side and violations of the
singleton cutoff require a positive diameter. Only finitely many
loops need to be followed. The argument also works under integration
by taking continuity levels using Fubini.

Here are the details of the one-site replacement. Fix a surrounding
circuit $f$ of the junction colour outside the box of radius
$\sqrt\ve$, with its interior wired in that colour. Work on the
translated dual lattice when appropriate. Let $S$ mean site to wire
and let $Q$ require that the maximum mark-side radius of the loops
between the mark and the wire be at most $\ve$, with empty maximum
zero. Take $A$ to be connection from the $2\ve$ box to $f$. Both
$S$ and $Q$ imply $A$ up to rounding, by the incident bank on the
last separating loop for $Q$. Connection to the $\ve/16$ box implies
$Q$ by the quarter theorem. Its conditional probability given $A$
is bounded below uniformly. Indeed, impose a circuit between $4\ve$
and $8\ve$ and a crossing from the $\ve/16$ box beyond this circuit,
using positive association and buffered crossings.

Put $u=\ve^{2/3}$ and $v'=\sqrt\ve/2$. Require a circuit of the same
colour in the band from $10\ve$ to $u/2$. Failure costs $o(1)$
relatively on $S$ by positive association and repeated bounded-ratio
crossings. The same holds on $Q$ by comparison with $A$ and the
conditional lower bound. On $A$ a successful circuit is attached
to $f$. The two tests against it, each multiplied by the circuit
success indicator, are local functions in the $u$ box, equal on $A$
to the corresponding tests against $f$ with that indicator.
Apply the conditional one-arm ratio estimate of
Section~\ref{sec:plane} \cite[v1, Lemma~A.1, pp.~16--18]{Potts}
to these nonnegative functions \emph{given $A$}. The starting set
is the $2\ve$ box, the target lies beyond $v'$ and we can average
over the exterior data there. The relative error is
$O((u/v')^\gamma)$ for some $\gamma>0$, also for the rare site
event. Cancelling the probability of $A$ gives a ratio
$\Pr_f(Q)/\Pr_f(S)$ independent of the wire to relative error
$o(1)$, in the mesh limit followed by the cutoff limit.

To apply this comparison, search from outside for circuits of the
chosen colour in disjoint mark boxes between $\sqrt\ve$ and a fixed
small radius. On $E_\ve$ the junction cluster comes within
$\ve+O(\text{mesh})$ and reaches another mark box. Hence a successful
circuit belongs to it. Failure at one mark costs $o(\ve^{Md})$
by the necessary arms at all marks, opposite monotonicity of that
arm and circuit failure, and successive buffered comparisons in the
disjoint boxes. For the site test the same argument costs $o(a^{M})$
with $a$ the one-site mesh normalization of
Section~\ref{sec:plane}. After success, the exterior determines the
exact block relation on the circuits. The wired interiors are
independent and use precisely the tests $Q$ or $S$.

In one fixed reference domain $\Pr(Q)\asymp\ve^d$ and
$\Pr(S)\asymp a$ by the arm estimates and gluing. Use identical
translated reference wires and sites in the two colours. The marked
locations in the radius tests may differ by a tile. A maximizing
radius above $\ve/2$ contains a ball of radius $\ve/8$ on the
marked side, so the same loop separates the nearby mark and its
radius changes by $o(1)$ at fixed $\ve$ by distortion. Apply this in
both directions. Extract a common mesh subsequence for the reference
maximum and $\Pr(S)/a$, use continuity levels, then extract a positive
limit $b_1$ of $a\Pr(Q)/(\ve^d\Pr(S))$ along those levels after the
mesh limit. Translation and duality give the same normalized site
density. Summing the two disjoint junction colours gives the factor
two once for the entire list. The disjoint arm estimates bound the
normalized integrands at fixed separation.
\end{proof}

For two marks use the normalized pair directly. More generally,
if $b=1$, there is exactly one shared block. Sending $y$ to infinity
by $x\mapsto x/(1-x/y)$ gives the scaled density
\[
 r^d |y|^{-2d}\prod_i |1-rz_i/y|^{-2d}
 P_\Pi\big((z_i/(1-rz_i/y))_i,\infty\big).
\]
Indeed the infinity density has degree $-(m-1)d$. Change variables
on the test before Taylor expansion. Powers of $r/y$ and its
conjugate give \eqref{shell:shift} from $D_0$. Henceforth $b\ge2$.

\subsection{Selecting the shell}

Write $V=B(0,v)$ and $U_j=B(0,u_j)$ with $u_j=u_0 e^{-j}$
and $u_0<v/10$. Choose generic radii, avoiding local extremal levels
of the ordered paths. Use $0\le j\le J=\lfloor T\rfloor-C_0$
with $C_0$ large enough to keep the entire inner patch deep inside
$U_J$. Reveal the maximal exterior segments avoiding $U_j$ and
visiting the exterior of $V$. Keep complete revealed loops separately.
Let $N_j$ count incomplete segments, giving $2N_j$ ends. Repeated
visits count separately. Keep the first $j$ with $N_j\le K$,
including zero. Trimming the observed segments and full loops at
level $j$ gives the earlier counts, so selection uses no hidden
matching. Indeed an unrevealed portion cannot visit the exterior
of $V$ while avoiding a larger inner disk. At fixed levels there
are finitely many passages by local finiteness and uniform
continuity on each traversal. Generic levels suffice since
extremal values on rational parameter intervals form a countable
set and strict hits on both sides bracket each retained end.

We justify the conditional law in this plane experiment. Fix a
closed ball containing $\overline V$ and all marks in its interior.
Count loops inside a larger ball of radius $M'$ having that closed
ball in one bounded complementary component. The count $L$ is
finite by local finiteness and $\Pr(L>0)\to1$ by surrounding
circuits. On this event insert $\sum_{\text{counted loops}}1/L$.
For each term use the ordered counted law of
Section~\ref{sec:plane}, exposing the other components first.
In the selected component every other candidate for this count
avoids the closed ball and is fully exposed. Thus $1/L$ is known
before sampling any interior connection. The selected loop and
the loops outside that component do not split the marks or affect
the retained component inside $V$.

In a round chart of the selected component the two rims have
positive conformal separation. Use the nested exploration law
\cite[v3, Definition~1.11, Theorem~1.12, p.~9, and Lemma~3.18,
p.~29]{AMY} of Ambrosio, Miller and Yuan. It gives finitely
many distinct prime ends and the multichordal law in the
component $W$ of $U_j$ left by the exploration. With exterior
pairing $\beta$ use the actual conditional mass
$\pi_{\alpha\mid\beta}$ of each interior pairing $\alpha$ and
then the pure law, with independent nested fillings
\cite[v3, Definition~1.5 and Theorem~1.6(iv), pp.~5--6]{AMY}.
The formula for these masses is proved in Section~\ref{sec:heat}.
At zero and one chord use ordinary nested CLE and an ordinary
chord with independent fillings, respectively. Summing over
the counted loops and taking $M'\to\infty$ proves the expectation
identity for bounded observations, hence for positive ones. No
final cycle test has been included in the matching probabilities.

To check the role of other pockets, at each deterministic level
consider also the full loops meeting the closed exterior of $V$.
Use \cite[v2, Lemma~3.2, p.~15]{GMQ} in the surrounding chart with
this connected closed exterior meeting the rim. The remaining
loops are lifted fillings of the components after full removal.
The marked components inside $U_j$ are obtained by cutting $W$
with the remaining chords. A loop in another component has
index zero at the protected marks. Indeed contract its actual
lift radially in its source disk, then pass to the limit off
the loop by continuity of the inverse chart on the closed disk.
Local connectivity here follows by finite small connected covers
of the exterior and of the finitely many large continuous traces,
attaching the null family of small traces that meet the exterior.
Adding finitely many chords preserves the assertion. We use
this support property simultaneously at the deterministic levels,
without conditioning the partial law on the full removal.

Take $f:W\to\mathbb D$ with $f(0)=0$ and $f'(0)=1/R>0$.
Then $R\ge u_j$ and $R\le4u_j$ for positive count by the ends
on the rim. At count zero and $j>0$ a previous visitor is now
a full revealed loop reaching the preceding rim, so $R\le4u_{j-1}$.
At $j=0$ we always have $R\le v$.

\begin{lemma}\label{shell:tail}
With just the complete-loop cutoff checks on the exterior marks,
the mass of the selected level $j$, multiplied by $\ve^{-bd}$,
is at most $C_K e^{-Lj}$ in the mesh limit for sufficiently
small $\ve$. The final failure on $E_\ve$, multiplied by
$r^{md}\ve^{-Md}$, costs $O_K(e^{-LT})$. Here $L$ can be
made arbitrarily large by increasing $K$.
\end{lemma}

\begin{proof}
Failure at level $j-1$ forces at least $2(K+1)$ disjoint
medial passages in each of at least $c'j-C'$ disjoint
buffered square annuli of fixed ratio between the rims.
Use strict crossings of cropped bands, which persist in ordered
matching. On the rounded lattice trim each passage from its
last departure at one rim to its next arrival at the other.
The resulting disjoint crosscuts divide the annulus into strips.
The primal bank lies in its adjacent strip and gives a connected
open walk within one tile of the crosscut, crossing a slightly
smaller band. At most two banks use each strip and distinct strips
cannot communicate inside the smaller band. There are therefore
at least $K+1$ distinct intrinsic crossing clusters. This argument
allows several passages of a single loop. Conditional on the entire
outside of a band the cost is at most $(1-c)^{K+1}$. Expose
complete internal crossing clusters successively from the rim.
After each success the remaining crossing probability is bounded
by restoring deleted edges with wired rims, and an interior dual
circuit blocks another crossing with probability at least $c$.
The band estimates multiply by conditioning, giving
$L=c'(K+1)|\log(1-c)|$.

Every surrounding loop contained in a small outer mark box is
fully exposed and subject to its radius bound. In a slightly
smaller box take the outermost such lattice loop. Its outside
bank approaches within $O(\ve)$ and must leave a cropped box,
since otherwise its own outer boundary supplies a larger loop.
If none exists use the cluster at the mark. Either colour gives
an arm costing $O(\ve^d)$. This necessary test passes with slack.
A violation of the relaxed radius bound in the smaller box
along a mesh subsequence gives a macroscopic violating limit by
ordered matching, winding and kernel convergence. Drop all other
checks and sum over the matching. The disjoint buffered mark
costs multiply with the annular costs. On final failure use
also the $m$ inner boxes of radii comparable to $r$, at cost
$O((\ve/r)^{md})$. This proves both bounds.
\end{proof}

\subsection{The record kept on the disk}

At fixed $T$ the cutoff allows us to reject singletons among
visiting loops and among the loops revealed when isolating the
marks in the fillings. Here is the reason for the second deletion.
In the proof of Lemma~\ref{shell:cutoff} require junction-colour
circuits in both windows
$[\ve^{2/3},\ve^{1/2}]$ and $[\ve^{1/3},\ve^{1/4}]$ around
each mark. The same necessary arms and circuit failure estimates
give an error $o_T(\ve^{Md})$. On success the first circuit
confines the pendant loops to distance $2\ve^{1/2}$ and the
second keeps visiting chords beyond $\ve^{1/3}/2$. These
necessary geometric consequences pass with slack by ordered
matching at each fixed threshold. A singleton violating the
confinement has diameter bounded below there.

In each chord component take disjoint pseudohyperbolic balls
about the marks, each of radius one tenth of the minimum of
one and its distances to the other marks in that component.
Expose the filling loops meeting the complement of those balls
in the closed disk chart. The chosen radii are bounded below
at fixed separation by Schwarz--Pick in $V$. By Schwarz's
lemma the physical singleton box maps within pseudohyperbolic
distance $4\ve^{1/6}$ of its mark, strictly inside its ball.
Thus this exposure sees no singleton on the retained event
up to the stated error. Section~\ref{sec:marks} proves the
corresponding intrinsic limit inside the balls. All conditioning
in the continuum concerns the loop observations themselves.

For complete exterior loops replace the inner sites by zero
\emph{with multiplicity}. Keep the true outer singleton tests.
If there is only one inner site, a complete loop isolating it
already fails for small enough $\ve$ by the protected ball.
For the cycles of $\alpha\cup\beta$ orient each cycle once.
For a directed chord $e$ from $a$ to $b'$ in the disk let
$I_e$ be its mod-two index after adjoining the counterclockwise
rim arc from $b'$ to $a$. In the physical cycle replace each
chord by the inverse image of the reverse of this arc, giving
a reference circuit $C$. The true bits at an outer mark $y$
and an inner mark $x$ are respectively
\begin{equation}\label{shell:offset}
 \operatorname{ind}(C,y),\qquad
 \operatorname{ind}(C,0)+\sum_{e\text{ in the cycle}} I_e(f(x))
 \pmod 2 .
\end{equation}
Indeed the difference of the two closed paths is the sum of
the capped chords. Radial contraction in the chart proves the
winding formula, and ordered Jordan approximation identifies
the unordered split. A filling loop has zero outer bits.

Here and below the stopped chord laws are those of
Section~\ref{sec:loss}. The directed bit persists on a surviving
chord under growth from either end. Replacing the old closure
and exposed prefix by the new closing arc changes the index by
a constant throughout the retained open component, by the same
contraction. To fix the constant, use an unadvanced end. On a
free incident rim interval choose a point avoided by the full
chord, possible by third-point avoidance on a countable dense set.
Reflection preserves rim order there. Just inside the rim the
index is one on the closing arc and zero on its complement,
as seen from the outside where it is zero. This gives the same
constant in both charts. A lost chord adds its constant retained
bit, possibly one, to the offset in \eqref{shell:offset}.
Keep the original cycle identities, closing a cycle only when
it has no chord left. Its inner bit is then common to the
patch. Apply these updates together at simultaneous losses.

Check constancy on blocks and the final distance tests on
the full list, with singleton suppression as above. Accumulate
distances in the additive quotient of counts into zero, positive
odd and positive even. In particular the outer distances already
include all pending outer Hamming distances. Within a filling
count the full inner subset when $m\ge2$. For $m=1$ the same
subset is a singleton, governed only by the radius test. For a fixed chord
bound and fixed lists this uses finitely many records. To define
them at arbitrary distinct angles require that prior counts have
a witness by block-compatible columns constant on the inner
patch, and require the stated outer checks. Appending a compatible
completed column preserves this condition. In the private case
no such completion can fail, since all inner blocks have size
at least two and the outer parts have passed. These histories,
including the exterior tests, are common to every nonempty
private row against the same exterior list, regardless of arity.

For $s\ge2$ the $s$ distinct same-colour junctions span at
least $s$ tree edges, since an opposite-colour vertex is needed.
Every such edge separates shared representatives on both sides
and needs a visiting cycle. Keep at least $s$ pending cycles
nonconstant on those outer representatives. Emptying any of
these cycles kills the record since its inner bit would be
constant. This restriction remains valid on formal records,
including simultaneous deletions. Thus no count below $s$
contributes.

\begin{lemma}[Last chord]\label{shell:last}
At zero or one chord for private lists, let $n_B$ be the prior
count from the common inner patch to outer block $B$ and let
$s_B$ be the last outer bit adjusted by the cycle offset.
Write $v_i$ for the chord bit on inner block $i$ and $u_i(F)$
for the bits of counted filling loops. Omit $s_B,v_i$ at zero
chords. Subject to the within-side tests put
\[
 \chi=(-1)^{v_i+\sum_F u_i(F)},\qquad
 \eta=(-1)^{n_B+s_B}.
\]
Write $C^+$ for the disk test with within-inner conditions,
$C^-$ for that test multiplied by $\chi$, and $C_i^0$ for
the test requiring all chord and filling bits zero on $i$.
Then the physical test at this record is
\begin{equation}\label{shell:lastformula}
 \tfrac12 C^+ +\tfrac{\eta}{2} C^-
 -\id_{\{\exists B:n_B=0\}}\sum_i C_i^0 ,
\end{equation}
where only in the last term we choose direction to make
$s_B=0$. For one shared block $i$ the answer is just $C_i^0$
with the same adjustment.
\end{lemma}

\begin{proof}
Even within-side distances make both signs independent of
their indices, since the common inner bits cancel between
two prior counts. All cross distances
$n_B+(v_i\operatorname{\,xor\,}s_B)+\sum_F u_i(F)$ therefore
have the parity $\eta\chi$. At most one $B$ has $n_B=0$.
Two such blocks would now be at distance at most one.
For that $B$ at most one $i$ can have zero cross distance,
since two would agree on every chord and filling bit.
A zero forces even parity throughout. Subtract exactly these
disjoint defects from the even indicator. Reversal of the last
chord changes its closure by one full rim, complementing the
chord bits. To express the same cross distances, complement
the adjusted outer bits as well and leave the fillings unchanged.
A shared block prescribes
the zero distance itself, forcing all other distances to
be even and strictly positive.
\end{proof}

For these cap tests use two dummy zero exterior labels.
No sign belongs to either dummy or to a suppressed singleton.
Under reversal $C^\pm$ acquire the factors $\pm1$, since the
within-list verdict is unchanged and the sign flips. There is
no such assertion for $C_i^0$. When the directed gap shrinks
to zero the short closure gives the empty test. At $2\pi$
it gives the empty test multiplied by $w=1,-1,0$ for
$C^+,C^-,C_i^0$, respectively. The two walls remain distinct.
Section~\ref{sec:loss} gives the fresh angular launch at every
prescribed rim point. Its use with these tests, after physical
cutoff removal, is justified in Section~\ref{sec:marks}.

\subsection{The real transitions at fixed count}

For a compatible record let $F_Y(\theta,X)$ denote the integrated
disk value at depth $Y$ and angular start $\theta$, with smooth
test $X$ supported on a fixed compact separated patch. Explicitly
the marks are $e^{-Y}z_i$ and the value is the integral against
$X(z)\dd^{2m}z$ of the expected final indicator or character times
\[
 \left(\frac{c_\kappa}{b_1}\right)^m
 \prod_{i=1}^m
 \left(\frac{e^{-Y}}{\operatorname{crad}_{T_i}(e^{-Y}z_i)}\right)^d .
\]
Here $T_i$ are the isolated mark domains and $c_\kappa$ is the
first surrounding radius constant of Section~\ref{sec:marks}.
Use the same normalization on all cap tests. For finite arrays
take direct sums and the sum of the $C^a$ test norms at each
required differentiability order $a$.

We detail the real inputs from the next sections. The physical
cutoff limit at fixed depth uses the separated-mark integrability
of Section~\ref{sec:marks}. On fixed late strips it supplies
bounded integrated values uniformly in the angles and continuity
at distinct ends. At finite radial stops it permits transporting
the clipped tests first and removing clips afterwards. In
particular the character evolution from the empty disk or from
a directed chord is exact at a deterministic horizon $h$, with
factor $w^{N(h)}$ for the number $N(h)$ of full turns. The
zero wall reflects and the full wall restarts at zero. For
higher counts stop on the first loss or at $h$. Keep the
joint chart and the record on exit. On survival the label is
unchanged. These rules also give a uniform bound at all larger
depths. For a cap stop down to one fixed late strip and apply
its bound to a larger smooth majorant. The full normalized
chart has bounded distortion by univalence. Inductively at
higher counts stop down to this strip or at the first loss,
using the lower-count bound at the actual remaining depth.
One may enlarge the patches and increase the strip depth a
finite number of times.

We need the spectral decomposition of the transition acting
on an \emph{unchanged} test. First consider survival with
$k$ chords, $n=2k$, under equal cycling of all tips. By
Sections~\ref{sec:loss} and~\ref{sec:heat} the limiting sublaw
on bounded continuous tests at interior starts is
\[
 K_h f=e^{-A_k h}G P_h(f/G),\qquad G=1/h_\alpha ,
\]
where $h_\alpha$ is the weight in Section~\ref{sec:heat} and
$P_h$ has generator $L=n^{-1}\sum_j L_j$ with
\[
 L_j=\tfrac\kappa2\partial_j^2+
 \sum_{i\ne j}\cot((\theta_j-\theta_i)/2)(\partial_j-\partial_i).
\]
The same local transform for growth from tip $j$ uses $L_j$.
Write $\nu$ for the normalized invariant weight and
$\Pi_\lambda$ for the polynomial projections of $-L$.
For clarity these give bounded projections even in the
pointwise supremum norm on bounded Borel functions.
The positive-time heat kernel of Section~\ref{sec:heat} is
bounded above and below at a fixed time. Since $K_h1\le1$,
first $\nu(1/G)<\infty$ at any one interior start and then
$\sup G<\infty$. Thus
\[
 E_{A_k+\lambda}f=G\Pi_\lambda(f/G)
\]
uses only integrable moments. The heat expansion with polynomial
bounds on normalized modes and their number gives a norm
convergent series for $K_h$ at positive time and a remainder
$O(e^{-\beta_* N})$ at integer $N\ge1$ starting at the first
omitted rate $\beta_*$. All these projections are semisimple.

For a cap split the test into the mean under common rotation and
the mean-zero remainder. On the latter the empty value vanishes.
Use the preceding survival transition at $k=1$, stopping at the
first wall, since either unchanged exit term vanishes. On the
mean use the full restart evolution, including the empty value.
Here are its spectral details. For gap $\theta\in[0,2\pi)$ put
$z=\sin^2(\theta/4)$ and $\delta=1/2-b_0$. Before passage to
$z=1$ its generator is
\begin{equation}\label{shell:jacobi}
 \frac{\kappa}{8}\big\{
 z(1-z)\partial_z^2+(1-\delta-(2-2\delta)z)\partial_z\big\}.
\end{equation}
Conjugation by $H_0=(1-z)^\delta$ gives the constant $-d$
and the Jacobi generator with drift $\kappa(1-\delta-2z)/8$.
For the orthonormal polynomials $P_n$ of
$\dd\mu\propto z^{-\delta}(1-z)^\delta\dd z$, integration by
parts and triangularity therefore give the killed transition
\[
 K_h^0 f=H_0\sum_{n\ge0}e^{-D_n h}P_n
 \int P_n f/H_0\,\dd\mu .
\]
Indeed $H_0P_n$ satisfy the stopped eigenfunction identities
by It\^o up to levels tending to one, vanishing there and
reflecting at zero. Polynomials determine the transition
multiplied by $H_0$. Markov's polynomial inequality gives an
interval of length at least $c(1+n)^{-2}$ where $|P_n|$
exceeds half its maximum, hence a polynomial bound on this
maximum by the weight of the interval. Since $\mu(1/H_0)$
is finite the series and its time derivatives converge in
operator norm away from time zero.

Let $\tau$ be the first passage to one. For $w=\pm1$ use
\[
 K_h^w f(z)=K_h^0 f(z)+w\int_{[0,h]}
           K_{h-u}^w f(0)\Pr_z(\tau\in\dd u).
\]
For $z<1$ the passage densities from differentiating the killed
survival series have mass one and vary continuously in $L^1$
by pointwise convergence and equality of masses. At zero the
convolution with a fixed integrable density makes $K_h^w f(0)$
equicontinuous for $h>0$ on the unit ball of inputs. As
$z\uparrow1$ the passage time tends to zero in probability by
the killed series. Hence at positive time the operators extend
continuously at one by $w$ times the zero value, equicontinuously
on that ball. They are compact by Arzel\`a--Ascoli and norm
continuous at positive times, splitting off an arbitrarily
short terminal interval of convolution where the passage
densities are uniformly bounded.

On a nonzero generalized eigenspace of $K_1^w$ the commuting
semigroup is invertible by factorization and is a matrix
exponential by continuity. Every generator eigenfunction is
detected at zero. Otherwise renewal makes it a killed eigenfunction
and $P_n(0)\ne0$ by orthogonality against $P_n/z$ if divisible
by $z$. The Laplace transform at zero is the killed resolvent
there divided by $1-wM_0(a)$, where by
\cite[v4, (3), p.~2, and Theorem~3, pp.~9--10]{SSW} for $\Re a>0$
\[
 M_0(a)=\mathbb E_0 e^{-a\tau}=
 \frac{\cos(\pi b_0)}{\cos(\pi\sqrt{b_0^2-8a/\kappa})}.
\]
This uses $\tau$ as the full-turn passage time, with no return
counted at the reflecting wall. The killed resolvent continues meromorphically by splitting at
time one and integrating its series on the tail. Its simple
poles at $-D_n$ cancel against denominator poles. The remaining
possible poles are simple, at $-B_j$ with $(-1)^j=w$, since
$0<b_0<1/2$. A Jordan chain would give a higher pole at zero-start
evaluation. This proves semisimplicity, with exponential bounds
on the complementary powers by the spectral radius formula at
any strict intervening rate. At $B_0$ the unsigned eigenfunction
is one. At $B_1=H=3\kappa/8-1$ the signed eigenfunction is
$\cos(\theta/2)$ by \eqref{shell:jacobi} with its restart
condition. Both are normalized at the empty start.

\subsection{Solving for the transported tests}

\begin{lemma}\label{shell:disk}
For fixed count bound, the disk functions have finite expansions
through any prescribed strict precision $P$ off the candidate
rates, with remainder bounded by $C e^{-PY}\|X\|_{C^a}$ for some
finite $a$, uniformly at distinct angular starts. Coefficients
are continuous there. A cap with $w=0$ uses just the $D_n$
starts and one with $w=\pm1$ just the $B_j$ starts of the
corresponding parity, with shifts as in \eqref{shell:shift}.
Each count $k\ge2$ adds at most the starts of
Proposition~\ref{shell:support} for that $k$, and their shifts.
\end{lemma}

\begin{proof}
Start at $Y+h$ for $0<h\le1$. At elapsed time $u\le h$
put $y=Y+h-u$ and let $g_u$ be the forward radial chart,
with $g_u'(0)=e^u$. In the scaled coordinates write
\begin{equation}\label{shell:push}
 \phi(z)=e^y g_u(e^{-Y-h}z),\qquad
 \mathcal T_\phi X=X\circ\phi^{-1}
 \prod_i|(\phi^{-1})'(z_i)|^{2-d}.
\end{equation}
Here composition acts in all arguments. Each radius ratio
gains the forward derivative to power $d$ and area gives the
inverse square factor. The inverse chart is
$z+\sum_{j\ge1} b_j e^{-jy} z^{j+1}$ with uniformly bounded
fixed coefficients by normalized univalence. Through order $B$
the remainder in $C^a$ is
$O(e^{-(B+1)y}\|X\|_{C^{a+B+1}})$ on a slightly enlarged patch,
by the interior power series bounds and Taylor's formula.
Each order $j$ is a bounded random linear combination of finitely
many fixed differential images, changing spin by
$-j,-j+2,\ldots,j$. The random chart scalars are common to
the direct sum. Every nonlinear coefficient is $O(h)$ by the
triangular coefficient equations of radial Loewner growth
with unit driving phases, including through restarts. A
product of two increments costs $O(h^2)$.

Use the unchanged transitions above, keeping positive-order
chart terms even on exits. At $k\ge2$ an exit with unchanged
test uses a lower count at depth $y$. In the mean-zero cap
the unchanged exit is zero. On the cap mean the unchanged
term includes all restarts. Induct on count, treating both
cap parts together. At each count begin with the all-depth
bound and increase the precision by steps strictly below
one, avoiding the locally finite preliminary list consisting
of all mean and averaged survival rates and their nonnegative
integer shifts. At a new precision $P$ take $B>P$. Every
positive-order term at the same count now uses known lower
orders, with errors strictly smaller than $e^{-PY}$. Lower
counts are already available through $P$. Translating the
depth by $h-u$ preserves polynomial degree. Consequently
\[
 F_{Y+h}-K_h F_Y
   =\sum_{\rho<P}e^{-\rho Y}b_{\rho,h}(Y)
      +O(e^{-PY}\|X\|_{C^{a'}})
\]
with polynomial $b_{\rho,h}$ and some finite $a'$. We use
$K_h$ here for the appropriate unchanged transition.

For equal cycling, obtain this equation first with finite
schedules and uniform bounds, passing to the limit in the
unchanged survival term at fixed $Y,h$ and start by continuity
at distinct ends and convergence including survival mass.
The finitely many scalar coefficients of the forcing have
bounded subsequences at each start. Any two limits approximate
the same function for every sufficiently large $Y$ with
the same remainder bound. Uniqueness of the coefficients
forces equality. This gives Borel limits with the uniform
bounds, without assuming convergence of exit decorations
jointly with chart coefficients. The argument also gives
the individual one-tip equations using a single schedule.

For each unit-time forcing solve the polynomial equation
\[
 e^{-\rho}a(Y+1)-K_1 a(Y)=b_{\rho,1}(Y).
\]
Off the rate-$\rho$ projection invert $e^{-\rho}-K_1$
and solve downwards in degree. On it ordinary finite
antidifferencing raises degree by at most one. Subtract
the resulting particular solutions. Forward summation on
the spectral complement above $P$ gives $O(e^{-PY})$ by
the strict gap. On each slower projection of rate $\beta$
multiply by $e^{\beta Y}$ and sum the exponentially small
increments to infinity. The residual is
$e^{-\beta Y}c_\beta(Y\bmod 1)+O(e^{-PY})$ with $c_\beta$
bounded. In the duration-$h$ equation set $Y=N+v$, $N$
integral, and let $N$ increase at fixed $v$. Separating rates
and powers shows that $c_\beta(v+h)-c_\beta(v)$ is constant
in $v$, since the other terms at that rate form a polynomial
in $Y$ independent of $v$. Iteration and boundedness make
this constant zero for every $h$. Thus $c_\beta$ is constant.
Only finitely many test derivatives have been used. Successive
uniform coefficient limits, starting with the highest power
at the lowest rate, give continuity at distinct starts.

It remains to remove the surplus averaged eigenvalues. Project
onto test spin $p$ with convention
$X(e^{\ii\psi}z)=e^{-\ii p\psi}X(z)$. Consider a first
forbidden rate and its highest nonzero polynomial degree.
All forcing there vanishes by the shift rule at lower orders.
The same homogeneous reasoning applies to any top degree
strictly above all forcing degrees. On the rotational mean
of a cap the spectral calculation already suffices.

For a surviving homogeneous coefficient at $k\ge2$, divide
by $G$. The result is a finite trigonometric polynomial in
the averaged eigenspace, and also solves the individual
$-L_i$ equations at the common eigenvalue $\rho-A_k$.
Indeed the local transform and differentiation at interior
starts give these equations by stopping on a compact
neighborhood, since leaving it in time $h$ has probability
smaller than every power of $h$. Expand in modes
$e^{-\ii\sum_i a_i\theta_i}$. Rotation covariance gives
$\sum_i a_i=p$. Choose a maximal frequency orbit in dominance
order, with descending frequencies $a_1,\ldots,a_n$ and
integral differences. The common eigenvalue on this orbit must be
\[
 \frac{\kappa}2 a_i^2+\sum_{j\ne i}|a_i-a_j|
 \quad \text{for each }i.
\]
Indeed, on a pair of swapped monomials the cotangent term
gives the endpoint coefficient $|a_i-a_j|$ and only inward
transfers besides the endpoints, by dividing the difference
of powers by the difference of variables. The maximal orbit
receives no such transfers. Equality across a strict drop
after position $l$ forces
$\kappa(a_l+a_{l+1})/2=2l-n$. The left side decreases and
the right side increases, so there is at most one drop.
Without a drop the excess is $\kappa p^2/(2n^2)$. With a
drop of integer size $b'$ it equals both
\[
 \frac{\kappa(p+(n-l)b')^2}{2n^2}+(n-l)b',
 \qquad
 \frac{\kappa(p-lb')^2}{2n^2}+lb'.
\]
Each gives precisely an allowed shift.

For a nonzero spin cap an unforced top coefficient would
have the form $G P$ on two ends, with $P$ a trigonometric
polynomial, and zero at empty. Start at empty at any rim
point $\xi$ and extract this coefficient at fixed $h$.
If the launch jets at this degree vanish, the identity gives
\[
 0=\mathbb E_0[w^{N(h)}e^{\rho h}G(\theta_h)P(\theta_h)]
\]
where $\theta_h$ denotes the two ends. In general the omitted
positive jets cost $O(h)$ by \eqref{shell:push}, which is also
sufficient here. For the gap variable $Z=z(h\wedge\tau)$
from zero, \eqref{shell:jacobi} gives
$\mathbb E Z=(\kappa/8)(1-\delta)h+o(h)$ and
$\mathbb E Z^2=O(h^2)$, since the generator on $z^2$ is
$O(z)$. Thus $\Pr(\tau\le h)=O(h^2)$, and
$\Pr(ch\le Z\le1/2)$ is bounded below for some $c>0$
by the second moment inequality. Before passage,
$G\asymp[Z(1-Z)]^\delta$ has first moment at least
$c' h^\delta$ and second moment $O(h^{2\delta})$. Both ends
tend to $\xi$ in probability. Cauchy--Schwarz therefore
forces $P(\xi,\xi)=0$ since $h=o(h^\delta)$. A first nonzero
normal Taylor power $l\ge1$ on that diagonal would have
coefficient $l[\kappa(l-1)+8]/2$ at power $l-2$ in $LP$
in the full gap coordinate. This cannot solve the eigenvalue
equation. Hence $P$ vanishes. This excludes an independent
one-chord series and excludes top logarithms above the forcing
in nonzero cap spin. Finally smooth Fourier approximation on
the rotated supports is valid in every finite seminorm used
above. We can always expand past a requested precision to
avoid preliminary spectral ties.
\end{proof}

\subsection{Returning to the plane}

\begin{proof}[Proof of Proposition~\ref{shell:support}]
Choose a strict precision $P$ above the required orders, then
$K$ so large that both $A_{K+1}$ and $L$ of
Lemma~\ref{shell:tail} exceed $P$. Increase $C_0$ so that
all disk estimates apply on the enlarged patches. Let
$\mu_{\ve,j}$ be the exterior measure on the selected level,
including complete-loop checks, matching mass, record and the
factor $\ve^{-bd}$. In particular it carries no inner
normalization. Put
\[
 Y=T+\log R=T-j+O(1),\qquad \phi(z)=e^Y f(rz).
\]
For physical and chart mark radii $L_i,L_i'$ we have
$r/L_i=e^{-Y}|\phi'(z_i)|/L_i'$. Thus the factors involving
$R$ cancel separately for every arity. By
Lemmas~\ref{shell:cutoff} and~\ref{shell:tail} the pairing of
the scaled plane density with $X$ differs from
\begin{equation}\label{shell:plane}
 \frac{1}{2b_1^b}\sum_{j\le J}\int
 F_{T+\log R}(\theta,\mathcal T_\phi X)\,\dd\mu_{\ve,j}
\end{equation}
by at most $O(e^{-LT})$ in limsup as $\ve\downarrow0$ at
fixed $T$. Indeed, after the two circuit deletions the
remaining singleton probabilities are the first surrounding
radius probabilities of Section~\ref{sec:marks}. Replace
$(r/\ve)^d p_0(\ve/L_i)$ by $c_\kappa(r/L_i)^d$ first on
bounded inverse radii, then remove the clipping by the
integrated $3/2$ moment on the fixed depth strip. This is
uniform after integration against the varying exterior
measures by their mass bound. The identity uses no limiting
conditional measure on an individual history.

Now $\phi^{-1}$ has the same series as in \eqref{shell:push}
from the normalized inverse $f^{-1}/R$. Apply
Lemma~\ref{shell:disk} and expand the test in the same finite
seminorms. The remainder summed over levels costs at most
\[
 C e^{-PT}\sum_{j\ge0}e^{-(L-P)j}.
\]
The coefficients of the inverse series before their depth
factors, the exterior records and the measures for each fixed
$j$ are independent of $T$. In defining their moments for
later $j$, a complete loop isolating the only inner label
is always rejected, as it is at every fixed retained level
in the cutoff limit. Extend only the coefficient sums past
$J$. For a retained rate $\rho<P$ and degree $a$ this
costs at most
\[
 C e^{-\rho T}\sum_{j>J}e^{-(L-\rho)j}(1+|T-j|)^a
 = O(e^{-LT}).
\]
After expanding the powers of $T+\log R$ all coefficient
moments are uniformly bounded by the corresponding convergent
series with $(1+j)^a$. Joint measurability for varying tests
follows by approximation on countable nets in the fixed test
seminorms. Take a common diagonal subsequence for the reference
ratios, the countably many moments and a dense set of depths,
for the whole finite array. Bounded exterior smears of either
sign use total variation under the same bounds. Continuity of
the plane density extends the estimate to all large depths.

This proves the restrictions for smooth separated tests.
Compare with Section~\ref{sec:packets} by uniqueness of finite
exponential polynomials, separating any imaginary frequencies
by averaging at successive real orders and descending degrees.
The uniform packet remainders permit smearing, and a continuous
coefficient pairing to zero with all product tests vanishes.
In reciprocal charts take outer points off the pole first,
then use this same continuity with the primary factors included.
This applies with the other lengths fixed before their commuting
extractions, so gives the assertion on the simultaneous tree.
\end{proof}

\subsection{The low orders}

We record the information on logarithms and common functionals
needed below. Denote the private plane marginal by $g(X)$ and
the unsigned empty coefficient at order zero by $G_+(X)$.
For a holomorphic change $z\mapsto z+\xi z^{l+1}$ write
$\mathcal D_l^*$ for the coefficient of $\xi$ on the pushed
test, namely
\[
 \mathcal D_l^*X=-\sum_i
 \big(z_i^{l+1}\partial_{z_i}+
       (l+1)(1-d/2)z_i^l\big)X .
\]
This is the distributional transpose without conjugation.
At maximal holomorphic shifts one and two the only operators
needed are $\mathcal D_1^*$ and then
$(\mathcal D_1^*)^2,\mathcal D_2^*$, by factoring off the
quadratic flow $z/(1-\xi z)$. Their scalars in a given
transport are the same for every row.

\begin{corollary}\label{shell:low}
For every valid private record the constant ground term is
$G_+(X)/2$ and $G_+$ is proportional to $g$ on each joint
finite family. At $4<\kappa<6$ the private scalar order
$H=3\kappa/8-1$ has no positive logarithmic power. It is
transferred solely from the signed cap at $B_1$. At spin
two the only possible orders in a sufficiently small fixed
neighborhood of two for $\kappa$ near six are $2$ and
$\beta=1+6/\kappa$. At distinct orders both are log-free.
At equality the polynomial degree is at most one.
\end{corollary}

\begin{proof}
At the last chord \eqref{shell:lastformula} gives the stated
constant, since $C^+$ alone has a zero rate and its mean
ground is simple. At higher counts the same constant solves
the equation because survival and all exits exhaust the mass
and every private exit preserves validity. It is unique since
the survival rate is strictly positive. Include in the array
a calibrating inner pair and all required pushed tests. For
a fixed exterior pair $Y$ with $g(Y)\ne0$, \eqref{shell:plane}
uses one common exterior at every row. Thus $\ker G_+$ kills
the ground pairing, which is $g(X)g(Y)$ by mixing. This proves
proportionality, and M\"obius covariance gives
$G_+\mathcal D_1^*=G_+(\mathcal D_1^*)^2=0$.

At scalar $H<2$ a scalar shift of positive degree costs at
least two. We have $D_0=d<H<D_1$, $B_{-1}<H=B_1$,
$B_{-2}=2$, and $A_2>H$ for $\kappa<6$. Thus the
last-record coefficient is $\eta/2$ times the signed cap
coefficient. The latter is $\cos((a-b')/2)G_-(X)$ at
directed ends $a,b'$ with $0<a-b'<2\pi$, where $G_-$
is its empty coefficient. With one shared block only the
$D_n$ series is available below $A_2$, so in particular it
misses scalar order $H$. The signed mean eigenvalue is simple,
and no higher count is resonant. In particular a test
killing $G_-$ kills the entire private scalar coefficient
by successive transfer. In the signed cap alone the orders
$(H+j,j)$ for $j=1,2$ can likewise come only by maximal
shifts from $B_1$. Indeed $0<H-B_{-1}<2$ and $B_{-3}=H+4$.
They are log-free by the highest-degree cap exclusion in
Lemma~\ref{shell:disk}. These are the two shifted coefficients
used in Section~\ref{sec:null}.

For order and spin $(j,j)$ with $j=1,2$ the only possible
scalar source is zero. All $k\ge2$ have $A_k\ge5/4$,
and $A_3\ge35/12$. Thus a strand contribution through these
orders can only be unshifted at $k=2$, spin two, of rate
$\beta$. The order-one coefficient vanishes by the quadratic
flow and the homogeneous exclusion. The order-two cap
coefficient is log-free by the same exclusion above constant
forcing. It vanishes on the kernel of
$J(X)=g(\mathcal D_2^*X)$, since the two second-order words
then both vanish on the ground. At count two the recurrence
has at most constant forcing at this rate, so resonance can
raise the degree at most once. The raised coefficient
vanishes on $\ker J$, with no such inference for the
constant at resonance. Higher counts have no homogeneous
solution there and cannot raise the degree. Outer charts in
\eqref{shell:plane} preserve this comparison. Finally the
lists are locally finite uniformly near six by their quadratic
growth. At six the next alternatives have a strict gap
from two, since a nonzero scalar costs at least $d$ in
addition to the spin shift and a shifted strand costs at
least $A_2+1$. This isolates the two orders uniformly.
When distinct, the first occurrence at $\beta$ has no
forcing from below and is semisimple. Reflection gives the
opposite spins.
\end{proof}

For example, the spin-two term of the unsigned cap at order
two can be read off before taking any shell sum. Write
$a=\phi+u$, $b'=\phi-u$ and the coefficient as
$e^{-2\ii\phi}f_2(u)$. Subtract the two tip equations, as
derived in Section~\ref{sec:null} by differentiating at
interior starts. Here the base rate is zero and the first
shift vanishes. With $\alpha=8/\kappa-1$ this gives
\[
 f_2'-\alpha\cot u\,f_2
   =-\frac4\kappa\sin(2u)G_+(\mathcal D_2^*X).
\]
The launch estimate in Lemma~\ref{shell:disk} excludes a
homogeneous multiple of $(\sin u)^\alpha$, since the chart
terms cost $O(h)=o(h^{\alpha/2})$ and the particular solution
is $O(\sin^2 u)$ at zero. Integration gives
\[
 f_2(u)=-\frac8{3\kappa-8}\sin^2 u\,G_+(\mathcal D_2^*X).
\]
The physical private one-chord coefficient is half this cap coefficient
independently of the adjusted outer sign.

\section{Joint continuation in the cut depths}\label{sec:analytic}

Call a buffered tree of similarities \emph{stable} if at least two ordinary
labels lie on each side of every cut and every vertex, including the root,
has at least two groups. A group is a local mark or a child slot. The
latter has map \(u\mapsto p_e+b_e e^{-T_e+\ii\theta_e}u\), with
\(b_e\ne0\). We require positive clearances already at \(T_e=0\)
between closed slot disks, other marks and the parent boundary when
present. Use one exact partition without singletons and the normalized
ordinary density \(F_0\) of Section~\ref{sec:packets}. Each mark carries
the \(d\)-th power of the product of \(|b_e|e^{-T_e}\) along its path,
as well as any fixed local frame factor.

\begin{proposition}[Simultaneous continuation]\label{analytic:domain}
Fix a stable finite tree and a compact family of strictly buffered data
as above. For some \(\epsilon>0\) and \(A_0<\infty\), \(F_0\) extends
jointly holomorphically in the depths \(z_e\), each in its own copy of
\[
 \mathcal D=
 \{z:\operatorname{dist}(z,[0,\infty))<\epsilon\}
 \ \cup\
 \{z:\Re z>A_0+2\log(2+|\Im z|)\}.
\]
There are fixed small complex neighborhoods of the real shape, center,
slope and twist parameters on which
\begin{equation}\label{analytic:growth}
 |F_0|\le C\prod_e
 \exp\!\left(C\big[(\Re z_e)_++\log^2(2+|\Im z_e|)\big]\right).
\end{equation}
Every fixed derivative satisfies the same estimate on smaller domains,
with constants allowed to depend on its order. The cuts may include
external projection slots.
\end{proposition}

In particular a vertical excursion in one depth need not be small
compared with the separation scales in any other slot.
To see the difficulty, a chart chosen by the parent can move the
center of a child by a fixed amount in the child's outer units.
Moving the center throughout a long complex evolution would require
a displacement radius tending to zero. We first evolve at fixed center,
then move it during a second step of bounded duration. We prepare the
wall conditions and the class of functions on which both steps act.

\subsection{Restrictions of the finite tests}

Use the real cut identity of Section~\ref{sec:marks}, with the actual
joint law of the retained pieces and matchings. For \(m\ge2\) inner
marks and \(n\) incoming tips the formal report consists of the bit at
each mark of each directed chord and the count class (zero, odd, positive
even) for each nonsingleton subset of marks enclosed by a filling,
including the full subset. The singleton cutoff has its own normalization.
Take the sup norm on the full finite set of formal reports, including
those which cannot be realized together. Choose an orientation for each
chord once throughout a linear combination.

A row closes the chords in a prescribed network of cycles using each
chord once. At an inner mark the bit of a cycle is a fixed offset plus
the bits of its incident chords modulo two. Retain the known exterior
bits and earlier splits. The tests require equal records within a block
and positive even distance between distinct blocks, distance counting
the separating cycles and fillings. We also allow a sign per mark
raised to its total bit count, with the \emph{same} sign for every
variable cycle and every counted filling. A prescribed zero on a block
for the remaining bits can be represented by an exterior label of that
block with zero bits, duplicated if necessary. Such copies carry no
site weight. Every mark retains a mate, possibly this extra label.

When there is one chord left, use the three functions
\(0^a,1,(-1)^a\), with \(0^0=1\), on the additive count classes.
They form a basis by the determinant of absolute value two.
Apply them to the remaining cross distances after checking the
exterior tests. An active zero prescription requires equality on
all preceding splits, equal last bits and no counted filling at
the inner block. Two such exterior records prescribing different
last bits would be at distance one, which is forbidden. Orient the
last chord so the common prescription is zero. Reversing a cycle
complements all its bits, including the exterior ones, and changes
a sign factor by a constant.
Combining the characters within each inner block \(i\) now gives,
apart from constants and the retained inner tests, the weight
\[
  \prod_i \mu_i^{\,b_i+\sum_f u_i(f)},\qquad
  \mu_i\in\{0,1,-1\},\qquad \omega=\prod_i\mu_i .
\]
Here \(b_i\) is the last chord bit and \(u_i(f)\) the counted
filling bit at a block representative. Two distinct blocks forced
to the same zero record give zero. A shared block necessarily has
a zero prescription. Hence when all \(\mu_i\ne0\) the exterior
labels may be removed, with an inner mate left for every mark.
When a zero occurs, keep its exterior copy. When no chord remains
omit \(b_i\).
The empty test so obtained is paired with the two-tip test of the
same character. With \(n=0,2\) both the number of report coordinates
and the entries \(0,\pm1\) of the generating rows are bounded for
fixed labels. A nonsingular maximal minor has modulus at least one,
so a unit vector in their span has a decomposition costing a bounded
constant by Cramer's rule. Only these counts require a change of basis
to physical characters.

For a coarser cut first reconstruct the original open chains and
closed fillings from the common exterior and the child reports. The
original matching indicator is fixed by concatenation. In a protected
ball a visiting cycle has the constant reference bit plus all local
chord incidences modulo two, by the lifted closures of
Section~\ref{sec:marks}. Outside that ball its bits are fixed when
the other reports are fixed. Complete retained cycles are constant
there. A new original filling isolating a single local mark is killed
after the real singleton removal, since it separates that mark from
its mate. This rule does not kill an open chain. Only now apply the
parent network. The reconstruction is a single precomposition, with
zero on rejected data, and thus contracts the sup norm even for
linear combinations. Its sections in each child belong to the same
enlarged span. Indeed each chord occurs once, orientation changes add
constants, and the signs on the new variable cycles and fillings have
the required common coefficient. At a lone mark we need only its
intrinsic bit function. A paired deletion is likewise a contraction by
deterministic bit insertion.

Consequently applying bounded functionals in successive children costs
at most the product of their operator norms. Each application leaves
the remaining sections in their spans by finite dimensional linearity.
For clarity, a scalar angular estimate uniform on the unit ball
also controls the angular norm of the pointwise operator norm at cost
at most \(2^{mn/2}3^{2^m}\). Choose a basis maximizing absolute
determinant in the closed unit ball of the span in any volume
coordinates. Every coordinate of a unit vector in that basis has modulus
at most one by column replacement. Sum the absolute values on this
basis. This cost is incurred only at the output, never along a sequence
of deletions.

\subsection{The reflecting condition before pinning}

Let \(Q(p,x,y)\) denote the two-tip character value at a freely
varying tuple \(p\) of \(m\ge2\) distinct marks in the central patch,
before multiplying by depth factors. At each positive scale use a
free neighborhood of the particular pinned configuration in question.
Write \(E(p)\) for its empty
value. On the common lift let \(x=a-b'\in(0,2\pi)\) be the
counterclockwise gap from the trailing to the active end and
\(y=(a+b')/2\) modulo \(2\pi\). Put
\[
 b=1-4/\kappa,\quad m_0(x)=\sin^{2b}(x/2),\quad
 \sigma=1-2b,\quad \delta=\sigma/2,\quad
 S(x)=\int_0^x m_0(s)^{-1}\,\dd s .
\]
For \(n\) angles \(\theta_j\) set
\[
 K(u)=\frac1n\sum_{j=1}^n
       \frac{1+u e^{-\ii\theta_j}}{1-u e^{-\ii\theta_j}},\qquad
 V_j=p_j K(p_j),\qquad
 D_p=d\sum_{j=1}^m\Re[K(p_j)+p_j K'(p_j)] .
\]
In mark velocities we identify a complex number with its two real
components. For the cap use \(n=2\), angles \(a,b'\).

\begin{lemma}[All reflecting modes]\label{analytic:wall}
The wall values at \(0,2\pi\) are \(E,\omega E\), respectively.
The weighted flux \(m_0 Q_x\) vanishes at zero and, when
\(|\omega|=1\), at \(2\pi\), in distributions in the tangential
variables. For \(\omega=0\) the far wall is Dirichlet.
These conditions persist on pinning the first mark at zero.
\end{lemma}

\begin{proof}
Use the two one-end laws and the empty launch from
Sections~\ref{sec:loss} and~\ref{sec:marks}. Stop at a wall or
at a small clock \(h\). As the gap tends to one end, the probability
of hitting the other end first tends to zero by the scale \(S\).
The mean exit time tends to zero too, by integrating
\((m_0 u')'=-2m_0/\kappa\) with zero boundary data. The chart on
the protected compact is the identity up to \(O(h)\) with derivatives.
The compact comparison and continuity of \(E\) give the wall values
on sending \(h\) to zero second. The enclosing return contributes
the full subset, hence the factor \(\omega\).

Averaging the two laws in the open chamber gives
\begin{equation}\label{analytic:free}
 0=\tfrac\kappa2 m_0^{-1}(m_0 Q_x)_x+
   \tfrac\kappa8 Q_{yy}+\sum_j V_j\cdot\nabla_{p_j} Q+D_p Q .
\end{equation}
Indeed the two angular drifts for the active and passive ends in
the first law are \((\kappa-6)\cot(x/2)/2\) and \(-\cot(x/2)\).
In the mean the midpoint drift and mixed second derivative cancel.
Work first on interior angular patches, where one can extend the
drifts smoothly and use the adjoint on test densities up to exit.
The exit from a larger interior patch in time \(h\) has probability
\(o(h)\) by the bounded stopped drifts and Brownian tails.
For the mark terms transport a smooth compactly supported density
with the primary derivatives before taking the short-time limit.

For such a mark density \(\varphi\) write
\(q_\varphi=\int Q\varphi\,\dd p\) and \(E_\varphi=\int E\varphi\,\dd p\).
Every fixed number of \(y\)-derivatives is bounded uniformly in \(x\)
by rotating the test. The coefficients at the marks are smooth up
to the ends. Thus \((m_0 q_{\varphi,x})'=m_0 O_\varphi(1)\).
Two integrations, using \(m_0\asymp x^{2b}\) near zero, give
\[
 q_\varphi(x,y)=E_\varphi+c_\varphi(y)S(x)+O_\varphi(x^2).
\]
The flux coefficient is smooth in \(y\), as follows by recovering
the integration constants from two interior interval averages and
rotating the test. The analogous expansion holds at the other end.

Average the launch identity over a uniform launch angle. Until the
first enclosing return \(\tau\), changing this angle translates the
reference midpoint \(Y_h\) and preserves the gap \(X_h\). Push
\(\varphi\) forward by the actual chart first. The weighted density
changes by \(O_\varphi(h)\) in \(L^1\) pathwise, by the interior
chart bound. This avoids conditioning the marks on a terminal angle.
For \(Z_h=\sin^2(X_{h\wedge\tau}/4)\) stopped at the far wall,
the drift before stopping is
\((\kappa/8)(1-\delta)(1-2Z_h)\), and that of its square is
\(O(Z_h)\). Starting at zero gives
\[
 \mathbb E Z_h\sim (\kappa/8)(1-\delta)h,\qquad
 \mathbb E Z_h^2=O(h^2),\qquad
 \mathbb P(\tau\le h)=O(h^2),
\]
since \(Z_h=1\) on the hit. The second moment inequality gives a
positive lower bound on \(\mathbb P(Z_h\ge c h,\tau>h)\). Hence
\[
 \mathbb E[\id_{\{\tau>h\}} S(X_h)]\gtrsim h^\delta,\qquad
 \mathbb E[\id_{\{\tau>h\}} X_h^2]=O(h).
\]
By boundedness the remainder estimate \(O_\varphi(x^2)\) may be
used also away from zero. Insert the expansion into the launch
identity, bounding the hit by the compact comparison. Canceling
\(E_\varphi\) shows
\(\int c_\varphi(y)\,\dd y=0\).

To recover every mode, for a small disk automorphism \(g\) write
\(\varphi_g\) for the pushforward of
\(\varphi(p)\prod_j |g'(p_j)|^d\,\dd p\) under \(p\mapsto gp\).
Its support is still in the free patch. Disk covariance gives
\[
 q_\varphi(x,y)
 =q_{\varphi_g}\big(g(a)-g(b'),(g(a)+g(b'))/2\big),
\]
using the boundary lift of \(g\) on angles. The new gap is
\(g'(y)x+O(x^3)\) and midpoint \(g(y)+O(x^2)\). Comparison of
the coefficients of \(S(x)\sim C x^\sigma\) yields
\[
 c_\varphi(y)=g'(y)^\sigma c_{\varphi_g}(g(y)),\qquad
 \int c_\varphi(y)g'(y)^{1-\sigma}\,\dd y=0 .
\]
Take \(g(u)=\phi_w(u)=(u-w)/(1-\bar w u)\). Removing the constant
numerator leaves
\((1-w e^{-\ii y})^{-2b}(1-\bar w e^{\ii y})^{-2b}\).
The pure powers of \(w\) and of \(\bar w\) isolate each Fourier
coefficient, with nonzero factors \((2b)_j/j!\) since \(\kappa>4\).
Uniqueness of the real analytic expansion proves \(c_\varphi=0\).
For \(|\omega|=1\) reversal takes \((x,y)\) to
\((2\pi-x,y+\pi)\) and multiplies the value by \(\omega\),
giving the other reflecting condition.

Finally mollify \(p_1\) radially about zero at radius \(r\), independently
of a fixed test of the other marks. Rotation differentiates only
the fixed test. In the divergence in \(p_1\) the one derivative of
the mollifier is multiplied by \(V_1=O(|p_1|)\), at bounded \(L^1\)
cost. The remainder \(O_\varphi(x^2)\) at a reflecting wall is
therefore uniform in \(r\). Take \(r\downarrow0\) first by interior
continuity and the compact bound. In the interior equation the
divergence integrates to zero against the value frozen at \(p_1=0\),
and the error vanishes by continuity. The direction of the second
mark is still free. For direction \(\alpha\) and absolute midpoint
\(y\), use the density \(\psi(T,y-\alpha,w)/J\) in the remaining
mark variables, where \(T,w\) are the depth and shapes defined
below and \(J\) is the volume Jacobian from \(T,\alpha,w\) to
those marks. The Jacobian is nonsingular on compact positive-scale
patches. Integrating in \(y\) now realizes arbitrary smooth tests
in the relative midpoint, proving the asserted tangential conditions.
\end{proof}

\subsection{The equation in grouped coordinates}

At every branching vertex choose a representative leaf in each group
recursively, retaining one of them to represent the vertex. In the
incoming disk pin this leaf and one in a different group at \(0,R\)
with \(R=e^{-T}\). Write \(p_j=R u_j\), \(u_1=0,u_2=1\).
Use as coordinates the differences from a vertex representative to
the other representatives there, divided in \(u\)-units by the
product \(s\) of the additional radial ratios down to that vertex.
Absorb fixed similarities and phases in the differences. Omitting
the pinned difference leaves \(m-2\) complex coordinates, whose real
components we denote by \(w\). Positions are sums along paths. At
positive real ratios this change in the remaining positions is
triangular and invertible. The ratios are held fixed under transport.

Set \(P+\ii I=K(R)\), \(M=D_p-mdP\) and
\(b_0(u)=u[K(Ru)-K(R)]\). A difference \(v=(u'-u)/s\) has velocity
\begin{equation}\label{analytic:difference}
 \frac{b_0(u')-b_0(u)}s
   =v\int_0^1 b_0'(u+\lambda s v)\,\dd\lambda .
\end{equation}
Denote all the real components of these velocities by \(B_w\).
In complexifying real coordinates continue the reflected series
independently, using the \emph{same} radial exponential in both
systems. Reconstructed coordinates are polynomial in the additional
ratios, with bounded coefficients on enlarged patches. Thus \(B_w\),
\(M\), \(I\) and \(P-1\), with all fixed shape derivatives, cost
\(O(e^{-\Re T})\) there for \(\Re T\) large. The same divided
difference identity with a chart in place of \(b_0\) will control
changes of shape without inverse powers of any small ratio.

Write \(F_n\) for the disk value including \(R^{md}\) and the
primary powers for all descendant edges. Suppress the matching and
row indices, writing \(h_n\) for the corresponding angular weight
of Section~\ref{sec:heat}. For \(n\ge4\), \(U_n=h_n F_n\) satisfies
\begin{equation}\label{analytic:transport}
 P\partial_T U_n=-H_n U_n-I\sum_i\partial_{\theta_i}U_n+
 M U_n+B_w\cdot\partial_w U_n+\mathcal B_n U_{n-2}.
\end{equation}
Here \(\mathcal B_n\) is the sum of the actual paired fluxes,
with the appropriate residual test in each slot. In particular
the oriented bit inserted is zero for collapse of the closing arc
and one for collapse of its complement. At \(n=2\) use the character
\(F_2\) itself in place of \(U_n\), omit the flux source, replace
the common derivative by \(\partial_y\), and use
\[
 A_c=-\tfrac\kappa2 m_0^{-1}\partial_x m_0\partial_x
           -\tfrac\kappa8\partial_y^2
 \quad\text{on } L^2(m_0\,\dd x\,\dd y)
\]
in place of \(H_n\). Supply \(h_2 F_2\), with the requisite change
of orientation and character expansion, to the four-tip equation.

Here are details justifying the weak equation. Apply the bounded
first-loss law with the smoothed cutoff still in place. Pair the
initial angles with \(h_n v\,\dd\nu_n\), \(v\) a bounded
eigenpolynomial. This cancels the denominator of the survival and
exit kernels. At duration \(s\) the absolute surviving density with
respect to \(h_n\,\dd\nu_n\) is dominated by \(e^{-sH_n}|v|\).
For exit in a slot \(i\) at \(\tau\le s\) the bound relative to the
lower \(h_{n-2}\,\dd\nu_{n-2}\,\dd\tau\) is
\(\|v\|_\infty\mathcal B_{n,i}^*e^{-\tau H_n}1\).
Its angular \(L^2\) norm is bounded down to time zero at fixed \(n\)
by the trace bound of Section~\ref{sec:heat}. Pair each bound
with the corresponding \(h/\pi\) from the compact comparison of
Section~\ref{sec:marks}. This removes the cutoff at fixed \(s\)
and fixed positive real separations.

Transport a smooth free mark density \(\psi\) with its primary
factors. At exit its change is \(O(s)\) uniformly on a fixed larger
compact and so contributes \(O(s^2)\) after time integration.
The unchanged part divided by \(s\) gives the sum of all paired
traces by continuity on the spectral core. On survival the density
correction divided by \(s\) is bounded with compact support and
converges in probability at each interior start to
\(-\operatorname{div}_p(V\psi)+D_p\psi\) by the equal-speed interior
law. Approximation of the terminal value after multiplication by
\(h_n\) in angular and mark \(L^2\) by bounded continuous functions
is valid uniformly as \(s\downarrow0\) by the survival bound.
The unchanged survivor term differentiates to \(-H_n\) on tests.
Pin as in Lemma~\ref{analytic:wall}, using the same divergence
estimate against the integrable angular comparison. The second
mark has logarithmic velocity \(P+\ii I\), so the depth decreases
at speed \(P\) and the compensating rotation has speed \(-I\).
Restoring the incoming normalization contributes \(-mdP\),
while the other powers are fixed. This proves
\eqref{analytic:transport}. For two tips the identical coordinate
change applies to \eqref{analytic:free}. On the Jacobi and circle
core of Section~\ref{sec:heat} the boundary terms vanish, since
at a reflecting end both weighted fluxes vanish and at a Dirichlet
end both values vanish with bounded weighted flux. Thus the cap
equation holds on the graph domain by approximation.

\subsection{A centered evolution followed by displacement}

We state the estimate in a form that can be iterated. Let \(M_*\ge1\)
be a bound depending on the descendant depths only. Suppose that
for every sufficiently large real \(T\), on fixed enlarged grouped
shape disks the initial data for all residual unit tests are
holomorphic in \(w\) and the allowed descendant parameters with
angular norm at most
\begin{equation}\label{analytic:initial}
 C M_* \exp(Cn^2+CT).
\end{equation}
Use \(U_n\) in \(L^2(\nu_n)\) and the character \(F_2\) in the cap
space. At a terminal vertex this is exactly the separated estimate
of Section~\ref{sec:marks} after restoring the powers of \(R\).
We shall obtain it at other vertices from the following lemma.

\begin{lemma}[Two successive evolutions]\label{analytic:restart}
Under \eqref{analytic:initial}, at depth \(z=X+\ii Y\) with
\(X>T_0+2\log(2+|Y|)\), the angular values extend jointly on
smaller shape disks, also allowing common rotation and displacement
on fixed small disks. In the respective angular norms the bound is
\[
 C M_*\exp(Cn^2+CX)(1+|Y|)^{n/2+1},\qquad n\ge2.
\]
It holds for the angular norm of the pointwise supremum over smaller
local parameter disks. The centered empty value has the two-tip bound.
\end{lemma}

\begin{proof}
Write \(H=H_n\) or \(A_c\) and denote the angular space by \(\mathcal H\).
Give \(\mathcal G=\operatorname{Dom} H\) the norm
\(\|(1+H)v\|_{\mathcal H}\). Take the dual in the bilinear angular
pairing. Along \(T+vZ\), \(0\le v\le1\), use the common angular map
\(g_v=\operatorname{Rot}_{v\xi}\phi_{v\zeta}\) at every count.
The two real components of \(\zeta\) are complexified. Divide
\eqref{analytic:transport} by \(P\) first, then transform the unknown
as a density, \(U\mapsto J_{\nu_n} U(g_v\theta)\), using the
Jacobian relative to \(\nu_n\). For the cap use \(J_{m_0}\)
relative to its own measure. For real maps this is inverse composition
on tests. For nonreal parameters continue the coefficients of the
transformed equation.

In \(\mathcal X=L^2([0,1],\mathcal H)\) and
\(\mathcal Y=L^2([0,1],\mathcal G^*)\) the equation for the
transformed unknown \(u_n\) has the form
\begin{align}
 (\partial_v+ZH)u_n
 &=\mathcal R u_n+Z (P^{-1}B_w)^{g_v}\cdot\partial_w u_n
                      + Z\mathcal C_n u_{n-2},\label{analytic:path}\\
 \|\mathcal R\|_{\mathcal X\to\mathcal Y}
 &\le C\big[|Z|(e^{-\Re T}+|\zeta|)+|\xi|+|\zeta|\big],
 \qquad \|\mathcal C_n\|\le e^{Cn} .\notag
\end{align}
The superscript \(g_v\) denotes evaluation at the transformed
angles. The last norm goes from the maximum of the lower \(\mathcal X\)
norms to \(\mathcal Y\), with no such term for the cap.
We spell out the use of the graph estimates of Section~\ref{sec:heat}.
The deviations \(P^{-1}-1,P^{-1}I,P^{-1}M\) are smooth symmetric
functions through the diagonals. First and diagonal second angular
derivatives are \(O(e^{-\Re T}/n)\) by the empirical average in \(K\).
First derivative differences gain the corresponding chord distance,
so pairing the cotangents gives \(O(e^{-\Re T})\) after division by
\(n\). At two tips the normal multiplier derivative vanishes at
both walls by symmetry. Thus the graph multiplier bounds apply.
The moving test velocity is
\(-\sum_i(\partial_v g_v/g'_v)(\theta_i)\partial_{\theta_i}\),
with graph cost \(C(|\xi|+|\zeta|)\). The common displacement
changes the test generator by \(O(|\zeta|)\) relative to the graph.
In a transformed slot the surviving Jacobian is already in the
lower density, leaving the trace cost \(e^{Cn}\).
In particular if \(G\) is the map on gap and midpoint, the
two-tip input on the \emph{entire} path is
\[
 \frac{J_{\nu_2}}{J_{m_0}}\,
 \frac{h_2(G)}{h_2}\,h_2 u_2 .
\]
The ratios are bounded holomorphic multipliers and \(h_2^2\dd\nu_2\)
is a fixed multiple of the cap measure. All these estimates use
bilinear transposes on the unknown. Since \(g_v\) is independent
of \(w\), the shape derivative term takes values in
\(\mathcal X\) itself at a loss of shape radius.

Weight both norms by \(e^{-Lv}\), \(L\ge0\).
Let \(\mathcal K\) be convolution from zero initial data by
\(e^{-vZH}\), \(1/2<\Re Z<4\). At eigenvalue \(\lambda\ge0\)
the weighted kernel has integral at most
\(\min(1,(L+\lambda\Re Z)^{-1})\), with value one allowed at
\(L=\lambda=0\). Multiplying by \(1+\lambda\) for the dual graph
cost and using the spectral decomposition gives
\[
 \|\mathcal K\|_{\mathcal Y\to\mathcal X}\le3,\qquad
 \|\mathcal K\|_{\mathcal X\to\mathcal X}\le L^{-1}\quad(L>0).
\]
Require the bound for \(\mathcal R\) in \eqref{analytic:path}
to be less than \(1/6\). Then \((1-\mathcal K\mathcal R)^{-1}\)
has norm at most two in every weight. Apply this inverse on the
left of the free initial evolution and of each of the two remaining
integral terms. A deletion costs \(C|Z|e^{Cn}\). A shape derivative
between disks of radii \(\rho>\rho'\) costs
\[
 \frac{C|Z|e^{-\Re T}}{L(\rho-\rho')}
\]
by Cauchy's estimate and the second convolution bound.

Iterate in the order of shape differentiations and deletions.
For \(j>0\) differentiations take \(L=j\) throughout and divide
a fixed available radius loss equally among the \(j\) steps.
The factor \(j\) per differentiation cancels. Undoing the weight
once costs \(e^j\). Use \(L=0\) if \(j=0\). There are at most
\(2^{j+\ell}\) orderings with \(\ell\le n/2-1\) deletions.
The deletion counts decrease by two, so their sum is \(O(n^2)\).
Each term ends at just one initial datum and incurs \(M_*\) once.
Taking \(|Z|e^{-\Re T}\) sufficiently small independently of \(n\)
now gives normal convergence on smaller disks, with
\begin{equation}\label{analytic:integral}
 \|u_n\|_{\mathcal X}\le C M_*
       e^{Cn^2+C\Re T}(1+|Z|)^{n/2-1}.
\end{equation}
The convergent convolutions are holomorphic, as is seen first on
finite spectral projections and then by the local bounds.
For uniqueness with zero initial data induct in the count.
With the lower term zero, iterating just the shape derivative
with one further fixed radius loss bounds the difference by a
geometric tail tending to zero.

For real parameters at fixed positive ratios the weak equations
give absolute continuity in the dual graph space on smaller shape
disks. Indeed the right side of \eqref{analytic:path}, including
the generator moved to the right, is integrable there by
\eqref{analytic:initial} and Cauchy's estimate. Interior continuity
identifies the initial weak trace, by truncating angular tests to
interior compacts and using the locally uniform angular bound on
the discarded part. Pairing with spectral modes gives the same
variation formula, first at real shapes and then on the smaller
disks by holomorphy. Uniqueness therefore identifies the constructed
solution with the real one.

Integration gives a holomorphic endpoint initially in the dual
graph space. For the first step take \(\xi=\zeta=0\). The endpoint
with duration \(vZ\) is the value at fraction \(v\) by real
identification and analytic uniqueness wherever both are defined.
Take a fixed small disk about \(Z\) inside the bounds above, leaving
slack in the smallness condition. For
\(1-c_1/(1+|Z|)<v<1\) its dilate by \(v\) covers a fixed smaller
disk about \(Z\). Apply submean to squared norms on finite spectral
projections and average over this interval of \(v\).
By \eqref{analytic:integral} the cost in squared norm is at most
\(C(1+|Z|)\) times the squared integrated bound. Exhausting the
projections gives a locally bounded, hence holomorphic, angular
\(\mathcal H\) endpoint.

Restart all counts there with anchor \(T+Z\) and duration \(W\)
in a small fixed disk about \(3/2\). Only on this step use \(\xi,\zeta\).
The bound on the perturbation now involves \((1+|W|)|\zeta|\),
so their disks are fixed. Apply the same iteration with the remaining
shape margin. Its initial datum has count at most \(n\), and the
extra power of \(1+|W|\) is absorbed in the count constant.
Repeat submean in \(W,\xi,\zeta\), holding \(Z\) fixed. The interval
of \(v\) near one has fixed length this time. Undo the density
Jacobians and the weight ratio \(h_n(g_1\theta)/h_n(\theta)\)
once at the end, at cost \(e^{Cn^2}\) by Section~\ref{sec:heat}.
Thus we control \(h_n(\theta)F_n(T+Z+W,g_1\theta,w)\) or the
corresponding cap value. On smaller disks the Cauchy series bounds
the angular norm of the pointwise parameter supremum by summing the
geometric radius ratios. The same reasoning gives local holomorphy
with passive parameters present.

On the real rectangles the endpoint depends on \(Z,W\) through
their sum. The difference of the two partial derivatives vanishes
by continuation. Choose convex conjugation-invariant duration
domains, a vertical strip about \(\Re Z=3/2\) truncated with slack
in \(|Z|e^{-T}\), and the disk for \(W\). The fibers of addition
are connected. Sum domains at different real anchors have connected
overlaps meeting the real axis whenever nonempty. They give one
function by uniqueness. Setting \(T=X-3\), \(Z=3/2+\ii Y\) and
\(W=3/2\) gives the asserted domain with room for fixed endpoint
disks after increasing \(T_0\).

For the empty value take the corresponding two-tip character at
zero displacement and rotation. There
\[
 A_c F_2=-P\partial_W F_2-I\partial_\xi F_2+
                 M F_2+B_w\cdot\partial_w F_2
\]
first in the dual graph space by the real equation and then by
continuation. All three differentiations, including the shape
derivative, have fixed Cauchy radii, so the right side lies in
the angular Hilbert space with the same bound up to constants.
Testing eigenmodes puts \(F_2\) in the graph domain.
Since \(\int_0^{2\pi}m_0^{-1}<\infty\), weighted Cauchy--Schwarz
between an interior slice and zero, averaged over the interior
slice, controls the \(L^2_y\) trace by the form norm. Its mean
gives the empty value by Lemma~\ref{analytic:wall} and real
uniqueness. This applies also to an initially empty state.
\end{proof}

\subsection{Returning to the physical charts}

Use a buffered hole of exterior depth \(D\), in outer units, and
run the one-unit real smoothing of Sections~\ref{sec:heat}
and~\ref{sec:marks} at a fixed reference, stopping at exhaustion.
The reference need not be a mark. The law of the chart and angular
history is independent of the free positions in the protected ball.
The composite chart \(f\) to the disk fixes the reference zero and
has positive derivative there. The protected ball and the outer rim
bound the initial conformal radius below and above even with no
incoming chord. There is at most one unit of further logarithmic
loss. Thus for fixed \(D\) distortion gives uniform Taylor bounds
and a derivative bounded away from zero near the reference.

Let the incoming positions be \(a_j=c_0+e^{-z}u_j\), where \(c_0\)
varies in a small disk about the reference. Here the \(u_j\) are
in the original grouped shapes, before pinning. On the real slice
put
\[
 p_j=f(a_j),\quad \zeta=p_1,\quad q_j=\phi_\zeta(p_j),\quad
 T'=-\log|q_2|,\quad \xi=-\arg q_2 .
\]
The rotated centered positions have ratios \(q_j/q_2\).
Factoring \(q_2=e^{-z}L_+\) gives
\[
 L_+=\frac{f'(c_0)(u_2-u_1)}{1-|f(c_0)|^2}
                    +O_D(e^{-\Re z}).
\]
The leading coefficient is bounded above and away from zero on
the real patches by separation and distortion. In the reflected
system write \(q_2^{\rm ref}=e^{-z}L_-\) with the \emph{same}
exponential. Take local logs of the remaining factors, conjugate
on the real slice, so that
\[
 T'=z-\tfrac12(\log L_++\log L_-),\qquad
 \xi=-\frac{\log L_+-\log L_-}{2\ii}.
\]
In particular the rotation has no drift proportional to \(\Im z\).
For a deeper difference use \eqref{analytic:difference} with
the composite chart in place of \(b_0\) before dividing by \(L_+\)
or \(L_-\). After removal of the leading similarity, every grouped
coordinate differs from its limiting one by \(O_D(e^{-\Re z})\).
The primary factor per mark converting the normalized centered
answer to outer units is
\[
 \left(\frac{e^{-z}|f'(a_j)|\,|\phi_\zeta'(p_j)|}{|q_2|}\right)^d
\]
on real data. Its continuation is bounded by the same factorization,
using local logs for nonzero derivative factors. Descendant powers
have been left unchanged.

Choose the center margin after \(D\), then increase the depth
threshold to fit the fixed disks of Lemma~\ref{analytic:restart}.
A bounded range of shifts in \(T'\) is covered by finitely many
endpoint disks locally at each \(z\), with the number depending
only on \(D\) and the patches. Cover leading rotations by finitely
many \emph{fixed} rotations, conjugating the displacement by each
rotation too. These shifts preserve \(h_n,\nu_n\) and the cap
measure. Use the angular norm of the pointwise parameter supremum
on this cover before averaging over the joint chart and angles.

Indeed, starting at \(N\) tips, the positive-count marginal after
smoothing on a history at \(n\) tips is
\(h_n p_n\,\dd\nu_n\), with \(\sum\|p_n\|_2\le e^{CN^2}\)
over histories by Section~\ref{sec:heat}. A single \(h_n\)
cancels, using \(h_2^2\dd\nu_2\) for the cap. Cauchy--Schwarz
and the empty bound now give for the physical functional
\begin{equation}\label{analytic:physical}
 C_D M_*\exp(CN^2+CX)(1+|Y|)^{N/2+2},\qquad z=X+\ii Y .
\end{equation}
The coefficient of \(N^2\) is fixed \emph{before} \(D\).
A bounded \(D\)-dependent imaginary shift can cost at most an
additional \(C_D^N\), absorbed in \(e^{N^2}\) and a new prefactor.
All estimates hold on smaller joint neighborhoods and locally
dominate the holomorphic integrals. For real identification one
may take a countable dense set of the endpoint parameters and
use interior continuity to obtain agreement for all the parameters
off a single angular null set. Equivalently, test first in all
free marks. At fixed positive ratios the frame change with both
anchors restored is a local diffeomorphism. For each stopped chart
the map from free marks to disk marks has nonzero Jacobian, so
Fubini and the angular marginal discard exceptional sets even for
correlated charts and angles. Real continuity then identifies the
pinned values.

\subsection{Induction and the product domain}

\begin{proof}[Proof of Proposition~\ref{analytic:domain}]
First take all surviving depths large. We prove
\eqref{analytic:initial} up the tree, with \(M_*\) a product of
weights as in \eqref{analytic:growth} over the strict descendant
edges. Start with the separated estimate of
Section~\ref{sec:marks} and apply Lemma~\ref{analytic:restart}
and \eqref{analytic:physical} even at the terminal branching
vertices. A child consisting of a lone mark instead uses the
one-mark operator of Section~\ref{sec:marks}, of cost
\(C_D e^{C N^2}\) in outer units.

Fix a parent at real incoming scale \(R=e^{-T}\). In the
unconditioned disk take disjoint buffered holes of outer sizes
comparable to \(R\) at the nominal group centers. Use enlarged
compact sets with slack and place descendants inside the protected
balls. Hold the geometry fixed for the small shape motions.
Each group in its outer units has a free center displacement
and a grouped configuration multiplied by its own incoming ratio,
with the fixed slopes and phases included. At attained parent
starts the real coarse-cut identity of Section~\ref{sec:marks}
applies first at fixed positive scales. In particular the
singleton limits have already been identified by conditioning
down from the finer singleton holes. No bound uniform over
conditional child matchings is needed for that limit.

Keep the actual joint matching law and the indicator of the original
parent matching \(a\). Given the retained data and matchings,
contract the continued child functionals on the formal product.
The section argument above gives the product bound. Each descendant
weight occurs once. The parent \(R^d\) at each mark cancels the
chart cost \(R^{-d}\) in passing to the child's outer units, leaving
its frame powers. The singleton constants cancel once per leaf
under the real identity. Drop the matching indicator only for the
absolute bound, dividing once by the parent probability
\(\pi_{a|b}\) for the chosen exterior pattern \(b\).

For \(K\) the maximum child tip count the unconditioned tail
is at most \(C_D e^{-c_2 D K^2}\) by a union bound on the individual
traversal estimates. Choose \(D\) after the quadratic costs \(C_i\)
in \eqref{analytic:physical} are fixed, so that
\(\alpha=c_2D-\sum_i C_i>0\). For
\(L=\sum_i\log(2+|\Im z_i|)\) over the incoming child edges, the
count-dependent exponent is bounded by
\[
 -\alpha K^2+(K/2+2)L
 \le -\tfrac12\alpha K^2+L^2/(8\alpha)+2L .
\]
The sum over \(K\) converges normally, and \(L^2\) is controlled
by a fixed multiple of the sum of squared logarithms. This step
uses no independence of the counts. We obtain the grouped
estimate divided by \(\pi_{a|b}\) on fixed small shape disks.
Choose the displacement margins and late thresholds with this
\(D\). Multiplying by \(h_a\) and using the angular matching bound
of Section~\ref{sec:heat} gives \eqref{analytic:initial}.
To extend from the dense attained starts at fixed count,
use local positivity of \(\pi_{a|b}\), normal families and
uniqueness on the real open patches by interior continuity.
The extensions are measurable by the same uniqueness, and the
angular majorant gives Hilbert-space holomorphy. This extends
scalar bounds without assigning a conditional history to a
prescribed unrealized start. Applying the two evolutions at this
vertex closes the induction. At the plane root repeat the
contraction without a matching denominator, retaining the plane
conversion constant and all fixed frame factors. For a single
plane pair use its explicit two-point value.

It remains to allow finite and large depths in arbitrary combinations.
Near a point of the real compactification \([0,\infty]^h\) of the
\(h\) depths, merge the finite edges. This preserves the bipartitions
of the retained edges and the branching condition. Varying finite
depths and chart data near the given real point moves the resulting
separated centers and slopes holomorphically. Before normalizing
by any actual anchor difference use the polynomial path sums in
the prescribed radial ratios. At the first separating vertex the
remaining leading difference is nonzero by the strict buffers.
After removing the common scales in both reflected systems the
local divisions, logs and frame powers thus have holomorphic
branches on smaller patches. With no infinite edge use the separated
plane estimate of Section~\ref{sec:marks} directly.

Take a finite subcover by smaller real product boxes with slack,
also covering the compact real chart data. In each late slot take
its real tail sufficiently far beyond the corresponding threshold
to allow a small tube about that tail. Choose \(\epsilon\) smaller
than the resulting finite margins and \(A_0\) larger than all late
thresholds. To cover a product point, assign each slot in the
indented region to infinity and every other slot to the nearest
point of the nonnegative real ray. A box covering this assignment
supplies the desired extension. For gluing, finite disks centered
on the ray and late indented regions have intersections retracting
vertically to their real intervals, which meet the positive ray
in an open interval whenever the intersection is nonempty. Use
real-centered parameter boxes in local coordinates and finite
lifts of the twist tori. Uniqueness on real products identifies
all overlaps, including changes of anchor and local log branch.
This proves \eqref{analytic:growth} with uniform constants by the
finite cover. Decreasing \(\epsilon\) and increasing \(A_0\)
leaves fixed Cauchy radii since the indentation function is
Lipschitz. The weights change by a bounded factor on these disks,
giving all the derivative bounds.
\end{proof}

For use in Section~\ref{sec:crossing}, the same majorant with
increased \(C\) absorbs any fixed polynomial in inverse pair
differences and inverse path slopes, and all their fixed derivatives
on separated supports. Indeed factor a pair difference at its first
separating vertex. The residual is bounded away from zero in both
systems even for arbitrary rotations of the shrunken slots, since
\(|e^{-z_e}|\le e^\epsilon\) and the clearances are strict.
Each inverse common path factor costs at most a constant times
\(\exp(\sum_e(\Re z_e)_+)\). Shrink the complex chart neighborhoods
and use Cauchy again. This observation applies to the coefficients
of finite differential operators on the completed scalar. The
passage to spectral windows requires the real finite expansions
as well.

\section{A positive norm from two connected pairs}\label{sec:thermal}

Fix \(1<q<4\) and write \(H=3t/2-1\). We will normalize a scalar
coefficient of the exact private pair using a covariance. The two
observables differ. In the covariance both pairs have to connect, so
their clusters may coincide. We shall see that the term with coincident
clusters has no scalar coefficient at order \(H\).

Use a pair at \(x\pm u/2\), in one block private to these two marks,
and multiply its density by \(|u|^{2d}\). Write \(E(x)\) for the
coefficient of \(|u|^H\) at spin zero and logarithmic degree zero,
in the physical displacement coordinate \(u\). Coefficients are
tested at separated centers. In particular, when the order is free
of logarithms we can put \(u=r v\), integrate in \(v\) against a
smooth radial test on an annulus and divide the \(r^H\) coefficient
by the test's \(H\)-moment. We use the finite expansions of
Sections~\ref{sec:packets} and~\ref{sec:shell}.

\begin{proposition}[Private pair normalization]\label{thermal:norm}
There is a real \(K=K(q)>0\) such that
\begin{align}
 \ip{E(x)\sigma(z)\sigma(w)}
   &=K\frac{|z-w|^{H-2d}}{|x-z|^H|x-w|^H},\label{thermal:three}\\
 \ip{E(x)E(y)}&=K|x-y|^{-2H}.\label{thermal:two}
\end{align}
The two ordinary marks denoted by \(\sigma\) form a single block
separate from the first pair. There are no positive logarithmic
powers at the scalar order \(H\) in this four-mark extraction.
\end{proposition}

The input that fixes the sign will be an average over two bands at
each scale. This allows us to count sites after exposing open paths.
We first give a local estimate for how many sites this procedure
finds. We then carry the effect of a change of boundary wiring across
the gap and separate the change of the observable from the change of
law. A pointwise upper bound will suffice to project the average to
spin zero.

\subsection{Lattice estimates and sites attached to a crossing}

Write \(\Lambda_L\) for the square of radius \(L\) in the maximum
norm. In lattice units let \(\pi(L)\) denote the plane one-arm
probability to that radius, and \(a_4(l,L)\) the plane alternating
four-arm probability. Set
\[
 \Delta(l,L)=\phi^1_{\Lambda_L}[\mathcal C(\Lambda_l)]
              -\phi^0_{\Lambda_L}[\mathcal C(\Lambda_l)]
\]
for the difference of wired and free horizontal crossing probabilities
at criticality \cite[Definition~1.5, (1.13)]{DM}. Lengths on the
lattice are rounded, with slack in all fixed buffers.
In this section comparison constants may depend on \(q\) and on the
fixed shapes and buffers. We use the following estimates for \(2l\le L\)
and some \(\delta>0\),
\begin{align}
 a_4(l,L)&\lesssim (l/L)^\delta\Delta(l,L),\label{thermal:gain}\\
 |\operatorname{Cov}(\id_U,\id_V)|
   &\lesssim \phi(U)\phi(V)\Delta(l,L).\label{thermal:mix}
\end{align}
In \eqref{thermal:mix} the events use edges inside \(\Lambda_l\)
and outside \(\Lambda_L\), respectively, in the plane. These estimates
follow from \cite[Theorem~1.6(iv),(v), (1.17), (1.18), (4.32)]{DM}
and arm quasi-multiplicativity \cite[Proposition~6.3]{DMT}.
We use quasi-multiplicativity and fixed-factor changes for \(\Delta\)
as in \cite[Theorem~1.6(ii), Corollary~4.12, (4.17), (4.24)]{DM}.
For buffered crossings, one-arm estimates and comparison of interior
events under arbitrary boundary conditions we use
\cite[Theorem~2.1, Propositions~2.2, 2.3, 2.9]{DM}
and \cite[(2.4)]{DMT}. In particular one may compare the probability
of any event in a box with its plane probability if a sufficiently
large fixed enlargement is untouched. We take buffers this large
whenever using this comparison.

\begin{lemma}[Sites in a band]\label{thermal:band}
Let \(D\) be an open square annulus of fixed radii and
\(D'\Subset D\) a compact subannulus. Fix \(b_*>0\). In \(nD\)
let \(M(\gamma)\) count the sites connected to \(\gamma\) by open
paths in \(nD\). Then
\[
 \lim_{\lambda\downarrow0}\limsup_{n\to\infty}
 \phi\bigl[\exists\,\gamma\subset nD'\text{ simple open},
   \ \operatorname{diam}\gamma\ge b_* n,
   \ M(\gamma)<\lambda n^2\pi(n)\bigr]=0 .
\]
The same bound holds uniformly under boundary conditions outside
a sufficiently large fixed enlargement of the enclosing square.
\end{lemma}

\begin{proof}
The event is local, so it suffices to work in the plane. Rescale
by \(n^{-1}\). Choose finitely many horizontal and vertical lines
so that every path in question spans a fixed distance on both sides
of one line in the normal direction. Orient the path from the
negative to the positive side and use its last hit of that line
before reaching the chosen positive distance. Use the nearest lattice
lines. Cover their relevant parts by \(O(h^{-1})\) intervals of
length \(h\). At the hit there is an open crossing from one interval
to the other three sides of a half-square on the positive side,
centered at the interval midpoint and of radius \(\rho\). Choose
\(\rho\) fixed well below the span and the clearance to \(\partial D\),
then \(h\ll\rho\).

\emph{One fixed interval.}
Regard the interval and the union of the other three sides as the
terminal arcs of a quadrilateral. When there is a crossing take the
lowest one, choosing one of the two intervening boundary arcs as the
lower side. Reveal the chain and the lower side. To see that this
is a valid exploration, truncate crossings at the terminal arcs and
order them from the lower side, using exterior fans at the ends only
to order the paths. A competing crossing going below a given one
can be spliced with it at meetings to give a lower crossing on the
revealed side, by following the lower boundary of their union. Thus
the event of being lowest is decided there. At boundary contacts
keep the incident edges of the open upper side unexamined. The chain
wires its vertices in the remaining FK law. The fans add no wiring.

Except at arbitrarily small unconditional cost the chain stays a
fixed positive distance from a chosen point in the interior of the
upper boundary arc. Indeed approaching that point forces an arm
from a small ball to a fixed distance. Also, except at arbitrarily
small cost, the chain has a point at fixed positive distance from
the boundary of the quadrilateral. Otherwise a subpath runs a
fixed length along a straight boundary strip of vanishing width.
There are finitely many candidate stretches, even allowing turns at
the corners. Each has arbitrarily many disjoint buffered transverse
dual blockers with conditional probabilities bounded below by the
crossing estimate. These two exceptional probabilities are estimated
before conditioning on the chain.

A small disk just inside the chosen boundary point now lies on the
unexamined side. Join its center to the interior chain point by a
segment. By convexity the segment stays at positive clearance from
the boundary. Stop when its distance to the chain first decreases
to \(B\), a fixed small number below all these clearances. This gives
a disk of radius \(B\) in the unexamined side tangent to the chain at
a point \(p\), up to lattice rounding.

\emph{Attachment in one shell.}
Use shells about \(p\) with radii \(s/10\) and \(8s\), for \(s\ll B\).
At distance \(s\) along the inward disk normal put a ball of radius
a small fixed fraction of \(s\). It misses the chain. Work first
under free FK on the full shell. In a central subball count sites
with arms past a small circuit annulus around that subball, using
only the ball. With \(m=sn\) and this count denoted by \(X\),
\[
 \mathbb E X\gtrsim m^2\pi(m),\qquad
 \mathbb E X^2\lesssim m^4\pi(m)^2.
\]
Indeed choose the subball and arm length to leave a large fixed
buffer. Comparison gives the first bound. For two sites at lattice
distance \(l\) the disjoint short arms in separate boxes cost at most
\(C\pi(l\vee1)^2\), by conditioning outside the buffered boxes.
By \cite[Propositions~2.2 and~2.3]{DM} this is at most
\(C'\pi(m)^2m/(l\vee1)\), also an upper bound on the diagonal.
Summation gives the second bound.

Paley--Zygmund, positive association and the crossing estimates now
give a probability bounded below, uniformly in \(s\) for \(sn\)
large, of all the following events. The count exceeds a fixed
multiple of \(m^2\pi(m)\), an open circuit occurs in its annulus,
another surrounds \(p\) between \(2s\) and \(5s\), and an open
connector runs from the subball past the larger circuit, crossing
both. For the connector use a fixed chain of overlapping rectangles
in the shell. The large circuit must meet the exposed path, which
runs from \(p\) beyond the shell. Truncating at first contact gives
an attachment witness using only edges on the unexamined side up
to the wire.

This last increasing event transfers to the actual conditional law.
In the free full shell the deleted side can induce identifications
on the retained side only between vertices of the chain. These
vertices are already wired by the exploration. Comparison therefore
works even given all edges in the other shells. For \(k\) shells
with successive radii differing by factors greater than \(100\),
the failure probability is at most \((1-\eta_0)^k\) for some
\(\eta_0>0\). Choose \(k\) first. Each of these finitely many gains
is at least a positive constant times \(s^2 n^2\pi(n)\), by
monotonicity. We can thus take \(\lambda\) below the smallest gain
in units of \(n^2\pi(n)\).

\emph{From the lowest crossing to every path.}
If the original path and the lowest crossing belong to different
components in \(D\), there are three disjoint primal arms in the
annulus of radii \(2h,\rho/2\) about the interval midpoint. Two
come from the two halves of the simple path, the third from the
other component. Take proper traversals by last exit from the inner
square before first reaching the outer one. In each of the two
sectors adjacent to the third arm there is no primal join to its
neighbor, so quadrilateral duality gives a dual separator. Read
the cyclic order in this annulus, trimming the end collars with
fixed slack for lattice cuts. The five arms have order \(10101\),
even though two of the primal arms can belong to the same cluster.
The plane bound \cite[Proposition~6.6, (6.6)]{DMT} costs
\(O((h/\rho)^2)\) per interval. At fixed \(h\) take the lattice
limsup and then \(\lambda\downarrow0\) for the finite list of
lowest crossings. The remaining union bound is \(O(h/\rho^2)\),
which tends to zero.
\end{proof}

\subsection{Two separate wires}

We specify the parts of the flower construction that we use.
In the terminology of \cite[Definitions~3.1, 3.3, 3.5]{DM} an inner
flower on \(\Lambda_L\) contains that square and an outer flower
contains its exterior. Their boundary arcs, called petals, alternate
between primal and dual and meet at points of \(\partial\Lambda_L\).
For \(\eta\)-separation these endpoints have mutual distances greater
than \(\eta L\). The domain retains the dual-petal edges and omits the
primal-petal edges. Coherent wiring identifies the vertices of each
primal petal and leaves the dual interiors free. It may further group
primal petals. A coherent boosting pair consists of two ordered such
wirings, with some two primal petals separate below and joined above.

In a double four-petal flower between \(\Lambda_l\) and
\(\Lambda_{2l}\), explore interfaces in both directions from
\(\partial\Lambda_{\sqrt2 l}\) towards the two reference squares.
The remaining inner and outer flowers each have four petals
with \(1/2\)-separation. In the middle, numbering from a primal
petal, there are matching primal links at indices 1 and 3 and dual
links at 2 and 4. The exposed primal chains constituting the two
wires extend to the reference squares. This exploration and the
middle links use no completion in either remaining domain.

We need the particular event in the proof of
\cite[Theorem~3.6(i), pp.~28--30, (3.11)]{DM}. Fix a sufficiently
large dyadic \(M\). On a \(1/M\)-separated inner flower at \(8Ml\)
with separately wired petals, choose two primal petals. Take the
boost merging them, \(\eta=1/M\), \(R=4Ml\), and a regular square
quad at scale \(R\) with its four corners, containing
\(\Lambda_{\eta R}\). The cited event has probability bounded below
for this fixed \(M\). Retain the double flower between
\(\eta R/4=l\) and \(\eta R/2=2l\), and the following exterior
requirements. The two primal petals on its outer boundary connect
respectively to the two chosen petals, stay separate and touch no
other original primal petal there. The wiring induced on the remaining
inner flower is separate. These are physical links and exclusions.
They persist as an event of comparable probability under other
coherent groupings keeping the chosen petals in different blocks.
Indeed separation bounds the number of original petals, and each
identification multiplies unnormalized weights by a factor in
\([1/q,1]\). The exclusions prevent the new groups from connecting
the two wires through other original petals.

For a four-petal flower denote by \(0\) the separate wiring and by
\(+\) the joining of the two primal petals. Write \(J\) for a
connection between them through the remaining edges, always tested
using \(0\). The unnormalized weight ratio is \(1\) on \(J\) and
\(1/q\) off \(J\). Thus for the same bounded edge test \(U\) in
both laws,
\begin{equation}\label{thermal:tilt}
 \phi_+(U)-\phi_0(U)=
 \frac{(q-1)\operatorname{Cov}_0(U,\id_J)}
      {1+(q-1)\phi_0(J)} .
\end{equation}
For well-separated flowers,
\cite[Theorem~3.6, (3.6), (3.8)]{DM} gives a uniformly positive
difference on the left for a local crossing indicator. Inside, use
a regular square at half the reference scale. Outside, use a regular
square translated into the annulus of radii twice and four times
the reference scale. The covariance on the right is at most
\(\phi_0(J^c)\). Hence \(\phi_0(J^c)\gtrsim1\) and
\(\phi_+(J^c)\ge\phi_0(J^c)/q\). In the latter inequality the
artificial identification is excluded from the test of connection.

For an exterior flower this also works in sufficiently large finite
free boxes, with half the crossing gain. Indeed at a fixed lattice
scale the separate exterior law can be obtained by finite conditioning
at the hole, opening the petal chains and closing the other removed
edges. Critical uniqueness and absence of infinite clusters give
convergence of the local test and of connections between these finite
chains. The bounded tilt gives convergence for the joined law too.
There are only finitely many possible flowers in the fixed annulus.
We take the volume limit before changing scales.

\subsection{A lower bound for a band average}

Let \(a,N\) be large lattice lengths with \(b=8Ma\), \(4b<N\).
For nonnegative smooth compactly supported functions \(f,g\) on
ordered pairs set
\[
 F=a^{-4}\sum_{i,j} f(i/a,j/a)\id_{\{i\leftrightarrow j\}},
 \qquad
 G=N^{-4}\sum_{k,l} g(k/N,l/N)\id_{\{k\leftrightarrow l\}} .
\]
Use square-radius bands. Take \(f=1\) on the product of the bands
\((3,4)\) and \((9,10)\), and \(g=1\) on the product of
\((1.55,1.65)\) and \((1.78,1.88)\), with slack. Keep both supports
off the diagonal and the two coordinates of \(g\) away from zero.
Take
\[
 f(u,v)=\chi((u+v)/2)\psi(u-v)
\]
with Euclidean radial bumps \(\chi,\psi\). This is possible with
\(|u|,|v|<30\) and \(|u-v|>1\) on the support, since on the indicated
bands the midpoint norm is at most \(7\sqrt2\) and the displacement
norm lies between \(5\) and \(14\sqrt2\).

\begin{lemma}[Averaged covariance]\label{thermal:lower}
For all sufficiently large \(a\) and sufficiently small \(a/N\),
in the plane,
\begin{equation}\label{thermal:average}
 \operatorname{Cov}(F,G)\gtrsim \pi(a)^2\pi(N)^2\Delta(a,N).
\end{equation}
\end{lemma}

\begin{proof}
\emph{The outer bands.}
Prepare the double flower from \(N\) to \(2N\) by the cited
event with \(l=N\), starting from a square with alternating petal
data at \(8MN\). Keep only the middle exploration and its two
separate matching wires, alternating dual links and separated
boundaries. This event uses edges inside \(\Lambda_{3N}\).
By buffered comparison its probability is bounded below in a
sufficiently large free box, after dropping the artificial boundary
data. Here and below choose \(M\) large enough for all such buffers.

Explore the middle in this box and reveal the exterior, leaving
the inner flower untouched. Even given the inner completion the
exterior wiring at the hole can only be \(0\) or \(+\), so the
preceding bound gives a positive conditional probability of no
physical exterior join. Integrating over that completion leaves
a positive probability of histories with separate inner wiring.
Both \(g\)-bands lie entirely in the revealed region since the
remaining inner flower lies inside
\(\Lambda_{\sqrt2 N+O(1)}\). Each wire has a simple traversal
across a compact subband of each band.

Use Lemma~\ref{thermal:band} in the original box law before
restricting to these histories, with the threshold small enough
to lose at most half their probability. The within-band witnesses
are measurable at the stop. On the retained histories at least
a constant times \(N^2\pi(N)\) sites in the first band attach to
the first wire, and as many in the second to the second wire.
For each ordered pair so obtained the full connection indicator
is exactly \(\id_J\) in the remaining inner flower.

Write \(\mathcal F_\tau\) for the revealed data and \(B\) for
these good histories. Superscripts on \(F\) specify the wiring
used to test connection. We have
\[
 \operatorname{Cov}(F,G)
 \ge \mathbb E[\operatorname{Cov}(F,G\mid\mathcal F_\tau)]
 \gtrsim \pi(N)^2\mathbb E\bigl[\id_B
                   \operatorname{Cov}_0(F^0,\id_J)\bigr].
\]
Indeed, at each edge reveal the conditional mean of the product of
the two martingale increments is the conditional Bernoulli variance
times the product of the two open-minus-closed differences in
conditional means. Both differences are nonnegative by boundary
comparison, and distinct increments are orthogonal. This gives the
first inequality by total covariance. For the second, conditional
positive association allows us to retain just the indicated
\(G\)-summands on \(B\), whose total weight is \(\gtrsim\pi(N)^2\).
It remains to bound the last conditional covariance from below
on each good history.

\emph{The inner bands.}
Couple the \(0,+\) laws on this inner flower at \(N\) down to
radius \(b\). By \cite[Theorems~4.1(i) and~4.8, (4.13)]{DM}
the increasing decision tree succeeds with probability
\(\gtrsim\Delta(b,N)\). At the stop the conditional marginal laws
given both histories are the induced FK laws
\cite[Proposition~2.6]{DM}. Failure contributes a nonnegative
difference for the full connection tests by increasing completion.
On success the remaining inner flower on \(\Lambda_b\) is
\(1/2\)-separated. Its induced wirings bracket a coherent boosting
pair \(\alpha\le\beta\). Since all \(f\)-sites are inside the
untouched square, monotonicity in both edges and wiring bounds
the conditional gain below by
\(\phi_\beta(F^\beta)-\phi_\alpha(F^\alpha)\).

Choose two petals belonging to distinct \(\alpha\)-blocks merged
under \(\beta\). In the \(\alpha\)-sample apply the fixed-scale
construction at \(l=a\) with these choices. The remaining four-petal
inner flower has separate boundary conditions. With probability
bounded below there is no join in its completion, by
\eqref{thermal:tilt} and the crossing gain. Thus two physical paths
from radius \(2a\) to the chosen petals cross both \(f\)-bands
in distinct \(\alpha\)-components. Apply Lemma~\ref{thermal:band}
in the restored \(\alpha\)-law, with the buffer inside
\(\Lambda_b\), before imposing this fixed-probability event.
The exceptional probability can again be made smaller than half
the success bound. In particular the exceptional cost is paid
conditionally on successful transport to \(b\).

With probability bounded below there are consequently
\(\gtrsim a^2\pi(a)\) sites in each specified component in the
respective bands. On these same edges the additional identification
gives \(F^\beta-F^\alpha\gtrsim\pi(a)^2\). Changing the edge law
from \(\alpha\) to \(\beta\) can only increase the mean of
\(F^\beta\). This uses neither a dual of the grouping \(\alpha\)
nor a common realization of the small flower in the two samples.
Averaging over the decision tree gives
\[
 \phi_+(F^+)-\phi_0(F^0)
 \gtrsim\pi(a)^2\Delta(b,N)
 \gtrsim\pi(a)^2\Delta(a,N).
\]

\emph{Holding the observable fixed.}
The identity needed to apply \eqref{thermal:tilt} is
\[
 \phi_+(F^0)-\phi_0(F^0)
   =\bigl(\phi_+(F^+)-\phi_0(F^0)\bigr)-\phi_+(F^+-F^0).
\]
A pair whose test changes
has two distinct components reaching the petals before the extra
identification. It forces local arms from the two sites to a small
fraction of \(a\). In the annulus of radii \(C_0a,N/K_0\) take
proper traversals of the two components, using last exits before
first outer hits. In each complementary sector there is a dual
traversal since the components do not join. Choose \(C_0,K_0\)
large and fixed to give buffers between the local boxes, this
annulus and the boundary. Interior comparison under the joined
law, followed by the buffered plane estimates, now gives
\[
 0\le\phi_+(F^+-F^0)
 \lesssim \pi(a)^2 a_4(a,N)
 \lesssim (a/N)^\delta\pi(a)^2\Delta(a,N).
\]
The first upper bound holds per pair before summing the weights
of total order one. By \eqref{thermal:gain} the correction
is negligible. Equation~\eqref{thermal:tilt} with \(U=F^0\)
therefore gives
\(\operatorname{Cov}_0(F^0,\id_J)\gtrsim\pi(a)^2\Delta(a,N)\).
Combining with the exterior count proves \eqref{thermal:average}
in large free boxes. Take the volume limit at fixed \(a,N\),
using absence of infinite clusters for the finite-site tests.
\end{proof}

\subsection{The upper comparison}

\begin{lemma}\label{thermal:upper}
Put \(i,j\) in a bounded region at scale \(a\) with mutual distance
comparable to \(a\), and \(k,l\) at distances from zero and from
each other comparable to \(N\). Uniformly on compact sets of these
rescaled shapes for small \(a/N\),
\[
 0\le \operatorname{Cov}\bigl(\id_{\{i\leftrightarrow j\}},
                         \id_{\{k\leftrightarrow l\}}\bigr)
 \lesssim \pi(a)^2\pi(N)^2\Delta(a,N).
\]
\end{lemma}

\begin{proof}
The lower bound is positive association. Take dyadic radii
\(s_p=2^p s_0\), \(0\le p\le m\), from a large multiple of \(a\)
to a small multiple of \(N\). For the inner pair take the disjoint
events \(U_p\) of first connection inside the increasing squares,
using unrestricted connection at the last index \(m\).
For the outer pair take \(V_\nu\) of first connection outside the
squares in decreasing order, with unrestricted connection at
index zero.

Every success requires a short arm at each site. For \(p>0\)
the previous failure leaves two distinct inner components which
must reach the previous boundary to connect in the larger graph.
The two traversals, separated in each sector by duality in that
previous annulus, force alternating arms up to a fixed fraction
of \(s_p\). For \(\nu<m\) the two distinct exterior components
must similarly reach the previously excluded square. Trimming
the traversals within the previously allowed exterior gives
alternating arms from a fixed multiple of \(s_\nu\) to a small
multiple of \(N\). Thus
\[
 \phi(U_p)\lesssim\pi(a)^2a_4(a,s_p),\qquad
 \phi(V_\nu)\lesssim\pi(N)^2a_4(s_\nu,N).
\]
In these bounds one separates the short-arm boxes from one another
and the annuli by fixed buffers, using comparison successively.
Bounded-ratio arm factors can be dropped at constant cost.

Divide all covariance estimates by \(\pi(a)^2\pi(N)^2\).
For \(\nu\ge p+3\) both events are restricted to their respective
sides, so \eqref{thermal:mix}, \eqref{thermal:gain} and
quasi-multiplicativity bound the absolute covariance in these units by
\[
 C a_4(a,s_p)\Delta(s_p,s_\nu)a_4(s_\nu,N)
 \lesssim \Delta(a,N)2^{-\delta(p+m-\nu)}.
\]
For \(\nu<p+3\) trim the inner witness to a small multiple of \(s_p\)
and start the exterior witness at a large multiple of \(s_p\),
since \(s_\nu\le4s_p\). Omit bounded-ratio pieces. The remaining
witnesses have disjoint buffers. Both the joint probability and
the product are bounded in the same units by \(C a_4(a,N)\)
by quasi-multiplicativity. The separated sum is geometric and
\((m+1)^2(a/N)^\delta\) is bounded, which proves the claim.
\end{proof}

\subsection{The four-mark coefficient}

\begin{proof}[Proof of Proposition~\ref{thermal:norm}]
\emph{Passage to the plane.}
At four distinct points put
\[
 R(z_1,z_2,z_3,z_4)
   =\frac{P_{1234}+P_{12\mid34}}{P_{12}P_{34}}-1.
\]
Here \(P_{34}\) denotes the two-site density at \(z_3,z_4\).
The numerator includes exactly the partitions for which both
specified pairs connect. Neither crossed pairing contributes.

Take \(a=\lfloor rN\rfloor\) and let \(N\) tend to infinity at fixed
small \(r>0\). We use the fixed-ratio conclusion
\cite[Theorem~1.1, (3)]{Mixing}, with the complete plane loop
convergence of \cite[Theorem~1.1(ii)]{OAI} in the matching topology
of Section~\ref{sec:plane}. It gives
\begin{equation}\label{thermal:ratio}
 r^H\lesssim\liminf_{N\to\infty}\Delta(a,N)
 \le\limsup_{N\to\infty}\Delta(a,N)\lesssim r^H,
 \qquad H=3\kappa/8-1.
\end{equation}
The constants hold for all sufficiently small \(r\). An exponent
with an unspecified subpower error would not give these bounds.

Pair probabilities at distances comparable to \(a\) and \(N\)
are comparable to \(\pi(a)^2\) and \(\pi(N)^2\), respectively.
Use two disjoint short-arm boxes for the upper bound, and arms,
circuits about the marks and a connecting corridor with positive
association for the lower bound. Dividing the bound in
Lemma~\ref{thermal:upper} by the product and using the plane limits
of Section~\ref{sec:plane}
therefore yields
\begin{equation}\label{thermal:point}
 0\le R(ru,rv,z,w)\lesssim r^H
\end{equation}
on compact rescaled patches with \(u\ne v\) and \(0,z,w\) distinct.

Let \(a_N\) be the single-site normalizer of Section~\ref{sec:plane}.
The compact, separated convergence at fixed \(r\) gives
\begin{align}
 D(r)&=\int f(u,v)g(z,w)|u-v|^{-2d}|z-w|^{-2d}
          R(ru,rv,z,w)\,
          \dd^2u\,\dd^2v\,\dd^2z\,\dd^2w \notag\\
     &=\lim_{N\to\infty}
       \frac{r^{2d}\operatorname{Cov}(F,G)}{a_N^4}
       \gtrsim r^H .\label{thermal:positive}
\end{align}
Indeed \(a^{-4}\) and \(N^{-4}\) in \(F,G\) are the respective
area weights for ordered pairs. The factor \(r^{2d}\) cancels
the inner pair's \(r^{-2d}\). More explicitly, by testing one
fixed separated shape at each scale, the product
\(\pi(a)^2\pi(N)^2\) is comparable to a pair-probability product
whose ratio to \(a_N^4\) tends to a fixed positive multiple of
\(r^{-2d}\). Thus Lemma~\ref{thermal:lower} and
\eqref{thermal:ratio} give the last inequality, with no conversion
constant needed between Euclidean and square one-arm conventions.

\emph{Projection of the average.}
Only now let \(r\downarrow0\). Write \(m=(u+v)/2\), \(s=u-v\).
This change has absolute Jacobian one. Translate the four points
by \(-rm\) and shift the exterior integration variables accordingly.
Dropping the shift in the smooth exterior test costs \(O(r^{H+1})\)
by \eqref{thermal:point}. The integral over \(m\) then supplies
\(\int\chi(m)\,\dd^2m>0\), leaving the centered pair at
\(\pm rs/2\) with radial weight \(\psi(s)|s|^{-2d}\). By translation
invariance we may further translate the entire configuration by a
physical center \(x\) integrated against a smooth nonnegative bump
of mass one. This gives a smooth test of the scalar coefficient,
without restricting a distribution to a fixed center or shape.

The scalar support of Section~\ref{sec:shell} has real orders.
Take a finite expansion to a strict cutoff above \(H\). On every
such inclusive test \eqref{thermal:point} excludes all orders
below \(H\) and all positive logarithmic powers at \(H\), since
the first nonzero term would otherwise violate the bound. On
the test just constructed, \eqref{thermal:positive} forces the
remaining \(H\) coefficient to be strictly positive. The radial
moment here is \(\int\psi(s)|s|^{H-2d}\,\dd^2s>0\).

The all-connected term has one shared block. Its scalar origins
from the magnetic series start at \(d\) and then \(d+t\), while
all strand origins are at least \(A_2\). We have
\[
 d<H<d+t,\qquad A_2-H=2+\frac{3}{2t}-2t>0 .
\]
A positive scalar-to-scalar shift costs at least two by spin
parity. Even at \(H=d+1\) the order cannot occur, and interchange
of the centered pair cancels odd spin. The constant subtraction
has order zero. Consequently the entire scalar \(H\) term comes
from \(P_{12\mid34}\), with no positive log powers there. This
argument permits lower terms in the private pair to cancel
against the shared one.

\emph{The second extraction.}
We follow the normalization of \cite[Section~4]{Thermal}, using
only the averaged lower bound here. For the centered displacement
\(u\) the identity
\[
 |z-w|^{-2d} R(x+u/2,x-u/2,z,w)
   =|u|^{2d}\bigl(P_{1234}+P_{12\mid34}\bigr)-P_{34}
\]
shows that the scalar coefficient at order \(H\) on the left is
precisely \(\ip{E(x)\sigma(z)\sigma(w)}\).
Under a M\"obius map \(f_0\) the factor \(|u|^{2d}\) cancels both
inner metric factors by the exact distance identity. The transformed
midpoint of \(x\pm u/2\) differs from \(f_0(x)\) by \(O(|u|^2)\)
and the transformed relative vector is
\(f_0'(x)u+O(|u|^3)\). For \(u=rs\) on compact separated patches
away from poles, the errors in the center and rescaled relative
coordinate are \(O(r^2)\) with their derivatives. Transfer these
changes and their Jacobian to the smooth tests. By
\eqref{thermal:point} the resulting error is \(o(r^H)\).
The linear similarity rotates the annular test and scales its
\(H\)-moment by \(|f_0'(x)|^H\). The coefficient thus transforms
with dimensions \(H,d,d\) at the three marks.

Dividing by the smooth positive template in
\eqref{thermal:three} gives a M\"obius-invariant scalar distribution
on ordered distinct triples. It is constant, since the infinitesimal
action spans the tangent space by transitivity. All factors multiplying
this constant on the positive average are positive on the interior
of the test, so \(K>0\). Reflection of the lattice law gives the
same real convention in either orientation.

Finally set \(z,w=y\pm v/2\) in \eqref{thermal:three} and multiply
by \(|v|^{2d}\). The leading term is
\(K|v|^H|x-y|^{-2H}\). By commutation of the two disjoint private
extractions in Section~\ref{sec:packets} this is
\eqref{thermal:two}, with the same \(K\). The one-point value of
\(E\) is zero by the exact two-point law.
\end{proof}

We henceforth take
\[
 \ve=E/\sqrt K,\qquad
 \ip{\ve(x)\ve(y)}=|x-y|^{-2H}.
\]
The response to one ordinary pair is then \(+\sqrt K\) times the
template in \eqref{thermal:three}. Section~\ref{sec:null} handles
general spectators. No uniform control of \(K\) as \(q\downarrow1\)
is used. At \(q=1\) the tilt in \eqref{thermal:tilt} is trivial
and the gap \(A_2-H\) closes.

\section{The thermal null equations and the stress tensor}\label{sec:null}

Fix \(1<q<4\) and write
\[
 h_\sigma=\frac d2,\qquad H=\frac{3t}{2}-1,\qquad h=\frac H2,\qquad
 c=\frac{(3t-2)(3-2t)}{t}.
\]
The null equation will follow from growing the same directed chord
from its two ends. The difference of the two equations leaves one
integration constant at each spin. A launch from a specified rim point
fixes this constant at one wall. Reversal supplies the other wall
condition, which at spin two imposes a relation on the scalar
coefficient itself. Thus the two shifted orders are needed only in
the disk with one chord. The argument in \cite[Sections~3 and~6]{Thermal}
uses a rank comparison at shifted orders and a separate continuity
argument at \(q=3\). Here the same calculation applies throughout
the interval.

For an exact partition \(Z\) without singleton blocks let \(E(x)\)
denote the spin-zero coefficient of order \(H\) from a private block
at \(x\pm v/2\), after multiplication by \(|v|^{2d}\).
Here and below a private block is distinct from every other block.
Use the normalization \(\ve=E/\sqrt K\) of Section~\ref{sec:thermal}.
For spectators at \(z_i\) write
\[
 W_x(Z)=\sum_i\left(\frac{h_i}{(x-z_i)^2}
                          +\frac{1}{x-z_i}\partial_{z_i}\right),
\]
where \(h_i=h_\sigma\) at an ordinary site and \(h_i=h\) at a thermal
insertion.

\begin{proposition}[Thermal decoupling]\label{null:decoupling}
The private scalar coefficient has no positive powers of
\(-\log|v|\) against any separated ordinary \(Z\). It transforms with
weights \((h,h)\). On separated configurations,
\begin{equation}\label{null:bpz}
 \bigl(\partial_x^2-tW_x(Z)\bigr)\ip{\ve(x)Z}=0
\end{equation}
and the reflected equation holds. Both equations hold in the weak
sense, including when \(Z\) contains any finite number of additional
thermal insertions.
\end{proposition}

\subsection{The signed cap}

Use the signed cap \(C^-\) of Section~\ref{sec:shell} on an inner list of
\(m\) sites, with private blocks of size at least two and two dummy
zero labels outside. Keep all within-list tests. On one chosen block
take the sign \((-1)\) to the power of the sum of its counted filling
bits and the directed chord bit, closing the chord by the
counterclockwise arc from \(b\) to \(a\). Even distances between
blocks make the sign independent of this choice. Deleted singletons
contribute no sign. At an empty start retain just the filling bits.
The surrounding multiplier is \(-1\) at the first enclosing return,
after which the sample is fresh.

Write \(a=\phi+u,\ b=\phi-u\), with \(0<u<\pi\), for lifted
angles. Reversing this cap complements every chord bit and leaves
the fillings and within-list tests unchanged. Indeed a nonconstant
successful split is a union of whole blocks on each side, so neither
it nor its complement creates a singleton. Reversibility of the
one chord therefore changes the sign of the value. This operation
applies to the cap after the decomposition. The offsets and bits of
an actual exterior history must still be retained.

Use the cap integral at depth \(T\) in scaled coordinates \(w_i\),
including the factor \(e^{-mdT}\), and a smooth compact separated
test \(X\) of spin \(j\), so \(X(e^{\ii\beta}w)=e^{-\ii j\beta}X(w)\).
For \(j=0,1,2\), denote its coefficient at order \(H+j\) by
\[
 A_j(a,b;X)=e^{-\ii j\phi}f_j(u;X).
\]
Let \(G(X)\) be the order \(H\) coefficient of the empty signed cap.
We use the operators on densities and their transposes on area
tests, without complex conjugation, given by
\begin{align*}
 D_l&=\sum_i\bigl(w_i^{l+1}\partial_{w_i}+(l+1)h_\sigma w_i^l\bigr),\\
 D_l^*&=-\sum_i\bigl(w_i^{l+1}\partial_{w_i}+(l+1)(1-h_\sigma)w_i^l\bigr).
\end{align*}
In particular \(D_l^*\) lowers test spin by \(l\).

\begin{lemma}[Two ends of the signed cap]\label{null:ends}
The three coefficients above are uniformly bounded in the angles,
continuous at distinct ends and free of positive logarithmic powers. One has
\(f_0(u;X)=\cos u\,G(X)\) and
\begin{equation}\label{null:capidentity}
 G\bigl(((D_1^*)^2-tD_2^*)X\bigr)=0
\end{equation}
for every smooth separated test. The reflected identity also holds.
\end{lemma}

\begin{proof}
Use the finite cap expansion of Section~\ref{sec:shell} with a
strict cutoff above \(H+2\). The signed scalar origins are among
\(B_l=t l(l+2-2/t)/2\) for odd \(l\).
A shift to spin \(j\ge0\) costs at least \(j\) and has its parity.
Since \(H<2\), the cost here must be exactly \(j\), from \(B_1=H\).
In particular \(B_{-1}=1-t/2\) and \(B_{-3}=H+4\) do not enter.
All positive chart orders feeding this coefficient must use the
maximal holomorphic spin change. At \(H\) the unforced signed mean
is simple by the renewal calculation. Its eigenfunction normalized
at zero is \(\cos u\), since
\[
 \left(\frac{\kappa}{8}\partial_u^2+
       \frac{\kappa-4}{4}\cot u\,\partial_u\right)\cos u=-H\cos u
\]
and it has reflecting derivative at zero and the required sign at
\(\pi\). Inductively for \(j=1,2\) a highest positive log power
would have no forcing, since every positive chart order uses an
earlier coefficient. Its empty value is zero by rotation. The
homogeneous cap exclusion of Section~\ref{sec:shell} therefore
eliminates it. The uniform finite expansion gives boundedness and,
by successive uniform coefficient limits, continuity in the interior.

\paragraph{The two growth equations.}
In the positive derivative frame the passive end has speed
\(-\cot u\) under growth from \(a\), and the full gap has drift
\((\kappa-4)\cot u/2\). Hence the two generators at unit capacity
are
\begin{align*}
 L_a&=\frac{\kappa}{2}\partial_a^2+
          \frac{\kappa-6}{2}\cot u\,\partial_a-\cot u\,\partial_b,\\
 L_b&=\frac{\kappa}{2}\partial_b^2-
          \frac{\kappa-6}{2}\cot u\,\partial_b+\cot u\,\partial_a.
\end{align*}
For either \(p=a\) or \(p=b\), the stopped laws of
Section~\ref{sec:loss} give, in the angular interior,
\begin{equation}\label{null:tip}
 (L_p+H+j)A_j(a,b;X)
   =-2\sum_{l=1}^j e^{-\ii lp} A_{j-l}(a,b;D_l^*X).
\end{equation}

Here are details of the differentiation. First fix a small duration
\(s>0\) and evolve from \(T+s\) to \(T\). On survival the normalized
map is \(w\mapsto e^Tg_s(e^{-T-s}w)\).
The radial field \(z+2\sum_{l\ge1}e^{-\ii lp}z^{l+1}\), with its
moving driver, loses its linear part under this normalization.
At intermediate time \(r\) the degree \(l\) increment has the
factor \(2e^{-l(T+s-r)}e^{-\ii lp_r}\). After removing \(e^{-lT}\)
the integrated coefficient is \(O(s)\) uniformly and, divided by
\(s\), tends in probability to \(2e^{-\ii lp}\) at an interior
start. Products of two or more increments cost \(O(s^2)\) at
each fixed order by the triangular Taylor equations. The inverse
change on area tests includes the inverse derivative to power
\(2-d\) at each site, giving \(2e^{-\ii lp}D_l^*\) and the reflected
operator as first variations. Only the former can feed this spin.
The unchanged term gains \(e^{(H+j)s}\) upon extracting at depth
\(T+s\). All these comparisons use finitely many fixed differential
images of \(X\) and the uniform test remainder before \(s\) tends to
zero. On a compact angular interior the probability of leaving a
slightly larger interior is \(o(s^N)\) for every \(N\), by bounded
local drift and Brownian displacement. The stopped terms at the
extracted orders are bounded.

For the unchanged term, extend the drift smoothly with bounded
derivatives outside this larger interior. For fixed additive
Brownian noise, the time \(s\) flow is translation by its noise
increment plus \(s\) times the initial drift, with \(O(s^{3/2})\)
error in mean also for its first derivative. Indeed the displacement
has expected supremum \(O(\sqrt s)\), and the derivative solves
the variational equation with bounded coefficients. The inverse
subtracts that increment and \(s\) times the drift at the endpoint
to the same accuracy. Its Jacobian is one minus \(s\) times the
drift divergence to this accuracy. Taylor expansion on a smooth
angular test and averaging now give the transpose generator, even
though only one end carries noise. This proves \eqref{null:tip}
distributionally without differentiating a remainder or separating
the chart from the angles.

\paragraph{The weighted wall conditions.}
Set \(\alpha=8/\kappa-1\in(1/3,1)\). Since
\(L_a-L_b=(\kappa/2)(\partial_u-\alpha\cot u)\partial_\phi\),
subtraction gives, for \(j=1,2\),
\begin{equation}\label{null:difference}
 f'_j-\alpha\cot u\, f_j
  =-\frac{8}{\kappa j}\sum_{l=1}^j
           \sin(lu)f_{j-l}(u;D_l^*X).
\end{equation}
Continuity makes this first-order equation classical inside.
The right side is \(O(\sin u)\) at both ends. Thus
\(f_j/(\sin u)^\alpha\) has finite limits there, since its derivative
is \(O((\sin u)^{1-\alpha})\). We claim that
\begin{equation}\label{null:walls}
 \lim_{u\downarrow0}\frac{f_j(u;X)}{(\sin u)^\alpha}
 =\lim_{u\uparrow\pi}\frac{f_j(u;X)}{(\sin u)^\alpha}=0 .
\end{equation}
The unweighted values would leave a free multiple of
\((\sin u)^\alpha\).

Start the empty disk at the prescribed rim angle \(\xi\). Let
\(N_s\) count enclosing returns through time \(s\). The empty
spin-\(j\) test vanishes exactly. The launch law of
Section~\ref{sec:loss} with the marked tests of
Section~\ref{sec:marks} gives, at the same order,
\[
 0=e^{(H+j)s}\mathbb E\!\left[
      (-1)^{N_s} e^{-\ii j\phi_s} f_j(u_s;X)\right]+O(s).
\]
Every nonconstant chart contribution contains an \(O(s)\)
increment, also across restarts because the composed chart grows
for total duration \(s\) with bounded driving phases. Let \(\tau\)
be the first enclosing return and use the gap just before resetting
at \(\tau\). The stopped variable \(Y_s=\sin^2(u_{s\wedge\tau}/2)\)
starts at zero and has generator before stopping
\[
 \frac{\kappa}{8}\left(y(1-y)\partial_y^2+
        (1-\alpha/2)(1-2y)\partial_y\right).
\]
Its drift is bounded and strictly positive at zero. Applying the
generator to the square gives \(O(y)\), hence
\(\mathbb E Y_s\asymp s\), \(\mathbb E Y_s^2=O(s^2)\) and
\(\Pr(\tau\le s)=O(s^2)\). The second moment inequality gives
probability bounded below for \(c_0s\le Y_s\le1/2\) with some
\(c_0>0\). Consequently
\[
 U_s=\id_{\{\tau>s\}}(\sin u_s)^\alpha,\qquad
 \mathbb E U_s\gtrsim s^{\alpha/2},\qquad
 \mathbb E U_s^2=O(s^\alpha),
\]
using \(\sin u_s=2\sqrt{Y_s(1-Y_s)}\) on survival and concavity.
There both ends tend to the chosen root in probability. The phased
quotient is bounded and approaches \(e^{-\ii j\xi}\) times its
zero-wall limit in mean square on survival. Cauchy--Schwarz shows
that replacing it by this value in the expectation weighted by
\(U_s\) costs \(o(s^{\alpha/2})\). The reset and chart errors are
also \(o(s^{\alpha/2})\). The lower bound on \(\mathbb E U_s\)
forces the first limit in \eqref{null:walls} to vanish. Reversal
takes \((\phi,u)\) to \((\phi+\pi,\pi-u)\), so
\(f_j(\pi-u;X)=(-1)^{j+1} f_j(u;X)\). This gives the second limit.

\paragraph{The compatibility relation.}
The first equation in \eqref{null:difference} now yields
\[
 f_1(u;X)=-\frac{8\sin^2u}{\kappa(2-\alpha)}G(D_1^*X).
\]
Integrate the second equation against \((\sin u)^{-\alpha}\)
from zero to \(\pi\). The boundary term vanishes by
\eqref{null:walls}. With
\(I=\int_0^\pi(\sin u)^{1-\alpha}\cos^2u\,\dd u>0\),
integration of the derivative of \((\sin u)^{2-\alpha}\cos u\)
gives \(\int_0^\pi(\sin u)^{3-\alpha}\,\dd u=(2-\alpha)I\).
It follows that
\[
 0=-\frac8\kappa I\,G((D_1^*)^2X)+2I\,G(D_2^*X).
\]
This is \eqref{null:capidentity} since \(t=\kappa/4\).
Rotation invariance of \(G\) selects just spin two of an arbitrary
test in this equation, and the cap is real, giving its reflection.
\end{proof}

\subsection{Transferring just the scalar order}

\begin{proof}[Proof of Proposition~\ref{null:decoupling}]
Shrink a list of ordinary spectators against a fixed exterior pair,
with no links across the cut. At the last record in
Section~\ref{sec:shell} the scalar \(H\) coefficient can only be
the signed one, with its exterior multiplier \(\eta/2\).
Indeed the unsigned
mean starts at zero with next possible origin \(2\), and the killed
mean starts at \(d\) with next origin \(d+t\), where \(d<H<d+t\).
A positive shift of a scalar back to spin zero costs at least two.
This applies also to a shift followed by a chart change. All
higher-count origins are excluded by
\[
 A_2-H=2+\frac{3}{2t}-2t>0.
\]
Thus the order \(H\) at zero or one chord has no positive log
powers and vanishes on \(((D_1^*)^2-tD_2^*)X\) for a spin-two
test \(X\), by Lemma~\ref{null:ends}. This holds for each valid
history with its own prior counts, offsets and exterior bits.

At larger counts a highest positive log coefficient would solve
the homogeneous unchanged-test equation, by induction on count.
For the indicated test combination this holds even at log degree
zero. Both are impossible since the survival spectrum starts at
least at \(A_2\). In the final chart only the linear similarity
can act at this order. Its test action
\(U_\lambda X(w)=|\lambda|^{m(d-2)}X(w/\lambda)\)
satisfies \(D_l^*U_\lambda=\lambda^l U_\lambda D_l^*\), so the two
terms in the combination acquire the same factor. Apply the shell
estimate of Section~\ref{sec:shell} to this finite family of tests
with strict precision \(P_0>H\), choosing the count cutoff and shell
decay to leave a summable remainder at \(P_0\). Here the mesh limit
and removal of mark cutoffs are taken at fixed depth before the
large-depth comparison. The plane scalar coefficient is therefore
log-free and satisfies the same relation on spectator tests.
This argument makes no multiplicity claim. In particular it never
uses a physical exclusion at spin one and order \(H+1\), where
another origin is possible at \(t=6/5\).

\paragraph{Exchanging the disks.}
Let the inner sites be \(\zeta w_i\), the fixed pair \(1/y_j\).
Write \(P\) here for the density with this exact partition, in
the indicated order of the two lists. Inversion \(z\mapsto\zeta/z\)
and translation by \(x\) give
\begin{align*}
 &|\zeta|^{md}\prod_{j=1}^2 |y_j|^{-2d}
       P\bigl((\zeta w_i)_i,(1/y_j)_j\bigr)\\
 &\hspace{8mm}=
 |\zeta|^{2d}\prod_i |w_i|^{-2d}
       P\bigl((x+1/w_i)_i,(x+\zeta y_j)_j\bigr).
\end{align*}
Multiplication by \(|y_1-y_2|^{2d}\) supplies exactly the pair
normalization on the right. Use separated patches off the poles,
with an overall similarity if needed for the buffers.

To obtain a centered pair from full-dimensional shape tests,
average the scaled midpoint against an independent smooth radial
bump of mass one supported near zero. Move its physical displacement
to the smooth center and spectator tests. Its first moment vanishes,
so Taylor's formula costs \(O(|\zeta|^2)\) against bounded normalized
data on the separated patches. This is negligible at \(H<2\).
A smooth radial relative test \(\psi\) on an annulus is divided by
\(\int |v|^H\psi(v)\,\dd^2v\ne0\).
Thus the scalar on the right is the centered \(E(x)\) with exactly
the normalization of Section~\ref{sec:thermal}. The operations
on the pair are independent of the spectator test.

For \(z_i=x+1/w_i\), the action of \(D_l\) on the right, after
removing \(\prod_i|w_i|^{-2d}\), becomes
\[
 \sum_i\bigl((l-1)h_\sigma w_i^l-w_i^{l-1}\partial_{z_i}\bigr).
\]
The weight contributes \(-d w_i^l\) at site \(i\).
Hence \(D_1\) becomes \(-\sum_i\partial_{z_i}\), and \(D_2\)
becomes \(W_x(Z)\). Translation covariance replaces the square
of the first operator by \(\partial_x^2\). This proves
\eqref{null:bpz} and its reflection after division by \(\sqrt K\).
For empty \(Z\) the coefficient is zero by the two-point law.

\paragraph{Additional thermal leaves.}
Under a M\"obius map \(g\), the distance normalization cancels
the pair's two primary factors exactly. The transformed midpoint
differs from \(g(x)\) by \(O(|v|^2)\), and the new separation is
\(g'(x)v+O(|v|^3)\). On compact annular shape tests both errors
after removal of the linear map, including the change of Jacobian,
are of order two. Moving them to the tests shows that no lower
order contributes, since all orders are nonnegative and \(H<2\).
Log-freeness now gives the scalar factor \(|g'(x)|^H\).

For a further pair at \(y\pm v/2\), put \(V(z)=1/(x-z)\).
Its two terms in \(W_x\), conjugated by \(|v|^{2d}\), act as
\[
 \frac{V_++V_-}{2}\partial_y+
 \frac{V_+-V_-}{v}\,v\partial_v+
 h_\sigma(V'_++V'_-)-d\,\frac{V_+-V_-}{v},
 \qquad V_\pm=V(y\pm v/2).
\]
Here \(V'_\pm=V'(y\pm v/2)\). The scalar multiplier is \(O(v^2)\),
and the two derivative coefficients are \(V(y)\) and \(V'(y)\)
up to the same order.
The relative Euler derivative \(v\partial_v\) acts by \(h\) on
the log-free scalar at \(H\). Thus the projected action is
\(V(y)\partial_y+hV'(y)\). These comparisons hold by integration
by parts on compact center and annular shape tests. The strict
remainders and commuting finite projections of
Section~\ref{sec:packets} allow the operation on every disjoint
leaf, proving the proposition.
\end{proof}

\subsection{A stress insertion from two thermal coefficients}

Write \([a,b]\) for the whole polynomial in \(-\log|u|\) at order
\(a+b\) and spin \(a-b\) in the variable \(u\). Define
\[
 F(u,y;Z)=|u|^{2H}\ip{\ve(y+u)\ve(y)Z}.
\]
Each thermal insertion here uses a separate private pair. We use
\(\mathcal T,\overline{\mathcal T}\) for the stresses, reserving
\(T\) for depth.

\begin{proposition}[Ordinary stress extraction]\label{null:stress}
For ordinary and thermal spectators, the coefficients
\([2,0]F\) and \([0,2]F\) are log-free. The prescriptions
\begin{equation}\label{null:prescription}
 \ip{\mathcal T(y)Z}=\frac{c}{2h}[2,0]F,\qquad
 \ip{\overline{\mathcal T}(y)Z}=\frac{c}{2h}[0,2]F
\end{equation}
on any finite number of disjoint disks give the separated Ward
recursion at charge \(c\). In the holomorphic equation extend
\(W_y\) by weights \(2,0\) at \(\mathcal T,\overline{\mathcal T}\)
respectively. Then
\begin{equation}\label{null:ward}
 \ip{\mathcal T(y)Z}=W_y(Z)\ip{Z}
       +\sum_{i:\,Z_i=\mathcal T}
          \frac{c}{2(y-z_i)^4}\ip{Z\setminus i},
\end{equation}
where \(Z\setminus i\) deletes the indicated insertion. The
reflected rule holds for \(\overline{\mathcal T}\).
\end{proposition}

\begin{proof}
Use the ordinary tree of Section~\ref{sec:packets} with the two
pair leaves on a common shrinking parent. Conversion of each
leaf from parent to physical coordinates costs \(|u|^{-H}\).
Their product cancels the prefactor in \(F\), so the parent has
nonnegative total orders. Taking its vacuum first gives
\([0,0]F=\ip{Z}\), independent of \(y\), by private factorization
and the unit two-point normalization. For empty \(Z\) use \(F=1\)
directly. For other thermal leaves commute their projections with
the parent vacuum.

Put \(D=u\partial_u\) and \(\delta=2t-1\in(1,2)\).
In \eqref{null:bpz} at the first thermal position, the derivative
at the second with the first held fixed is \(\partial_y-\partial_u\).
Multiplying by \(u^2\) and conjugating by \(|u|^{2H}\) gives
\begin{equation}\label{null:euler}
 D(D-\delta)F=t u\partial_y F+t u^2 W_{y+u}(Z)F .
\end{equation}
Indeed \(D\) becomes \(D-2h\) in the polynomial
\(D(D-1)+t D-th\), and \(4h=3t-2\) cancels its constant term.
The reflected equation has the same form.

On a coefficient polynomial in \(L=-\log|u|\), \(D\) acts by
\(a-\tfrac12\partial_L\). Hence the left side is invertible
on these polynomials whenever \(a(a-\delta)\ne0\).
With \(b\) fixed, every source on the right descends by a
positive integer in \(a\), by the Taylor expansion on separated
patches. For \(a<0\) this descent reaches negative total order,
so all such coefficients vanish. Reflection excludes \(b<0\).
The comparison is weak on rescaled annuli, with derivatives moved
onto smooth tests and the cutoff taken strictly above the orders
compared. Since the vacuum is independent of \(y\), triangular
inversion first gives \([1,0]F=0\) and then
\begin{equation}\label{null:calibration}
 [2,0]F=\frac{t}{2(3-2t)} W_y(Z)\ip{Z}
       =\frac{2h}{c} W_y(Z)\ip{Z}.
\end{equation}
The right side is independent of \(L\), so the solution is constant
in \(L\) too. The reflected calculation gives \([0,1]F=0\) and
the other stress coefficient.

For the joint rule first extract at \(y\), keeping the two
thermal fields at every other disk. At \(w+u,w\), write
\(V(z)=1/(y-z)\). Including the derivative of the removed
normalization, the action on the normalized pair is
\begin{align*}
 V(w)\partial_w
 &+\frac{V(w+u)-V(w)}{u}\,D\\
 &+h\left(V'(w+u)+V'(w)
              -2\frac{V(w+u)-V(w)}{u}\right).
\end{align*}
In \([2,0]\) the first line gives translation and weight two,
since the first-order term is absent and \(D\) kills the vacuum.
The second line starts at \(hu^2 V'''(w)/6\). Its vacuum term,
multiplied by \(c/(2h)\), gives \(c/(2(y-w)^4)\) times the
amplitude with the pair deleted. In \([0,2]\) only translation
survives, since \(D\) kills that constant polynomial and positive
holomorphic powers cannot enter from negative \(a\). Reflection
gives both remaining rules. Each summand acts on a single disk,
so commuting the other projections gives \eqref{null:ward} by
induction. This derivation uses the thermal equation only with
ordinary and thermal spectators.
\end{proof}

Each prescription in \eqref{null:prescription} uses four added
ordinary sites in two fresh private blocks. In a chart of scale
\(\zeta\) the four site factors combine with the two local pair
normalizations to give the two physical normalizations. The leaf
coefficients then supply \(|\zeta|^{2H}\), which combines with
the local parent normalization to give the physical one. Thus
\([2,0]\) contributes just \(\zeta^2\), with no extra logarithmic
term. For a reciprocal insertion at \(1/w\) the factor is \(w^{-4}\)
inside the test. Section~\ref{sec:algebra} uses these identities to
prove that ordinary tests detect the entire separated quotient.

\begin{corollary}\label{null:modes}
In the quotient of Section~\ref{sec:algebra}, the unit thermal
state is primary of weights \((h,h)\) and satisfies
\[
 (L_{-1}^2-tL_{-2})\ve=0,\qquad
 (\overline L_{-1}^{\,2}-t\overline L_{-2})\ve=0 .
\]
\end{corollary}

\begin{proof}
We now apply the mode action and ordinary spanning of
Section~\ref{sec:algebra}. For \(q>1\) the spanning argument there
uses Proposition~\ref{null:stress}.
By nondegeneracy the nilpotent part of dilations kills the
thermal state, since the coefficient of the first logarithmic power
vanishes against every ordinary test. Positive modes would have negative
total order except possibly at \(H-1\), where spin \(1\) and
\(-1\) are both absent by Section~\ref{sec:shell}.
Move the mode contour to a fixed physical circle around the pair
before taking its coefficient. For \(L_{-n}\) the local contour
contributes the factor \(\zeta^n\) on changing to the physical
coordinate, so the coefficient needed on this circle is exactly
the original thermal one. By \eqref{null:ward} the translation
residue is \(\partial_x\), and the regular coefficient at \(x\)
is the spectator action \(W_x(Z)\). Two translations give
\(\partial_x^2\), since the additional translation derivative
of the inner contour variable integrates to zero. Thus
\eqref{null:bpz} and its reflection annihilate the displayed
vectors against all ordinary tests, which suffice by spanning.
\end{proof}

\section{The separated coefficient space and its local fields}\label{sec:algebra}

The stress poses a separation problem. A vector that pairs to zero
with every ordinary cap might still pair with a stress insertion.
We first allow stresses on \emph{both} sides of every cut, using a formal
Ward recursion. We then show that ordinary caps span this larger
quotient. The construction through Lemma~\ref{algebra:span} is independent
of stress detection and in particular supplies the auxiliary space used
in Section~\ref{sec:endpoint}.

\subsection{A formal hierarchy at separated points}

Write $\mathcal T,\overline{\mathcal T}$ for the two stress insertions
and keep $T$ for depth. In an affine coordinate put
\[
 f_p(x)=\frac1{p-x},\qquad K(p,x)=\frac{c}{2(p-x)^4}.
\]
Starting with the ordinary amplitudes, extend them recursively by
\begin{equation}\label{algebra:rec}
\begin{aligned}
 \ip{\mathcal T(p)X}
 &=\sum_{i\in X}\bigl(f_p(x_i)\partial_{x_i}
          +h_i f_p'(x_i)\bigr)\ip{X}\\
 &\quad+\sum_{i\in X_+}K(p,x_i)\ip{X\setminus i}.
\end{aligned}
\end{equation}
Here $X_+$ denotes the slots of $\mathcal T$, and $h_i$ is $d/2,2,0$
at an ordinary site, $\mathcal T$, $\overline{\mathcal T}$ respectively.
Use the reflected rule for $\overline{\mathcal T}$, extending complex
linearly in the tests. Stresses carry no block names. All derivatives
may be taken on distributions in the ordinary coordinates.

\begin{lemma}\label{algebra:recursion}
The result is independent of the order of additions. Each stress is
holomorphic in its own chiral coordinate away from the other insertions.
The amplitudes are M\"obius covariant with the indicated weights.
\end{lemma}

\begin{proof}
Opposite additions commute by independence of the two derivatives and
the zero opposite weights. For the last two additions $p,z$ of the
same chirality, the commutator on an old slot is the Lie derivative
with vector coefficient $f_p f_z'-f_z f_p'$. This cancels the terms
from differentiating and weighting the two new slots, since
\[
 \begin{aligned}
 0={}&f_p f_z'-f_z f_p'
   +(f_p(z)\partial_z+2f_p'(z))f_z\\
   &-(f_z(p)\partial_p+2f_z'(p))f_p .
 \end{aligned}
\]
Differentiating in the old coordinate gives the weight identity.
The direct deletion $K(p,z)$ is symmetric. Double deletions of
distinct old slots agree after exchange. In a deletion at $x$, the
derivatives on the remaining amplitude cancel, leaving
\[
 \begin{aligned}
 &\bigl(f_p(x)\partial_x+2f_p'(x)
         +f_p(z)\partial_z+2f_p'(z)\bigr)K(z,x)\\
 &\hspace{25mm}=\frac{c}{(p-x)^2(p-z)^2(z-x)^2},
 \end{aligned}
\]
again symmetric. This proves exchange by induction. Adding a given
stress last proves holomorphy.

Under a M\"obius map $g$ finite at $p$, the pushforward of
$f_p(x)\partial_x$ differs from $g'(p)^2 f_{g(p)}(w)\partial_w$ by
a global holomorphic vector field. Their principal parts agree, and
the original field is regular at infinity. The global field annihilates
the lower amplitude by infinitesimal covariance, with its weights
included. The remaining identity is
$K(p,x)=g'(p)^2g'(x)^2K(g(p),g(x))$. Induction starting with ordinary
covariance now gives the result, including reciprocal charts.
\end{proof}

This argument works formally for any central constant. For the
ordinary realization we use $c=1-6(t-1)^2/t$ throughout.

\subsection{Two caps and the graded pairing}

Use the ordered shared names of Section~\ref{sec:packets}. In sector
$r$ a cap is a finite separated configuration in the open unit disk
with $r$ named ordinary blocks, every private block of size at least
two, and any finite list of stresses. Allow the empty cap. Match
corresponding names across the cut, leaving all other blocks distinct.
Unlike sectors pair to zero. We take finite complex linear combinations
of compactly supported smooth tests in the separated configuration
spaces. A stress may also be evaluated at a separated point or integrated
on a contour. Local disk averages and radial averages of contours in
a vacant annulus give the same values by holomorphy.

For $\zeta=e^{-T+\ii\theta}$ let $B_\zeta(X,Y)$ be the amplitude pulled
back by $w=\zeta x$ and $w=1/y$ in the two caps. In particular the ordinary
factors are $|\zeta|^d,|y|^{-2d}$ and the holomorphic stress factors are
$\zeta^2,y^{-4}$. The change $w\mapsto\zeta/w$ gives symmetry, with
no conjugation of test coefficients. Write $C_{\lambda,j}$ for the
coefficient of $e^{-\rho T+\ii\ell\theta}T^j$ at $\lambda=(\rho,\ell)$.

\begin{lemma}\label{algebra:rank}
The mixed two-cap coefficients exist with finite total rank through
each finite degree cutoff, over all sectors and finite lists. Their
possible grades come from the ordinary grades by adding nonnegative
integers to each of $(\rho+\ell)/2,(\rho-\ell)/2$. The kernels are
bounded at large depth on fixed separated tests, in a finite test
seminorm.
\end{lemma}

\begin{proof}
Use the ordinary rank and compact estimates of Section~\ref{sec:packets},
with the real orders of Section~\ref{sec:shell}. Put
\[
 D_n=\sum_{x\in X}\bigl(x^{n+1}\partial_x+(n+1)h_x x^n\bigr),
 \qquad n\ge-1 ,
\]
omitting the weight at $-1$. Add a stress at a finite exterior $w$
before pulling back its weight. The terms of \eqref{algebra:rec}
involving the shrunk side are
\begin{equation}\label{algebra:exterior}
\begin{aligned}
 &\sum_{n\ge-1}w^{-n-2}\zeta^n D_n B_\zeta(X,Y)\\
 &\quad+\frac{c}{12}\sum_{n\ge2}(n^3-n)w^{-n-2}\zeta^n
       \sum_{x\in X_+}x^{n-2} B_\zeta(X\setminus x,Y).
\end{aligned}
\end{equation}
The factor $\zeta^2$ of a deleted stress is retained. All remaining
terms act only on exterior variables. Translation invariance replaces
$\zeta^{-1}D_{-1}$ by minus the sum of exterior translations in the
global chart. To handle $D_0$, dilate the inner cap by $\eta$ near
one, with all weights. This replaces $\zeta$ by $\eta\zeta$. Compare
coefficients first and then differentiate in $\eta$ to get
\begin{equation}\label{algebra:euler}
 D_0 C_{\lambda,j}
   =\frac{\rho+\ell}{2}C_{\lambda,j}
      -\frac{j+1}{2}C_{\lambda,j+1}.
\end{equation}
Reflection replaces $\ell$ by $-\ell$. Thus only positive $n$ in
\eqref{algebra:exterior} produce new orders. A tail from $n=N>0$
costs $O(|\zeta|^N)$ in every fixed test seminorm on compact separated
patches by the geometric series. Transpose derivatives onto the tests.
Starting with the ordinary bound, each addition after the translation
replacement preserves boundedness at some finite distribution order.
This proves the expansion and its error bound by induction, without
differentiating an asymptotic error in $\zeta$.

Here is why arbitrarily many insertions do not give arbitrarily high
rank at fixed cutoff $L$. First take $Y$ ordinary and add all stresses
of $X$ as exterior stresses after interchanging the disks. The factors
on $Y$ through $L$ belong to the span of words of positive $D_n$ and
their reflections of total index at most $L$ on a finite set of ordinary
factors. Indeed \eqref{algebra:euler} absorbs the zero terms into the
coefficients of shorter lists, and exterior derivatives act on $X$.
Choose finitely many $Y$ tests separating this finite span. The
corresponding evaluations give a finite family of factors on the
disjoint union of \emph{all} $X$ lists. Now add the stresses of $Y$
using \eqref{algebra:exterior} as written. For each $n$ the deletion
sum on $X$ is one operator on this union, pulling back from shorter
lists and summing with the displayed weights. Words in these operators
and positive derivatives still have bounded total index. This proves
the rank bound. The operations never increase the maximal logarithmic
degree.

For exterior supports through $y=0$ the global translation pulls
back to $-y^2\partial_y$ with the corresponding weight derivative.
All exterior Lie derivatives and fourth-order kernels are regular in
their local charts off the diagonals. In \eqref{algebra:exterior}
the new stress weight turns $w^{-n-2}$ into $y^{n-2}$ at $w=1/y$.
To justify the cancellations at the center, localize the tuple and
use $w\mapsto w/(1+bw)$ with fixed small $b$ making all $y+b$ nonzero
in the disk. The inner change is $x\mapsto x/(1+b\zeta x)$.
Its action on localized smooth tests, with weights, has a Taylor
expansion to any finite order with uniform seminorm remainder. This
gives the distributional expansions through the center and local
uniformity for the new stress by disk averaging. Equivalently one
may identify its coefficients by continuity from $y\ne0$. Ordinary
coordinates at zero were already allowed in the initial estimates.
The recurrence thus applies on both full disks.
\end{proof}

Let $E_r$ denote this cap space and set
\[
 B_\lambda=C_{\lambda,0},\qquad
 V_{r,\lambda}=E_r/\operatorname{rad} B_\lambda,\qquad
 V=\bigoplus_{r,\lambda} V_{r,\lambda}.
\]
The radical tests against the whole opposite cap space. We write
$[X]_\lambda$ for projection and $B$ for the orthogonal direct sum
of the induced symmetric bilinear forms. Each summand has a perfect
pairing by finite rank. Missing grades give zero summands. No
positivity is needed. Let $O$ be the graded
span \emph{in $V$} of projections of ordinary probes. A priori the
ordinary quotient is $O$ modulo the radical of the restriction of $B$.

\subsection{Modes and separation}

We give the contour argument in the conventions of
\cite[\S\S5.1--5.2]{Products}. In a cap integrate an additional stress
against $x^{n+1}\dd x/(2\pi\ii)$ on a circle enclosing its supports
and the origin, with room inside the unit disk. Call this operation
$M_n$. For $\overline M_n$ use the positive orientation in the
conjugate variable. All finite words admit nested contours.

\begin{proposition}\label{algebra:modes}
The prescriptions
\[
 L_n[X]_{\rho,\ell}=[M_nX]_{\rho-n,\ell-n},\qquad
 \overline L_n[X]_{\rho,\ell}=[\overline M_nX]_{\rho-n,\ell+n}
\]
give commuting Virasoro actions of charge $c$, preserving $r$ and
satisfying $L_n^\top=L_{-n}$ and its reflection. Write
$H=L_0+\overline L_0$ and $\mathsf S=L_0-\overline L_0$.
On grade $\lambda=(\rho,\ell)$, $\mathsf S=\ell I$ and
$N=\rho I-H$ is nilpotent, with
\begin{equation}\label{algebra:log}
 C_{\lambda,j}(X,Y)
   = B(N^j[X]_\lambda,[Y]_\lambda)/j! .
\end{equation}
\end{proposition}

\begin{proof}
At fixed positive separation, deformation across the empty annulus
gives
\[
 B_\zeta(M_nX,Y)=\zeta^{-n}B_\zeta(X,M_{-n}Y).
\]
Indeed the inner substitution $w=\zeta x$ gives the displayed factor,
and in $w=1/y$ the derivative sign cancels the reversed orientation.
Comparing constant coefficients proves descent and adjunction,
including the case of missing grades. Swapping two nested contours
takes the residue at their mutual pole in \eqref{algebra:rec}.
The simple pole differentiates the inner stress, the double pole
weights it by two, and the fourth pole differentiates the outer
monomial three times. Integration by parts on the inner contour gives
\[
 [L_m,L_n]=(m-n)L_{m+n}
    +\frac{c}{12}(m^3-m)\id_{\{m+n=0\}} I .
\]
The reflected formula follows in its own coordinate. The opposite
stress has no mutual pole since it is independent of the other
chiral variable. The mixed commutator vanishes.

The residue $M_0$ acts by $D_0$, the fourth pole making no
contribution. Adding and subtracting \eqref{algebra:euler} and its
reflection gives the spin identity and
$C_{\lambda,j}((M_0+\overline M_0)X,Y)
=\rho C_{\lambda,j}(X,Y)-(j+1)C_{\lambda,j+1}(X,Y)$.
Induction gives \eqref{algebra:log}. The bounded log degree at this
grade and nondegeneracy imply nilpotence.
\end{proof}

In particular a scale $s\in\C^\times$ acts by
\[
 D(s)=\exp\bigl(\log|s|\,H+\ii\arg(s)\mathsf S\bigr),
 \qquad D(\zeta)|_{V_{r,\lambda}}
     =e^{-\rho T+\ii\ell\theta}e^{TN}.
\]
There is no choice of branch because spin is integral. Translation
in depth recovers every logarithmic coefficient, even when a
particular entry has zero constant coefficient.

\begin{lemma}\label{algebra:span}
Negative-mode words in both chiralities on ordinary projections span
$V$. The empty cap $\Omega$ spans the entire degree-zero space and
$B(\Omega,\Omega)=1$. In sector zero,
\[
 V_{0,(2,2)}=O_{0,(2,2)}+\C\tau,\qquad \tau=L_{-2}\Omega ,
\]
with the reflected statement at $(2,-2)$. For an ordinary private cap
$X$ we have
\begin{equation}\label{algebra:stress}
 B(\tau,\tau)=c/2,\qquad
 B(\tau,[X]_{2,2})=J(X)=\ip{D_2 X}.
\end{equation}
Here the last expression means the cubic point push on the vacuum
marginal, including the primary weights.
\end{lemma}

\begin{proof}
First allow words with all integer indices. We prove simultaneous
spanning in all grades by induction on the number of stresses in a
cap. The case of no stresses is the definition of $O$. Assume the
claim for shorter lists. At one target grade take a functional killing
the word span, represented by a finite opposite cap combination.
Localize the other insertions in disjoint small closed
disks and keep one stress variable $p$ free. After projection the
functional is holomorphic in $p$ off these disks by the uniform
estimates of Lemma~\ref{algebra:rank} and the Cauchy formula.
On the annulus outside the disks each Laurent coefficient is the
functional applied to $L_n$ on the shorter cap at the corresponding
source grade. It vanishes by induction, since the shorter class is in
the word span. The complement of the disks is connected, so the
function vanishes there. Local partitions of unity cover every
separated configuration. Use the conjugate coordinate for a reflected
stress. Finite-dimensional duality completes each inductive step.

For $n\ge-1$ the residue on ordinary probes just differentiates and
weights their points, hence preserves $O$ by transposition to smooth
tests. Commuting nonnegative modes to the right gives negative-word
spanning. Degrees are nonnegative. Thus only ordinary projections
occur at zero, where Section~\ref{sec:packets} gives the product of
the two marginals in sector zero and zero in all other sectors.
The empty cap has norm one and is killed by modes $n\ge-1$ by the
empty contour. Negative words reaching degree two use only translations
unless they use a single index $-2$ on the vacuum. Its chirality is
fixed by the spin. Finally move $L_{-2}$ to the opposite cap and use
the commutator or the ordinary $L_2$ residue, respectively, to obtain
\eqref{algebra:stress}.
\end{proof}

\subsection{Simultaneous coefficients and products}

In a family of legs an incidence specifies which named blocks are
to agree. Each resulting class meets at least two legs, at most once
on each. At any intermediate cut one name is used for each class
meeting both sides. All statements below fix this incidence.

\begin{lemma}\label{algebra:trees}
The commuting finite extractions and rectangular remainder bounds of
Section~\ref{sec:packets} hold on buffered similarity trees with
finitely many stress slots. A constant-log projection in each external
leg depends only on its class in $V$. An internal coefficient at
$\lambda,j$ contracts the two complementary tensors by $B$ with
$N^j/j!$ on one end.
\end{lemma}

\begin{proof}
Let $F$ be the pulled-back mixed kernel and $F_0$ its ordinary kernel
after removal of all stress slots, with the same ordinary frame factors.
A cut with no ordinary point on one side has no effect on $F_0$ by
covariance. Use $F_0=1$ for no ordinary points. Initially work with
finite root coordinates. For some integers $m_e\ge0$,
\[
 G=\left(\prod_e|\zeta_e|^{2m_e}\right)F
    =\sum_\nu a_\nu(\zeta,\bar\zeta,u)\,\partial_u^\nu F_0
\]
as distributions in the ordinary local variables $u$. Indeed, expand
\eqref{algebra:rec} first. Each point difference factors into the common
ancestor slope times a smooth difference bounded away from zero at the
first separating vertex. A global derivative on an ordinary point
costs an inverse composite slope. The frame factors of the ordinary
points cancel against those in $F_0$, with the product rule for
derivatives. A finite power of each slope and its conjugate therefore
clears all poles, including those of deletion terms. The $a_\nu$ are
smooth up to zero collar sizes with all required seminorms bounded.
After transposition to the tests, Taylor expansion in each slot
multiplies the ordinary expansions by nonnegative integral powers of
$\zeta_e,\bar\zeta_e$. The interpolation and rectangular remainder
proof of Section~\ref{sec:packets} applies to $G$, uniformly in the
other slots, also for partial coefficients.

To divide out the powers, freeze every variable except one at a time.
In that cut $F$ is a two-cap kernel with tests independent of this
variable, after fixed frame changes. Lemma~\ref{algebra:rank} shows
that the coefficients of $G$ below $2m_e$ vanish identically, and
that the term at $2m_e$ has no positive log powers. These identities
persist on all partial coefficients. In slots $e$ where a remainder
below cutoff $L_e$ is desired, use cutoff $2m_e+L_e$ for $G$, with
$L_e>0$ off the spectrum. In every other unextracted slot use the
strict cutoff $2m_e$, so that its remainder is the identity. The
rectangular estimate still holds at this endpoint. In the proof by
splitting off a finite band followed by a higher remainder, the first
band term is bounded by a constant times $e^{-2m_e T_e}$ since it
has no logarithm. Dividing gives the product bound
$C\prod_{e\in I}e^{-L_e T_e}$ for the alternating remainder on $I$,
uniformly in unused variables.

Take any external projection first. The opposite diagram at fixed
remaining parameters is an opposite cap. Thus a radical vector gives
zero pointwise in those parameters and after all further extractions.
At an internal cut take that coefficient first and insert a basis
and its $B$-dual in \eqref{algebra:log}. Both are finite lists of cap
combinations. Commutation gives the stated contraction on extracting
the remaining slots.
\end{proof}

Write the three cap maps at $z,0,\infty$, $z\ne0$, as
\[
 w=z+\zeta_A x,\qquad w=\zeta_B y,\qquad w=1/(\zeta_C u).
\]
For small enough collars, multiplication by $\zeta_C$ gives a buffered
tree with finite root points $1/u$ if $u\ne0$. For spanning, caps
avoiding the center suffice. Indeed simultaneous translation of one
cap by $b$ differentiates by $M_{-1},\overline M_{-1}$ in $b,\bar b$.
On projection to degree $\rho$, every derivative of total order
greater than $\rho$ vanishes by the mode shifts. This argument acts
on translated smooth tests at fixed collars before comparison.
The projection is polynomial in the translation near zero. Localize
the supports in small boxes, then interpolate from translations
moving them off zero with room to spare. This works for any finite
set of grades at once.

For the actual three-cap coefficients through $u=0$ one can also
move the pole. In $w'=\zeta_C w$ apply
\[
 w'\longmapsto\frac{(1+b\zeta_C z)w'}{1+bw'}
\]
with small fixed $b$ avoiding zero for every $u+b$ on the localized
supports. Both child centers stay fixed. At $p=z,0$ the new child
coordinate in place of $x$ in $p+\zeta_i x$ is
\[
 \frac{(1+b\zeta_C z)x}
 {(1+b\zeta_C p)(1+b\zeta_C(p+\zeta_i x))}.
\]
The reciprocal coordinate becomes $(u+b)/(1+b\zeta_C z)$.
These changes with their weights act smoothly on compact test spaces
to every required Taylor order. The proof of Lemma~\ref{algebra:trees}
therefore applies, after smooth averaging of stress centers if needed.

For homogeneous classes $a,b,v$, write $A_z(a,b,v)$ for the three
constant-log projections. Define the product $Y(a,z)b$ at each output
grade by
\begin{equation}\label{algebra:prod}
 B(Y(a,z)b,v)=A_z(a,b,v)
   =A_1(D(z)^{-1}a,D(z)^{-1}b,D(z)v).
\end{equation}
The first equality uses the inverse of the finite pairing. For the
second, scale $w$ by $1/z$. The collar parameters become
$\zeta_A/z,\zeta_B/z,z\zeta_C$ and the log polynomials translate
by \eqref{algebra:log}. No infinite grade sum enters this definition.

\subsection{Ward contours and local coordinates}

For an amplitude $\mathcal A$ of finitely many projected caps in
projective coordinates and a rational vector field regular outside the
punctures, write the local components as
$f_i(\xi)=\sum_n f_{i,n}\xi^{n+1}$. At infinity use
$-\xi^2 f(1/\xi)$. Then
\begin{equation}\label{algebra:ward}
 \sum_{i,n} f_{i,n}\mathcal A(\ldots,L_n v_i,\ldots)=0 .
\end{equation}
Indeed at fixed collars sum the physical integrals of $f\mathcal T$
around the caps. The integrand is holomorphic on their complement.
On the disk of leg $i$ the vector component becomes
$\zeta_i^{-1} f_i(\zeta_i x)$. Its $n$th term contributes
$\zeta_i^n M_n$ and thus $L_n$ after projection. The positive tail
from $n=K$ has test seminorm $O(|\zeta_i|^K)$ on the contour.
Taking this leg first, Lemma~\ref{algebra:rank} kills the tail for
$K>\rho_i$. There are finitely many negative powers. The reflected
formula follows with the reflected orientation.

With the other names identified, the empty first cap leaves the
two-cap kernel at $\zeta_B\zeta_C$, so $Y(\Omega,z)b=b$.
With the second cap empty, take the output coefficient first at
small $|z|$. Translate the first disk from zero to $z$ and use the
translation polynomial proved above. Taking the first cap coefficient
then gives
\[
 Y(a,z)\Omega=\exp(zL_{-1}+\bar z\overline L_{-1})a .
\]
Only finitely many translation powers contribute at each output
grade, and \eqref{algebra:prod} extends this identity to all $z\ne0$.
Apply \eqref{algebra:ward} with $f(w)=1/(w-z)$ and first leg
$\Omega$. The expansions at zero and infinity give
\[
 \begin{aligned}
 B(Y(\tau,z)b,v)
 &=\sum_{j\ge0}z^{-j-1}B(L_{j-1}b,v)
   +\sum_{j\ge0}z^j B(b,L_{j+2}v)\\
 &=\sum_{n\in\Z}z^{-n-2}B(L_n b,v).
 \end{aligned}
\]
For fixed input and output grades at most one index contributes.
The reflected stress acts in the same way. Differentiating
\eqref{algebra:prod} and applying \eqref{algebra:ward} with $f(w)=w$
gives $\partial_z Y(a,z)b=Y(L_{-1}a,z)b$, and likewise in $\bar z$.

For a general puncture germ $h$ into a projective chart the prescribed
pullback is
\[
 h^*\mathcal T=h'^2\mathcal T\circ h+\frac{c}{12}Sh,\qquad
 Sh=\frac{h'''}{h'}-\frac32\left(\frac{h''}{h'}\right)^2.
\]
The scalar term deletes the stress slot. The chain rule for the
Schwarzian gives composition. To check the state action, factor the
slope $s=h'(0)$ on the left after subtracting the center. It acts by
$D(s)$. For a remaining change $g$ tangent to the identity, the cap
test changes by $x\mapsto g(\zeta x)/\zeta$. For the time-$a$ flow
of $\xi^{n+1}\partial_\xi$, $n\ge1$, this is the time-$a\zeta^n$
flow on the disk. Its infinitesimal action is $M_n$ by the Ward
residue, since the infinitesimal Schwarzian is the third derivative
of the vector field. Taylor expansion of the transported tests thus
gives $\exp(aL_n+\bar a\overline L_n)$ on projection. Products of
changes act in composition order, pushing the innermost change first.
Successively matching coefficients from degree two upwards factors
any finite tangent jet into these flows. Agreement through degree
$K+1$ gives a test difference $O(|\zeta|^{K+1})$ in each needed
seminorm, including the Schwarzian of the disk map. Taking $K>\rho$
makes the calculation finite at degree $\rho$.

In these frames use $f_i=(f\circ h_i)/h_i'$ in
\eqref{algebra:ward} and replace its right hand side by
\begin{equation}\label{algebra:schwarzian}
 \frac{c}{12}\sum_i
 \operatorname{Res}_{\xi=0}
  \bigl(f_i(\xi)Sh_i(\xi)\,\dd\xi\bigr)\,
 \mathcal A(v_1,\ldots,v_s).
\end{equation}
Indeed the physical contour pulls back to the local stress
\emph{minus} the scalar correction. At infinity first pass to the
reciprocal projective chart. This is a rule for local coordinates
at punctures, with the physical sphere fixed.

\subsection{Detection by ordinary caps}

\begin{proposition}\label{algebra:detection}
In every sector and grade $O=V$. The ordinary quotient maps
isometrically onto the mixed quotient. All the log forms, mode
actions and three-leg tensors above are consequently defined on the
space detected by ordinary tests.
\end{proposition}

\begin{proof}
For $1<q<4$ use the stress replacement of Section~\ref{sec:null}.
We recall why its grade-preserving property suffices. For a fixed
finite mixed minor, use the ordinary replacements with fresh private
blocks. One may add two private pairs in spare disks at each endpoint,
normalized to their vacuum projections. With these pairs all auxiliary
trees have the required buffers after localization, even for empty
endpoints. At a fixed main collar the vacuum projections delete the
padding by mixing, and the replacements give \eqref{algebra:rec}.
Taking the main coefficient first instead is legitimate by
Section~\ref{sec:packets}. The two normalized thermal leaves on an
inner cap supply the two thermal scale factors of the parent
normalization. Its stress coefficient carries $\zeta^2$ or
$\bar\zeta^2$ without a log shift. At a reciprocal point the
$y^{-4}$ or reflected factor stays inside the test. Each resulting
operation acts on a whole row or a whole column at the same main
grade. A minor larger than the ordinary rank therefore vanishes by
multilinearity, applying the projections one row and then one column
at a time. Off-center tests suffice by translation interpolation.
A maximal nonsingular ordinary minor at log index zero now spans
the full quotient. In particular both vacuum stresses are ordinary.

At $q=1$ use instead Section~\ref{sec:endpoint}. The needed inference
takes place \emph{before} quotienting by any ordinary radical.
For a private $X$ with $J_1(X)\ne0$, put $x=[X]_{2,2}$. By
\eqref{algebra:log} the ordinary vector
\[
 u=\frac{(2I-H)x}{(2/5)J_1(X)}
\]
pairs with every ordinary $Y$ as $J_1(Y)$. It pairs to zero with
$\tau$ since $H^\top=H$ and $H\tau=2\tau$. The same pairings
hold for $\tau$ by \eqref{algebra:stress}, since $c=0$.
Lemma~\ref{algebra:span} gives $u=\tau$. Reflection gives the other
stress.

To see directly why these two ordinary vectors suffice in all sectors,
take $a\in O$ homogeneous and consider $Y(\tau,z)a$ with all names
of $a$ passed to the output. Choose ordinary representatives of the
two input grades. Take a fixed output coefficient first while holding
the input collars at positive sizes. In the output disk the combined
inner test is an ordinary cap. Thus the output lies in $O$ at that
grade, even when paired against arbitrary mixed tests. The two input
extractions preserve this subspace, as is seen by applying any of its
annihilators first. By Lemma~\ref{algebra:trees} the result is the
desired product. Its stress formula isolates each $L_n a$ by fixing
the output grade, and reflection does the same for $\overline L_n a$.
Now apply negative-word spanning. Since $B$ is nondegenerate, an
ordinary cap pairs to zero against all ordinary caps precisely when
its image is zero. Formula~\eqref{algebra:log} gives the same
identification for every higher coefficient on this space.
\end{proof}

\subsection{Local measurements at independent scales}

\begin{proposition}\label{algebra:local}
Each fixed homogeneous state has a representative by finitely many
ordinary smeared probes in a shrinking disk, with fixed relative
radii and rotations and depth-dependent scalar multipliers. The
choice is independent of the exterior. For any finite family these
measurements converge weakly on separated configurations to the
simultaneously projected amplitude as the radii tend to zero at
arbitrary relative rates.
\end{proposition}

\begin{proof}
By Proposition~\ref{algebra:detection} it suffices to realize the
constant-log projection of one ordinary cap $X$ at $(\rho,\ell)$.
Choose $L>\rho$ off the spectrum. For every grade $(\sigma,k)$
below $L$ in the sector, list the functions
\[
 e^{-\sigma u+\ii k\phi}u^j
\]
including all powers from zero up to the maximal log degree there.
Fourier independence and independence of exponential polynomials
make the list independent on any open positive interval times the
circle. Choose a square invertible evaluation matrix at finitely
many offsets $(u,\phi)$ there. At base depth $T$ measure at depths
$T+u$ and twists $\phi$, including all frame factors. Invert the
matrix and keep the polynomial belonging to $(\rho,\ell)$.
On the truncated expansion it equals
\[
 e^{-\rho T}\sum_j C_{(\rho,\ell),j}(X,Y)(T+u)^j
\]
against an opposite test $Y$. Evaluate this polynomial at $u=-T$
and multiply by $e^{\rho T}$. Only the measurements at the chosen
positive offsets are needed. The operation is exact on the truncation
and its norm on errors is at most $C e^{\rho T}(1+T)^b$ for fixed
maximal degree $b$.

Apply this procedure in each external slot. Write each slot as its
finite reconstruction plus remainder. In a term with remainders
precisely on $I$, take the exact extractions in the other slots first.
The rectangular estimate on that partial coefficient bounds the
error after applying all the measurements. Summed over nonempty $I$
the bound is
\[
 C\left(\prod_i
 \bigl[1+(1+T_i)^{b_i}e^{-(L_i-\rho_i)T_i}\bigr]-1\right).
\]
It tends to zero independently of the relative depths. Fixed slopes
can be absorbed by $D$ and other puncture germs by the finite actions
above. All mesh limits precede these operations.
\end{proof}

For example, in a translated chart a single named mark smeared to
mass one at grade $(d,0)$ gives the original centered insertion by
continuity at fixed spectator positions. A single stress at grade
$(2,2)$ gives the value at the center by holomorphy, equivalently the
residue against $x^{-1}\dd x/(2\pi\ii)$ on the empty cap. It is
therefore $\tau$. Taking each such slot first recovers the separated
Ward amplitudes, now by ordinary measurements. These limits concern
the compatible correlations. They do not assert convergence in law
of a particular microscopic stress observable.

\section{The stress at the percolation endpoint}\label{sec:endpoint}

At \(q=1\) the stress has zero squared norm. We detect it by a term
linear in the depth, using just one four-site measurement to fix the
constant. The two-rate collision and the partner normalization follow
the argument in \cite[\S\S 3--5]{Perc}. Here we work entirely with
ordinary private configurations. In particular the calibration above
one uses two thermal leaves, so the rank argument must include rows
with several private blocks.

Write \(g_q(X)=\ip{X}_q\) for the marginal of a private configuration
and \(h=d/2\). Here \(D_j\) denotes the infinitesimal push by
\(z^{j+1}\partial_z\), including the primary factors, acting on
tests as \(\mathcal D_j^*\) of Section~\ref{sec:shell}. Thus
\(J_q(X)=g_q(D_2 X)\) applies
\(\sum_i(x_i^3\partial_{x_i}+3h x_i^2)\) to the marginal before
smearing. In particular, on a connected pair
\begin{equation}\label{endpoint:J}
 J_q(x_1,x_2)=h(x_1-x_2)^2 |x_1-x_2|^{-2d}.
\end{equation}
Use \(\zeta=e^{-T+\ii\theta}\), sites \(\zeta x_i,1/y_j\) and
respective factors \(|\zeta|^d,|y_j|^{-2d}\) per site. No block
joins the two sides. Take the harmonic with weight
\(e^{-2\ii\theta}\dd\theta/(2\pi)\) and denote its coefficient of
\(e^{-2T}T^j\) by \(C_{j,q}(X,Y)\). These are symmetric bilinear
forms by inversion \(z\mapsto\zeta/z\), which leaves \(\theta\)
unchanged.

\begin{proposition}\label{endpoint:log}
For all ordinary private tests,
\[
 C_{1,1}(X,Y)=\frac25 J_1(X)J_1(Y),\qquad C_{j,1}=0\quad(j\ge2).
\]
The opposite harmonic has the reflected formula with the same
constant. In the formal Ward space of Section~\ref{sec:algebra}
this realizes both vacuum stresses by ordinary probes. The bulk
logarithmic coupling in the normalization below is \(-5\).
\end{proposition}

\subsection{The two coefficients at fixed parameter}

\begin{lemma}\label{endpoint:rank}
For \(q>1\) sufficiently close to one,
\[
 C_{0,q}=\frac{2}{c}J_q\otimes J_q,\qquad C_{j,q}=0\quad(j\ge1).
\]
At \(q=1\) we have \(C_{1,1}=\lambda J_1\otimes J_1\) and
\(C_{j,1}=0\) for \(j\ge2\). In a common interval about order two,
the only other possible spin-two rate for nearby \(q>1\) is
\(\beta=1+6/\kappa\), with no positive powers of \(T\).
\end{lemma}

\begin{proof}
Use the low-order comparison of Section~\ref{sec:shell} on any
finite array, including all required pushed tests and a positive
pair in each slot. Suppress \(q\). The important point for the
kernel calculation is that the unsigned ground \(G_+\) is the
\emph{same} functional across row types. In fact in the last
record the cross parity tests are repeated copies of the same
indicator \((1+\eta\chi)/2\), since the completed cycles have one
bit across the protected patch and all within-side distances are
even. Excluding zero distances separately by the killed caps
leaves the unsigned ground multiplier \(1/2\) independent of
arity. The common exterior history and mark normalization give
\(G_+\) proportional to \(g\) on the array by comparison with the
vacuum product. In particular \(G_+D_1=G_+D_1^2=0\) by the
flow \(z/(1-az)\).

For total order and spin \((j,j)\), \(j=1,2\), the scalar shifts
from zero use \(D_1\) at first order and \(D_1^2,D_2\) at second
order. The homogeneous nonzero-spin cap terms vanish by the
empty-start and launch argument of Section~\ref{sec:shell}.
Thus the entire \((1,1)\) term vanishes, including on pushed
rows, and the \((2,2)\) cap forcing is constant after removal of
\(e^{-2T}\) and kills \(\ker J\). The same low-order comparison
isolates \(2,\beta\) as a group, with the sole unshifted strand
at count two, of rate \(A_2+\kappa/8=\beta\).

For \(q>1\) sufficiently near one the two terms have no positive
logarithmic powers and there is no homogeneous ambiguity at two.
The kernel vanishing propagates to all higher counts at that rate.
At \(q=1\) the count-two survival projection is resonant and
semisimple. On it the unit recurrence is
\(P(T+1)-P(T)=e^2 b_0\), with constant forcing \(b_0\) vanishing
on \(\ker J\). The complementary equation has a constant solution.
Thus the slope vanishes on this kernel, while the constant term
can survive there. Higher counts cannot raise the degree and
preserve the vanishing of the slope. Outer charts compose the
same pushes and shift depth by fixed offsets. The strict shell
loss bound in Section~\ref{sec:shell} makes the sum absolutely
convergent with these polynomial factors. The comparison through
chart centers follows by continuity in Section~\ref{sec:packets}.
The empty side contributes nothing in positive orders.

For the resulting form \(F=C_{0,q}\) above one and \(F=C_{1,1}\)
at one, the kernel inclusion in the first slot and symmetry give
\[
 F(X,Y)=\frac{F(Z,Z)}{J(Z)^2}\,J(X)J(Y)
\]
on adjoining a single pair \(Z\) with \(J(Z)\ne0\) by
\eqref{endpoint:J}. Choose it real and reflection invariant.
Mirror symmetry of the plane law then identifies the constants
for the two harmonics.

For \(q>1\) write \(a_q=F(Z,Z)/J_q(Z)^2\). To determine this
constant at a fixed such parameter use two centered private
pair leaves at \(a,b\) in the inner disk, with a single exterior
pair \(Y\) for which \(J_q(Y)\ne0\). Normalize each leaf of relative
vector \(r\) by \(|r|^{2d}\), take its scalar coefficient of order
\(H=3t/2-1\), then multiply by \(|a-b|^{2H}/K\), where \(K\)
is the squared norm of Section~\ref{sec:thermal}. Use separated
center smears with nonzero moment of \((a-b)^2\) and the normalized
shape tests there. The leaf and main coefficients commute by
Section~\ref{sec:packets}.

On \(C_{0,q}\) the physical leaf factors supply
\(|\zeta|^{2H}\), giving the normalized unit thermal pair at
\(\zeta a,\zeta b\). By Section~\ref{sec:null} its coefficient is
\[
 \frac{2h_{\ve}}{c}(a-b)^2 J_q(Y),\qquad h_{\ve}=H/2.
\]
Indeed negative antiholomorphic degrees are excluded by the
conjugate equation. Translation by \(\zeta b\) adds nothing since
the vacuum is center independent and the holomorphic first order
vanishes. At zero the Ward operator on a reciprocal spectator
\(z=1/y\) is \(-y\partial_z+h y^2\) inside the weight. This is
precisely the image of \(y^3\partial_y+3h y^2\) after it also
differentiates the weight \(|y|^{-2d}\).
On \(J_q\) the cubic push on \(a\pm r/2\) has center velocity
\(a^3+3ar^2/4\) and relative velocity \(3a^2r+r^3/4\).
Conjugating by \(|r|^{2d}\) leaves weight term \(h r^2\).
The degree-two corrections miss \(H<2\), and the relative Euler
derivative \(r\partial_r\) acts by \(H/2\) on this scalar coefficient
without logarithms. The projected operator is therefore
\(a^3\partial_a+3h_{\ve}a^2\). Acting at both centers on
\(K|a-b|^{-2H}\) and only then multiplying by \(|a-b|^{2H}/K\)
gives \(h_{\ve}(a-b)^2\). Comparison yields \(a_q=2/c\).
This calculation is at a single parameter and uses no uniform
lower bound on \(K\).
\end{proof}

\subsection{Common crossing bounds from a wired square}

Fix a real nonnegative reflection-invariant pair smear \(X_*\) in
small disks about two distinct nonzero real points strictly inside
the unit disk, so \(J_1(X_*)\ne0\). Denote by \(f_q(T)\) the tested
harmonic on \(X_*,X_*\) for the exact partition \(12|34\). We will
prove convergence of each fixed sample and a bound common to all
late samples. Throughout this argument take \(\kappa\) in a closed
left neighborhood of six in \((4,6]\). Every lattice limit is taken
first at fixed \(q\).

\begin{lemma}\label{endpoint:cross}
For any finite family of rectangles with prescribed positive buffers,
long crossings have a common positive lower bound under arbitrary
exterior data, for all sufficiently large lattice scales at each
\(q\). The same holds for dual crossings and for surrounding
circuits of either type in fixed buffered annuli.
\end{lemma}

\begin{proof}
Normalize a square to half-width one, with open perimeter as in
\cite[\S\S 13.1--13.2, pp.~78--79]{OAI}. In logarithmic conformal
radius loss time the force gap \(\theta=O-W\), initially zero,
has instantaneous reflection and generator
\[
 \frac{\kappa}{2}\partial_\theta^2+
 \frac{\kappa-4}{2}\cot(\theta/2)\partial_\theta
 \quad (0<\theta<2\pi)
\]
by \cite[Proposition 14.3, p.~89]{OAI}. Its scale and speed
densities are \(s'=\sin(\theta/2)^{-2+8/\kappa}\) and
\(2/(\kappa s')\). Both integrals are uniformly bounded. The
mean first hit of \(2\pi\) is bounded by their product, by
integrating the reflecting-to-killed mean time equation.
Given \(\ve>0\), choose \(L\) so this hit occurs before \(L\)
with probability at least \(1-\ve/2\) throughout.

By \cite[Lemmas 15.3--15.4, pp.~96--98]{OAI}, at sufficiently
small mesh for each \(q\) the first true winding switch occurs
by \(L\) with probability at least \(1-\ve\). The retained pocket
has conformal radius at least the initial radius times \(e^{-L}\).
Its Koebe disk, with slack for rounding, keeps the actual medial
Jordan loop outside the radius \(e^{-L}/8\) disk. A primal path
from the perimeter cannot cross this loop. Consequently the wired
boundary cluster misses the central square of half-width
\(a=e^{-L}/32\) with probability at least \(1-\ve\).

Couple any smaller boundary partition to wired using the ordered
one-edge kernels of \cite[Proposition 2.6]{DM}. Explore the wired
boundary cluster by testing incident edges with common uniforms.
The wired perimeter can be forced open since its endpoints are
identified. At exhaustion all edges to untouched vertices are
closed in both samples. The remaining free conditional laws agree,
so use one filling. Adaptive choices preserve the two marginals by
their own conditional kernels at every step. Thus the central
restrictions disagree with probability at most \(\ve\), also
for an exterior mixture such as the plane restriction.

In the self-dual invariant plane the square horizontal crossing
has probability at least \(1/2\). Its complementary dual crossing
is in a taller, narrower rectangle and implies a crossing of a
rotated translated square after clipping. The easy crossing of the
taller rectangle of half-width \(n\) and half-height \(4n\) has
at least this square probability. Positive association and the
planar crossing theorem \cite[Theorem 1, p.~2]{KST} give probability
at least \(c_0=\psi_4(1/2)>0\) for the long crossing of
\([-4n,4n]\times[-n,n]\). Use \(\ve<c_0/2\) in the coupling and
center a square of half-width \(\lceil6n/a\rceil\) on this bar.
The wired crossing dominates the plane one. Hence even the free
law in the enlarged square has probability at least \(c_0/2\)
at large scales. Every induced boundary partition dominates this
free law. For dual crossings compare primal data to wired
in an interior square and use its free internal dual faces, leaving
one mesh of slack.

To fit the prescribed buffer, take \(n\) a sufficiently small fixed
fraction of the short side. Place a row of bars extending beyond
both ends, with consecutive centers at most \(4n\) apart. A rotated
bar of width \(2n\) in each overlap spans the horizontal strips.
The long crossings then join by planarity and clipping. All enlarged
squares fit and positive association costs a fixed number of factors.
The same construction around four sides gives the circuits.
For opposite types in disjoint buffered bands, condition off each
band in turn.
\end{proof}

\subsection{Continuity of separating loops}

For finitely many punctures, record the multiset of splits by loops
putting at least two punctures on each side. On the lattice we use
the rounded medial drawing. The continuum bit is nonzero winding.

\begin{lemma}\label{endpoint:splits}
In the plane this record has a mesh limit at fixed \(q\). Its law
converges in total variation to the \(q=1\) law as \(q\downarrow1\),
also for punctures tending to distinct limiting positions.
\end{lemma}

\begin{proof}
We first work in a fixed wired square. We use the joint tree and
the switch and label conclusions of \cite[Propositions 14.3--14.4,
pp.~89--92, \S 15.2 and Lemmas 15.1--15.6, pp.~93--100]{OAI}
at fixed parameter. Include the limiting punctures among its
deterministic targets. Every retained loop has diameter bounded
below by the minimum pair spacing. In a matching in the closed
square the finitely many relevant macroscopic loops avoid all the
targets, so their bits persist for displacements tending to zero.
Positive clearance bounds the clock needed to reach the enclosed
targets by Lemma 15.3. There are finitely many full turns up to
each bounded time. The exhaustion on p.~98 and the common labels
in Lemmas 15.5--15.6 therefore give the canonical square record
including multiplicities. This requires no identification of the
whole traversal along the wall.

In target \(i\)'s clock write \(u_{ij}\) for separation from \(j\).
Starting at zero, let \(b_i^k\) be the successive alternating hits
of the opposite endpoint, and \(a_i^k\) the last hit of the starting
endpoint before \(b_i^k\). Count both directions. For the corresponding
loop labels the rule is
\begin{equation}\label{endpoint:labels}
 L_i^k=L_j^\ell
 \quad\Longleftrightarrow\quad
 k=\ell,\quad a_i^k<u_{ij},\quad a_j^\ell<u_{ji}.
\end{equation}
Indeed a shared successful label has a common interior state of its
excursion strictly before separation by the proof of
\cite[Lemma 15.6, p.~100]{OAI}. The prefix transports endpoint
contacts and their sides, hence also the ordinal. Conversely two
such starts on the common prefix are in the same excursion. A
completed earlier turn is common, and a return before the cut
would end both attempts. The overlapping interior state gives the
same default continuation to the same force access by
\cite[\S 15.2, pp.~95--96 and p.~100]{OAI}. This also covers a
completion at the split. A successful start exactly at a cut has
probability zero. The cut is a stopping time in that target's
clock and at a regular instantaneous wall there are returns
arbitrarily close on the right. We have used no restart at the
last hit.

\paragraph{Drivers and contacts.}
With \(v\) denoting clock time, the equations in this convention are
\[
 \dd\theta=-\sqrt\kappa\,\dd B+
       \frac{\kappa-4}{2}\cot(\theta/2)\dd v,\qquad
 \dd O=\cot(\theta/2)\dd v .
\]
The variable \(X=\cos(\theta/2)\) has drift
\(-(3\kappa-8)X/8\) and volatility
\(\sqrt{\kappa}\sqrt{1-X^2}/2\). These bounded coefficients give
tightness jointly with \(B\). The martingale identities including
cross variation pass to limits and pathwise uniqueness by the
square-root modulus identifies the joint law from convergent starts.
Retain the lifted side at a wall and use
\[
 \Delta W=\frac{2\sqrt\kappa\,\Delta B+(6-\kappa)\Delta\theta}
                 {\kappa-4}.
\]
The contact sets converge on compact horizons locally about each
contact. In fact a start within distance \(\delta\) of a wall hits
it before leaving a fixed small neighborhood with probability
tending uniformly to one by the scale formula. The mean time
to either boundary of that neighborhood is bounded by scale
distance to the wall times total speed mass. Apply these estimates
at first near-entrances in rational subintervals. In a coupling
with uniform path convergence they give nearby contacts in
probability, hence almost surely along a further subsequence,
and contacts cannot accumulate away from the limiting contact
sets. A true full crossing has a compact middle away from both
ends. Spurious full crossings cannot shrink to zero duration by
uniform continuity. Thus successive \(a_i^k,b_i^k\) converge.

\paragraph{Separation times.}
The radial equation for another point \(e^{\ii Z}\) is
\(\dd Z=\cot((Z-W)/2)\dd v\). Before collision this gives the
lower bound on limiting cut times by ordinary differential equation
stability. For the reverse bound we need a uniform estimate at
the approaching branch's own first near-entrance.

Uniformly in the force state,
\(\mathbb E|\theta_v-\theta_0|^2\le C v\), since
\((\theta-\theta_0)\cot(\theta/2)\) is bounded above. Applying
It\^o's formula also to \(\theta(2\pi-\theta)\) gives
\[
 \mathbb E\int_0^v|\cot(\theta_w/2)|\,\dd w\le C(\sqrt v+v).
\]
Indeed the test is Lipschitz and its derivative times the cotangent
dominates a positive multiple of the absolute cotangent minus a
constant. Stop first at bounded absolute drift integral and then
remove the stop. Choose the lift of \(Z\) nearest \(W\) and let
\(r=|Z-W|\) at entrance. On scaling space by \(1/r\) and time by
\(1/r^2\), the drift of \(W\) has expected total variation through
scaled time \(K_0\) at most
\(C|6-\kappa|(\sqrt{K_0}+rK_0)\), including a starting force at
the wall. Along any sequence with \(r\to0,\ \kappa\to6\) and
convergent normalized starting gap, the scaled gap therefore
converges up to compact pre-collision intervals to
\[
 \dd(X+\ii Y)=\frac{2}{X+\ii Y}\dd v-\sqrt6\,\dd B,
 \qquad |X_0+\ii Y_0|=1,\quad Y_0\ge0.
\]
In time \(\dd s=\dd v/(X^2+Y^2)\), if \(Y_0>0\) we have
\(Y=Y_0e^{-2s}\) and \(U=\operatorname{arsinh}(X/Y)\) solves
\(\dd U=\tanh(U)\dd s-\sqrt6\,\dd B_s\) for a time-changed
Brownian motion. Since \(Y_0\cosh U_0=1\), this gives
\[
 |X+\ii Y|\le \exp(-s+\sqrt6\,|B_s|).
\]
For real starting gaps use
\(\dd\log|X|=-\dd s\pm\sqrt6\,\dd B_s\) up to collision.
The changed equations exist for all finite \(s\).
For large \(A\), the event \(\sqrt6\,|B_s|<A+s/2\) for all
\(s\ge0\) has probability \(b>0\). On it the gap enters every
small level strictly before time \(K_0=2e^{2A}\) while staying
below \(M=2e^A\), since \(\dd v=|X+\ii Y|^2\dd s\).
Transfer only a strict entrance below a fixed \(\epsilon>0\)
before collision. Compactness of the closed upper unit semicircle
and pre-collision stability give probability at least \(b/2\)
to reach \(\epsilon r\) before \(Mr\) or time \(K_0r^2\) for
small \(r\) and \(\kappa\) close to six.

Choose \(\epsilon\) small, then \(0<p<2\) small, so that
\(\gamma=(b/2)\epsilon^p+(1-b/2)M^p<1\), by differentiating
at \(p=0\). Restart at the new radius after each trial until
swallowing or reaching a fixed small \(r_0\) with \(Mr_0<\pi\).
The conditional \(p\)-moment of the next radius is at most
\(\gamma\) times the present one to power \(p\).
Stopping this supermartingale bounds the escape probability by
\((r/r_0)^p\). Summing the time costs gives expected elapsed time
at most \(K_0 r_0^{2-p}r^p/(1-\gamma)\). On accumulation the
radii tend to zero, forcing swallowing by continuity. A finite
cut must be approached by arbitrarily small gaps, since away from
the tip the radial equation bounds approach speed to the rim by
a constant times the distance to it. Applying the estimate at the
first near-entrance gives the upper bound in probability, and
hence convergence of each cut together with its driving path.
Cuts are finite almost surely. An infinite common prefix would
yield infinitely many distinct common full turns winding both
points, contradicting local finiteness.

\paragraph{Joint tree and return to the plane.}
In a joint subsequential coupling take an old list and adjoin one
target. On each compact interval strictly before their cut, an old
branch determines the recentered clock, tip and lifted force access
by the disk automorphism and \cite[(14.11)]{OAI}. These quantities
depend continuously on the drivers there. The supremum of the
recentered times is at most the corresponding limiting new-target
cut. It has that cut's distribution by target invariance at six
and single-branch convergence, so equality holds almost surely.
The longest of the recentered prefixes is thus determined by the
old tree, with ties agreeing. Take endpoint values by continuity.
The shifted continuation conditional on this prefix and the entire
old tree has the fresh law from its lifted state. This follows by
recursive restart in \cite[proof of Proposition 14.4, pp.~91--92]{OAI},
generating the group containing the new target first and leaving
detached siblings to independent noises. After the final detachment
no old target uses the new noise. This identity passes to the
limit against bounded continuous tests of the old drivers, stopped
prefix, stopping time and shifted future by the continuity from
arbitrary starting states proved above. Induction identifies the
joint limit without recentering at a degenerate split.

The strict comparisons in \eqref{endpoint:labels} stabilize almost
surely in a subsequence coupling. Stop each list at the first start
strictly beyond all its cuts. This occurs at a finite index, eventually
the same in the coupling. All omitted labels wind at most one point.
Group equal labels and take their membership vectors as winding
bits, preserving repetitions of a split by distinct loops. This
gives total variation convergence of the wired-square record.

Finally enclose the punctures in a fixed box. By repeated use of
Lemma~\ref{endpoint:cross} in separate annuli, choose a larger box
with probability at least \(1-\ve\) of an intervening primal
circuit. Put this larger box inside the central region of the
wired-square coupling with error \(\ve\), leaving rounding slack.
With probability at least \(1-2\ve\) the edges agree and there is
a common circuit. Every separating loop meets the convex hull of
the punctures and cannot cross the circuit. The plane and square
records then coincide. At fixed \(q\) the plane mesh limits exist
by the Cauchy criterion in total variation on the countable record
space. Comparing \(q\) and one costs at most \(4\ve\) plus the
distance for the same fixed square. Let \(q\downarrow1\), then
\(\ve\downarrow0\). All comparisons allow moving punctures with
distinct limits.
\end{proof}

\subsection{Replacing point tests uniformly}

We need a relative error even when a point event has very small
probability. The following is the large-scale uniform version of
the one-arm comparison in \cite[Lemma A.1, pp.~16--18]{Potts}.
Use lattice units in this comparison and write \(\Lambda_a\) for
the square of half-width \(a\).

\begin{lemma}\label{endpoint:ratio}
Let \(\varnothing\ne D\subseteq\Lambda_u\), \(v\ge32u\).
Fix exterior edges beyond \(\Lambda_v\), boundary data and a target
strictly outside \(\Lambda_v\). Condition on an actual open path
from \(D\) to that target, assuming positive probability.
For any two such data with the same \(D\), the conditional
expectations of every nonnegative test on \(\Lambda_u\) differ
by at most \(C(u/v)^\alpha\) times the second expectation, with
common \(C,\alpha>0\) for \(u\) sufficiently large depending on
\(q\). The target can be chosen from the exterior data.
\end{lemma}

\begin{proof}
First compare the unconditioned probabilities of each configuration
on \(\Lambda_a\) under all boundary conditions on \(\Lambda_b\),
\(b\ge32a\). For ordered wirings the likelihood ratio of the larger
to the smaller is proportional to \(q^{-m}\), where \(m\) counts
the additional mergers. Opening edges can only reduce \(m\).
The marginal ratio is increasing as well by conditional FK
monotonicity. The wired/free ratio is therefore maximal at all
open. Even given these open inner edges under wired, a dual circuit
in a buffered intervening annulus has probability bounded below
by Lemma~\ref{endpoint:cross}. In the unconditioned wired sample
expose the outermost such circuit from outside. Its free interior
gives probability of all open inside \(\Lambda_a\) at most the
free \(b\)-box probability. Comparing the two evaluations of the
joint event bounds the maximum ratio. At the all-closed maximum
of the reverse ratio use a primal circuit under free conditions
and wired domination. The same extrema and stochastic order give
both bounds for intermediate wirings and hence for mixtures.

Let \(D\subseteq\Lambda_a\) for an intermediate scale and denote
the exterior datum at \(b\) by \(\Theta\). Given the configuration
\(\omega\) on \(\Lambda_a\), let \(p(\omega,\Theta)\) be the
probability of the required path. Let \(F(\omega)\) be the
probability of reaching \(\partial\Lambda_{2a}\) from \(D\)
inside that box, given \(\omega\) under wired conditions at
\(4a\). Let \(G(\Theta)\) be the probability that the target
reaches \(\partial\Lambda_{4a}\) using no edges of \(\Lambda_{4a}\),
given \(\Theta\) and all edges of \(\Lambda_a\) open. Then
\[
 c_1 F(\omega)G(\Theta)\le p(\omega,\Theta)
           \le F(\omega)G(\Theta).
\]
For the upper bound condition on the exterior of \(\Lambda_{4a}\)
and then increase \(\omega\) for the outer event. For the lower
bound the actual inner event costs at most a constant factor
relative to \(F\), by exposing an outermost open circuit between
\(3a\) and \(4a\). Its wired interior dominates the reference
restriction, with \(\omega\) still fixed. Similarly an innermost
open circuit between \(2a\) and \(3a\) gives an exterior dominating
the reference for \(G\). Join the actual two events by circuits
between \(3a/2,2a\) and \(4a,6a\) and a crossing from \(3a/2\)
to \(6a\). These five estimates use fixed buffers away from the
conditioned edges. Positive association gives the lower bound.

Write \(m_a\) for the marginal in the wired \(32a\)-box. By the
first comparison, restriction to this box and normalization, the
conditional law on \(\Lambda_a\) lies between common positive
multiples of
\[
 Q_a(\omega)=\frac{m_a(\omega)F(\omega)}
                  {\sum_{\omega'}m_a(\omega')F(\omega')}.
\]
Starting with \(b=v\), set \(a=\lfloor b/32\rfloor\),
\(b'=\lfloor a/2\rfloor\) and continue while \(b'\ge32u\).
In the annulus from \(b'\) to \(a\), require an open circuit
strictly surrounding \(\Lambda_{b'}\). This has probability
bounded below also under the path conditioning by positive
association. Consequently the two annulus marginals have a
common part of uniformly positive mass on this event, by taking
a small multiple of the corresponding restriction of the
\(Q_a\) marginal. Couple on this part. On failure draw the
residual annulus marginals. In either case complete the exterior
of \(\Lambda_{b'}\) by each law's conditional distribution given
its annulus.

On success the circuit fixes the inside wiring. It must already
reach the target on the outside by the last visit of a witnessing
path. The only remaining condition is the connection of \(D\)
to that circuit, so the interiors can be identical. On failure
repeat with each updated exterior datum and \(b=b'\).
There are at least \(c_2\log(v/u)-C_2\) trials. On the final failure
both conditional expectations are at most a common multiple of
the deterministic \(Q_u\) expectation, which is in turn at most
a common multiple of the original second expectation. Multiplying
by the failure probability gives the relative estimate. Mixtures
over admissible exterior data preserve it.
\end{proof}

\begin{lemma}\label{endpoint:samples}
For sufficiently large \(T_0\),
\[
 \lim_{q\downarrow1} f_q(T)=f_1(T)\quad(T\ge T_0\text{ fixed}),
 \qquad \sup_{q,\ T\ge T_0}|f_q(T)|<\infty .
\]
Here \(q\) ranges over the chosen neighborhood of one.
\end{lemma}

\begin{proof}
Work first with an inclusive partition of \(n\) sites, allowing
its blocks to merge and requiring at least two sites in each
block. Replace each site by two dual punctures approximating
\(z_i\pm r/2\) by the same translated offsets from the lattice
site. The new test asks that the witnessing primal cluster separate
these punctures in the complement of its embedded graph.

\paragraph{Fixed spacing.}
Thickening primal clusters gives the rounded interfaces. The
regions form a tree with primal and dual clusters as vertices and
loops as edges, since each new disjoint Jordan curve splits a region.
It suffices to take the finite hull of the punctures, using distant
surrounding circuits in the plane. A primal cluster separates a
pair precisely when its vertex lies on the tree path joining the
two dual puncture vertices. This follows by removing its regular
neighborhood, whose complementary components preserve the face
incidences of the embedded graph. Each block needs a common
primal vertex on all its paths.

An edge with at most one puncture on one side may be contracted
toward the other side.
That branch supports at most one path and the path already passes
through the attachment vertex. Thus no common vertex of two or
more paths is lost or gained on the remaining tree. If no edge
remains there is just one central vertex. The retained splits
determine this tree with the puncture placements, since rooting
at one puncture orders the opposite sides by inclusion, repeated
splits giving chains. Its bipartition is determined up to a single
global flip.

Average the plane test with its self-dual image, which has the same
expectation and tests dual clusters at punctures displaced by a
half-step. At fixed \(r\), with probability tending to one no loop
of diameter at least one quarter of the minimum spacing changes a
bit. Indeed it would meet the displacement and reach macroscopic
distance, precluded by a surrounding primal circuit between these
scales. Use Lemma~\ref{endpoint:cross} on separated bands. Smaller
loops have the same majority side in both placements, so the
contracted core is the same even in the one-vertex case.
The average thus tests the recorded tree with one fair choice of
color for all blocks. This averaging is in the plane, with the
wired square used only for the uncolored splits.
Lemma~\ref{endpoint:splits} gives convergence of the paired
probabilities at fixed \(r\) in the required order of limits.
The paired reference at sites \(0,1\) has strictly positive limit
at one by circuits about one puncture of each pair and joining
corridors of fixed positive width, using positive association.

\paragraph{Relative comparison.}
Fix \(d_0>0\) much smaller than all site distances, including in
the reference, and put
\[
 l=2r,\quad m=d_0(r/d_0)^{2/3},\quad
 v=d_0(r/d_0)^{1/3},\quad w=d_0.
\]
Use these physical half-widths with rounding slack. Change one
test at a time. At site \(i\) let \(U\) require that an intrinsic
component in the \(m\)-box passes its current test and reaches
the box boundary. Delete the edges of the \(v\)-box and let
\(S\) be the union of the exterior clusters passing all other
tests of \(i\)'s block, provided every other block also has an
exterior witness. Otherwise put \(S=\varnothing\). Let \(A\)
denote connection from the \(l\)-box to \(S\) in the full sample.

On the inclusive event \(E\) add primal circuits between \(l,m\)
around all paired sites and at \(i\), and between \(v,w\) at \(i\).
A witnessing cluster meets the puncture segment or the tested site
and also a distant test. Hence it touches the local circuit.
Its portion on or inside the circuit is connected to the circuit
by following paths towards the distant test up to first contact.
This portion still separates the punctures, since a complementary
path leaving the inside would hit the circuit. At \(i\) the path
extends to the \(m\)-boundary. For the other sites these local
witnesses lie outside the \(v\)-box, and connections visiting it
can be rerouted along the outer circuit. This gives \(U\cap A\).
Conversely on \(U\cap A\) a circuit between \(l,m\) at \(i\)
joins both paths and gives \(E\). Mergers preserve success.
All underlying events are increasing, so by positive association
the circuit failures cost a relative \(O((r/d_0)^\alpha)\) on
the respective events, by repeated buffered trials. We decrease
\(\alpha>0\) as needed.

Apply Lemma~\ref{endpoint:ratio} with \(D\) the \(l\)-box,
\(u\) the full rounded \(m\)-radius in lattice units and
exterior radius \(\lfloor v/\delta\rfloor-3\) for mesh \(\delta\).
Thus \(S\) is strictly exterior, and empty targets contribute zero.
Compare with the same translated conditioning to a deterministic
distant target, writing \(p_D(U)\) for its conditional expectation
of the indicator. This gives
\[
 \Pr(E)=\bigl(1+O((r/d_0)^\alpha)\bigr)p_D(U)\Pr(A).
\]
The event \(A\) is unchanged by switching the test at \(i\).
The common local factor ratio cancels on dividing by the unit
two-site probability to power \(n/2\). Explicitly, for all
paired tests \(E^s\), all point tests \(E^p\) and the corresponding
references \(E_2^s,E_2^p\),
\[
 \frac{\Pr(E^s)}{\Pr(E_2^s)^{n/2}}
  =\bigl(1+O((r/d_0)^\alpha)\bigr)
      \frac{\Pr(E^p)}{\Pr(E_2^p)^{n/2}} .
\]
All divisions are legitimate by finite energy on the lattice.
The point quotient has the normalization of
Section~\ref{sec:plane}, since the two-point density at unit
separation is one.
First take the mesh limit separately at each \(q\), then let
\(q\downarrow1\) at fixed \(r\), and finally \(r\downarrow0\).
One fixed small \(r\) bounds the point quotients near one, so the
common relative error gives convergence. Moving sites with distinct
limits give the same conclusion, hence uniformity on separated
compacts. Subtract the all-connected density from the inclusive
two-pair density for \(12|34\), now using absolute convergence.
At fixed \(T\) the full circle and the two smears form a separated
compact. The chart factors converge there, giving the first claim.

\paragraph{Uniform bound in depth.}
Around each mark take a box of radius a small fixed multiple of
its within-pair distance \(L_{\mathrm{in}}\) or \(L_{\mathrm{out}}\),
with the \(32\)-fold enlargements disjoint for all \(T\ge T_0\).
Each mark must send an intrinsic arm to its box boundary.
Conditioning outside the enlarged boxes in turn and using the
unconditioned comparison from Lemma~\ref{endpoint:ratio} bounds
this probability by a common multiple of the product of the four
plane arm probabilities. For each pair the product of its two arm
probabilities is bounded by a common multiple of its connection
probability. Add circuits between half and full box radii and
join the half-boxes by a bounded number of overlapping crossing
bars. Use Lemma~\ref{endpoint:cross} and positive association.
After unit normalization and the mesh limit at fixed \(q,T\),
the two-point law gives the bound
\(C L_{\mathrm{in}}^{-2d} L_{\mathrm{out}}^{-2d}\).
Including the chart factors leaves just
\(C|x_1-x_2|^{-2d}|y_1-y_2|^{-2d}\), uniformly bounded on the
smears. The Fourier weight has absolute mass one. This proves the
second claim without a common mesh threshold over depths.
\end{proof}

\subsection{Taking the collision as a group}

\begin{proof}[Proof of Proposition~\ref{endpoint:log}]
Fix \(T_0\) as in Lemma~\ref{endpoint:samples}, a step \(b>0\)
and \(T_n=T_0+nb\). Lemma~\ref{endpoint:cross} supplies the
uniform crossing hypothesis in Section~\ref{sec:packets}. For
the one signal at hand we obtain
\[
 \left|\det\bigl[f_q(T_{n+i_a+j})\bigr]_{
       1\le a\le s,\ 0\le j<s}\right|
       \le D^s (B_b/\sqrt{s})^{(n-1)s}
 \quad(n\ge1,\ i_a\ge0)
\]
for integer offsets, with common \(D,B_b\). We give the
denominator argument of \cite[Lemma 4.1 and the following
estimate]{Perc} to specify why fixed-sample convergence now
controls the sum of the two contributions.

Write \(U_q(z)=\sum_{n\ge0}f_q(T_n)z^n\) near zero. Choose
\(R_2>R_1>e^{2b}\) within the range of the finite real-order
expansion about the collision, and \(s\) large enough that
\(\theta_0 R_2<1\) for \(\theta_0=B_b/\sqrt{s}\).
For each \(n\ge1\) take a minor within a factor two of the supremum
over the offsets. If the supremum is zero take an exact column
dependence. Otherwise every row is a linear combination of the
selected rows with coefficients of modulus at most two by Cramer's
rule. The smallest singular value of the minor is at most the
\(s\)-th root of its absolute determinant. Hence there is a vector
\((a_0,\ldots,a_{s-1})\) of maximum coordinate modulus one whose
dot product with every row is \(O_s(D\theta_0^{n-1})\).

Set \(m=s-1\), \(Q_n(z)=\sum_{j=0}^m a_j z^{m-j}\) and truncate
\(Q_nU_q\) before degree \(n+m\) to obtain \(P_n\).
The omitted coefficients obey the row bound. Therefore
\(P_{n+1}Q_n-P_n Q_{n+1}\) has degrees only between \(n+m\)
and \(n+2m\), and is \(O((\theta_0 R_2)^n)\) on \(|z|\le R_2\).
Pick a circle of radius in \((R_1,R_2)\) avoiding every root
modulus of every \(Q_n\) by at least \(\delta/(1+n)^2\).
The sum of excluded lengths allows a common small \(\delta>0\).
On this circle \(|Q_n|\ge c_2(1+n)^{-2m}\). Indeed the leading
coefficient in modulus times the product of \(1+|\xi|\) over
roots \(\xi\) is at least one by normalization, and each ratio
\(|z-\xi|/(1+|\xi|)\) has the required lower bound of order
\((1+n)^{-2}\). The successive differences of \(P_n/Q_n\) thus
sum absolutely and uniformly there, with the initial bound from
Lemma~\ref{endpoint:samples}. The maximum principle bounds \(P_n\)
inside, uniformly even though the circle may depend on \(q\).
Taking subsequential limits in \(n\) gives a polynomial \(Q_q\)
of degree at most \(m\) and maximum coefficient modulus one, with
\(Q_q U_q\) holomorphic and uniformly bounded on \(|z|<R_1\)
by Taylor coefficient agreement.

Along a sequence \(q\downarrow1\) extract a subsequence with
\(Q_q\to Q\ne0\). Each Taylor coefficient of \(Q_q U_q\)
converges by Lemma~\ref{endpoint:samples}. The common bound
gives locally uniform convergence on the disk, identifying the
limit with \(Q U_1\) by continuation. Choose a small positively
oriented circle \(\Gamma\) about \(e^{2b}\) avoiding the roots
of \(Q\), excluding zero and isolating the group of
Lemma~\ref{endpoint:rank} for all sufficiently late parameters.
For each fixed \(n\),
\[
 -\frac{1}{2\pi\ii}\int_\Gamma U_q(z) z^{-n-1}\dd z
\]
converges to the endpoint integral. At each parameter separately
this integral is exactly the group's contribution at \(T_n\).
Indeed the finite expansion past the circle leaves a holomorphic
remainder. For \(e^{-\rho T}\) the generating function is
\(e^{-\rho T_0}/(1-e^{-\rho b}z)\), and
\((-\partial_\rho)^j\) gives the identity for a factor \(T^j\).
Only the real rates through this cutoff are used.

Write \(A_q=2J_q(X_*)^2/c\) and let \(V_q\) be the coefficient
at \(\beta\). For \(q>1\) the grouped expression is
\[
 A_q(e^{-2T}-e^{-\beta T})+(A_q+V_q)e^{-\beta T}.
\]
By \eqref{endpoint:J} and
\[
 \Delta=\beta-2=\frac{6-\kappa}{\kappa},\qquad
 \frac{\Delta}{c}=\frac{2}{3\kappa-8}\longrightarrow\frac15 ,
\]
the first term tends at fixed \(T\) to
\((2/5)J_1(X_*)^2 T e^{-2T}\).
The sample at \(T_0\) now forces a finite limit of \(A_q+V_q\).
Comparing also at \(T_1\) determines the slope of the endpoint
polynomial in Lemma~\ref{endpoint:rank}, giving \(\lambda=2/5\).
This uses neither continuity of individual residues nor any
uniform large-depth remainder.

\paragraph{The stress and its partner.}
Use only the formal Ward recursion, mode relations and negative-word
spanning of Section~\ref{sec:algebra}, proved there before ordinary
stress detection. Write \(H=L_0+\overline L_0\) for the dilation
operator here, \(x=[X_*]_{2,2}\), \(J_*=J_1(X_*)\) and
\(\tau=L_{-2}\Omega\). In the mixed space let
\[
 u=\frac{(2-H)x}{\lambda J_*}.
\]
The numerator is ordinary by the zero-mode pushes. The coefficient
of \(T\) is \(B((2-H)x,[Y]_{2,2})\), so \(u\) pairs with every
ordinary opposite projection just as \(\tau\) does, with value
\(J_1(Y)\). Against \(\tau\) both pairings vanish by adjunction,
\(H\tau=2\tau\) and \(c=0\). These tests suffice in the mixed
space. A negative word reaching \((2,2)\) uses only translations,
which preserve ordinariness, or the single \(L_{-2}\) on the
unique vacuum. Thus nondegeneracy gives \(u=\tau\) without
assuming nondegeneracy on ordinary probes alone.

Since \(L_0-\overline L_0=2\) on this grade, the vector
\(t_{\log}=-5x/J_*\) satisfies
\[
 (L_0-2)t_{\log}=\overline L_0 t_{\log}=\tau,\qquad
 L_2t_{\log}=-5\Omega,\qquad B(t_{\log},\tau)=-5 .
\]
Here \(L_2x=J_*\Omega\) by adjunction. Also \(L_1x\) is an ordinary
push with zero ordinary pairings by the \((1,1)\) calculation.
The only additional word there is \(L_{-1}\Omega=0\), so \(L_1x=0\).
The grades \((1,3)\) and \((0,4)\) are absent by the support
bounds and negative-word spanning, and higher positive indices
give negative total order. All other positive modes therefore
annihilate \(t_{\log}\). In particular
\[
 B(e^{-TH}t_{\log},t_{\log})
   = e^{-2T}\bigl(B(t_{\log},t_{\log})+10T\bigr).
\]
Reflection supplies the other stress. This gives the two ordinary
representatives required in Section~\ref{sec:algebra}.
\end{proof}

\section{Crossing by smooth spectral windows}\label{sec:crossing}

We show that cutting a sphere into disks and summing the products of
Section~\ref{sec:algebra} recovers a single separated correlation.
Two limit operations enter. At each puncture we want a fixed asymptotic
coefficient, whereas at each internal cut we want the value at a finite
depth. Uniform approximation on the real ray alone cannot justify the
first operation. For example, for \(a>0\) the functions
\(e^{-aT}(1-e^{-T})^n\) tend uniformly to zero on \(T\ge0\), yet their
coefficient at \(a\) is always one. We realize both operations by
integrals on the same product domain.

\subsection{The amplitude and its cuts}

At each puncture take a finite state, that is, a finite sum of homogeneous
vectors of Section~\ref{sec:algebra}. Fix a partition of
the named incidences on the legs. Each class has at least two incidences
and at most one on any leg. Blocks private to a representative remain
private. At a cut give each class meeting both sides one name, in the
same order on both sides. The contraction uses the complex bilinear
pairing \(B\) in reciprocal coordinates with these names identified.
This rule fixes the sector at every cut, even when several legs on
one side meet the same class. For an inclusive observable one sums
over the allowed exact global coarsenings, determining the names anew
for each one.

Write \(H=L_0+\bar L_0\), \(\mathsf S=L_0-\bar L_0\). On a grade
\(\lambda=(\rho,\ell)\) we have \(H=\rho I-N\) with \(N\) nilpotent
and \(\mathsf S=\ell I\). Put
\[
 D(b)=\exp\big((\log|b|)H+\ii(\arg b)\mathsf S\big),\qquad b\in\C^\times .
\]
Integral spin makes this single valued. At distinct finite points
\(p_i\) with translated coordinates, use the cap maps
\(x\mapsto p_i+b_i\zeta_i x\), where
\(\zeta_i=e^{-T_i+\ii\theta_i}\) and the fixed nonzero \(b_i\) are
small enough for disjoint closed disks. Include the factor
\(|b_i\zeta_i|^d\) for each ordinary site in that cap. Take the coefficient of
\(e^{-\rho_i T_i+\ii\ell_i\theta_i}T_i^0\) at each cap.
A cap \(X_i\) contributes \(D(b_i)[X_i]_{\lambda_i}\), since changing
the slope replaces \(T_i\) by \(T_i-\log|b_i|\) in the polynomial
and adds \(\arg b_i\) to the twist. Thus to insert \(v_i\) of grade
\(\lambda_i\) use an ordinary representative of \(D(b_i)^{-1}v_i\).
Such finite representatives exist also for the stress descendants
by Section~\ref{sec:algebra}.

Denote the result by \(\mathcal A(v_1,\ldots,v_s)\), suppressing
points, frames and incidence data. Taking any one cap first at fixed
values of the other parameters exhibits the rest as an opposite test.
The radical in this cap therefore gives zero before every further
extraction. Commutation of finite coefficients from
Section~\ref{sec:packets} and the change of slope just computed prove
independence of the representatives and auxiliary radii.
Use the finite coordinate action of Section~\ref{sec:algebra} for a
holomorphic puncture germ with nonzero derivative. This rule applies
one puncture at a time with all other collars fixed. M\"obius
covariance before extraction gives the same value in intersecting
projective charts, with the local inputs transported. In particular
we can use the reciprocal coordinate at infinity.

An admissible tree has a plane root, unit disks at the other vertices
and child maps
\[
 x\longmapsto p_e+b_e\zeta_e x,\qquad
 \zeta_e=e^{-T_e+\ii\theta_e},\quad b_e\ne0,\quad T_e\ge0.
\]
The closed child disks at \(T_e=0\) have positive clearance from one
another, the local punctures and the rim where present. Local punctures
are distinct and interior, and may occur at any vertex. On transporting
a frame to the root include the slope of every map on its path once.
For prescribed root frames one can equivalently undo the path action
on the inputs. The vertex tensors are the finite coefficients of
Section~\ref{sec:algebra} in the indicated frames, with \(D(b_e)\)
at the parent. At a variable edge of width \(M\) insert
\begin{equation}\label{crossing:edge}
 D(\zeta_e)m_M(H)
 = e^{-\rho T_e+\ii\ell\theta_e}e^{T_e N}
       \sum_{j\ge0}\frac{(-N)^j}{j!}m_M^{(j)}(\rho)
\end{equation}
on each grade. The sum terminates. In particular a log monomial
\(T^j e^{-\rho T}\) becomes
\((-\partial_\rho)^j[e^{-\rho T}m_M(\rho)]\), with derivatives
on the whole bracket.

\subsection{The windows and the crossing theorem}

Start with the smooth windows of \cite[\S3]{Products}. To specify
the convolutions, let all the following uniforms be independent and set
\[
 U=-2+\sum_{k\ge1}U_k,\quad
 U_k\sim\operatorname{Unif}[0,6/(\pi^2 k^2)],\qquad
 V=1+\sum_{k=1}^8 V_k,\quad
 V_k\sim\operatorname{Unif}[0,1/8].
\]
For a sum \(S_n\) of \(n\) independent copies of \(V\), independent
of \(U\), put \(\varphi_n(x)=\mathbb P(U\le x\le U+S_n)\).
This equals one on \([0,n-2]\) and vanishes off \([-2,2n-1]\).
For a sufficiently large integer \(M\) set
\[
 L=\lfloor M/\log^2 M\rfloor,\qquad b_*=\log\log M,\qquad
 a=b_*^{-1/2},\quad u=ab_*,\quad \alpha=1-e^{-b_*}.
\]
With \((x)_j\) the rising factorial, define
\begin{equation}\label{crossing:multiplier}
 \begin{aligned}
 p_M(\rho)&=e^{-u\rho}\sum_{j=0}^M
                 \frac{(a\rho)_j}{j!}\alpha^j,\\
 m_M(\rho)&=\varphi_L(\rho)+
             \big(\varphi_M(\rho)-\varphi_L(\rho)\big)p_M(\rho).
 \end{aligned}
\end{equation}
For \(\rho\ge0\) extending the first sum to infinity gives one
after the prefactor, with nonnegative summands. Hence \(0\le m_M\le1\)
on the spectrum. It fixes every grade through \(L-2\), including all
its logarithmic terms, and kills grades above \(2M-1\).
Thus \eqref{crossing:edge} gives a finite contraction, denoted by
\(\mathcal A_{\mathbf M}\).

\begin{theorem}[Buffered crossing]\label{crossing:theorem}
For every admissible finite tree with internal edges \(I\),
\(\mathcal A_{\mathbf M}\) tends to \(\mathcal A\) as the \(M_e\)
increase independently. On compact families with strict clearances,
nonvanishing slopes and bounded nonnegative depths, keeping a
designated reciprocal puncture at infinity fixed when present,
\begin{equation}\label{crossing:error}
 \big|\mathcal A_{\mathbf M}-\mathcal A\big|
 \le C\left(\prod_{e\in I}
           \big(1+e^{-c_0 M_e/\log M_e}\big)-1\right),
 \qquad c_0>0 .
\end{equation}
The estimate holds on small complex neighborhoods of these data,
with reflected parameters independent locally, and for every fixed
order of differentiation on smaller neighborhoods, with constants
allowed to depend on that order and the fixed data. The amplitude is
single valued and real analytic on separated configurations. Trees
giving the same points, frames and partition agree in the limit,
including trees with incompatible cuts.

In each slot telescope the windows at
\(M_j=\lceil\exp(j^2)\rceil\) from any sufficiently large initial
index. The series of fully contracted scalar bands converges absolutely
and locally uniformly in arbitrary band order.
\end{theorem}

\subsection{Stabilizing the ordinary diagram}

\begin{lemma}\label{crossing:padding}
The finite exterior projections and every finite internal coefficient
can be computed on a finite linear combination of ordinary diagrams
having at least two groups per vertex and at least two physical marks
on either side of every cut, including the exterior projection cuts.
Here a group is a child disk or a local mark.
\end{lemma}

\begin{proof}
The mixing estimate of Section~\ref{sec:packets} gives the product of
the two cap expectations at degree zero for private lists and zero
in a nonempty shared sector. Hence the entire degree-zero space is
spanned by the private vacuum \(\Omega\) at \((0,0)\), with
\(B(\Omega,\Omega)=1\). Indeed the limit in each twist excludes
every other character at zero, and boundedness excludes positive log
powers. A private pair in a spare small disk, divided by its positive
framed two-point expectation in disk units, has projection exactly
\(\Omega\). Taking this projection first deletes the pair, by testing
against the rest at fixed collars.

To represent a cap \(X\) at grade \(\lambda\), add
such a pair in a disjoint subdisk, giving the pair its own variable
depth and twist. Suppose a linear functional at \(\lambda\) vanishes
on all the padded cap classes at finite pair parameters. Represent
the functional by a finite combination of dual caps using \(B\).
Taking the enclosing coefficient first gives zero identically in the
pair parameters. Taking the pair projection next, and commuting these
two finite extractions, gives the functional on \([X]_\lambda\).
Thus every such functional kills \([X]_\lambda\). Finite-dimensional
duality gives exact spanning by finite combinations of padded caps.
This argument requires only finite coefficients, also when an empty
side is evaluated by covariance.

Use these representatives at every puncture. Add private vacuum pairs
as extra punctures wherever a vertex would have fewer than two groups.
If the root has a puncture at infinity, apply this rule to its
\emph{finite} groups alone. In particular, a single finite child gets
a second, disjoint vacuum slot before any rescaling.
Their vacuum coefficients delete these punctures even in each fixed
internal tensor by the same commutation. Every outgoing subtree now
contains at least two marks and a sibling supplies at least two on
the complementary side. Each new terminal cap has at least two groups.
There is room for the finitely many extra disks with strict margins,
locally in the chart parameters.
\end{proof}

Let \(E\) denote the exterior projection slots, including the added
ones. For each stabilized diagram write \(F\) for its ordinary plane
density times all site frame factors. In addition to the cuts in \(I\),
retain the variables in \(E\). By Section~\ref{sec:analytic}, \(F\)
extends jointly to copies, one per slot, of
\begin{equation}\label{crossing:domain}
 \mathcal D=
 \{z:\operatorname{dist}(z,[0,\infty))<\delta\}
 \ \cup\ \{z:\Re z>A_0+2\log(2+|\Im z|)\},
\end{equation}
with
\begin{equation}\label{crossing:weight}
 |F|\le C\prod_{e\in I\cup E} W(z_e),\qquad
 W(z)=\exp\big(C[(\Re z)_++\log^2(2+|\Im z|)]\big).
\end{equation}
The bound includes small joint neighborhoods of the positions, slopes,
shapes and twists. In both reflected coordinate systems the radial
factor is \(e^{-z_e}\). Compact sets of cap tests and the exterior
twist tori can be covered by finitely many patches. Integrating fixed
tests preserves the bound.

For a root puncture at infinity the same reduction works directly.
Use an off-center representative in the reciprocal frame
\(w=1/(b_\infty\zeta_\infty x)\), possible by continuity and finite
rank on ordinary caps. Scale the plane by \(b_\infty\zeta_\infty\).
The root marks from this cap are now \(1/x\) with factors
\(|x|^{-2d}\). The finite part of the tree fits in a fixed large
disk of radius \(R\). Divide its coordinates by \(R\) and give it
the incoming map \(y\mapsto R b_\infty\zeta_\infty y\).
The new disk has at least two groups by the finite-root rule above.
Its complement contains the two or more marks of the infinity cap.
Choosing \(|b_\infty|\) small gives strict margins. This realizes
the exterior variable at infinity on a finite root diagram with
all internal parameters unchanged.

On the real orthant \(F\) is bounded by Section~\ref{sec:packets}.
Sections~\ref{sec:packets} and~\ref{sec:shell} give, in each slot
with real spectators, for arbitrarily large \(P\) off the rates,
\begin{equation}\label{crossing:asymptotics}
 F(T)=\sum_{\rho<P}\sum_j A_{\rho j}T^j e^{-\rho T}
              +O_P(e^{-PT}).
\end{equation}
Here the rates are real and nonnegative, with common finite lists of
rates, spins and log degrees below each cutoff. The twist dependence
of each \(A_{\rho j}\) is a finite Fourier sum. It suffices that the
support restriction of Section~\ref{sec:shell} hold against smooth
tests at each finite precision. A forbidden continuous coefficient
nonzero at a point would survive integration against a small bump
at that point. The finite joint coefficients commute.
All these facts concern the continuum scalar after the real limits
have been taken.

One can also retain finitely many separated stress tests provided the
ordinary diagram after their removal is stable. In the Ward recursion
of Section~\ref{sec:algebra} cancel the ordinary frame powers first
and transpose the finitely many ordinary derivatives onto the compact
tests, including the product rule for their coefficients. Each inverse
point difference factors at the first separating vertex. Its inverse
common slope costs at most a constant times
\(\exp(\sum_e(\Re z_e)_+)\). The remaining difference is bounded
away from zero by the disk clearances, since \(|e^{-z_e}|\le e^\delta\)
and we may decrease \(\delta\) and the shape neighborhoods. This applies
separately to both reflected systems, also for derivatives and the
\(c/2\) deletion terms. Thus the integrated mixed expression obeys
\eqref{crossing:weight} with a larger constant. Real boundedness and
\eqref{crossing:asymptotics} then use the mixed coefficient estimates
of Section~\ref{sec:algebra} after clearing the powers of the slopes.
Boundedness is needed for the sum of the Ward terms.

\subsection{Fixed projections and the large-depth estimate}

We give the contour argument of \cite[\S\S3--4]{Products} in the
form needed to keep the exterior coefficients fixed. Write
\[
 G(w)=\mathbb E e^{wU},\qquad B_*(w)=\mathbb E e^{wV},\qquad
 K_n(w)=\int_{\R}e^{wx}\varphi_n(x)\,\dd x
       =G(w)\frac{B_*(w)^n-1}{w}.
\]
Direct integration over \([U,U+S_n]\) gives the removable value at
zero. For a uniform variable on \([0,h]\) the modulus of the transform
is at most \(e^{h(\Re w)_+}\min(1,2/(h|w|))\). Using the first
\(\lfloor c_1\sqrt{|w|}\rfloor\) factors in \(G\), with \(c_1\)
small, gives for \(v=\Re w\)
\begin{equation}\label{crossing:transforms}
 \begin{aligned}
 |G(w)|&\le C\exp\big(\max(-v,-2v)-c_2\sqrt{|w|}\big),\\
 |B_*(w)|&\le e^{v+v_+}\min(1,16/|w|)^8 .
 \end{aligned}
\end{equation}
In particular \(U\) has a smooth density by Fourier inversion, so
\(\varphi_n\) is smooth.

Put \(Z(w)=A+w+3\log(1+w)\) for \(\Re w\ge0\), with \(A\) sufficiently
large that the image lies in \(\mathcal D\). Use the upward contour
\(\Gamma=Z(\ii\R)\). Along it,
\(\Re z=A+\tfrac32\log(1+y^2)\) and
\(\Im z=y+3\arctan y\) for \(w=\ii y\).
For a test \(g\) set
\[
 \widehat g(z)=\int_{\R}e^{zx}g(x)\,\dd x,\qquad
 \mathcal L_g F=\frac1{2\pi\ii}\int_\Gamma
                         F(z)\widehat g(z)\,\dd z .
\]
We use \(g(x)=e^{-sx}\varphi_n(x)\) for fixed \(n,s\), giving
\(\widehat g(z)=K_n(z-s)\), and the tests
\[
 g_{\rho j}(x)=\psi_\rho(x)(\rho-x)^j/j!.
\]
Here \(\psi_\rho\) equals one near \(\rho\) and is supported in an
interval isolating this rate, extending to negative arguments if
necessary. Convolve an interval indicator with the density of a
sufficiently small rescaling of \(U+3/2\). By
\eqref{crossing:transforms} the resulting transforms on \(\Gamma\)
decay as \(e^{-c_3\sqrt{|y|}}\) times a fixed polynomial.
Polynomial factors in the test preserve this estimate by Cauchy
differentiation of the transform on unit circles. All the integrals
thus converge absolutely with the weight \(W\).

\begin{lemma}\label{crossing:extract}
With real spectators we have
\begin{equation}\label{crossing:fixed}
 \mathcal L_g F=\sum_{\rho,j}A_{\rho j}(-\partial)^j g(\rho).
\end{equation}
Products of the isolating integrals \(\mathcal L_{g_{\rho j}}\)
give the corresponding joint real coefficients. A spin \(\ell\)
is selected by the additional integral
\(e^{-\ii\ell\theta}\dd\theta/(2\pi)\) over the twist circle.
\end{lemma}

\begin{proof}
Subtract the sum in \eqref{crossing:asymptotics} with \(P\) larger
than the upper support bound of \(g\), and call the remainder \(R_P\).
On the closed right half-plane,
\[
 |R_P(Z(w))|\le C_P
   \exp\big(-P\Re Z(w)+C(1+|w|)^{1/4}\big).
\]
Indeed multiply the remainder by
\(\exp(PZ(w)-(1+w)^{1/4})\). The positive real ray is controlled
by \eqref{crossing:asymptotics}. On the imaginary axis the fourth
root absorbs the logarithmic growth of \(\Re Z\), all fixed powers
and the square of the logarithm in \eqref{crossing:weight}. The
interior growth is at most exponential in \(|w|\). Apply the maximum
principle on quarter-disks, first damping in the upper and lower
quadrants respectively by
\(\exp(-\ve e^{\mp3\pi\ii/8}w^{3/2})\), then let \(\ve\downarrow0\).

Move the remainder integral to \(Z(R+\ii\R)\) and send \(R\)
to infinity. For \(\Re z\) large the transform is bounded by
\(C_g\exp(P'\Re z-c_g\sqrt{|z|})\) for some \(P'<P\), by the same
uniform-factor estimate, choosing the support bounds strictly
inside \(P\). The difference \(P-P'\) and the square-root decay
absorb the fourth root, since \(|Z(w)|\) is comparable with \(|w|\)
at infinity and \(|Z'|\le4\). The connectors for each fixed displacement
vanish as well. For each subtracted monomial move back to the line
\(\Re z=A\), where Fourier inversion gives
\((-\partial)^j g(\rho)\). The intervening horizontal segments cost
only polynomial factors against the square-root decay. This proves
\eqref{crossing:fixed}. In particular the sign in \(g_{\rho j}\)
gives \(\mathcal L_{g_{\rho j}}F=A_{\rho j}\).

Write \(Q_n F(s)=\mathcal L_{\exp(-s\,\cdot)\varphi_n}F\).
For sufficiently large \(\Re s\) and \(|\Im s|\le1\),
\begin{equation}\label{crossing:split}
 \begin{aligned}
 Q_n F(s)&=F(s)+\mathcal E_n F(s),\\
 \mathcal E_n F(s)&=\frac1{2\pi\ii}\int_\Gamma
      F(z)\frac{G(z-s)B_*(z-s)^n}{z-s}\,\dd z .
 \end{aligned}
\end{equation}
To see this, use the quadrant estimate with \(P=0\) on \(F\)
itself, using real boundedness. Close the part
\(-G(z-s)/(z-s)\) to the right. The contours \(Z(R+\ii\R)\)
sweep that region once. Indeed \(\Re Z'>0\), their imaginary
coordinate increases strictly, and at fixed imaginary coordinate
the real part increases with derivative \(|Z'|^2/\Re Z'\) in \(R\).
The clockwise orientation and the minus in the kernel give \(+F(s)\).
Both \eqref{crossing:split} and \eqref{crossing:fixed}, the latter
with \(A_{\rho j}\) written as isolating integrals, now continue
in every spectator by \eqref{crossing:weight} and absolute convergence.
This order only uses the real-ray bound for real spectators.

For an integral of evaluations in the depth variable let its cost
be the total variation of the integration measure weighted by \(W\)
at the evaluation point. For \(\Re s\ge-1\), \(|\Im s|\le1\), on
\(\Gamma\) we have
\[
 |B_*(z-s)|\le C_Ae^{-\Re s},\qquad
 |G(z-s)|\le C_A e^{2(\Re s)_+-c_4\sqrt{|\Im z|}}.
\]
Indeed \(e^{2\Re z}=O_A((1+|\Im z|)^6)\), absorbed by the eight
inverse powers in \eqref{crossing:transforms}. The remaining
square-root decay pays for \(W(z)\). At \(|z-s|<1\) the removable
quotient \((B_*^n-1)/(z-s)\) costs at most \(n C^n\) by a geometric
sum and the derivative bound on the unit disk. In the split formula
\(s\) stays a fixed distance from \(\Gamma\). We obtain
\begin{equation}\label{crossing:costs}
 \begin{aligned}
 \operatorname{cost}(Q_n(s))&\le C\exp(Cn+2(\Re s)_+),\\
 \operatorname{cost}(\mathcal E_n(s))&\le
     C e^{2\Re s}(C_Ae^{-\Re s})^n
                      &&\text{for sufficiently large \(\Re s\)}.
 \end{aligned}
\end{equation}

Finally, apply any fixed isolating integrals in the other slots to
both continued identities. In the next real variable the finite
expression for \(Q_n\) differs from evaluation by
\(O_n(e^{-(n-2)T})\) by \eqref{crossing:costs}, with the previous
tests fixed. For any requested precision take \(n\) more than two
above it. Since \(\varphi_n\) equals one through that precision,
uniqueness of the polynomial coefficients in
\eqref{crossing:asymptotics} identifies the new contour coefficients
with the next real extraction. Iterate using commutation of the
finite real coefficients. The absolute bounds allow the Fourier
integrals throughout.
\end{proof}

\subsection{From large depths to all buffered cuts}

\begin{proof}[Proof of Theorem~\ref{crossing:theorem}]
Keep the isolating integrals of Lemma~\ref{crossing:extract} at all
exterior slots. In each internal slot put
\[
 s(w)=T+u+a\log(1-\alpha w),\qquad
 \mathcal T_M f(T)=\sum_{j=0}^M [w^j] f(s(w)).
\]
This is Taylor evaluation at \(w=1\), where \(s(1)=T\). On
\(e^{-\rho T}\) it gives \(e^{-\rho T}p_M(\rho)\) by the binomial
series. Differentiating in \(\rho\) shows that the operation
\[
 R_M=\mathcal T_M Q_M+(1-\mathcal T_M)Q_L
\]
acts on the finite exponential polynomials precisely by
\eqref{crossing:multiplier} and its derivatives. Thus applying these
operations in all internal slots gives the finite tensor contraction
\(\mathcal A_{\mathbf M}\). Indeed the joint coefficients are the
real ones by Lemma~\ref{crossing:extract}. Splitting at any edge with
a pair of dual bases inserts \(N^j/j!\) for its \(j\)-th log
coefficient by Section~\ref{sec:algebra}. Multiplying by
\((-\partial_\rho)^j[e^{-\rho T}m_M(\rho)]\) and summing over \(j\)
gives exactly \eqref{crossing:edge} with the twist restored.

On a small fixed complex neighborhood of a bounded box of target
depths, decompose the difference from evaluation as
\begin{equation}\label{crossing:difference}
 R_M-1=(\mathcal T_M-1)+\mathcal T_M\mathcal E_M
                           +(1-\mathcal T_M)Q_L.
\end{equation}
Only the germ near \(w=0\) in the middle term needs
\eqref{crossing:split}. We estimate each term as an integral of
evaluations of the original scalar.

On \(|w|\le r_M=1+1/(2\log M)\) the real part of \(1-\alpha w\)
is at least \(1/(2\log M)\) and its modulus at most \(2\). Hence
\[
 -a\log2\le\Re(s(w)-T)\le u+a\log2,\qquad
 |\Im(s(w)-T)|\le\pi a/2 .
\]
Since \(a\to0\), the whole image stays in the tube of
\eqref{crossing:domain} with \(\Re s\ge-1\), \(|\Im s|\le1\).
Cauchy's integral for the Taylor tail at one has kernel
\(1/(w^{M+1}(w-1))\) against \(\dd w/(2\pi\ii)\) and mass at most
\(r_M^{-M}/(r_M-1)\). In the first term we pay \(W(s(w))\). In the
last we pay the cost of the entire unsplit kernel \(Q_L(s(w))\).
By \eqref{crossing:costs} the two tails together cost at most
\[
 C\log M\exp(-c_5 M/\log M+CL+Cu).
\]
On the smaller circle \(|w|=1/2\) we have \(s(w)=T+u+O(a)\), so the
split applies on this disk for large \(M\). Evaluation of the Taylor
polynomial costs at most \(2^{M+1}\) by Cauchy's formula. With the
second estimate of \eqref{crossing:costs} the middle term costs at most
\(\exp(-Mu+O(M+u))\). Since \(u\to\infty\) and \(L=o(M/\log M)\),
the total cost in \eqref{crossing:difference} is
\(O(\exp(-c_0M/\log M))\).

Insert such differences on any subset of \(I\), with evaluations
on the remaining internal slots. The product bound
\eqref{crossing:weight} pays for the product of the costs by Fubini,
with one fixed constant for all exterior integrals. Expanding the
product of the \(R_{M_e}\) about evaluation gives
\eqref{crossing:error} for the difference from the exterior projection
of \(F\) at the actual internal parameters. Cauchy's inequalities on
smaller neighborhoods give the asserted derivative bounds. The
finite slope and germ actions preserve these estimates, using a
fixed finite basis at every required exterior grade on each patch.

At finite internal depths, composing the similarities gives exactly
the plane diagram used to define \(\mathcal A\), with the full
transported slopes. Exterior projection deletes the added vacua and
identifies the same states by Lemma~\ref{crossing:padding}. This gives
the desired value for each tree separately. It proves agreement on
overlaps without identifying the individual intermediate grades of
different cuts. The flat definition with only exterior projections
gives local analyticity everywhere off the diagonals and permutation
covariance with the names carried along.

For the last assertion, use the first window and successive
differences \(R_{M_{j+1}}-R_{M_j}\). Each difference has a
representation with cost bounded by the sum of the two errors.
These bounds are summable, and each first window has finite cost.
The product estimate therefore proves absolute normal summability of
the scalar contractions in these bands. Moreover
\(L(M_{j+1})>2M_j+2\) eventually, so the bands have bounded overlap.
\end{proof}

\subsection{Local products and changes of channel}

The empty amplitude is one. A single leg must be private and has value
\(B(v,\Omega)\) in its standard frame. At \(0,\infty\) in reciprocal
frames the two collar parameters enter by their product. The joint
constant in the two log variables is \(B(v,w)\) for matching grades
and names, with zero for different grades. The three-leg amplitude
at \(z,0,\infty\) is \(B(Y(a,z)b,v)\) by Section~\ref{sec:algebra}.

For example put \(a,b,v,w\) at \(x,y,0,\infty\) with the standard
translated and reciprocal frames. Keeping the same global partition,
the following expressions give their common amplitude in the indicated
regions.
\[
 \begin{array}{ll}
 \displaystyle\lim_{M\to\infty}
 B\big(Y(a,x)m_M(H)Y(b,y)v,w\big), & |x|>|y|>0,\\[2mm]
 \displaystyle\lim_{M\to\infty}
 B\big(Y(b,y)m_M(H)Y(a,x)v,w\big), & |y|>|x|>0,\\[2mm]
 \displaystyle\lim_{M\to\infty}
 B\big(Y(m_M(H)Y(a,x-y)b,y)v,w\big), & 0<|x-y|<|y|.
 \end{array}
\]
For the first product take a disk about zero with
\(|y|<R<|x|\). In disk units the two inner states are scaled
by \(D(1/R)\), so their product at \(y/R\) equals
\(D(1/R)Y(b,y)v\) by the three-leg scaling identity.
The parent supplies \(D(R)\), cancelling this change even at finite
width because \(m_M(H)\) commutes with it. Interchange the points for
the second product. For the iterate, take a disk about \(y\) with
\(|x-y|<R<|y|\). The same cancellation gives the last formula.
Thus associativity and exchange hold for these summed matrix elements
on overlaps and by continuation of the separated amplitude.

In fact the three-leg tensors suffice. Move all punctures to finite
positions, transport their frames, and choose an origin off the sites
and their finitely many perpendicular bisectors. The radii are
positive and distinct. Insert vacua at zero and infinity and draw
concentric circles strictly between successive radii. This realizes
the amplitude by successive products on \(\Omega\) in increasing
order of radius, paired finally against \(\Omega\), with independent
windows between the products. At each circle retain the names induced
by the original partition. The same construction applies to a vertex
of higher valence with its incident grades fixed. The error estimate
on the original tree uses exact tensors at these vertices. It also
applies to a refinement that is itself an admissible buffered tree.

The limit satisfies the Ward identities of Section~\ref{sec:algebra}
by its identification with the projected amplitude. In a general
frame \(h_i\) into a projective coordinate, the sum of the local
mode insertions for \(f_i=(f\circ h_i)/h_i'\) has right hand side
\[
 \frac{c}{12}\sum_i\operatorname{Res}_{\xi=0}
       \big(f_i(\xi)Sh_i(\xi)\,\dd\xi\big)\,\mathcal A(v_1,\ldots,v_s).
\]
It vanishes in projective frames. The reflected formula uses the
reflected Schwarzian. For translated finite coordinates,
\[
 \partial_{p_i}\mathcal A
       =\mathcal A(\ldots,L_{-1}v_i,\ldots),\qquad
 \partial_{\bar p_i}\mathcal A
       =\mathcal A(\ldots,\overline L_{-1}v_i,\ldots).
\]
Indeed the fixed exterior integrals permit differentiation of the
flat diagram in \(p_i\). At fixed collars the derivative is
\((b_i\zeta_i)^{-1}\) times the translation residue \(M_{-1}\)
on that cap. On a smooth ordinary test this residue is simultaneous
translation of its sites, and can be transposed to the test.
Such tests span by finite rank and continuity. The factor \(e^{T_i}\)
shifts a test \(g(x)\) to \(g(x-1)\), while the phase shifts the
selected spin by one. Choose the support small enough to isolate both
the original rate and, after translation, the shifted rate. Thus we select grade
\((\rho_i+1,\ell_i+1)\) of the translated cap and use
\(b_i^{-1}D(b_i)L_{-1}=L_{-1}D(b_i)\).
Reflection reverses the spin shift. This proof takes no commutator
with a spectral cutoff.

On finite-dimensional spaces of external inputs the estimates hold
in every multilinear norm, by choosing bases. With an open output one
tests against finitely many dual grades. The absolute convergence is
for complete contracted bands. It gives no sharp spectral summation
or operator-norm convergence on a completion.

\section{Recovery from ordinary point values}\label{sec:recovery}

Which of the orders in Section~\ref{sec:shell} actually occur?
We give a reconstruction that works without that list or even a
reality assumption on the exponents. Exponents differing by
$2\pi\ii$ give identical sequences at integer depths. We use large
integer depths to find the dimension of a whole band, then vary
the depth and angle on one side of a basis matrix to measure the
two generators. At a second, shallower depth we can undo the
dilations while keeping the errors in the measured exponents small
enough to recover individual coefficients. For a finite sum of
polynomial exponentials, the use of shifted Hankel matrices to recover
a multiplication operator is classical. See, for example,
\cite[Theorem~2.3 and Propositions~3.5--3.6]{HKM}.
Here the finite band itself is unknown, and the samples include all
higher bands.

\begin{theorem}\label{recovery:theorem}
Fix $1\le q<4$ and a real $L\ge0$. Given the site weight $d$ and
the exact normalized ordinary continuum densities, there is a sequence
of tests using only finitely many separated point values at each
stage, with the following properties for the detected space of
Section~\ref{sec:algebra}.
\begin{itemize}
\item The tests return a list of occupied grades $(\rho,\ell)$ through
$\Re\rho\le L$, resolved by number of shared blocks. The list length,
spin labels, dimensions, Jordan block counts and indices of ordinary
point bases eventually stabilize at their exact values. The exponents
$\rho$ converge to their exact values.
\item In those bases the pairing, the two sets of Virasoro modes
between the retained grades and all product matrices with the three
grades retained are limits of the tests. The dimensions of the joint
kernel of the positive modes, both on a whole grade and on its
dilation eigenspace, are eventually exact.
\end{itemize}
No candidate exponents, gap bounds or multiplicities are needed.
The assertion is pointwise in $q,L$ and gives no criterion
for stopping at a finite stage.
\end{theorem}

\subsection{A remainder uniform over the probes}

Enumerate caps $X_i$ on all finite tuples of distinct nonzero points
of the unit disk with rational real and imaginary parts. Include all
allowed partitions, ordered shared blocks and the empty cap. Use the
same list at the reciprocal end. Let $P_\lambda(X)=[X]_\lambda$ denote the
projection at $\lambda=(\rho,\ell)$, with the shared names understood.
These point vectors span at each grade. Indeed, pairing against a
finite dual basis of ordinary tests gives continuous coordinates by
Sections~\ref{sec:packets} and~\ref{sec:algebra}. Integrating them
gives the smeared vectors. A linear functional vanishing at all the
rational points therefore annihilates every ordinary projection, hence
the entire grade. The same continuity gives the pairing formula at
points.

Divide each probe of arity $m_i$ by the weight of
\eqref{packets:weights},
\[
 w_i^*=e^{(1+m_i)^2}\delta_i^{-m_i},
\]
where $\delta_i$ is $2^{-12}$ times the minimum of $1$, the distances
to zero and to the rim, and the pair separations, ignoring empty
minima. Section~\ref{sec:packets} gives a uniform endpoint bound
$C_0 C_1^{m_i}\delta_i^{-d m_i}\le C_2 w_i^*$ at unit step. The
constants are unnecessary for the tests. The weights are bounded on
compact separated neighborhoods away from zero and the rim.

Augment the divided list by all shifts $(u,v)$ with rational $u\ge0$
and rational angle $v$ in radians, including $(0,0)$. For two
shifted indices write $M_{ij}(a)$ for the value of \eqref{packets:pair} at
depth $a+u_i+u_j$ and angle $v_i+v_j$, divided by $w_i^*w_j^*$.
Use zero for unequal link counts. The common depth $a$ is a positive
integer. On the band $\Re\rho\le K$ let $H=L_0+\overline L_0$,
$\mathsf S=L_0-\overline L_0$ and let $B$ be the direct sum of the
constant bilinear forms. Write $X$ for the
matrix whose columns are the band projections of the divided probes
acted on by $e^{-u_i H+\ii v_i \mathsf S}$.

\begin{lemma}\label{recovery:uniform}
For every fixed $K\ge0$ there are $C<\infty$ and $\eta>0$ such that
\begin{equation}\label{recovery:band}
 M(a)=X^{\mathsf T}B e^{-aH}X+E(a),
 \qquad \sup_{i,j}|E_{ij}(a)|\le C e^{-(K+\eta)a}.
\end{equation}
\end{lemma}

\begin{proof}
The entries are uniformly bounded by using one packet and adding
$a-1$ to one end shift. For $x,y\in\ell^1$ put
$c_a=x^{\mathsf T}M(a)y$. The shifted determinant estimate of
Section~\ref{sec:packets} gives
\[
 \left|\det[c_{a+p+l}]_{p,l=0}^{s-1}\right|
 \le (C_2^2\|x\|_1\|y\|_1)^s
       (B_1/\sqrt{s})^{(a-1)s}.
\]
Here $p,l$ are added to the respective end shifts. Expand first in
the rows and then the columns, passing from finite sums by absolute
convergence. This step uses summability after division by $w_i^*$.

Thus the meromorphy argument in the proof of
Theorem~\ref{packets:ordinary} applies to the entire shifted array.
In particular $\sum_{a\ge1}M(a)z^a$ is meromorphic in the entry
supremum norm. This is the step that allows the number and arity of
the probes to grow. A compact-patch estimate alone would leave the
error on the new probes uncontrolled.

Choose $\eta>0$ with no real orders in $(K,K+2\eta]$.
For each fixed entry the one-cut expansion identifies the principal
parts inside $|z|\le e^{K+\eta}$. Terms with equal $e^{-\rho}$ are
added first, including all spins. Indeed, each retained sequence
$e^{-\rho a}a^j$ has a rational series with its only pole at
$e^\rho$, obtained by applying $(z\partial_z)^j$ to the geometric
series. The fixed entry remainder has analytic series on a slightly
larger disk by expanding inside the gap. The sum of the retained
terms is the first term of \eqref{recovery:band} by
\eqref{algebra:log} and the bilinear adjoint relations.
Subtracting the array principal parts and applying Cauchy's estimate
on $|z|=e^{K+\eta}$ proves the uniform bound.
\end{proof}

\subsection{Finding the occupied grades}

Set $K=3L+1$ for the rest of the proof. At stage $n$ use the first
$n$ augmented probes. All searches for sublists below use only the
first $n$ entries of the indicated enumeration, ordered by largest
index and then lexicographically. Return a blank at any stage with
too few entries, a failed search, an inadmissible sample geometry
or inconsistent provisional answers.

\begin{lemma}\label{recovery:generators}
The dimension $R$ of the band through $K$ is eventually exact.
In an eventually fixed basis the tests approximate $H,\mathsf S$ with
error $O(e^{-b n^3})$ for some $b>0$. They identify the occupied
pairs $(\rho,\ell)$ in this band, with exact spins for large $n$ and
errors $O(e^{-b' n^3})$ in the exponents for some $b'>0$.
\end{lemma}

\begin{proof}
The augmented columns span the band. The functions
$e^{-\rho u+\ii\ell v}u^j$ for distinct triples are
linearly independent on the shift set. By continuity one may work
on all offsets, separate spins by Fourier integration and then use
independence of exponential polynomials. For the last step, applying
sufficient powers of $\partial_u+\rho'$ for the other exponents
kills their terms and acts invertibly on the remaining polynomial
after its exponential is removed. On a finite list of functions,
finitely many evaluations thus isolate any coefficient. Applied to
each shifted probe this isolates its constant projection in each
grade, and those projections span.

Put $A=n^5$. Count the singular values of the leading $n\times n$
square of $M(A)$ above
\[
 \tau_n=e^{-KA-n^3}.
\]
The error in operator norm is at most $Cn e^{-(K+\eta)A}$ by
\eqref{recovery:band}. In any fixed basis of $R$ columns $X_0$,
the corresponding principal square of the retained term has inverse
\[
 X_0^{-1}e^{AH}B^{-1}X_0^{-\mathsf T},
 \qquad
 \bigl\|X_0^{-1}e^{AH}B^{-1}X_0^{-\mathsf T}\bigr\|
 \le C(1+A)^C e^{KA}
\]
by the finite Jordan formula. Compression cannot increase the ordered
singular values. The count is therefore eventually $R$, even if an
exponent has real part exactly $K$. Choose the first principal square
of the estimated size with least singular value above $\tau_n$.
A fixed basis passes eventually. All earlier dependent choices fail
by the error bound, so the choice stabilizes. A zero count calls for
the empty band.

On the chosen square $M$ take two further matrices $M_T,M_\theta$
with extra depth or angle $h=2^{-n^3}$ on the column side only.
In the chosen basis set
\[
 \widehat H=\frac{I-M^{-1}M_T}{h},\qquad
 \widehat{\mathsf S}=\frac{M^{-1}M_\theta-I}{\ii h}.
\]
For either true translation $U=e^{-hH}$ or $e^{\ii h\mathsf S}$ the
truncated shifted matrix is the truncated original times $U$.
Thus the quotient error is $M^{-1}(E_{\rm shifted}-EU)$.
The inverse bound above holds up to a factor two for the actual
square for large $n$. The errors in both generators are at most
\[
 C h+C(1+A)^C e^{-\eta A}/h=O(e^{-b n^3}).
\]
In particular no choice of logarithm of a sampled eigenvalue occurs.

For each estimated generator join eigenvalues at distance at most
$e^{-n^2}$ and use the mean in each connected component, counting
multiplicities. The estimated roots are bounded. Evaluating the true
monic characteristic polynomial at them gives $O(e^{-b n^3})$,
so each is within $O(e^{-b n^3/R})$ of some true root. By continuity
of polynomial roots, each limiting group has the correct multiplicity.
Round the real parts of the spin means to integers.

To match the two lists, take the spectral projector of each group on
a circle of radius $2e^{-n^2}$ about its unrounded mean. This is a
finite matrix operation, for instance by polynomial interpolation
equal to one modulo the group's characteristic factors and zero modulo
the others, retaining their multiplicities. On these circles the true
resolvent has norm at most $\exp(O_R(n^2))$ by Jordan form. The
resolvent identity therefore bounds the projector errors by
$O(e^{-b' n^3})$ with $b'>0$ decreased if necessary. Products of
estimated projectors, one from each family in that order, approximate
the joint projectors to the same accuracy, even though the estimates
need not commute. Rounding the real parts of their traces gives the
joint dimensions and selects the occupied pairs.

Use tolerance $e^{-n^2}$ for comparing real and imaginary coordinates
of the exponents, including comparisons with $L$ and the fixed integer
shifts needed below. Group ties successively by real part, imaginary
part and spin. All these finite comparisons stabilize, including at
equality.
\end{proof}

\subsection{Returning to the individual coefficients}

\begin{proof}[Proof of Theorem~\ref{recovery:theorem}]
Use the estimated band of Lemma~\ref{recovery:generators} at the
shallower depth $a=n^2$. If $R=0$ there is nothing to fit.
For each estimated pair $(\widehat\rho,\ell)$ take the columns
\[
 (u,v)\longmapsto e^{-\widehat\rho u+\ii\ell v}u^j,
 \qquad 0\le j\le R.
\]
Enumerate rational offset pairs as before. Choose the first square
evaluation matrix on a sublist of the first $n$ pairs with least
singular value above $e^{-n}$. The exact columns are independent by
the argument of Lemma~\ref{recovery:generators}. A fixed nonsingular
grid therefore exists. On it and each earlier grid the matrix error
is $O(e^{-b n^3})$ for some $b>0$. Earlier singular grids eventually
fail the test, so the chosen grid stabilizes and its inverse has
bounded norm.

Sample at depths $a+u$ and angles $v$ on this grid in one collar or
independently in three collars. In the latter case use the three
point tuples in the projective frames
\[
 z=1+\zeta_A x,\qquad z=\zeta_B y,\qquad
 z=1/(\zeta_C w),\qquad \zeta_i=e^{-a-u_i+\ii v_i}.
\]
Include the $d$th power of each absolute derivative, in particular
$|\zeta_C|^{-d}|w|^{-2d}$ at the reciprocal end. Multiplying $z$ by
$\zeta_C$ puts the third tuple at $1/w$ with the first two in a
common shrinking chart. For example, subtract a large fixed $T_0$
from each of the three depths for the purpose of choosing disks.
The common disk has initial radius $2e^{-T_0}$, and in its unit
coordinate the two children have centers $1/2,0$ and initial radii
$e^{-T_0}/2$. This gives the required buffers at the largest radii.
We fit the coefficients in the original depths.
For an empty leg use a nonempty private pair divided
by its two-point value at the vacuum projection. This gives the unit
by mixing. Empty legs have zero projection at other grades.

The same list of columns suffices in each of the three
collars. At a fixed grade in one slot, a zero projection gives zero
coefficient by extracting that slot first. Joint constant coefficients
on the three point tuples are the trilinear form on their projections.
Indeed, the rectangular estimates of Section~\ref{sec:packets} give
continuous coefficients by locally uniform extraction, and integration
against disjoint test boxes gives the trilinear identity of
Section~\ref{sec:algebra}. Continuity identifies its point values.
Increasing a slot depth by $s\ge0$ acts on its projection by $e^{-sH}$
as seen by pairing with all dual caps. On a term
$e^{-\rho T}p(T)$ the shifted constant coefficient after factoring
out $e^{-\rho T}$ is $e^{-\rho s}p(s)$. Applying the identity to
all three shifts independently shows that each degree is less than
the nilpotency index in that slot, hence at most $R$. This argument
also accounts for every mixed power of the three depths.

Invert the grid in each slot. If $b_p$ are the fitted coefficients
in powers of $u$ after removal of the offset character, the recovered
coefficient of $T^j$ in that slot is
\[
 e^{\widehat\rho a}\sum_{p=j}^R
      \binom{p}{j}(-a)^{p-j}b_p .
\]
Keep only grades through $L$. With the true grid, omitted terms cost
$O(e^{-Ka})$ before inversion. In one collar this holds uniformly
over all divided probes by \eqref{recovery:band}, putting $(u,v)$ on
one end. In three collars it holds for each fixed tuple of probes by
the rectangular remainder at a slightly larger order within the gap.
The one-collar samples are uniformly bounded and the three-collar
samples grow at most polynomially in $a$ by that expansion.
Changing the grid to the estimated one perturbs its inverse by
$O(e^{-b n^3})$. Translating and unscaling costs at most
$C(1+a)^C e^{La}$ per retained slot. The error in this operation is
bounded by the same expression times $O(e^{-b' n^3})$ by
differentiation in $\rho$, since an extra factor $a$ is harmless.
Thus for at most three slots the total error is bounded by
\[
 C(1+a)^C e^{3La}\bigl(e^{-Ka}+e^{-b' n^3}\bigr)
       = O(e^{-b''n^2})
\]
for some $b''>0$, using $K-3L=1$. In three slots we use this
estimate only after the ordinary bases have stabilized.

\paragraph{Link counts and bases.}
In one collar use the first $n$ unshifted divided probes. For each
grade and link count take the coefficient matrices of $T^j$,
$0\le j\le R$, and count singular values above $e^{-n}$.
Their operator norm errors are at most $n$ times the entry bound.
On the grade $\lambda=(\rho,\ell)$, \eqref{algebra:log} pairs the
two projections with $N^j/j!$ on one side, where $N=\rho I-H$.
By spanning and nondegeneracy its full rank $r_j$ is the rank of
$N^j$. A fixed finite minor realizes each nonzero rank, so these
tests are eventually exact. This holds simultaneously across link
counts since the band is finite dimensional and the error is uniform
even for a zero block first tested at stage $n$. The number of
Jordan blocks of length $j\ge1$ is $r_{j-1}-2r_j+r_{j+1}$, with ranks
past the nilpotency index set to zero.

For each nonzero block take the first principal constant matrix of
size $r_0$ with least singular value above $e^{-n}$. Any basis of
point projections gives an invertible principal matrix by
nondegeneracy, even for an indefinite form. As before the indices
stabilize. Undo the probe weights on these bases. The resulting Gram
matrices $G$ and their inverses converge, and if $\mathsf C_1$ denotes the
matrix of the linear depth coefficient then $N=G^{-1}\mathsf C_1$ in the
limit. Hence $L_0=(H+\ell I)/2$ and $\overline L_0=(H-\ell I)/2$ are recovered.
Relabellings are obtained by pairing the permuted probes with the
chosen basis.

\paragraph{Modes and primary spaces.}
We need derivatives only of extracted coefficients. In the disk,
for $j\ge0$ and $X=(x_1,\ldots,x_m)$, the Ward rule gives
\begin{equation}\label{recovery:ward}
 \sum_{p=1}^m\left(x_p^{j+1}\partial_{x_p}
               +(j+1)\frac d2 x_p^j\right)P_\lambda(X)
     = L_j P_{\lambda+(j,j)}(X).
\end{equation}
The barred rule uses $\bar x_p$ and shift $(j,-j)$. Missing grades
give zero. These identities hold distributionally by transposing
the primary Ward action onto tests before grade extraction. For
$m>0$ the derivative matrix for $j=0,\ldots,m-1$ is a Vandermonde
matrix times the invertible diagonal of the $x_p$. Inverting both
systems gives continuous distributional first derivatives. Local
mollification and integration on coordinate segments give classical
$C^1$ regularity. Applying this argument at all grades together
and iterating gives smoothness. This use of the existence of modes
requires no knowledge of their entries.

For a positive mode evaluate the left side of \eqref{recovery:ward}
at a \emph{source} basis probe using its \emph{target} grade
$\lambda$, paired with the target basis. Form the Wirtinger
derivatives from forward differences along real coordinates of step
$2^{-4n}$. Include the extra rational points in the one-collar fit
at stage $n$. They eventually remain in fixed compact separated
patches, so undoing the weights before taking differences costs a
bounded factor. The error is
\[
 O(2^{-4n})+O(2^{4n}e^{-b''n^2})=o(e^{-n}).
\]
Invert the target Gram matrix to get the mode entries, and take
bilinear adjoints for the opposite modes. Only $1\le j\le L$ can
give nonzero positive modes from these grades. Stack the matrices
of both positive families on each source grade. Testing singular
values at $e^{-n}$ gives the eventual kernel dimension, also after
adjoining $N$ to impose the eigenvector condition.

\paragraph{Products.}
Use the three-collar fit above on the chosen unweighted bases for
each compatible incidence. Take the joint constant coefficient and
raise the output index by the inverse Gram matrix. This recovers the
product at separation one. For $z\ne0$, the change of scale acts on
the two inputs by $D(z)^{-1}$ and on the paired output test by $D(z)$,
where $D(z)=\exp(\log|z|H+\ii\arg(z)\mathsf S)$. Thus the limits determine
the other separations including the logarithmic terms.

Every array at a given stage is finite. Mesh limits are taken first
at the individual point configurations. Recovery then takes
$n\to\infty$ at fixed cutoff, before any smooth spectral windows of
Section~\ref{sec:crossing} are sent to infinity.
\end{proof}

\section{Geometric connectivities at four states}\label{sec:four}

There are two different limits here. At fixed lattice parameter we
first recover the probabilities with every cluster incidence recorded.
We can then vary the parameter in those continuum functions. We will
use the disk evolution only below four and transport its consequences
through the second limit. In particular, we never have to invert
a vanishing Fourier factor in a four-state boundary condition.

\subsection{The square-lattice law at four}\label{fourlaw:real}

Write \(P_\Pi^{(q)}\) to indicate the parameter. At four set
\(t=1,\ \kappa=4,\ d=1/8\), and take the critical square-lattice
plane law at \(p_c=2/3\). We use criticality, uniqueness, absence
of infinite clusters and plane duality at four as in
\cite{BDC,DST,Grimmett}. We first compare probabilities at
separated points. This step will let us use the chord laws at
\(\kappa>4\) only.

\begin{proposition}\label{fourlaw:ordinary}
Proposition~\ref{plane:densities}, Theorem~\ref{packets:ordinary}
and Proposition~\ref{packets:joint} hold at \(q=4\). For every
fixed exact partition without singletons,
\[
       \lim_{q\uparrow4}P_\Pi^{(q)}=P_\Pi^{(4)}
\]
locally uniformly on separated configurations. The determinant
constants in Proposition~\ref{packets:det} can be taken common
near four as specified there. The mesh tends to zero first at
each parameter.
\end{proposition}

\begin{proof}
We first obtain estimates on large scales.
Lemma~\ref{endpoint:cross} applies also for
\(4<\kappa\le\kappa_0<6\), with a common lower bound.
Indeed the powers in its scale and speed densities are
\(\pm(2-8/\kappa)\), uniformly inside \((-1,1)\).
The first-switch argument uses
\cite[Proposition~14.3 and Lemmas~15.3--15.4]{OAI} at each
fixed \(\kappa>4\), with only the bound on the limiting mean
time needed in common. The remainder of the coupling and gluing
uses the same plane square symmetry and positive association.
At \(\kappa=4\) use \cite[Theorem~2.1]{DM} separately. Taking
the smaller bound gives the hypothesis of the proof of
Lemma~\ref{endpoint:ratio}, including for nonnegative tests
of arbitrarily small probability. Each required lattice scale
threshold may depend on \(q\).

\paragraph{Splits in the plane.}
Use the multiset of Lemma~\ref{endpoint:splits}, including every
repetition of a split with at least two punctures on each side.
At four we use the full-plane nested \(\mathrm{CLE}_4\) convergence
of \cite[Corollary~1.3, p.~4]{HM} on the isoradial square,
rotated and rescaled to our convention, forgetting orientations.
We also use the macroscopic bijection of
\cite[Setup~5.1, Proposition~5.2, Lemmas~5.3--5.4 and
Proposition~6.1]{P2}. Along a coupled subsequence of every mesh
sequence one has unique partners in parametrized distance on
bounded windows above positive diameter thresholds, with slack
in the window and threshold. This last input excludes two
different lattice loops approximating the same limit loop.

A splitting loop meets the convex hull of the punctures and
has diameter bounded below by their minimum spacing. A surrounding
primal circuit confines all lattice witnesses to a fixed window
with arbitrarily high probability, by repeated buffered trials.
The simple plane limit has only finitely many candidate loops
meeting that hull or a fixed compact neighborhood. They avoid
the punctures almost surely, by the arm argument of
Section~\ref{sec:plane}. Thus one can enlarge the window, decrease
the cutoff and apply the bijection. The straight homotopy of
matched parametrizations preserves all relevant winding bits.
This proves convergence in total variation of the record at four,
also for punctures moving to distinct limits.

For \(\kappa>4\) the first and last paragraphs of the proof of
Lemma~\ref{endpoint:splits} compare the limiting plane record
to that in a fixed large wired square, with arbitrarily small
error uniform near four. The first paragraph identifies the
square record with the canonical nested ensemble at fixed
parameter, using the ordered switches of
\cite[Sections~14--15]{OAI}. In the last paragraph use the
common crossing estimate just proved and the same first-switch
coupling. We may take the square arbitrarily large.

Map a fixed square to the unit disk. The map extends
homeomorphically to the boundary by the Jordan domain theorem,
so the comparison retains contacts with the square boundary. By
\cite[v2, Section~2.1.6 and Proposition~3.12, p.~40]{AHPS},
as \(\kappa\downarrow4\) the enclosing traces and their marked
components converge jointly for rational targets and all finite
indices, in Hausdorff and pointed kernel topology respectively.
Here enclosure means nonzero winding, with iteration in the
target component. Use a representation coupling for this countable
product. Around each limiting puncture choose a disk disjoint
from the others. Almost surely some finite enclosing loop at
four lies strictly in that disk. Indeed the conformal radii
tend to zero by the independent positive logarithmic losses
of \cite[Proposition~1 and Theorem~1]{SSW}. In the successive
normalized charts taking the puncture to zero, the next simple
enclosing loop stays in some fixed compact subdisk with fixed
positive probability. Independence gives infinitely many such
trials, and distortion bounds their physical diameters by a
constant times the incoming conformal radius.
Choose a rational target in the selected loop's interior. Up to that
depth, at each index a compact tube from the target to the
puncture, including a neighborhood of the puncture, lies in
the limiting marked component. It lies there eventually in the
approximations by kernel convergence. The moving puncture therefore
has exactly this enclosing prefix. Two targets sharing a limiting
loop share its depth and its simple interior. The same tube
argument between them identifies the approximating loops at
that index by uniqueness in the nesting. Different limiting
traces in these finite prefixes remain different by Hausdorff
convergence. The terminal traces stay in the disjoint disks,
as do their winding interiors and all descendants. This exhausts
the splits, preserving multiplicities. The random choices of
targets and indices are allowed by simultaneous countable
convergence. In particular the argument does not infer winding
from convergence of traces alone.

Finally map the growing squares centered at zero to disks by
maps fixing zero with derivative one. Their radii tend to infinity
and the maps tend to the identity on compact sets by scaling.
At four, nested ensembles in these disks can be coupled to agree
with the plane on loops contained in any fixed smaller disk with
probability tending to one
\cite[v2, Proposition~4 and Section~3.2, pp.~13--14]{KW}.
For the identification of the simple nested laws see
\cite[Section~5.1]{P2}. Choose the smaller disk large enough
that with arbitrarily high probability it contains a plane
loop surrounding a neighborhood of all punctures. This common
loop confines every split to the agreement region. Displacement
of the punctures by the maps is harmless by local finiteness
and point avoidance. The square comparison now proves the
plane analogue of Lemma~\ref{endpoint:splits} as \(q\uparrow4\).

\paragraph{Separating pairs of punctures.}
First require connection within each block allowing different
blocks to merge. Let \(b_N^2\) be the connection probability
at unit physical separation, using the site at
\((\lfloor N\rfloor,0)\) in lattice units. For \(n\) marks write
\(V_N\) for the inclusive probability divided by \(b_N^n\).
Let \(W_N(r)\) be the corresponding quotient for the paired
puncture tests of Lemma~\ref{endpoint:samples}, using their
own two-site reference to power \(n/2\). Every block has a
distant requirement. Thus at fixed small \(r\) the comparison
in that proof gives
\[
          W_N(r)=(1+O(r^\alpha)) V_N
\]
on any fixed separated compact set, with common constants for
sufficiently fine mesh at each \(q\). Indeed all the intervening
radii in the comparison are macroscopic at fixed \(r\).
The fixed-spacing argument there uses one fair choice for the
bipartition of the entire contracted tree. Hence \(W_N(r)\)
has a mesh limit continuous at four, also for moving marks,
by the split comparison. Its reference limit at four is positive
by the circuit and corridor construction there.

At four one fixed \(r\) bounds \(V_N\). For each smaller \(r\)
the limsup and liminf along any sequence approaching the same
separated tuple differ by \(O(r^\alpha)\), with the same limiting
paired quotient in the two bounds. This gives the point limit
independently of approximants. One fixed \(r\) likewise bounds
the point limits near four, so comparison at fixed \(r\) followed
by \(r\downarrow0\) proves parameter continuity. The sequential
statements imply local uniformity. Finite partition inversion
gives the exact result. The two-point value and
\eqref{plane:covariance} pass from below, since \(d\to1/8\).
The same argument covers the reciprocal frames by using a
common chart finite at a limiting configuration.

\paragraph{One-arm normalization.}
For clarity we check that \(b_N\) gives the convention of
Proposition~\ref{plane:densities} also at four. The disk and
annular tests of Section~\ref{sec:plane} have mesh limits here
by the same matching argument. Indeed the simple loops have
the tree and no-tie properties of \cite[Lemmas~5.3--5.4]{P2}.
Their finite ancestral paths are preserved by the bijection
with slack, including intervening loops, and plane duality gives
the single fair color as before. The truncation by the outer
window uses \cite[Proposition~2.2]{DM}. Write \(y(u)\) for the
limiting probability of a primal cluster meeting the two radius
\(u\) disks at \(0,1\), and \(p(u)\) for the annular limit in
Section~\ref{sec:plane}. Both are strictly positive for fixed
small \(u\).

Use \(D=B_{uN}\cap\Z^2\) in Lemma~\ref{endpoint:ratio} and
let \(p_D(U)\) be the local point factor in the proof of
Lemma~\ref{endpoint:samples}, using \(l=u\) and the same intermediate
boxes for both comparisons. For the point arm to the exterior
of \(B_N\) the outer event is the arm from \(D\). For the pair,
replace each point successively by its disk, using translated
copies of \(D\). A circuit between \(l\) and \(m\) joins the two
paths in the reverse implication in each case, and in the forward
implication the outer circuit reroutes any visit to the deleted
box. Thus, writing \(y_N(u)\) for the corresponding mesh test,
\[
 \pi_1(N)=(1+O(u^\alpha))p_D(U) A_N(u),\qquad
 b_N^2=(1+O(u^\alpha))p_D(U)^2 y_N(u).
\]
The same relative squeeze gives
\[
    \lim_{N\to\infty}\frac{\pi_1(N)}{b_N}
       =\lim_{u\downarrow0}\frac{p(u)}{\sqrt{y(u)}}\in(0,\infty).
\]
Its inverse square is \(C_2\). The pair law now gives
\(\pi_1(sN)/\pi_1(N)\to s^{-d}\), and comparing the arm with
outer radius \(N/s\) using the same \(D\) gives
\(p(su)/p(u)\to s^d\). Monotonicity gives local uniformity in
\(s>0\). In fact at four and uniformly near four,
\[
 c\,\pi_1(2uN) A_N(u)\le \pi_1(N)
           \le C\,\pi_1(uN/2) A_N(u),\qquad 0<u<1/4 ,
\]
at sufficiently fine mesh for fixed \(u,q\). For the lower
bound join the two paths by a primal circuit in their overlap
and use positive association. For the upper bound stop the point
arm at the smaller radius and start the distant arm at the last
exit from the larger disk. Use Lemma~\ref{packets:collar} across
the intervening gap, whose proof uses only buffered crossings.
Taking the limits gives \(p(u)\asymp u^d\) with common constants.
The separated forest construction at the end
of Section~\ref{sec:plane} proves strict positivity of each exact
density at four.

\paragraph{All arities and shared names.}
The proof of Section~\ref{sec:packets} now applies in full.
It uses the critical FK comparisons, the point limits, the
two-point cost and covariance. These hold at four, with the
common large-scale crossing hypothesis just proved. In particular
the Gaussian collar estimate is used in mesh limsup at each
fixed count. To bound the total reference mass, truncate the
count, control the discarded part by the summable fixed-parameter
bound, then sum the common bounds on the limsups. No microscopic
threshold uniform in the count or parameter is required.
The record still retains every ordered shared block and every
private inequality. Thus the rank bound \(B_h^2 e^{2hL}\) holds
over all probes together, and the simultaneous estimates use
one global exact partition. The weighted estimates with
\eqref{packets:weights} hold as well since \(d<1\).
\end{proof}

\subsection{Continuation and spectral windows at four states}
\label{fourtree:section}

Write \(F_\kappa\) for the ordinary scalar \eqref{packets:tree} in
the normalization at \(\kappa\), including the factors \(s_i^{d}\).
The endpoint input in this subsection is convergence of the ordinary
\(P_\pi\) on each fixed separated configuration as \(\kappa\downarrow4\),
to the square four-state densities in unit pair normalization.
All mesh limits precede this limit. We use the common buffered crossings
for \(4<\kappa\le\kappa_0\) with \(\kappa_0\) close to four.
Indeed the proof of Lemma~\ref{endpoint:cross} works on this interval
as well. Both gap integrals there are bounded as \(\kappa\downarrow4\),
and the switch approximation is made at each fixed \(\kappa>4\).

\begin{proposition}\label{fourtree:continuation}
At \(q=4\), with \(d=1/8\), Propositions~\ref{analytic:domain}
and~\ref{shell:support} hold. In the latter the three starting
dimensions become
\[
 \frac{k^2}{2}+\frac{l^2}{2k^2},\qquad
 \frac{(2n+1)^2}{8},\qquad \frac{j^2}{2},
\]
with the same sectors, spins and shifts. For each fixed stable
tree the domains of Proposition~\ref{analytic:domain} can be chosen
in common down to four, with the improved ordinary estimate
\begin{equation}\label{fourtree:bound}
 |F_\kappa|\le C\prod_e W_0(z_e),\qquad
 W_0(z)=\exp\!\big(C\log^2(2+|\Im z|)\big).
\end{equation}
The convergence to \(F_4\) is locally uniform there, including all
fixed derivatives on smaller domains.
\end{proposition}

\begin{proof}
In Lemma~\ref{analytic:wall} the pure Fourier factors
\((2b)_j/j!\) vanish at \(b=0\) for \(j>0\). We apply the lemma only
at \(\kappa>4\). Its conclusion is an exact zero flux before any
estimate on a complex domain. We check the constants that enter
after this identification.

\paragraph{Ordinary real estimates.}
The real packet argument needs only the separated convergence here.
Covariance, \eqref{packets:minor}, \eqref{packets:links} and the
entry bounds pass to four at fixed configurations. Indeed
\eqref{packets:cost} has common constants with the current \(d\),
and the count truncation in Lemma~\ref{packets:collar} precedes
the parameter limit. In \eqref{packets:mix} the circuit and common
submeasure probabilities have common positive lower bounds, so the
estimate passes as well. Continuity also follows from the separated
extension proved below. Thus the meromorphic and finite extraction
arguments of Section~\ref{sec:packets} give
Theorem~\ref{packets:ordinary} and Proposition~\ref{packets:joint}
at four, initially with possibly nonreal orders.

\paragraph{Plane estimates.}
Write \(a\) for the one-site mesh normalization,
\(a(r)\) for the point arm to radius \(r\), and \(b(s,r)\) for the
annular arm from \(s\) to \(r\), in physical units.
For each fixed \(\kappa>4\) and fixed positive radii, once
the mesh is sufficiently small, one has
\[
 a(r)\asymp a r^{-d},\qquad
 b(s,r)\asymp (s/r)^d\quad(0<s<r/8)
\]
with common constants. The upper point bound is in the proof of
Proposition~\ref{packets:det}. The reverse follows by bounding the
connection at distance \(10r\) by the two necessary arms, using
Lemma~\ref{packets:collar} and the unit pair law. Join the point
arm to \(2s\) and the annular arm by a circuit between \(s\) and
\(2s\) to get \(a(r)\gtrsim a(2s)b(s,r)\).
Conversely \(a(r)\lesssim a(s/4)b(s,r)\) by comparison across
the intervening gap. Duality gives the same estimates in the other
colour. In the fixed reference wire of Lemma~\ref{shell:cutoff},
\(\Pr(S)\lesssim a\) by interior comparison. The wired connection
to the \(\ve/16\) box forces \(Q\) and dominates a plane annular
arm to beyond the wire. Thus \(\Pr(Q)\gtrsim\ve^d\) and \(b_1\)
is bounded below. In particular the plane conversion
\(c_\kappa^m/(2b_1^m)\) for \(m\ge3\) stays bounded.

These comparisons give common constants in Lemma~\ref{marks:attain}.
In its layer argument take each count threshold and each shell depth
fixed before the mesh limit, so \(c_0\) in \eqref{marks:tail} is common.
The successful histories there need only have positive probability
at the given parameter. The physical comparison holds conditionally
on the coarser exterior and costs no reciprocal success probability.

\paragraph{Angular and mark estimates.}
In Section~\ref{sec:heat}, \(1<\beta\le2\), the paired power
\(2-\beta\) is nonnegative, and \(1\le\lambda\le2\) in the
matching weights. This makes the angular \(L^2(\nu_n)\) upper bounds on
\(h\) and \(h/\pi\) common. The control energy in \eqref{heat:coupling},
the regular polygon box bounds and the insertion estimate in
Lemma~\ref{heat:flux} are uniform, since the diffusion coefficient
squared is \(\kappa/n\), the slot prefactor is
\(\kappa(\beta-1)/n\), and the distance powers stay bounded.
Thus the lower bound on \(h\) and the constant in
\eqref{heat:moment} are common. Take a fixed
\(3/4<\alpha_*<1\) in Lemma~\ref{heat:trace}. The dyadic sum
has a fixed margin, and \(A_{n/2}-d\gtrsim n^2\). Hence the two
absorption constants in Proposition~\ref{heat:unit} and the
resolvent and displacement bounds of Lemma~\ref{heat:graph}
are common. In Lemma~\ref{heat:cap} the trace integral
\(\int m_0^{-1}\) stays bounded, and cancellation of the normal
poles uses only bounded coefficients multiplying the graph terms.
In particular there is no division by \(1-4/\kappa\).

Choose \(2d<p<A_1\) with fixed slack near four.
The moment product after \eqref{heat:moment} and the graph
inverse in Lemma~\ref{marks:one} give a common one-mark radius
and cost \(C\exp(Cn^2)\). For \eqref{marks:angular}, use the
one-hole-per-mark integral after the real cutoff limits at
fixed parameter and separation. Each mark costs
\(C_D r^{-d}\exp(C_iN_i^2)\), with \(C_i\) fixed before the
shell depth \(D\). The maximum-count tail pays all quadratic
costs after choosing \(c_0D>1+\sum_i C_i\). The powers of \(r\)
cancel. Choose the shape radius afterwards by distortion.
Thus the constants and disks of \eqref{marks:angular} are common.
This argument uses neither uniform convergence of the cutoff
laws nor a lower bound on an individual matching probability.

\paragraph{Iteration.}
In \eqref{analytic:initial} we may now omit \(\exp(CT)\) at
terminal vertices. In the proof of Lemma~\ref{analytic:restart}
it enters only through the initial datum at the end of a word.
The shape derivatives use \(|Z|e^{-T}\) on the first segment and
bounded duration on the displaced segment. Consequently
\eqref{analytic:physical} holds without \(\exp(CX)\), with the
same ordering of the choices of margins and depths. This applies
also to the cap trace and to the norm of the parameter supremum
before averaging over a correlated chart.

At a real parent scale \(R\) the factor \(R^d\) per leaf pays the
change to child units. Keep the joint matchings through the
contraction, including lone marks in the maximum count. The
quadratic completion in the proof of Proposition~\ref{analytic:domain}
then introduces only \(\exp(C\sum_e\log^2(2+|\Im z_e|))\) on the
child edges, charging each strict descendant weight once.
This proves the improved initial estimate at the parent.
At the root use the plane conversion above, or the unit pair law.
Merging finite edges in the compactification argument of that
proposition now uses common real boxes and complex margins.
This gives \eqref{fourtree:bound}, also on a tree without cuts.
Montel's theorem and uniqueness on the real open sets give the
asserted convergence, with the derivative conclusion by Cauchy.

\paragraph{The support through a collision.}
Consider one ordinary cut with at least two points on either side,
first with finite exterior positions. Use \(Q_n\) of
Section~\ref{sec:crossing} with \(n\ge4\) fixed. By
\eqref{fourtree:bound} and \eqref{crossing:transforms},
\(Q_n F_\kappa(s)\to Q_n F_4(s)\) locally uniformly for
\(s\in\C\), also after taking any twist harmonic. At
\(\kappa>4\) apply \eqref{crossing:fixed}. In harmonic \(p\)
only the branches \(\beta_i(\kappa)\) of Proposition~\ref{shell:support}
with this spin and the prescribed number of shared blocks can
occur. Take every branch entering \([0,2n]\) anywhere in our
parameter interval, retaining coincidences. Their union over
spins is finite by the displayed starting dimensions and shifts
in that proposition. One common integer
\(J>B_1^2 e^{4n}\), with \(B_1\) the unit-step packet constant,
bounds the degree plus one of every contributing
polynomial by Theorem~\ref{packets:ordinary} and
Proposition~\ref{packets:det}. Indeed a term of degree \(j\)
supplies \(j+1\) independent translates after character isolation.
Thus
\[
 \prod_i(\partial_s+\beta_i(\kappa))^J
       (Q_n F_\kappa)_p(s)=0 .
\]
An empty product means that the harmonic vanishes. Pass this
equation to four by Cauchy's formula. Its solutions are finite
exponential polynomials at the limiting nodes, with repetitions
allowing increased log degrees. The split \eqref{crossing:split}
passes to four at each fixed sufficiently large real \(T\) by
domination on the same contour. Hence by \eqref{crossing:costs}
\[
 Q_n F_4(T)-F_4(T)=O_n(e^{-(n-2)T}).
\]
As \(n\) is arbitrary, uniqueness in \eqref{packets:expansion}
gives the support, including reality. This argument takes no
limits of individual coefficients. Continuity covers a reciprocal
center. For a one-point inner side use analyticity on separated
configurations in the displacement \(e^{-T+\ii\theta}x\),
with the additional \(e^{-dT}\). This gives the shifts from \(D_0\).
Interchange the caps for a one-point exterior. An empty side uses
covariance. Taking any cut first proves the joint restriction.
\end{proof}

\paragraph{Ordinary projections and recovery.}
For clarity one can first work entirely with the ordinary quotient
at four. On each finite grade quotient by the radical of the
constant form against ordinary tests. Moving a cap inward by
\(u\ge0\), including all site factors, replaces its depth
polynomial \(p(T)\) by \(e^{-\rho u}p(T+u)\). This shift can act
on either end, so preserves the radical. After multiplication by
\(e^{\rho u}\) the resulting operator is polynomial in \(u\)
by pairing with a dual basis. Its semigroup law gives \(e^{uN}\)
with \(N\) nilpotent by differentiation at zero. Thus
\eqref{algebra:log} holds on the ordinary quotient independently
of stress detection. For a fixed incidence of names the opposite
diagram at positive collar sizes is an ordinary test. Taking the
cut first, inserting dual bases and using
Proposition~\ref{packets:joint} gives precisely the finite tensor
contraction of Lemma~\ref{algebra:trees} on this quotient.

It follows that Theorem~\ref{crossing:theorem} applies at four in
the indicated similarity charts. In detail, the vacuum padding
of Lemma~\ref{crossing:padding} uses only mixing and commuting
finite coefficients. Apply Proposition~\ref{fourtree:continuation}
on each resulting stable tree with \emph{all} exterior collars,
including the auxiliary pairs and the rescaled finite tree for a
reciprocal leg. The fixed exterior contour integrals have finite
cost under \eqref{fourtree:bound}. They commute with the internal
operations by absolute convergence. Lemma~\ref{crossing:extract}
identifies their values even after the other slots have been
filtered. The Taylor operation in \eqref{crossing:difference}
then gives \eqref{crossing:error} down to zero additional depth
on every strictly buffered family. This uses the full jets
\eqref{crossing:edge} on coincident grades. The positive clearance
at zero depth remains necessary for this argument.

The point-value recovery of Section~\ref{sec:recovery} likewise
applies to the ordinary grades, forms, nilpotents, relabellings and
products. Indeed \(d=1/8<1\) in \eqref{packets:weights}, so the
uniform bound of Lemma~\ref{recovery:uniform} holds over all arities.
The three-collar fit uses \eqref{packets:alternating} after the
reciprocal scaling, including the factor \(|\zeta_C|^{-1/8}|w|^{-1/4}\)
per reciprocal site before that scaling. Its polynomial degrees
are bounded by the finite band rank by the shift argument above.
Thus the two-depth estimates with \(K=3L+1\) still apply,
without using the support list.
Once both stress states are ordinary in the mixed space, the last
argument of Proposition~\ref{algebra:detection} gives \(O=V\).
Then the coordinate action and Ward conclusions of
Section~\ref{sec:crossing} and the mode and primary-space assertions
of Theorem~\ref{recovery:theorem} follow without change, using
\(d/2=1/16\) in \eqref{recovery:ward}.

\paragraph{Uniformity for the normalized scalar.}
In fact for \(F_\kappa\) on a fixed stable tree, \eqref{crossing:error}
holds uniformly near and at four on a small complex tube of the
\emph{whole} real depth orthant, also after fixed exterior contour
and twist tests. Use the fixed local frames of \eqref{packets:tree}.
For this assertion exterior tests are functions of the spectral
variable fixed across parameters. A plateau around a limiting rate
therefore selects the entire nearby group.

Indeed on \(|\Im s|\le1\) and \(\Re s\ge-1\), \(Q_n(s)\), \(n\ge4\),
can be represented at cost \(Ce^{Cn}\) with weight \(W_0\).
Use the first bound of \eqref{crossing:costs} up to a fixed real
part, then the split and the second bound, since evaluation in the
late strip now costs \(O(1)\). In \eqref{crossing:difference} the
large Taylor circle thus costs at most \(Ce^{CL}\) for the integrand
of the last term and \(C\) for the first. On the small circle
the middle error integrand costs
\(C\exp(-(M-2)(\Re T+u)+CM)\).
The Taylor tail and polynomial bounds there give the same product
error uniformly in all depths. Cauchy gives the derivative bounds
on a smaller tube.

The filtered scalars converge as \(\kappa\downarrow4\) uniformly
on this smaller tube for each fixed product of windows. To see
this, use the differential equation above with the union of all
the spins for each retained variable. It holds after filtering
the other slots by continuation, and the Taylor operation on
the finite terms preserves the same degree bounds. Keep the
stationary zero root just once by \eqref{packets:mix}. All
other roots of the differential equation are bounded away
from the imaginary axis on the left. The companion matrices
\(C_\kappa\) converge, and so do \(e^{T C_\kappa}\) uniformly
throughout the tube. Indeed integrate the resolvent on a fixed
contour enclosing the negative roots strictly in the left
half-plane and use the separate spectral projection at zero
when present. The exponential factor on that contour stays
bounded. The initial jets at zero converge by the fixed contour
bounds. Taking tensor products proves the assertion. The uniform
error now gives the same convergence before internal filtering,
and the summable difference costs in Section~\ref{sec:crossing}
give convergence in the sum of uniform norms of the complete
contracted bands. All these statements include fixed derivatives
after further shrinking the neighborhoods. They concern fixed
ordinary diagrams. No statement is made about continuity of a
chosen state basis or bounds after undoing unbounded path dilations.

\subsection{A single private pair detects the four-state stress}
\label{fourstress:subsection}

We use the standing inputs below four, the ordinary endpoint
coefficients, the convergence of the
normalized densities on separated compact sets as \(q\uparrow4\),
and the common crossing bounds. We keep the event exact. In
particular the two new marks must belong to a single cluster
distinct from every spectator cluster.

\begin{proposition}\label{fourstress:pair}
Use the private tests and second harmonic of
Section~\ref{sec:endpoint}. At four,
\begin{equation}\label{fourstress:form}
 C_{0,4}=2J_4\otimes J_4,\qquad C_{j,4}=0\quad(j\ge1).
\end{equation}
Writing \(Z\) for any separated ordinary spectator partition, in an
affine chart we have
\begin{equation}\label{fourstress:limit}
 \ip{\mathcal T(p)Z}=
 \lim_{r\downarrow0}8r^{-2}\int_0^{2\pi}
 e^{-2\ii\theta}r^{1/4}
 P_{12\mid Z}^{\,4}\bigl(p+\tfrac r2 e^{\ii\theta},
                         p-\tfrac r2 e^{\ii\theta},Z\bigr)
 \frac{\dd\theta}{2\pi}.
\end{equation}
Here the superscript denotes the parameter. Reflection gives the
other chirality. Finitely many such prescriptions in disjoint disks
with distinct private blocks give the Ward recursion
\eqref{algebra:rec} at \(c=1\), with independent shrinking rates.
In every sector and grade \(O=V\).
\end{proposition}

\begin{proof}
Write \(f_q(T)\) for the tested harmonic on private \(X,Y\). We claim
that, uniformly near four,
\begin{equation}\label{fourstress:estimate}
 f_q(T)=\frac{2}{c}J_q(X)J_q(Y)e^{-2T}
                  +O_{X,Y}(e^{-(2+1/16)T}).
\end{equation}
An empty side gives zero. Work first with \(4<\kappa\le9/2\).
In \eqref{shell:shift} a scalar source costs at least two more
orders to reach spin two. Apart from \(B_0=0\), all such sources
are at least \(1/8\). Indeed \(D_n\ge d\ge1/8\) and
\(B_j\ge B_{-1}=1-\kappa/8\) for \(j\ne0\), including
\(B_1=H\). In particular \(B_{-2}=2\) is scalar. A shifted strand
costs at least \(A_2+1>2+1/8\), and an unshifted one at spin two
costs at least \(1+6/\kappa\ge7/3\) for \(k=2\), or \(A_3\)
for \(k\ge3\). Hence below \(2+1/8\) only the second shift of
the vacuum can contribute.

The kernel calculation of Lemma~\ref{endpoint:rank} therefore
applies at each such fixed parameter. Explicitly, on a joint
array the common unsigned ground is proportional to the marginal.
The quadratic flow kills its first shift and its iterated first
shift. At the second shift the only remaining functional is
\(J_q\). Lemma~\ref{shell:disk} excludes an unforced coefficient
at nonzero cap spin, including any degree above the forcing.
No higher count is resonant at this grade, so the coefficient
is constant in depth after removing \(e^{-2T}\), and vanishes on
\(\ker J_q\). The outer chart uses the same two pushes.
This gives rank at most one. For \(q<4\) we already have ordinary
spanning by Proposition~\ref{algebra:detection} using
Proposition~\ref{null:stress}. Since \(B(\tau,\tau)=c/2\ne0\)
and \(B(\tau,[X]_{2,2})=J_q(X)\), the coefficient is exactly
\(2J_q(X)J_q(Y)/c\).

To make the error uniform put \(1\le a\le2\) and
\(U(z)=\sum_{n\ge0}f_q(a+n)z^n\). By
Proposition~\ref{packets:det}, \eqref{packets:hankel} holds with
common constants and unit step. Assign the angular integral to
the row and integrate the two smears by multilinearity. This
works for arbitrary fixed arities, with bounded initial samples.
The denominator argument in the proof of
Proposition~\ref{endpoint:log} gives a polynomial \(Q\) of
uniformly bounded degree and maximum coefficient modulus one
such that \(QU\) is holomorphic and uniformly bounded up to
radius \(e^{2+3/32}\). All bounds are uniform in \(a\).
Choose a circle between radii \(e^{2+1/16}\) and \(e^{2+3/32}\)
avoiding the root moduli of \(Q\) by a fixed positive distance.
On it \(|Q|\) is bounded below uniformly by the same factorization
estimate as in that proof. Inside, the fixed-parameter expansion
leaves only the possible pole of
\[
 \frac{2J_q(X)J_q(Y)}{c}\,\frac{e^{-2a}}{1-e^{-2}z}.
\]
Thus the integral of \(U(z)z^{-n-1}\dd z/(2\pi\ii)\) on this
positive circle is exactly the error in \eqref{fourstress:estimate}
at \(T=a+n\), with the required bound. The mesh limit preceded
all these estimates at each parameter.

Now pass to four at fixed \(T\). For \(J_q\) transpose the cubic
derivative onto the smooth test, so separated convergence suffices.
This proves \eqref{fourstress:estimate} at four and hence
\eqref{fourstress:form} by uniqueness, including every log degree.
The same conclusions hold across chart poles by covariance and
continuity.

Use the formal mixed quotient of Section~\ref{sec:algebra} at
\(c=1\), before imposing ordinary detection. For a private pair
test \(X\) with \(J_4(X)\ne0\) put
\(x=[X]_{2,2}/(2J_4(X))\). Then \(x-\tau\) pairs to zero with
every ordinary class by \eqref{fourstress:form} and
\eqref{algebra:stress}, and also with \(\tau\), since
\(B(x,\tau)=1/2\). Lemma~\ref{algebra:span} and nondegeneracy
give \(x=\tau\). Reflection gives \(\overline L_{-2}\Omega\).
The last argument of Proposition~\ref{algebra:detection} now
applies with all names preserved, giving \(O=V\) in every grade.

At the pair \((1/2,-1/2)\) the value of \(J_4\) is \(1/16\)
by \eqref{endpoint:J}. We may take this shape by continuity
of the ordinary coefficients. A centered stress gives \(\tau\)
by its constant Taylor coefficient, so the normalization
\(1/(2J_4)=8\) gives \eqref{fourstress:limit}. Equivalently, after
removing \(|y|^{-2d}\) at a reciprocal spectator \(z=1/y\), its
cubic push becomes \(-y\partial_z+(d/2)y^2\), precisely the Ward
operator at zero. Translate and rescale to reach \(p\).
Finally take the second harmonic in each added disk. At each
such leaf no lower order survives, and order two has no logarithm.
The commuting extractions and rectangular errors of
Proposition~\ref{packets:joint} therefore give the joint limit
at arbitrary relative speeds. Lemma~\ref{algebra:trees} identifies
it with the mixed amplitude, including the vacuum deletion terms.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
For \(1\le q<4\), Proposition~\ref{plane:densities} fixes the common units.
Theorem~\ref{packets:ordinary} and Proposition~\ref{shell:support}
give the finite bands and their real orders. In the formal space
of Section~\ref{sec:algebra}, Proposition~\ref{algebra:modes}
and the dilation formula give (i). The two inputs to
Proposition~\ref{algebra:detection} are Proposition~\ref{null:stress}
above one and Proposition~\ref{endpoint:log} at one. The latter also
gives \eqref{eq:partner}. Thus all these assertions hold in the
ordinary space. Lemma~\ref{algebra:trees} and
Proposition~\ref{algebra:local} give (ii).
Theorem~\ref{crossing:theorem} now applies with these external states,
proving (iii). Theorem~\ref{recovery:theorem} gives (iv) at fixed
cutoff, before any limit of the windows.

At \(q=4\), replace the plane and packet arguments by
Proposition~\ref{fourlaw:ordinary} and the support and continuation
steps by Proposition~\ref{fourtree:continuation}. The formal
construction in Section~\ref{sec:algebra} now uses \(d=1/8\)
and \(c=1\). Proposition~\ref{fourstress:pair} supplies both
ordinary stresses, with all spectators allowed. The same local
representatives, crossing and recovery arguments therefore give
(i)--(iv) at four.
\end{proof}

\section{Uniqueness with the ordinary mark fixed}\label{sec:unique}

What freedom remains if a different sphere theory gives all the same
probabilities? We specify the locality required of such a theory.
Use the same exact partitions, ordered names and incidences as in
Section~\ref{sec:packets}. A realization $W$ has a distinguished
one-name scalar primary $\sigma_W$ of dimension $d$ whose separated
amplitudes for all these partitions are the given $P_\pi$. We use
the following sphere conventions.
\begin{itemize}
\item Grades $(r,\lambda)$, $\lambda=(\rho,\ell)$, have
$\rho\ge0$, $\ell\in\Z$, with finite total dimension through each
cutoff. The symmetric reciprocal pairing
$B_W(a,b)=\mathcal A_W(a(0),b(\infty))$ is perfect on each
grade, with different grades orthogonal. Dilations and rotations
act by $D_W$ as in Section~\ref{sec:algebra}, with nilpotent
$N_W=\rho I-H_W$ on that grade.
\item Separated multilinear amplitudes have vacuum insertion,
equivariance under permutations of legs and names, M\"obius
covariance and the projective
Ward identities \eqref{algebra:ward} and their reflections, with
translation given by differentiation. The two commuting Virasoro
actions preserve sectors and have $L_n^\top=L_{-n}$ and its reflection.
Use the local coordinate action of Section~\ref{sec:algebra} and define products by
raising the third index as in \eqref{algebra:prod}. We allow the
central charges initially to be unspecified.
\end{itemize}

We require only the following asymptotic insertion rule. For an
ordinary cap $X$ on $m$ sites, shrink about zero with
$\zeta=e^{-T+\ii\theta}$. For every fixed compatible list $Z$ of
separated finite states away from zero, including a possible reciprocal
leg at infinity, require
\begin{equation}\label{unique:insert}
 |\zeta|^{md}\mathcal A_W\big((\sigma_W(\zeta x_i))_i,Z\big)
 =\sum_{a\le L,k,j}e^{-aT+\ii k\theta}T^j
    \mathcal A_W\big(u_{akj}(X)(0),Z\big)+o(e^{-LT})
\end{equation}
at each $L\ge0$. Here $a\ge0$, $k\in\Z$, $j\in\Z_{\ge0}$, with
finitely many terms through each cutoff. The finite states $u_{akj}$
are in the sector of $X$ and independent of $Z$. No grades for them, joint expansion or
summation prescription are specified.

Define $p_\lambda^W(X)$ in the sector of $X$ by
\[
 B_W(p_\lambda^W(X),v)=\mathcal A_W(X,v(\infty))
 \qquad(v\in W_{r,\lambda}).
\]
Let $U$ be the graded span of these vectors and $R=U\cap U^\perp$.
Call the realization minimal if $U=W$. A pointed isomorphism preserves
the mark, the name conventions and the graded sphere structure.

\begin{theorem}[Pointed uniqueness]\label{unique:theorem}
Under the hypotheses of Theorem~\ref{thm:main}, the theory $V$ of
Section~\ref{sec:algebra} is minimal. Every minimal realization admits
a unique pointed isomorphism to $V$, including its two charges.
For any realization the assignment
\[
                   p_\lambda^W(X)\longmapsto [X]_\lambda
\]
identifies $U/R$ with $V$, preserving the pairing, all logarithmic
coefficients, puncture coordinates, products and smooth sewn amplitudes.
On this quotient negative modes are recovered by adjunction. If both
charges of $W$ equal $c$ in \eqref{eq:parameters}, one may also take
the Virasoro span of $U$ and divide by its own radical. This gives the
same theory with all modes induced from $W$.
\end{theorem}

\begin{proof}
In $V$ take the mark to be the $(d,0)$ projection of the single
named site at zero, as in Proposition~\ref{algebra:local}.
Pairing $X$ with an ordinary projection at infinity extracts
the constant coefficient in the reciprocal cap, so $p_\lambda^V(X)
=[X]_\lambda$. These projections span by Proposition~\ref{algebra:detection}
and continuity in finite dimension, since smooth tests are limits of
point sums. Represent the spectators by ordinary projections with
fixed auxiliary slopes undone as in Section~\ref{sec:crossing}.
Proposition~\ref{packets:joint} and Lemma~\ref{algebra:trees} give
\eqref{unique:insert} on the resulting partial coefficients. In
particular the cap inserted at $(\rho,\ell,j)$ is
$N^j[X]_\lambda/j!$.

In $W$ take just $v(\infty)$ as spectator, of grade $\lambda$.
Scaling the sphere by $1/\zeta$ makes the left side of
\eqref{unique:insert} equal to
\[
 B_W(p_\lambda^W(X),D_W(\zeta)v)
 = e^{-\rho T+\ii\ell\theta}
 B_W(e^{TN_W}p_\lambda^W(X),v).
\]
Compare first the smallest differing order and then the highest
power of $T$ there, using independence of the twist characters.
By perfect pairing at every grade this forces
\[
 u_{\rho\ell j}(X)=N_W^j p_\lambda^W(X)/j!
\]
with zeros at missing grades. Take the opposite cap $Y$ ordinary in
reciprocal coordinates. Inverting $w\mapsto1/w$ takes the inserted
state at zero to the reciprocal frame at infinity with unit slope.
Thus
\[
 C_{\lambda,j}(X,Y)
   =B_W(N_W^j p_\lambda^W(X),p_\lambda^W(Y))/j!.
\]
In particular the two spans have identical Gram matrices on all
lists at $j=0$. Since the images span $V$ with perfect pairing,
the stated prescription defines a surjection $\Phi:U\to V$ with
kernel $R$. It respects permutations of names and sends the empty
cap and the single mark at zero to the vacuum and mark. Scaling a
cap inside its disk with its site factors acts on its projection by
$D_W$ by the same calculation at infinity. Thus $U$ is stable under
$N_W$ by differentiation, and $\Phi N_W=N\Phi$ by the $j=1$
identity. Invertibility on each finite grade also allows arbitrary
nonzero slopes.

At distinct finite centers put ordinary caps of small positive sizes.
The two theories agree there. Extract one collar at a time by
\eqref{unique:insert}, holding all others fixed. At each step the
constant in $T$ at the selected grade inserts the corresponding
projection. Hence all amplitudes on $U$ agree via $\Phi$. A leg at
infinity can equally be extracted first in the reciprocal chart.
All extractions use one global partition, with one name per class
crossing a cut, even if several inner legs belong to that class.

We also need closure of outputs in $W$. Place the finite centers
inside the unit disk and put a homogeneous test in $U^\perp$ at
infinity. Before extraction the entire finite configuration is one
ordinary cap, so the amplitude vanishes. Successive extractions
preserve zero. By double orthogonality in the finite output grade,
raising the last index gives a vector in $U$. Scaling removes the
unit disk restriction. Pairing this vector against $U$ shows that
it maps to the corresponding output in $V$ and belongs to $R$
if any input belongs to $R$. This proves descent at every valence,
in particular for the products.

For $n\ge-1$, the Ward identity with vector field $w^{n+1}$ and
test at infinity gives \eqref{recovery:ward} for $p^W$, including
the translation case with zero weight term. Indeed the component at
infinity is $-\xi^{1-n}$, giving the adjoint mode with a minus sign.
The derivatives of the projection lie in its finite-dimensional
span. Applying $\Phi$ commutes with these derivatives, proving
intertwining for these modes and their reflections. This includes
the positive modes generating changes of puncture coordinate.
Their adjoints on $U/R$ recover the remaining modes, even if the
ambient negative modes do not preserve $U$. When $U=W$
these are the original adjoints, so the commutator
$[L_2,L_{-2}]=4L_0+cI/2$ in $V$ fixes the charge, and likewise for
the other chirality. Every pointed isomorphism must carry the
projections to each other by their defining pairings. This proves
uniqueness.

For the equal-charge assertion write $E$ for the span of negative
mode words on $U$ in both chiralities. Commuting nonnegative modes
to the right proves invariance. Pair two such words, move the first
word across the pairing and order the resulting modes with negative
indices on the left. Move those back across. Only pairings on $U$,
nonnegative modes there and the two central constants are needed.
Thus the Gram matrices agree with those of the same words on the
images in $V$. As before this gives a surjection $E\to V$ with
kernel $E\cap E^\perp$, intertwining all modes by commutation.

For amplitudes on $E$ commute translations to the right, where they
preserve $U$. An outer $L_{-m}$, $m\ge2$, at $p$ can be removed by
\eqref{algebra:ward} with $(w-p)^{1-m}$, or with $-w^{m+1}$ at
infinity. At every other leg only indices at least $-1$ occur,
finitely many by the grade bound. Thus the total degree drops by at
least one. Induction from ordinary projections proves agreement of
amplitudes, also for the reflected modes. With a test in $E^\perp$
at infinity remove modes only at finite legs. The test stays in
$E^\perp$ by adjunction and the same induction gives zero by the
output argument above. This proves closure and descent for $E$.

Finally root any buffered tree and raise one output at a time.
Each finite contraction on ordinary projections passes to the
quotient, since every vertex descends and \eqref{crossing:edge}
is a polynomial in the nilpotent on each retained grade, times a
scalar. This avoids inverting a degenerate restriction of $B_W$.
The identical finite sums inherit Theorem~\ref{crossing:theorem},
with independent widths and fixed derivatives. The argument applies
also to $E$ in the equal-charge case. No assertion of uniqueness
is made for extra states outside the observed quotient.
\end{proof}

Equivalently, minimality means generation by the vacuum and mark
under grade components of binary products with all allowed incidences.
Indeed $U$ is closed under these operations. Conversely, in $V$ the
span generated this way is stable under $D(s)$ by \eqref{algebra:prod}
and hence under $N$ and all the windows. For a cap with positive
distinct radii, insert the vacuum at zero and test at infinity.
The concentric expansions of Section~\ref{sec:crossing} express each
cap projection as a limit of such finite products, by testing against
a dual basis of the output grade. The span is closed in that grade.
Continuity removes the restriction on radii, proving generation in
$V$ and therefore in every minimal realization.

\begin{remark}
Even a perfect ambient pairing allows $R\ne0$. For example, tensor
$V$ with $A=\C[x,y]/(x^2,y^2)$ in degree zero. Multiply each amplitude
by the trace of the product of its $A$ entries, where the trace adds
the constant and $xy$ coefficients. The trace pairing is perfect,
and the modes act on $V$ alone. Use $\sigma\otimes(1+x)$ as mark.
An $m$-site cap acquires the factor $1+mx$ by multiplication, of
trace one, so \eqref{unique:insert} holds and the ordinary data agree.
The vacuum and the degree-zero projection of a private pair span
$\Omega\otimes\operatorname{span}\{1,x\}$. Thus $\Omega\otimes x$
lies in $R$ although it pairs to one with $\Omega\otimes y$.
\end{remark}

\section{Two families of scalar fields}\label{sec:reset}

A spectrum recovered by limits need not come with formulas for its
multiplicities. Here and in Section~\ref{sec:constants} we compute the multiplicities
at two infinite sequences of starting orders. The same calculation will let us test
convergence with a sharp cutoff on one four-point probability.

\begin{lemma}[Simple starting orders]\label{reset:heads}
With one shared name the grade \((d,0)\) is the line of the ordinary
mark \(\sigma\), for every \(1<q<4\).
Suppose also that \(t\) satisfies no nonzero rational polynomial
of degree at most two. At each of the following dimensions the
whole indicated sector has dimension at most one, has spin zero
and consists of primary eigenvectors whenever present:
\[
\begin{array}{c|c|c}
 \text{shared names}&\text{dimension}&\text{index}\\ \hline
 0 & \beta_n=B_{n-1}=1-n+(n^2-1)t/2 & n\ge1\\
 1 & D_j=d+t j(j+1)/2 & j\ge0 .
\end{array}
\]
\end{lemma}

\begin{proof}
Multiply the shifted orders of Proposition~\ref{shell:support}
by \(2t\). The constant terms of the resulting polynomials for
\(B_i,D_j\) and a strand of index \(k\) are respectively \(0,-1\)
and \(k^2-1\). Within the first two lists the quadratic coefficient
determines \(|i+1|\) and \(j\), respectively. The other sign for
\(\beta_n\) starts at \(B_{-n-1}=\beta_n+2n\). Consequently none
of the displayed starts can be reached from below by an integral
shift, and each is the only start there. For \(d\) with one
shared name the same conclusions hold without the arithmetic
condition, since it is strictly lowest. This proves the spin
assertion and excludes positive modes on these grades.

We check the rank on arbitrary finite arrays, first with at least two
marks on each side. Work at any strict precision above the chosen
dimension \(\rho\) in Lemma~\ref{shell:disk}. There is no forcing
from a positive chart degree. At the last chord, for \(\beta_n\)
only the cap with \(w=(-1)^{n-1}\) in \eqref{shell:lastformula}
can contribute. For \(D_j\) with one shared name only the killed cap
on the specified block can contribute. At zero chords use its empty
value. The rotational mean resolvent following \eqref{shell:jacobi}
has a simple pole at most, with evaluation at zero injective on its
eigenspace. For the killed cap the same facts follow from the
Jacobi expansion and \(P_j(0)\ne0\). Thus each of these coefficients
is free of logarithms and has the form
\[
                         a(\text{record},\theta)\,G(X)
\]
for an inner test \(X\), where \(G\) is the corresponding empty
coefficient. For a shared name reverse the chord, if necessary,
to put the adjusted outer bit at zero. This choice depends only
on the exterior. All tests can therefore use the same cap convention.

Here and at higher counts the records can be taken in common across
the rows. In the private case this was shown before
Lemma~\ref{shell:last}. For one shared name also require the outer
part of that block to agree with the common inner bit on each
completed cycle. This again uses no inner row. For a pending cycle
keep its entire outer pattern and offset. One can carry even records
where no inner completion is possible, assigning the failed tests
zero. Indeed loss appends one common bit on the protected patch,
and the update of the outer data and rejection of a completed
mismatch are independent of the number of marks in the block.
At the last chord the shared equality suffices by
Lemma~\ref{shell:last}. This describes the same transitions on
every summand of a formal linear combination of rows.

For any combination with \(G(X)=0\), induct on the count. When
the lower coefficients at \(\rho\) vanish, a surviving highest
power there would solve the homogeneous equations of
Lemma~\ref{shell:disk}. At count \(k\ge2\) their possible rates
are strand starts and their shifts, excluded above. Applied first
to positive powers this also excludes logarithms for arbitrary
\(X\). The transfer \eqref{shell:plane} uses the same exterior
measure for all rows, with the normalization per inner mark already
in the disk function. At degree zero the normalized chart leaves
a scalar coefficient unchanged apart from \(R^{-\rho}\). Thus the
plane matrix kills \(\ker G\) and has rank at most one. Continuous
point coefficients follow by approximation with smooth tests,
and Lemma~\ref{crossing:padding} removes the size restriction.
At \(d\) a single mark on each side gives coefficient one.
\end{proof}

\section{Three-point constants from thermal fusion}\label{sec:constants}

We apply the shift method of the analytic bootstrap
\cite{MR,HJS,NRJ} to the ordinary connectivity states.
The thermal field and its two null relations were obtained in
Section~\ref{sec:null}. The order of the argument matters here.
We first determine the return after two fusions as a vector
identity, since other states could share a dimension.

Throughout this section \(1<q<4\). Set
\[
 g(u)=\frac{u^2-(t-1)^2}{4t},\qquad
 \delta=\frac t2,\qquad \Delta=2t-1,\qquad
 p_\pm(u)=\frac{1-t\pm u}{2}.
\]
A scalar primary with parameter \(u\) has weights \((g(u),g(u))\).
Start with \(X_1=\Omega\) and \(S_0=\sigma\), the unit site with
one shared name. Their parameters are \(t-1,\delta\), respectively.
On a primary \(a\) of parameter \(u\), let \(A_\pm a\) be the
coefficient of \(|z|^{2p_\pm(u)}\) in \(Y(\ve,z)a\), with the
thermal pair private. Use the normalization
\[
 X_{n+1}=A_+X_n,\qquad S_{j+1}=A_+S_j\qquad(n\ge1,\ j\ge0).
\]
In particular \(X_2=\ve\). Write \(C(a,b,e)=\ip{a(0)b(1)e(\infty)}\)
in the standard frames. All \(S\) legs of a triple use the same name.

\begin{proposition}\label{constants:triples}
For every \(1<q<4\) the normalization of
Proposition~\ref{thermal:norm} is
\begin{equation}\label{constants:K}
 K=-\frac{\Delta\,\Gamma(-\Delta)\Gamma(t)\Gamma(\delta)^2}
          {\Gamma(\Delta)\Gamma(1-t)\Gamma(1-\delta)^2}.
\end{equation}
For irrational \(t\), the \(X_n,S_j\) are nonzero scalar primaries
of parameters \(nt-1,(j+1/2)t\), hence dimensions \(B_{n-1},D_j\).
Their bilinear norms and all compatible triples are given by the
finite products below. For \(n\le m\), the nonzero
\(C(X_n,X_m,X_l)\) have
\(l=m-n+1,m-n+3,\ldots,m+n-1\). For \(C(X_n,S_j,S_l)\) the
condition is that \(l\) or \(-l-1\) belong to
\(\{j-n+1,j-n+3,\ldots,j+n-1\}\).
All triples of three \(S\)'s are nonzero.
\end{proposition}

\begin{proof}
Write \(Y_z=Y(\ve,z)\), \(D=z\partial_z\).
By Corollary~\ref{null:modes} and \eqref{algebra:ward},
\begin{align}
 [L_k,Y_z]&=z^k(D+(k+1)h)Y_z,\qquad k\in\Z, \label{constants:comm}\\
 [D(D+t-1)-tg(u)]Y_z a&=t\sum_{k\ge1}z^kL_{-k}Y_z a .
 \label{constants:rec}
\end{align}
Indeed the vector field \(1/(w-z)\) for \(L_{-2}\ve\)
gives the terms with \(k\ge2\) after multiplication by \(z^2\),
together with \(zY_z L_{-1}a+Y_zL_0a\). Commuting the translation
gives the displayed equation. Both identities have reflected versions.

For \(u\notin\Z\) the roots \(p_\pm(u)\) are simple and
incongruent modulo integers. In each chirality descend in integer
steps with the other weight fixed, stopping below dimension zero.
Away from the roots the indicial operator is invertible on log
polynomials. At a first root there is no source and only constants
survive. Thus there are no logs and all coefficients are descendants
of the two leading vectors \(A_\pm a\). Integral spin excludes the
mixed roots. The leading vectors are scalar primaries of weights
\(g(u\pm t)\) when nonzero, by \eqref{algebra:prod} and
\eqref{constants:comm}, since positive modes would require
predecessors. Commuting negative modes by \eqref{constants:comm}
shows that the same descendant spans suffice with any descendant of
\(a\) as input.

\paragraph{Connection formula.}
Consider \(\ip{a(0)\ve(x)b(1)e(\infty)}\) with respective parameters
\(u,\Delta,v,w\), where \(u,v\) are positive and nonintegral.
The null equation at \(x\) and its reflection reduce to Gauss equations.
Indeed translation and dilation replace the derivatives at \(0,1\)
by \((x-1)\partial_x+J,-x\partial_x-J\), where
\(J=g(u)+h+g(v)-g(w)\).
Removing \(x^{p_-(u)}(1-x)^{p_-(v)}\) in the first equation gives
parameters
\[
 A=(1-u-v-w)/2,\qquad B'=(1-u-v+w)/2,\qquad C'=1-u .
\]
On \(0<x<1\) normalize both local bases to leading coefficient one,
lower power first. The classical Gauss connection rows from zero
to one are
\[
\begin{array}{ll}
 U_0=\dfrac{\Gamma(C')\Gamma(v)}{\Gamma(C'-A)\Gamma(C'-B')},
 &V_0=\dfrac{\Gamma(C')\Gamma(-v)}{\Gamma(A)\Gamma(B')},\\[6pt]
 U_1=\dfrac{\Gamma(2-C')\Gamma(v)}{\Gamma(1-A)\Gamma(1-B')},
 &V_1=\dfrac{\Gamma(2-C')\Gamma(-v)}{\Gamma(1+A-C')\Gamma(1+B'-C')}.
\end{array}
\]
Use reciprocal gamma at denominator poles. The determinant is
\(-u/v\) by the Wronskian. Locally the solution is a constant
combination of products of the two chiral bases, by applying the
inverse fundamental matrices in the two variables. Single-valuedness
allows only diagonal products at either end. Write \(P,Q\) for their
coefficients at zero, \(W,W'\) at one. Thus the connection matrix
\(M\) satisfies \(M^\top\operatorname{diag}(P,Q)M
=\operatorname{diag}(W,W')\), giving
\begin{equation}\label{constants:connection}
 PU_0=-\frac vu V_1 W,\qquad
 QU_1=\frac vu V_0 W,\qquad
 QV_1=-\frac vu U_0 W'.
\end{equation}
By Lemma~\ref{algebra:trees} these leading coefficients use the
actual products at the two ends, since no integer shift connects
the roots. The change from \(x-1\) to \(1-x\) has no sign at spin zero.

Take \(a=e=\sigma,\ b=\ve\). By the rank at \(d\) in
Lemma~\ref{reset:heads} and \eqref{thermal:three},
\(A_-\sigma=\sqrt K\,\sigma\). Hence \(P=K\), and \(W=1\)
by the vacuum coefficient. The first identity in
\eqref{constants:connection} gives \eqref{constants:K}, since
\(u=w=\delta,\ v=\Delta\) and \(U_0\ne0\). This calculation
applies also at \(q=3\).

\paragraph{Return to the initial weight.}
Now take irrational \(t\). Put \(a^+=A_+a\) and \(a^\downarrow=A_-a\)
for either sequence. We claim
\begin{equation}\label{constants:return}
 (a^+)^\downarrow=r(u)a,\qquad
 r(u)=\frac{\Delta\,\Gamma(1-u)\Gamma(-\Delta)\Gamma(t+u)\Gamma(t)}
 {u\,\Gamma(1+u)\Gamma(\Delta)\Gamma(1-t-u)\Gamma(1-t)} .
\end{equation}
It matters that this is a vector identity, even when unrelated
states occur at the same grade.

Indeed set \(b=\ve\) and test against \emph{any} \(e\) in the grade
and sector of \(a\). The four-point equations still have \(w=u\).
To see this, use Theorem~\ref{crossing:theorem} in the region
\(0<|x|<1\). After one thermal product the window acts on ordinary
dilation eigenvectors by scalars. After the second, every output in
each finite window contraction is in the descendant spans at weights
\[
 g(u-2t),\quad g(u),\quad g(u+2t),
\]
by \eqref{constants:rec} and \eqref{constants:comm}. Here reflection
of a negative parameter preserves \(g\), and the intermediate gaps
\(|u\pm t|\) are nonintegral on the occurring branches.
For the vacuum the lower branch is absent by creation.
The outside weights differ from \(g(u)\) by \(t-u,t+u\), respectively.
Neither difference is a negative integer, and all these descendants
are dilation eigenvectors. Thus every such contraction vanishes
with \(e\) replaced by a positive mode of \(e\) or by \(Ne\), by
graded pairing and adjunction. The same holds for \(|x|>1\) by
interchanging the thermal insertions, hence everywhere off collisions
by smooth crossing. These are precisely the corrections at infinity
in the Ward and null equations, so the homogeneous calculation applies.

At one \(W=B(a,e)\) by the unit thermal two-point law.
At zero \(Q=B((a^+)^\downarrow,e)\), since the return from the
upper branch can only use its lower root. The second identity of
\eqref{constants:connection} now gives \eqref{constants:return}
by nondegeneracy. Its multiplier has no zero or pole here.
Starting from \(B(X_1,X_1)=B(S_0,S_0)=1\), symmetry of the
scalar triple gives
\[
 B(a^+,a^+)=C(a,\ve,a^+)=r(u)B(a,a).
\]
This proves existence inductively, including the asserted
normalizations. The remaining bottom rules are
\(X_1^\downarrow=0,\ S_0^\downarrow=\sqrt K\,S_0\).

\paragraph{Finite products.}
Start with \(C(X_1,b,e)=B(b,e)\) and, by the independent
three-site evaluation \cite[Proposition~4.1]{Potts},
\[
 C(S_0,S_0,S_0)=\sqrt2\,R^{\mathrm{cluster}}(\kappa)
 =\sqrt2\, C_\beta^{\mathrm{ImDOZZ}}(\alpha,\alpha,\alpha),
 \qquad \beta=2/\sqrt\kappa,\quad \alpha=1/(4\beta)-\beta/2.
\]
The site normalization divides the original three-site coefficient
by the \(3/2\) power of the two-site coefficient. All other factors
come from \eqref{constants:connection} by multilinearity:
\begin{equation}\label{constants:step}
 C(a^+,b,e)=
 \begin{cases}
 \dfrac{v V_0}{u U_1}\,C(a,b^\downarrow,e), & U_1\ne0,\\[5pt]
 -\dfrac{v U_0}{u V_1}\,C(a,b^+,e), & U_1=0 .
 \end{cases}
\end{equation}
With three \(X\)'s reduce the smaller of the first two indices.
With one \(X\) reduce its index. For \(a=X_k\) write
\((b,e)=(X_m,X_l)\) or \((S_m,S_l)\). In both cases \(U_1=0\)
exactly at \(l=m+k\), by the gamma arguments and irrationality.
There \(V_1,U_0\ne0\) by the determinant. Elsewhere \(V_0\ne0\)
since \(A,B'\) are nonintegral or positive integers.
These rules give the asserted ranges by induction. The ordinary
step removes the top label \(m+k\) from the progression, and
the exceptional step attains it from \(b^+\). For \(b=S_0\)
the remaining progression \(-k,-k+2,\ldots,k-2\) is carried by
\(l\mapsto-l-1\) to \(1-k,3-k,\ldots,k-1\), as needed for
the self-return. For three \(S\)'s all \(U_1,V_0\) are nonzero
since the coefficients of \(t\) in \(A,B'\) are nonzero.
Reduce any positive first index, permuting as needed. The sum
of indices decreases to zero.
\end{proof}

In fact \(Y(X_n,z)X_m\) for \(n\le m\) and \(Y(X_n,z)S_j\)
have coefficients only in the descendant spans of the indicated
outputs. Induct from the vacuum. In
\(Y(\ve,x)Y(X_n,z)b\), every finite window contraction for
\(|x|>|z|\) has this property for \(n+1\), by
\eqref{constants:comm}--\eqref{constants:return} and the two
possible index steps. At each output grade test against any vector
annihilating the resulting span. Theorem~\ref{crossing:theorem}
gives zero on this region. Taking \(x\to z\) there, the leading
upper branch of the iterate gives \(Y(X_{n+1},z)b\), by uniqueness
of the finite asymptotics on an open angular interval. This proves
the assertion by nondegeneracy. In each listed primary grade the
coefficient at \(z=1\) is consequently \(C(X_n,b,e)/B(e,e)\)
times \(e\), since distinct listed dimensions within each output family
are incongruent modulo integers.

For later use put \(C_{n,0,0}=C(X_n,S_0,S_0)\) and
\(P(y)=\Gamma(1+y)/\Gamma((1+y)/2)^2\). Then, with \(u=nt-1\),
\begin{equation}\label{constants:ratio}
 \frac{C_{n+1,0,0}^2 B(X_n,X_n)}
      {C_{n,0,0}^2 B(X_{n+1},X_{n+1})}
 =R(u,-u):=-\frac{u+t}{u}
   \frac{P(-u)P(-u-t)}{P(u)P(u+t)} .
\end{equation}
Indeed \eqref{constants:step} gives
\[
 \frac{C_{n+1,0,0}}{C_{n,0,0}}
 =\sqrt K\,\frac{\delta\,\Gamma(1-u)\Gamma(-\delta)}
 {u\,\Gamma(1+u)\Gamma(\delta)}
 \prod_{y\in\{u,u+t\}}\frac{\Gamma((1+y)/2)}{\Gamma((1-y)/2)} .
\]
Squaring and dividing by \(r(u)\) gives \eqref{constants:ratio}
by \eqref{constants:K} and \(\Gamma(1+y)=y\Gamma(y)\).

\begin{corollary}\label{constants:rational}
Write \(t=p/s\in(1,3/2)\) in lowest terms. The construction,
norms and triple formulas \eqref{constants:return} and
\eqref{constants:step} apply to the states indexed by
\[
 1\le n\le s-1\quad\text{for }X_n,\qquad
 \begin{cases}
 j\ge0 & p\text{ odd},\\
 0\le j\le(s-3)/2 & p\text{ even}
 \end{cases}
 \quad\text{for }S_j.
\]
Each retained primary has nonzero norm. A triple can vanish
through a reciprocal gamma factor. At \(q=3\), for instance,
these formulas cover \(X_1,\ldots,X_4,S_0,S_1\).
\end{corollary}

\begin{proof}
All parameters of the retained states are nonintegral. For the
\(S\)'s this follows since \(2s\) cannot divide \((2j+1)p\) in
the stated range. For every step producing a retained state, both
intermediate parameters in the return argument are therefore
nonintegral up to reflection, omitting the absent vacuum branch.
The same proof gives \eqref{constants:return}, whose gamma
arguments are regular since \(u,u+t\) are nonintegral.

For \eqref{constants:step} one must also keep the second index
in range. With \(a=X_k\), use the same order of reduction as before
and write \(m,l\) for the indices of \(b,e\).
Then \(1-A>0\) and \(1-B'=(k+m-l)t/2\).
Whenever the second index has an upper bound, \(l<s\).
Thus \(U_1=0\) then requires \(l=k+m\), so \(m+1\le l\).
With three \(S\)'s and \(a=S_k\), we have \(1-A>0\) and
\[
 1-B'=\tfrac12+\frac{(2(k+m-l)+1)p}{4s}.
\]
For odd \(p\) this is nonintegral. For even \(p\) a nonpositive
integer would require the odd factor \(2(k+m-l)+1\) to be a
negative multiple of \(s\), impossible since \(l\le(s-3)/2\).
Thus the reduction terminates within range. All arguments are
at the fixed rational parameter.
\end{proof}

\section{What a sharp cutoff loses}\label{sec:divergence}

Consider the exact probability in the opening paragraph, in the frame
\[
 F_t(z)=|z|^{2d}P_{12\mid34}(0,z,1,\infty),\qquad 0<|z|<1.
\]
A sharp sum through \(L\) keeps every term of dimension \(\rho\le L\)
in its expansion at zero, combining all spins and logarithms at the
same dimension. Thus the question concerns canonical sums even
when there are degeneracies.

\begin{theorem}[Divergence by dimension]\label{sharp:failure}
There is a dense \(G_\delta\) set of \(q\) in \((1,4)\) on which
the sharp sums for \(F_t(z)\) are unbounded at \emph{every}
\(0<|z|<1\). This holds also for the circular mean.
In contrast, for almost every \(q\) the subseries of the isolated
terms at \(\beta_n\) alone converges absolutely for \(|z|<16\).
\end{theorem}

\begin{proof}
We can restrict to \(t\) satisfying the arithmetic condition in
Lemma~\ref{reset:heads}. Write \(a_n\) for the coefficient of
\(|z|^{\beta_n}\). This is the entire contribution at that
dimension after the radial factor is removed. Indeed the two
sites in each disk form a private pair. By Lemma~\ref{reset:heads}
and the three-point rule the coefficient is the square of the
coupling of that pair to \(X_n\), divided by \(B(X_n,X_n)\).
The reciprocal pair is in coordinates \(1,0\), with no additional
factor. A fixed buffer may be inserted in either chart and removed
by scalar covariance. In particular \(a_1=1\). Set
\[
 u_j=jt-1,\qquad
 Q(u)=\frac{P(-u)}{P(u)},\qquad
 P(u)=\frac{\Gamma(1+u)}{\Gamma((1+u)/2)^2}.
\]
The ratio \eqref{constants:ratio} gives exactly
\begin{equation}\label{sharp:product}
 a_n=(-1)^{n-1}\frac{u_n}{u_1}
        Q(u_1)Q(u_n)\prod_{j=2}^{n-1} Q(u_j)^2
                  \qquad (n\ge2).
\end{equation}
No infinite expansion was used to compute these coefficients.

View the right side as a meromorphic function of \(t\) for each fixed
\(n\). At \(t=p/n\) in our interval, with \(p\) odd and coprime to
\(n\), the last argument \(u_n=p-1\) is positive and even. Then
\(Q(u_n)\) has a simple pole. All previous arguments are positive
nonintegers, so all the other factors are finite and nonzero.
Such fractions with arbitrarily large denominators occur in every
open subinterval, by taking \(n\) a power of two.
For each \(N\) take the union over \(n\ge\max(2,N)\) of the open
sets on which the right side of \eqref{sharp:product} is regular
and has modulus greater than \(\exp(n^3)\).
Each union is dense. Intersect over \(N\) and exclude the countable
set of algebraic parameters. By Baire's theorem the result is a dense
\(G_\delta\), and \eqref{eq:parameters} transports it homeomorphically
to the \(q\) interval.

For any one of these parameters the jumps at \(\beta_n=O(n^2)\)
are unbounded along the resulting subsequence at every fixed
positive radius, independently of angle. Local finiteness allows
cutoffs immediately before and at each jump. Bounded sharp sums
would have bounded jumps. The same argument survives angular
averaging. The poles used in the proof concern individual
coefficients continued from nonresonant parameters. They imply
no singularity of a probability at a rational parameter.

Finally the duplication and reflection formulas give, for \(u>0\)
nonintegral,
\[
 Q(u)=2^{-2u}\cot(\pi u/2)
 \frac{\Gamma((1+u)/2)^2}{\Gamma(u/2)\Gamma(1+u/2)}.
\]
The last fraction tends to one. For almost every \(t\) the distance
of \(jt\) from the integers exceeds \(j^{-2}\) eventually, since
the exceptional lengths at step \(j\) are \(O(j^{-2})\).
Then the absolute logarithm of the modulus of the cotangent is
\(O(\log j)\). In \eqref{sharp:product} this gives
\[
 \log |a_n|=-2t n^2\log 2+O_t(n\log n),\qquad
 |a_n|^{1/\beta_n}\longrightarrow 1/16 .
\]
The parameter map preserves null sets. This determines the radius of
the indicated subseries only. It gives no estimate on the other
terms of the sharp sum.
\end{proof}

\section{Sharp sums with thermal insertions}\label{sec:sharp}

Here we can remove the windows completely for an infinite family
of products. At percolation the relevant thermal field is obtained
by taking a logarithmic coefficient. It has zero squared norm,
yet its products are detected by ordinary measurements.

\subsection{A scalar null field at one}

Let $a=5/4$, $q=1$, and take the private pair at $\pm1/2$ in
translated coordinates. Write $x$ for its constant-log state at
$(a,0)$, with the distance power of Section~\ref{sec:thermal}.
One can use any smaller centered pair, transporting its slope back.
Set $N=aI-L_0-\bL_0$ on this grade.

\begin{proposition}\label{sharp:perc}
The state $\ve=Nx$ is a nonzero scalar primary of weights $(5/8,5/8)$.
It satisfies
\[
 B(x,\ve)>0,\qquad B(\ve,\ve)=0,\qquad
 (L_{-1}^2-t L_{-2})\ve=(\bL_{-1}^2-t\bL_{-2})\ve=0 .
\]
Thus its insertion uses the coefficient of
$|u|^{5/4}\log(1/|u|)$ after multiplication by $|u|^{2d}$,
where $u$ is the pair displacement.
\end{proposition}

\begin{proof}
We first explain detection. Compare the triangular-site logarithm
in \cite[Theorem~1.1 and Section~3]{CF}. For square bonds let
$F,G$ indicate connection within pairs $12,34$ at scales $s,L$,
respectively. The first pair is near zero and the spectators and
zero are mutually separated at scale $L$. Write $p(s,L)$ for
the alternating four-arm probability and
$M=\pi(s)^2\pi(L)^2$ for the point-arm factors of
Section~\ref{sec:thermal}. We need
\begin{equation}\label{sharp:bond}
 \operatorname{Cov}(F,G)\asymp M p(s,L)\log(L/s)
\end{equation}
on compact separated shapes for large $s,L/s$. We give the
square-bond argument below.

At $s=\lfloor e^{-T}L\rfloor$ divide by the two pair probabilities,
whose product is comparable to $M$. Take the mesh limit at fixed
$T$, with inner points $\pm e^{-T+\ii\theta}/2$ and outer points
$\pm2$. Denote the angular average of the resulting relative
covariance by $Z(T)$. The joint event uses
$P_{1234}+P_{12\mid34}$. By Section~\ref{sec:plane} and
\eqref{sharp:bond},
\[
 Z(T)/T\asymp p(\lfloor e^{-T}L\rfloor,L)
\]
for every large fixed $T$ and all sufficiently large $L$ depending
on $T$. Indeed the convergence is uniform on this angle circle
and the arm probability has a positive lower bound at fixed ratio.
By \cite[Propositions~6.3 and~6.8]{DMT} and dual circuit blocking,
\[
 Z(2T)/(2T)\asymp (Z(T)/T)^2,\qquad
 e^{-(2-\delta)T}\lesssim Z(T)/T\lesssim e^{-\delta T}
\]
for some $\delta>0$. For the first comparison use the estimates
at $T$ at both outer scales $L$ and $\lfloor e^{-T}L\rfloor$,
and at $2T$ at scale $L$, before dropping bounded rounding changes.

By Sections~\ref{sec:packets} and~\ref{sec:shell}, the first
term of $Z(T)$ is $c_* T^j e^{-\rho T}$ with $0<\rho<2$ and
$c_*>0$. Doubling forces $j=1$. Below two a scalar can only
come from an unshifted scalar start. The killed starts are simple,
as are the unsigned and signed means. At count two the only
scalar start below two is $A_2=a$, coinciding with $B_1$,
and higher counts start above two. By Lemma~\ref{shell:last}
there is no signed mean in the one-shared-block term.
Thus only the exact private sector contributes the slope,
at $\rho=a$. The two unit pair shapes are reciprocal and their
frame product cancels the two-point denominator. Consequently
$B(x,Nx)=c_*>0$ by \eqref{algebra:log}.

Against every private array the slope at $a$ comes only from
constant forcing by the signed cap onto the semisimple count-two
projection. Antidifferencing adds at most one power and no higher
count raises it. Thus $N^2x=0$ by separation. This gives the norm
claim by adjunction. All positive modes kill $x$ by the absence of
$(a-1,\pm1)$ and negative total degrees, and likewise kill $Nx$.

For the null relation, use Lemma~\ref{null:ends} at $\kappa=6$.
Its signed-cap proof is unchanged. The only signed start feeding
$(a+j,j)$, $0\le j\le2$, is $B_1$ by maximal shifts, since
$B_{-1}=1/4$, $B_{-3}=a+4$. The wall estimates use
$\alpha=1/3$ and $0<\alpha<1$ suffices. In particular the
signed scalar kills $((D_1^*)^2-tD_2^*)X$. At count two this
kills the forcing at $a$ for this combination of spectator tests.
The homogeneous solution can supply a constant but its slope
is zero. This slope vanishing passes through higher counts,
the linear part of the exterior charts and the shell sum with
strict precision above $a$, just as in the proof of
Proposition~\ref{null:decoupling}. No positive chart order can
feed the scalar here. Exchanging the disks as there transposes
the combination to $\partial_x^2-tW_x$ at the pair center,
now on the \emph{highest} log coefficient. A depth translation
leaves this coefficient unchanged apart from the primary factor.
The centered averaging error is still of order two.
The reflected identity follows as well. By the Ward and translation
identities these are the asserted vector relations, since ordinary
opposite projections span. The empty probe contributes zero.
\end{proof}

\paragraph{Proof of the square-bond estimate.}
Split $F$ into first connections inside increasing dyadic squares
from a large multiple of $s$ to a small multiple of $L$, using
unrestricted connection last. For each restricted increment subtract
from $G$ connection outside a square twice as large, independent
of that increment. Bound the covariance above by the remaining
joint probability. The two separate reaching components from the
previous failure force four arms to that previous rim, and the
exterior failure forces four arms from the enlarged square to
scale $L$. Trim on buffered disjoint subannuli as in the proof of
Lemma~\ref{thermal:upper}, keeping the short point arms. Omit the
first or last bounded-ratio test where necessary. Quasi-multiplicativity
gives $O(Mp(s,L))$ per increment.

For the lower bound reserve two square holes $U,V$ of radii
$u=b/K,b$ centered at $0,(0,6b)$, with $K$ a large fixed integer.
Assign edges by midpoints. Take successive $b$ in decreasing ratio
$16K$, from a small multiple of $L$ to a large multiple of $Ks$,
rounding with slack. Expose the complement $H$ of the two holes,
then $V$, then the rest of $U$ outside the next two holes and
continue. Each block contributes nonnegatively to covariance by
conditional product association applied to the two conditional means.
At the step revealing $V$ the contribution is
\[
 \mathbb E_{H,I,J}\operatorname{Cov}_{V}
   (F(H,I,V),G(H,J,V))
\]
with independent copies $I,J$ in $U$. This follows by expanding
the conditional covariance of the means over the unrevealed edges.
The same identities hold with an infinite first block by product
association.

Let $A,B$ be the $H$-clusters of $3,4$. Require them to be
distinct, both reaching $U$, and exclude any other $H$-component
incident to both holes. In $H+I$ require $1,2$ attached to
$A,B$ respectively, and in both $H+I,H+J$ require $A,B$ separate.
Then both functions of $V$ agree with the indicator of joining
$A,B$ in $H+V$. Indeed after contracting $H$ a simple path from
$A$ to $B$ cannot switch holes at any interior vertex.
Their conditional covariance is the probability of joining in
one copy $S$ of $V$ and failing in an independent copy $D$.

We detail the trial giving these conditions. Before excluding the
extra component, arrange the attachments in $H+I$, a join in
$H+S$ and failure in both $H+I+D,H+J+D$. Use alternating arms in
\[
 [Cs,u/4]\text{ in }I,\qquad [4u,b]\text{ in }H,\qquad
 [16b,c'L]\text{ in }H
\]
with $C$ large, $c'$ small and endpoint scales chosen with ample
slack. We recall the precise separation used here. In each annulus
expose the middle and the two collar explorations of
\cite[Section~5.2, Definition~7 and Theorem~8]{gmm-2026}.
We use separation on both rims simultaneously, for the endpoints
of \emph{all} petals of the two explored flower domains. The
distance between distinct endpoints is at least a fixed fraction
of the corresponding rim scale. Between consecutive exits the
accessible face has a connected exposed boundary chain of the
corresponding colour. The exploration stops on that boundary,
leaving the accessible side unqueried
\cite[Figure~10 and Section~5.2]{gmm-2026}. Keep two through
interfaces directed outwards with primal on the left, their
adjacent primal and dual walks, and separated end intervals on
both rims. This observable success has probability at least a
constant times the ordinary arm probability. Indeed separated
alternating arms yield at least four through interfaces, one
between each consecutive pair by planar separation. They traverse
the middle and are followed in both collars. Their orientations
alternate, and the selected two have distinct adjacent intervals
of each colour at both rims. We keep the observable success alone,
leaving the unqueried bonds independent.

The terminal strips can be attached to the exposed petals with
fixed positive probability. Start at a straight subinterval of each
separated interval away from its ends and corners. Continue a narrow
rectangle across the rim past the collar in the accessible face,
stopping the crossing at first contact with the petal. For this
comparison one can sample fresh bonds behind its contour. From the
primal side an exposed switch either joins the primal vertices or
turns around the near vertex already on the chain. Hence first
contact needs no bond behind the contour. The dual rule is the
same. Keep the two sides separate at a pinch. Straighten the
terminals to the four axes in a fixed-ratio gap by interpolating
their cyclic angles with ordered lifts, with primal east and west.
The gaps stay bounded below. Connect by overlapping rectangles
and transverse crossings, using circuits at junctions.
At the inner and outer ends attach the respective marks to the
two primal legs and join the dual legs by a chord separating the
marks. Either assignment is possible by moving the two points in
the end disk with its rim fixed. The outer drawing avoids infinity.
Point arms to surrounding circuits cost a constant times $M$ in
all. Drawings with slack cover compact separated shapes by finitely
many choices.

In the gap about $u$ straighten at $u/2$ and $2u$. Continue the
four legs straight through in $H+I$. In $H+J$ join the two
incoming dual legs across $U$ by a vertical chord. Use common
dual junction circuits outside $U$ and separate overlapping
crossings across its boundary in the two copies.
In the gap about $b$ straighten at $2b$ and $12b$.
Continue the horizontal primal legs, branching at $(\pm3b,0)$
up to $(\pm3b,6b)$ and then horizontally through $V$ in $H+S$.
Continue the vertical dual legs straight in $H+D$. With narrow
strips the only crossing of opposite demands at the switch is
inside $V$ in different copies. On the joint product of all
remaining bonds, same-colour demands are positively associated
and opposite colours use disjoint variables. Each overlapping
rectangle across a hole rim uses its ordinary product marginal.
No individual bond landing is prescribed.

In each failed copy the dual closure separates the two outer
anchors. Indeed in the outermost arm annulus slide the two dual
walks onto their adjacent medial strands away from primal vertices
and replace the end joins by simple chords. Each replacement changes
the winding parities at the two middle anchors by the same amount.
On the resulting simple loop one outward strand is traversed
backwards and the other forwards, putting their left primal
anchors on opposite sides. The spectators reach the anchors in
$H$. Their paths to the inner marks in $H+I$ also show that both
$H$-clusters reach $U$. Thus all required events before exclusion
cost at least $c_0 M p(s,L)$ by quasi-multiplicativity, uniformly
in $K$ since the only growing intervening ratio is paid by the
middle arm event.

Finally an extra bridging component gives three distinct primal
traversals in $[4u,b]$ in $H$, separated by duality in the intervening
sectors, hence five arms of order $10101$. By
\cite[Propositions~6.6 and~6.8]{DMT} this costs at most
$C K^{-\delta}p(4u,b)$ for some $\delta>0$. In the ordinary marginal
$H+I+D$ the two distinct clusters carrying the marks force four
arms in the other two annuli and the short point arms in disjoint
boxes. Independence and quasi-multiplicativity thus bound the
rejection by $C K^{-\delta}M p(s,L)$. Fix $K$ to absorb it. Summing
the retained contributions proves \eqref{sharp:bond}.

\subsection{Arbitrary numbers of thermal fields}

For $1<q<4$ use the unit $\ve$ of Section~\ref{sec:null}.
For $q=1$ use Proposition~\ref{sharp:perc}. Call a puncture
restricted here if its input is a finite sum of descendants of
$\Omega$ or $\ve$, allowing the vectors themselves. All other
punctures can have arbitrary finite inputs and names.

\begin{theorem}\label{sharp:tree}
In the setting of Theorem~\ref{crossing:theorem} one may use
independent sharp dimension cutoffs on every internal edge if
either
\begin{enumerate}[label=(\roman*)]
\item at most three punctures are unrestricted, or
\item the positions of all unrestricted punctures in the root chart
are independent of the internal depths and twists.
\end{enumerate}
Use the transported slopes of the tree. The fully contracted terms
are absolutely summable, even separating spins and log powers.
On compact families with strict clearances and bounded depths the
error at dimension cutoffs $R_e$ is $O(\sum_e e^{-c_0 R_e})$
for some $c_0>0$, also with fixed derivatives in the indicated
family. In particular \(Y(\ve,z)v\), with the finite state \(v\) at the
disk center, converges sharply against finite spectators exterior
to a disk containing \(0,z\) with positive clearance.
\end{theorem}

\begin{proof}
Two ingredients are needed. We obtain a finite list of fractional
parts and log degrees in each slot. We then continue around each
disk at arbitrary imaginary depth, without reducing its radius.

\paragraph{The fractional parts.}
Let $W$ be generated by finitely many homogeneous states under the
two Virasoro actions. Enlarging the seeds to their span under
nonnegative modes gives a finite-dimensional space $U$ by positive
energy and local finiteness. Negative words on $U$ span $W$ by
the commutation relations. We claim that all graded outputs of
$Y(\ve,z)W$ belong to another such finitely generated space.

Put $h=3t/4-1/2$, $Y=Y(\ve,z)$ and $\mathcal D=z\partial_z$.
By \eqref{algebra:ward} and the vector null relation,
\begin{align}
 [L_j,Y]&=z^j(\mathcal D+(j+1)h)Y,\label{sharp:comm}\\
 \mathcal D(\mathcal D+t-1)Yv-tY L_0v
 &= t\sum_{m\ge1} z^m L_{-m}Yv
    +t\sum_{n\ge1} z^{-n}Y L_n v .\label{sharp:null}
\end{align}
Indeed expand the field $1/(w-z)$ at zero and infinity for
$L_{-2}\ve$, multiply by $z^2$ and use the commutator at $-1$
to replace $Y L_{-1}v$. Above one, the vector null relation
follows from \eqref{null:bpz} by the translation and Ward
identities and ordinary separation. All formulas are grade by
grade, also in the other chirality.

For each generalized weight pair $(u,\bar u)$ in $U$ take the output spaces
of weights $(v',\bar v')$ satisfying both equations
\[
 (v'-h-u)(v'-h-u+t-1)=tu,\qquad
 (\bar v'-h-\bar u)(\bar v'-h-\bar u+t-1)=t\bar u .
\]
There are finitely many such spaces in the given sector. Generate
$W'$ from them by all modes. Modulo $W'$ induct first on output
dimension and then on input dimension in $U$. The right sides of
\eqref{sharp:null} and its reflection vanish by induction.
By \eqref{algebra:prod} the first operator on the left, including
the $L_0$ term, is the scalar difference of the two sides of the
first quadratic plus a nilpotent on the matrix of coefficients.
Indeed $\mathcal D$ acts by $v'-h-u$ plus the difference of
the commuting output and input nilpotents, and the additional
input nilpotent from $L_0$ commutes with both. If either quadratic
fails, the corresponding operator is invertible. Otherwise the
output is already in $W'$. This proves the assertion on $U$.
Equation~\eqref{sharp:comm} commutes any remaining negative words
through $Y$, with differentiation preserving the coefficient
space. A descendant in the first slot works as well. For
$L_{-1}$ differentiate, and for $L_{-j}$, $j\ge2$, move
$(w-z)^{1-j}$ to zero and infinity by \eqref{algebra:ward}.
This reduces the word length with the input and output modes
acting within $W$ and $W'$. The vacuum starts with the identity.

Each internal cut has a side with at most one unrestricted
puncture. In (ii) two such punctures in a moving disk would have a
nonzero difference multiplied by the edge slope. Compute the state
of the chosen side against any fixed opposite grade, in reciprocal
coordinates if necessary. Translate its unrestricted puncture to
zero, or use a vacuum at a vacant origin if all punctures are
restricted. Apply the successive
three-leg construction of Section~\ref{sec:crossing} to the
remaining restricted punctures, ordered by radius. At each step
the space just proved to contain the outputs is invariant under
the intervening windows and slope actions. Undoing the translation
also preserves it grade by grade, since the change on the dual at
infinity uses nonnegative modes whose adjoints preserve the space.
Ties of radii follow by continuity,
taking the sum of the finitely many spaces for the possible orders.
Thus the state belongs grade by grade to a fixed finitely generated
space, since at each grade the smooth limit stays in that subspace.
This argument uses only finite tests at the cut. It holds at all
real values of the remaining slots before their own extractions.

Negative words shift dimensions by integers and intertwine
$N=\rho I-H$ at the respective grades. Consequently the dimension
in this slot belongs to a finite union of $\gamma+\Z_{\ge0}$,
$0\le\gamma<1$, and the log degree is bounded by a fixed $d_*$.
Here $\gamma$ and $d_*$ may depend on the inputs and the cut.
Use adjunction for a bound from the opposite side. Coincident
roots and Jordan extensions require no exclusions.

\paragraph{Continuation of the positions.}
We work in translated projective coordinates. By moving negative
modes as above and deleting vacua, it suffices to continue amplitudes
of thermal primaries and unrestricted states. Indeed a contour at
a restricted leg transfers modes of index at least $-1$ to the
other legs. Translations there are derivatives and nonnegative
modes preserve the corresponding finite seed spaces or lower
the descendant level, with zero modes preserving that level.
Thus the total level on restricted legs decreases at each
reduction. Rational coefficients have poles only on diagonals.
Take the unrestricted states together with their nonnegative-mode
spans. If needed use a fixed projective change sending infinity
to a finite point, with pole outside the bounded finite placements
of both coordinate systems.

Write $y$ for all thermal positions and their independent reflected
variables, and $p$ for the other positions and their reflections.
For the finite vector $F$ of primary thermal amplitudes the null
equations and the Ward expansion at every other puncture give
\begin{equation}\label{sharp:system}
 \partial_{y_i}^2 F
  =\sum_j A_{ij}\partial_{y_j}F+\sum_k B_{ik}\partial_{p_k}F+C_i F .
\end{equation}
The matrices are rational with poles only at like-chirality
collisions. The terms beyond translations act by nonnegative
modes. The initial holomorphic germs come from
Theorem~\ref{crossing:theorem}.

In (i), with $m\le3$ unrestricted punctures, eliminate their
derivatives by the global fields $1,w,\ldots,w^{m-1}$ in each
chirality. Their evaluation matrix is Vandermonde. The vector
of square-free $y$-derivatives of $F$ now obeys a first-order
matrix system in all coordinates. Indeed repeated $y$-derivatives
are reduced by \eqref{sharp:system}, decreasing total order at
every reduction. To differentiate in $p$ use the global equations
first. To continue the germ off the diagonals, solve the linear
system along a path with small constant offsets
in all coordinates and initial values from the germ. The resulting
holomorphic germs agree locally by uniqueness. More explicitly,
the system holds on the propagated germs by analytic continuation
in the path parameter along each straight segment, starting on a
short interval where the germs are the original ones.

In (ii) only the $y$ variables have to move, and $m$ is arbitrary.
Retain the $p$ derivatives in \eqref{sharp:system}. The derivative
of a square-free component indexed by $S$ in any $y$ direction
reduces to a finite sum of
\[
 A(y,p)\partial_p^\nu F_{S'},\qquad
 2|\nu|+|S'|\le |S|+1,\qquad F_{S'}=\partial_{y_{S'}}F .
\]
This follows by giving a spectator derivative weight two. Each
reduction still decreases the unweighted order. Along any finite
piecewise analytic path of the thermal variables avoiding the collisions,
iterate this linear differential system by ordered integrals,
again with small constant offsets. In $n$ factors there are at
most $(n+\# y)/2$ spectator derivatives by telescoping. On a
fixed smaller spectator polydisk each costs $O(n+1)$, dividing
the available radius loss equally among all derivatives and
applying Cauchy's bound to the current product. Coefficients
are bounded on the larger tube. Including the finite choices and
the simplex volume, the $n$th term is bounded by
\[
 C(C(1+\text{path length}))^n (n+1)^{(n+\# y)/2}/n! .
\]
This series converges normally. To identify the continuation,
observe that on each segment the ordered
series is holomorphic also in the final segment parameter in
a neighborhood of the real segment. Near its start the Taylor
recursion agrees with the given germs. Hence the differential
identities persist by the identity theorem, including equality
of offset derivatives with the position derivatives of the
propagated germs. In particular, the derivative in the path
parameter equals the velocity contracted with the offset
derivatives, so nearby germs agree under translation of the
offsets. This also proves local dependence on the fixed spectator
data. Piecewise analytic paths suffice for continuation on depth
domains, since these include the images of polygonal paths there.

In both cases substitute $e^{-z_e+\ii\theta_e}$ and
$e^{-z_e-\ii\theta_e}$ in the two coordinate systems.
By strict clearance neither system has a collision on the product
$\Re z_e>-\eta$, with some $\eta>0$, also on small shape and twist
neighborhoods preserving the hypotheses. Positions factor at the
first separating vertex. The slope actions are entire in the
lifted depths. The monodromy theorem therefore gives a single
holomorphic function on that simply connected product by
continuation from the real germ.

\paragraph{Removing the windows.}
For a single slot write $\mathcal S f(z)=f(z+2\pi\ii)$ and
\[
 P(X)=\prod_\gamma(X-e^{-2\pi\ii\gamma})^{d_*+1}.
\]
We claim that $P(\mathcal S)$ kills the amplitude. With the
other slots real, each finite $Q_n$ from
\eqref{crossing:split}, after the exterior projections, is
annihilated by $P(\mathcal S)$ by the support just proved.
For every fixed $B$, these $Q_n$ converge to the amplitude
for sufficiently large $\Re z$ and $|\Im z|\le B$. Indeed
the contour split and its estimate hold in that strip on taking
$\Re z$ sufficiently large depending on $B$. Then the evaluation
point lies to the right of $\Gamma$, the transform bound
\eqref{crossing:transforms} absorbs the bounded displacement,
and the error is at most $C_B e^{2\Re z}(C_B e^{-\Re z})^n$.
The split identity extends there by continuation from real
evaluation points. Exterior isolating integrals are paid for by
\eqref{crossing:weight} as before. Choose $B>2\pi\deg P$.
Passing to the limit proves the claim first at large depths
and then everywhere by holomorphy, in every slot.

Project onto the relatively prime factors of $P$ by polynomials
in $\mathcal S$. On the factor for $\gamma$, multiplication by
$e^{\gamma z}$ reduces the equation to
$(\mathcal S-1)^{d_*+1}f=0$. Hence $f$ is a polynomial in $z$
of degree at most $d_*$ with periodic holomorphic coefficients.
Indeed its $d_*$th difference is periodic. Subtract $z^{d_*}$
times this difference divided by $(2\pi\ii)^{d_*}d_*!$ and
descend. These operations commute across slots. Thus the
amplitude is a finite sum of terms
\[
 e^{-\boldsymbol\gamma\cdot z} z^{\mathbf j}
   f_{\boldsymbol\gamma,\mathbf j}((e^{-z_e})_e)
\]
with $f$ holomorphic on a product of punctured disks of radii
$e^\eta$.

There are no negative Laurent powers. First work in one slot
with the others real. On any fixed bounded imaginary strip the
amplitude grows at most exponentially in $\Re z$ as $\Re z$
tends to infinity, by \eqref{crossing:weight} after exterior
projection. Each periodic coefficient uses only finitely many
shifts and polynomial and exponential factors. It has at most a
pole at zero by the same bound over a full period. The Laurent
expansion now agrees term by term with the real asymptotics by
uniqueness, excluding negative indices since $\gamma<1$.
These asymptotics after exterior projection follow also from
\eqref{crossing:split} at fixed $n$ beyond the desired precision.
Vanishing of the negative Laurent coefficients continues in the
remaining slots and is preserved by the operations there. Apply
this argument in each variable. The multiple Cauchy formula
therefore extends each $f$ to the whole polydisk.

On circles of any common radius strictly between $1$ and $e^\eta$
Cauchy's estimate gives exponential tails in each index. The
bounds are local on the shape and twist neighborhoods, using
compactness on one period and finitely many shifts. Fourier
extraction on smaller twist strips gives an additional exponential
bound in the absolute spins. By uniqueness, successively in each
real depth, the coefficients are the joint ones of
Lemma~\ref{crossing:extract}, hence the full contractions in
\eqref{crossing:edge} with the multiplier removed. Smaller
neighborhoods allow all fixed derivatives. This proves the
theorem.
\end{proof}

\section{A singular vector visible on five sites and a logarithm on six}
\label{logs4:section}

Here we also use the one-sign neutral sum and the mixed four-spin
formula of \cite[Sections~2 and~5]{Four}, with their square-lattice
inputs. We give a different nonvanishing argument for the first case
of \cite[Theorem~1.1]{QuadLogs}, using only the orders at the three
punctures. It allows us to identify the whole quadratic coefficient.

Use two shared names $A,B$. Let $u$ be the projection of a pair
$A,B$ at unit separation onto $(2,0)$ at four states. For instance
take the sites $\pm1/2$ in the cap. Set
\[
 s=(L_{-1}^3-4L_{-2}L_{-1}+2L_{-3})u,\qquad b=B(u,u).
\]
Here $B(\cdot,\cdot)$ denotes the bilinear form, independently of
the name $B$.
\begin{proposition}\label{logs4:quadratic}
At $q=4$ we have $b=1/128$. On the entire two-name grade $(5,3)$,
\[
 N^3=0,\qquad N^2 x=\frac{B(s,x)}{27b}\,s,\qquad s\ne0 .
\]
Thus there is exactly one block of length three. For ordinary triples
$W=(A,A,B)$ in the two identical cap charts the coefficient of
$T^2 e^{-5T+3\ii\theta}$ is
$B(s,[W]_{5,3})^2/(54b)$, nonzero on an open dense set of triples.
The exact partition has block sizes four and two.
\end{proposition}

\begin{proof}
We take $t\downarrow1$ through irrational parameters avoiding the
countably many accidental rate equalities. We use convergence of
a separated group of terms at fixed spin as in
Proposition~\ref{fourtree:continuation}. Indeed take $Q_n$ large
enough that the terms in question are unchanged. The finite
exponential polynomials converge with all derivatives. The projection
to a group isolated at the limit is continuous, by a contour of the
resolvent of differentiation on the initial data of the common
order equation there. This also applies to derivatives of fixed
separated tests. In particular a single isolated simple term stays
log-free, and finite matrix rank bounds at that term pass to four.

\paragraph{The two bottom lines.}
For one and two shared names the grades $(d,0)$ and $(A_2,0)$,
respectively, are log-free of rank at most one. For one name use
Lemma~\ref{reset:heads} below four and pass its rank bound
through the isolated lowest dimension.
For two names the first possible count is two. Both visiting cycles
must separate the names, so each uses just one chord. The two-edge
tree is a path with the names at the ends. There is only one cyclic
order. In particular a private exterior junction cannot occupy a
further live vertex of that colour. Behind a complete edge it is
already separated from all inner vertices, and parity follows via
either shared name. Thus after the outer checks the inner prescription
is unique up to cyclic relabelling of the tips. The simple angular
ground gives a single row functional on the direct sum of the lists.
At larger counts keep the full outer bits and offsets. Closing a
cycle tests agreement of both outer shared names with the common
inner bit independently of the row. Failed completions contribute
zero, so all rows use the same unchanged-test transfer as in the
proof of Lemma~\ref{reset:heads}.
For both claims higher counts have no homogeneous solution at the
given order, and transport to the plane in \eqref{shell:plane}
uses only the unchanged row, with no positive jet. This proves the
bounds before passage to four.

The one-name line is normalized by the two-point function. For two
names take $0,z,1,\infty$, with the infinity frame. Subtract the
two-sign moment $XXYY$ from $XXXX$ for distinct nonconstant sign
characters $X,Y$. Colouring gives precisely the sum of the two
crossed partitions. After multiplication by $|z|^{1/4}$ its scalar
coefficient of order two is $1/64$. Indeed the pure expression is
\[
 \tfrac12\bigl(|1-z|^{1/4}+|1-z|^{-1/4}
                 +|z|^{1/2}|1-z|^{-1/4}\bigr).
\]
In the mixed formula write $w=e^{\pi\ii\tau}=z/16+O(z^2)$.
The factor $|(1-z)^{-1/8}/\theta_3|^2$ has holomorphic factor
$1+O(z^2)$. The scalar $|w|^2$ terms of the numerator cancel
between $(a,k)=(\pm1,0),(0,\pm2)$, and the terms of order
$1/2$ shift only by integers. The two crossed scalar coefficients
are equal by exchanging the short sites. Indeed translation of the
short pair at fixed shape affects only higher orders, and rotation
preserves the scalar. Thus each is $1/128$. Equivalently in the
two caps the bottom coefficient is
$b|x_1-x_2|^{2-2d}|y_1-y_2|^{2-2d}$ by translation, scaling and
rotation on each cap. The bottom state $u$ is primary, by minimality.

\paragraph{The singular vector couples.}
Let $G(z)$ be the correlation of $u$ at zero with
$A(z),B(1),A(\infty)$, where the letters prescribe shared
incidences. This is a nonnegative real analytic function off
$0,1$. Indeed it is the leading limit of positive five-site
densities. It is nonzero. Fuse the two $A$ sites in a reciprocal
chart. The bottom term replaces them by one $A$ with coefficient
$2^{1/4}$ after removal of the separation power. This follows
from the one-name rank just proved, testing against a single site
by the three-distinct-sign moment of \cite[Section~5]{Four},
which selects the all-connected triple. The remaining pairing is
nonzero by $b>0$. The two extractions commute by simultaneous
expansion.

The same expansions, now only using the lower bounds on the
orders, give for arbitrarily small $\delta>0$
\[
 G(z)=
 \begin{cases}
 O(|z|^{-d-\delta})& z\to0,\\
 O(|1-z|^{2-2d-\delta})& z\to1,\\
 O(|z|^{-d+\delta})& z\to\infty .
 \end{cases}
\]
At zero the combined insertion still has two shared names, hence
order at least $2$, against input dimension $2+d$. At one the two
distinct sites also have two shared names. At infinity the equal
pair has one, so its order is at least $d$ before removing the
two site dimensions, and inversion pays $|z|^{-2d}$.

Suppose the pairing of $s$ with triples of this type vanished
identically. In physical exterior coordinates put $h=1/16$ and
\[
 D_j=\sum_v v^{-j}\big((j-1)h-v\partial_v\big).
\]
Contour deformation gives $(D_1^3-4D_2D_1+2D_3)G=0$ and by
reality its conjugate, differentiating before fixing the other
points. The site at infinity drops out. To see the ordinary
differential equation explicitly, leave the second finite site at
$y$ until differentiation. After a word of degree $a$ the
holomorphic homogeneity in $z,y$ is $-1-h-a$. Thus at $y=1$ the
next $D_j$ acts by
\[
 z^{-j}\bigl((j-1)h-z\partial_z\bigr)
       +(j-1)h+1+h+a+z\partial_z .
\]
Zero is a regular singularity, with indicial polynomial
$-(p+1)(p^2-4h)$. The three roots are $-1,-1/2,1/2$.

On a slit neighbourhood the two equations express $G$ as a
constant linear combination of products of Frobenius solutions
and their conjugates. Indeed solve first in the holomorphic
variable in the complexified germ, then in the other variable.
Each root gives a solution starting at its own power, with any
resonant logarithm at higher power. In order of increasing sum
of the two roots, every product of negative sum is excluded by
the bound at zero. For a fixed sum the leading angular frequencies
are distinct. The two products of sum zero have frequencies
$\pm1$, so their combination must vanish by nonnegativity.
Only the squared modulus of the solution starting at $1/2$
can remain. In particular $G\to0$ at zero and
$G\partial\bar\partial G=|\partial G|^2$ there off the puncture.
Real analyticity extends the identity throughout the punctured
plane. Hence $G$ is subharmonic where positive, and also at its
zeros since they are minima. It tends to zero at all three
punctures, contradicting the maximum principle. This proves
nonvanishing. A common dilation moves the finite exterior points
outside the unit circle before reciprocation.

\paragraph{The collision.}
With two shared names, in spin three the only rates approaching five are
\[
 \alpha=A_2+3,\qquad \beta=A_2+2t+1,\qquad \gamma=A_3+t/2 .
\]
Indeed at count two the initial spins in \eqref{shell:shift}
must be $0,4$ and at count three only $3$ works. All three
terms are log-free at our generic parameters. Here are details
of the small rank argument. At irrational $t$ the strict drop
condition in Lemma~\ref{shell:disk} forces the drop to be in
the middle with opposite frequencies, hence total spin zero.
For nonzero spin only the unshifted constant-frequency orbit
can supply a homogeneous solution. At the unshifted origins
$(2,4),(3,3)$ (count and spin) there is no lower forcing and
the survival projection is semisimple. At $\beta$ the sole
positive shift is one from spin four. At $A_2+j$ in spin $j$,
$1\le j\le3$, only maximal holomorphic shifts from the scalar
occur. In both inductions, first on shift and then on count,
a highest positive log degree would therefore be homogeneous
and is absent.

Moreover the rank at $\alpha$ is at most three. All transported
rows there factor through the scalar ground row applied to
holomorphic push words of total index three. Indeed a test
annihilating these words gives zero under every positive jet by
the same induction, since successive jets compose, and exits
with unchanged test use lower counts. There is no homogeneous
remainder. This includes the exterior chart in \eqref{shell:plane}.
Factoring a germ through degree four into the flows of
$z^{j+1}\partial_z$, $j=1,2,3$, in order by successive removal of
coefficients gives only the partitions of three.
Proposition~\ref{algebra:detection} transfers this rank bound
to the full grade.

Let $u_t,b_t$ be the corresponding pair projection and its norm
at $A_2$, and $F_t(X)$ the column of pairings against $X$ of
$L_{-1}^3u_t,L_{-2}L_{-1}u_t,L_{-3}u_t$. These converge by the
isolated ground projection and contour adjunction. Put
$g=A_2/2$, $e=t-1$, $S=(1,-4,2)^\top$. The descendant Gram
matrix divided by $b_t$ is
\[
 K=\begin{pmatrix}
 6(2g)(2g+1)(2g+2)&(18g+6)2g&24g\\
 (18g+6)2g&(4g+c/2+4)2g&10g\\
 24g&10g&6g+2c
 \end{pmatrix}.
\]
Direct expansion gives $\det K=-3888e^2+O(e^3)$ and
$\operatorname{adj}K|_{e=0}=36SS^\top$. Thus these descendants
exhaust the generic grade and its coefficient $X_\alpha$ on
two caps $X,Y$ satisfies
\[
 e^2 X_\alpha=e^2 F_t(X)^\top K^{-1}F_t(Y)/b_t
 \longrightarrow -B(s,x)B(s,y)/(108b),
\]
where $x,y$ denote the endpoint grade projections.
On the grouped signal apply
$(\partial_T+\beta)(\partial_T+\gamma)$, then pass to four.
The remaining multiplier is
$(\beta-\alpha)(\gamma-\alpha)=-4e^2+O(e^3)$.
The limit polynomial times $e^{-5T}$ therefore has constant
second derivative after removal of this exponential, equal to
$B(s,x)B(s,y)/(27b)$. Equation~\eqref{algebra:log} and
nondegeneracy, using Proposition~\ref{fourstress:pair} at four,
give the assertion. Analyticity and the preceding
nonvanishing argument give the open dense set. The square is
bilinear, for a single Fourier coefficient.
\end{proof}

\paragraph{Five sites.}
Using also the spin comparison of \cite{Four}, the eleven
no-singleton densities are linearly independent as functions.
Up to a simultaneous permutation of the three sign characters,
the ten possible nonzero sign moments have a repeated
triple of one character and two other distinct characters.
Testing their identity term at each pair gives the same nonzero
three-sign constant times the incidence of pairs in triples.
On complementing triples this matrix $M$ records disjointness of
pairs, so $M^2=2I-M+\mathbf 1\mathbf 1^\top$ and $M$ is invertible.
On the other hand the scalar order-two projection at a fixed
pair followed by the above singular Ward operator annihilates
all spin moments. At weights $(1,1)$ the spin comparison has only
untwisted integer-weight sectors. Weight one in either positive
oscillator space is primary since $L_{-1}$ kills weight zero.
The singular word has zero norm by $K$ and hence vanishes.
Its nonzero value on the exact $3+2$ partition supplies the
eleventh direction.

\section*{AI assistance}
AI tools assisted with developing and checking the mathematical arguments
and with drafting and editing this manuscript. Selected deductions were
also checked in Lean. These checks cover parts of the argument only.

\end{document}